\IfFileExists{revtex4-2.cls}{%
  \documentclass[aps,prl,twocolumn,superscriptaddress,nofootinbib,longbibliography,floatfix]{revtex4-2}%
  \newif\ifrevtex\revtextrue
}{%
  \documentclass[twocolumn,10pt,letterpaper]{article}%
  \newif\ifrevtex\revtexfalse
}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{bm}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{etoolbox}
\usepackage{booktabs}
\usepackage{float}
\usepackage{graphicx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{linkblue}{rgb}{0,0.5,0.9}
\definecolor{equationred}{rgb}{1,0,0}
\definecolor{emailgreen}{rgb}{0,0.35,0.20}

\ifrevtex
\else
  \usepackage[letterpaper,textwidth=7.05in,textheight=9.3in,columnsep=0.25in,headsep=0pt,headheight=0pt]{geometry}
  \usepackage[numbers,sort&compress]{natbib}
  \usepackage{titlesec}
  \titleformat{\section}{\centering\normalsize\bfseries}{\thesection.}{0.6em}{}
  \titleformat{\subsection}{\centering\normalsize\bfseries}{\thesubsection.}{0.6em}{}
  \titlespacing*{\section}{0pt}{14pt plus 2pt minus 2pt}{8pt}
  \titlespacing*{\subsection}{0pt}{10pt plus 2pt minus 2pt}{6pt}
  \makeatletter
  \def\@author{}
  \renewcommand{\author}[1]{\g@addto@macro\@author{\vskip3pt{\normalsize #1\par}}}
  \newcommand{\email}[1]{%
    \g@addto@macro\@author{{\small
      \href{mailto:#1}{\textcolor{emailgreen}{\nolinkurl{#1}}}\par
    }}%
  }
  \newcommand{\affiliation}[1]{\g@addto@macro\@author{{\small\itshape #1\par}}}
  \newsavebox{\absbox}
  \renewenvironment{abstract}{\global\setbox\absbox\vbox\bgroup\hsize=0.84\textwidth\small\noindent\ignorespaces}{\par\egroup}
  \renewcommand{\maketitle}{%
    \twocolumn[%
      \begin{@twocolumnfalse}
        \begin{center}
          {\large\bfseries\@title\par}\vskip 10pt
          {\@author\par}\vskip 6pt
          {\small(Dated: \@date)\par}\vskip 9pt
          \usebox{\absbox}\par
        \end{center}
        \vskip 12pt
      \end{@twocolumnfalse}]%
  }
  \makeatother
  \newenvironment{acknowledgments}{\par\medskip\noindent\textit{Acknowledgments.---}\ignorespaces}{\par}
\fi

\usepackage[
  colorlinks=true,
  linkcolor=linkblue,
  citecolor=linkblue,
  urlcolor=linkblue
]{hyperref}

\AtBeginDocument{%
  \let\originaleqref\eqref
  \renewcommand{\eqref}[1]{%
    \begingroup
    \hypersetup{linkcolor=equationred}%
    \textcolor{equationred}{\originaleqref{#1}}%
    \endgroup
  }%
}

\ifrevtex
  \makeatletter
  \patchcmd{\@email}
    {\href{mailto:#2}{#2}}
    {\href{mailto:#2}{\textcolor{emailgreen}{#2}}}
    {}
    {\PackageWarning{manuscript}{REVTeX email-color patch failed}}%
  \makeatother
\fi

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\SR}{\operatorname{SR}}
\newcommand{\SN}{\operatorname{SN}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\PT}{\Gamma}
\newcommand{\Fd}{F_d}
\newcommand{\cZ}{\mathcal{Z}_{\mathrm{cert}}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cP}{\mathcal{P}}

\newcommand{\cH}{\mathcal{H}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\ED}{E_D}
\newcommand{\KD}{K_D}
\newcommand{\EC}{E_C}
\newcommand{\Qtw}{Q^{\leftrightarrow}}
\newcommand{\Ptw}{P^{\leftrightarrow}}
\newcommand{\seed}{\rho_\ast}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\braket}[2]{\langle #1|#2\rangle}
\newcommand{\ketbra}[2]{|#1\rangle\!\langle #2|}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\hb}{h_2}
\DeclareMathOperator{\CP}{CP}
\DeclareMathOperator{\SEP}{SEP}

\DeclareMathOperator{\vect}{vec}

\newcommand{\heading}[1]{\par\medskip\noindent\textit{#1.---}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\newtheorem{definition}{Definition}

\newtheorem{problem}{Open Problem}
\newtheorem{remark}{Remark}
\newcommand{\qedsymbol}{\ensuremath{\square}}
\ifcsname proof\endcsname\else
\newenvironment{proof}[1][Proof]{\par\noindent{\itshape #1.}\hspace{0.5em}\ignorespaces}%
  {\leavevmode\unskip\penalty9999\hbox{}\nobreak\hfill\quad\hbox{\qedsymbol}\par\medskip}
\fi
\newenvironment{restate}[1]{\par\medskip\noindent\textbf{#1.}\hspace{0.5em}\itshape\ignorespaces}{\par\medskip}

\newcommand{\SMstart}{%
  \clearpage
  \ifrevtex\onecolumngrid\else\onecolumn\fi
  \setcounter{secnumdepth}{2} 
  \setcounter{section}{0}
  \renewcommand{\thesection}{S\arabic{section}}
  \renewcommand{\thesubsection}{S\arabic{section}.\arabic{subsection}}
  \setcounter{equation}{0}
  \renewcommand{\theequation}{S\arabic{equation}}
  \renewcommand{\theHequation}{SM.\arabic{equation}}
  \renewcommand{\theHsection}{SM.\arabic{section}}
  \renewcommand{\theHsubsection}{SM.\arabic{section}.\arabic{subsection}}
\setcounter{theorem}{0}
\renewcommand{\thetheorem}{S\arabic{theorem}}

\setcounter{lemma}{0}
\renewcommand{\thelemma}{S\arabic{lemma}}

\setcounter{proposition}{0}
\renewcommand{\theproposition}{S\arabic{proposition}}

\setcounter{corollary}{0}
\renewcommand{\thecorollary}{S\arabic{corollary}}

\setcounter{definition}{0}
\renewcommand{\thedefinition}{S\arabic{definition}}

\setcounter{conjecture}{0}
\renewcommand{\theconjecture}{S\arabic{conjecture}}

\setcounter{problem}{0}
\renewcommand{\theproblem}{S\arabic{problem}}

\setcounter{remark}{0}
\renewcommand{\theremark}{S\arabic{remark}}

\def\theHtheorem{SM.\arabic{theorem}}
\def\theHlemma{SM.\arabic{lemma}}
\def\theHproposition{SM.\arabic{proposition}}
\def\theHcorollary{SM.\arabic{corollary}}
\def\theHdefinition{SM.\arabic{definition}}
\def\theHconjecture{SM.\arabic{conjecture}}
\def\theHproblem{SM.\arabic{problem}}
\def\theHremark{SM.\arabic{remark}}
  \setcounter{figure}{0}
  \renewcommand{\thefigure}{S\arabic{figure}}
  \renewcommand{\theHfigure}{SM.\arabic{figure}}
  \setcounter{table}{0}
  \renewcommand{\thetable}{S\arabic{table}}
  \renewcommand{\theHtable}{SM.\arabic{table}}
}

\begin{document}

\title{The composition of any two PPT channels is key breaking}

\author{Siddhartha Das}
\email{das.seed@iiit.ac.in}
\affiliation{q4i, Centre for Quantum Science and Technology (CQST) and Center for Security, Theory and Algorithmic Research (CSTAR), International Institute of Information Technology, Hyderabad, Gachibowli, Telangana 500032, India}

\author{Stefan B\"{a}uml}
\email{stefan.baeuml@fu-berlin.de}
\affiliation{Dahlem Center for Complex Quantum Systems, Freie Universit{\"a}t Berlin, 14195 Berlin, Germany}

\author{Karol Horodecki}
\email{karol.horodecki@ug.edu.pl}
\affiliation{Institute of Informatics, National Quantum Information Centre, Faculty of Mathematics, Physics and Informatics, University of Gda\'{n}sk, Wita Stwosza 57, 80-308 Gda\'{n}sk, Poland}

\begin{abstract}
Positive-partial-transpose (PPT) channels can carry secret key, yet the composition of any two finite-dimensional PPT channels has zero secret-key-agreement capacity. We prove this under arbitrary adaptive protocols with unlimited two-way public communication. One fixed two-qutrit PPT state activates entanglement distillation from every finite-dimensional state with negative partial transpose (NPT), using an input-dependent finite number of helper copies. For every integer \(N\ge1\), we construct a four-dimensional NPT channel with private information above \(1/100\) bit per use for which no initially unassisted adaptive protocol with at most \(N\) calls produces an entangled two-qubit state, even with postselection. We also prove that the two-way assisted quantum and secret-key-agreement capacities are continuous at their respective zero-capacity channels and throughout the set of qubit-to-qubit channels. Together, these results delineate the operational separation between entanglement and secrecy, revealing how channel composition, auxiliary resources, and finite-use constraints govern their utility for communication.
\end{abstract}

\maketitle

\heading{Introduction}
Distributing Bell pairs and establishing secret keys are basic tasks
of a quantum network. Bell pairs enable quantum teleportation, while
secret keys protect classical messages. Entanglement distillation and
key distillation extract these resources from noisy shared states
using local operations and classical communication
(LOCC)~\cite{BBPSSW96,DW05,HHHO09}. Their achievable rates quantify how
much usable entanglement or secrecy a noisy resource can supply.
Network protocols combine channels in series and in parallel, with
quantum memories and public communication coordinating repeated
uses~\cite{DBWH21}. Understanding their limits therefore requires
identifying which structural properties of noisy channels constrain
entanglement and key distillation under composition and adaptive
processing, independently of the particular protocol used.

Bound entanglement, entanglement from which no Bell pairs can be
distilled by LOCC, shows why these limits depend on the task. States
with positive partial transpose (PPT) cannot yield Bell
pairs~\cite{HHH98}, yet some permit key
distillation~\cite{HHHO05,HHHO09}. Faisal recently constructed a
bound-entangled state with negative partial transpose
(NPT)~\cite{Faisal26}, resolving a long-standing existence
problem~\cite{DSSTT00,DCLB00}. Blakaj and coauthors proved that this
state also has zero distillable key~\cite{Blakaj26}. At the channel
level, Christandl's PPT-squared conjecture proposed that the
composition of any two PPT channels is entanglement
breaking~\cite{Christandl12,CMW19}. OpenAI's counterexample showed
that entanglement can survive the two stages~\cite{OpenAI26}. This
leaves a distinct operational question: whether serial PPT
composition nevertheless imposes a universal restriction on the
cryptographic usefulness of the entanglement that survives.

We prove that every serial composition of two PPT channels is key breaking, in all finite dimensions (Fig.~\ref{fig:scheme}). For arbitrary PPT channels $\Phi:A\to B$ and $\Psi:B\to C$,
\[
 \Ptw(\Psi\circ\Phi)=0,
\]
where $\Ptw$ is the secret-key-agreement capacity with unlimited two-way public classical communication. Theorem~\ref{thm:main} allows arbitrary adaptive local operations, local quantum memories, and intermediate dimension, starting without shared entanglement or secret key. Thus entanglement may survive two PPT stages, whereas secret-key capacity always vanishes.

\begin{figure}[t]
\centering
\begingroup
\def\PPTfigurewidth{\columnwidth}
\begingroup
\definecolor{pptInk}{RGB}{32,43,53}
\definecolor{pptBlue}{RGB}{47,91,132}
\definecolor{pptTeal}{RGB}{0,102,99}
\definecolor{pptGray}{RGB}{105,115,122}
\definecolor{pptSkin}{RGB}{250,229,211}
\definecolor{pptHair}{RGB}{78,57,47}
\resizebox{\PPTfigurewidth}{!}{%
\begin{tikzpicture}[
  x=1cm,y=1cm,
  font=\sffamily\fontsize{8}{9.5}\selectfont,
  text=pptInk,
  >={Latex[length=2.0mm,width=1.4mm]},
  quantum/.style={->,draw=pptInk,line width=0.75pt},
  channel/.style={
    draw=pptBlue,line width=0.85pt,fill=pptBlue!6,
    rounded corners=2pt,minimum width=14.5mm,
    minimum height=9mm,inner sep=1mm,align=center},
  person name/.style={
    font=\sffamily\bfseries\fontsize{8}{9.5}\selectfont,
    inner sep=0pt}
]
\path[use as bounding box] (0,-3.85) rectangle (8.45,1.30);

\draw[draw=pptBlue!55,fill=pptBlue!2,line width=0.6pt,
      rounded corners=3pt,dash pattern=on 2.3pt off 1.8pt]
  (1.60,-0.66) rectangle (6.85,0.70);
\node[font=\fontsize{10}{11.5}\selectfont] at (4.225,0.99)
  {$\mathcal N=\Psi\circ\Phi$};

\begin{scope}[shift={(0.50,0)},scale=0.90,
              draw=pptInk,line width=0.6pt,line cap=round,line join=round]
  \path[draw,fill=pptHair]
    (-0.29,0.77) .. controls (-0.48,0.65) and (-0.43,0.22) .. (-0.46,0.02)
    .. controls (-0.49,-0.13) and (-0.32,-0.16) .. (-0.20,-0.07)
    -- (0.23,-0.07)
    .. controls (0.39,-0.16) and (0.49,-0.10) .. (0.43,0.08)
    .. controls (0.46,0.43) and (0.43,0.72) .. (0.27,0.81)
    .. controls (0.09,0.93) and (-0.12,0.91) .. cycle;
  \path[draw,fill=pptBlue!28]
    (-0.44,-0.50) .. controls (-0.42,-0.22) and (-0.29,-0.15) .. (-0.14,-0.12)
    -- (0.14,-0.12)
    .. controls (0.29,-0.15) and (0.42,-0.22) .. (0.44,-0.50) -- cycle;
  \path[draw,fill=pptSkin]
    (-0.11,0.13) -- (-0.11,-0.12)
    .. controls (-0.07,-0.24) and (0.07,-0.24) .. (0.11,-0.12)
    -- (0.11,0.13) -- cycle;
  \path[draw,fill=pptSkin] (-0.30,0.40) ellipse (0.055 and 0.085);
  \path[draw,fill=pptSkin] (0.30,0.40) ellipse (0.055 and 0.085);
  \path[draw,fill=pptSkin] (0,0.43) ellipse (0.30 and 0.35);
  \path[draw,fill=pptHair]
    (-0.30,0.49) .. controls (-0.34,0.75) and (-0.13,0.87) .. (0.06,0.84)
    .. controls (0.29,0.85) and (0.39,0.66) .. (0.29,0.49)
    .. controls (0.17,0.53) and (0.12,0.66) .. (0.02,0.71)
    .. controls (-0.06,0.58) and (-0.17,0.53) .. cycle;
  \fill[pptInk] (-0.11,0.41) circle (0.020);
  \fill[pptInk] (0.11,0.41) circle (0.020);
  \draw[line width=0.4pt] (0,0.36) -- (-0.025,0.29) -- (0.02,0.29);
  \fill[red!18!pptSkin] (-0.19,0.30) ellipse (0.043 and 0.023);
  \fill[red!18!pptSkin] (0.19,0.30) ellipse (0.043 and 0.023);
  \draw (-0.10,0.23) .. controls (-0.04,0.17) and (0.04,0.17) .. (0.10,0.23);
  \draw[pptBlue,line width=0.5pt] (-0.29,-0.32) -- (-0.28,-0.50);
  \draw[pptBlue,line width=0.5pt] (0.29,-0.32) -- (0.28,-0.50);
\end{scope}
\node[person name] at (0.50,1.09) {Alice};
\coordinate (alice-quantum) at (1.02,0);
\coordinate (alice-public) at (0.50,-0.52);

\begin{scope}[shift={(7.95,0)},scale=0.90,
              draw=pptInk,line width=0.6pt,line cap=round,line join=round]
  \path[draw,fill=pptTeal!25]
    (-0.44,-0.50) .. controls (-0.42,-0.22) and (-0.29,-0.15) .. (-0.14,-0.12)
    -- (0.14,-0.12)
    .. controls (0.29,-0.15) and (0.42,-0.22) .. (0.44,-0.50) -- cycle;
  \path[draw,fill=pptSkin]
    (-0.11,0.13) -- (-0.11,-0.13) -- (0,-0.23)
    -- (0.11,-0.13) -- (0.11,0.13) -- cycle;
  \path[draw,fill=white] (-0.15,-0.12) -- (-0.04,-0.30)
    -- (0,-0.23) -- cycle;
  \path[draw,fill=white] (0.15,-0.12) -- (0.04,-0.30)
    -- (0,-0.23) -- cycle;
  \draw[pptTeal,line width=0.5pt] (0,-0.30) -- (0,-0.50);
  \path[draw,fill=pptSkin] (-0.31,0.40) ellipse (0.055 and 0.085);
  \path[draw,fill=pptSkin] (0.31,0.40) ellipse (0.055 and 0.085);
  \path[draw,fill=pptSkin] (0,0.43) ellipse (0.30 and 0.35);
  \path[draw,fill=pptInk]
    (-0.29,0.50) .. controls (-0.36,0.65) and (-0.31,0.77) .. (-0.18,0.78)
    -- (-0.27,0.87)
    .. controls (-0.14,0.92) and (-0.03,0.84) .. (0.03,0.84)
    .. controls (0.21,0.90) and (0.34,0.75) .. (0.31,0.58)
    -- (0.25,0.50)
    .. controls (0.20,0.62) and (0.16,0.65) .. (0.11,0.68)
    .. controls (-0.02,0.59) and (-0.14,0.60) .. (-0.24,0.57) -- cycle;
  \draw[line width=0.55pt] (-0.13,0.42) ellipse (0.105 and 0.087);
  \draw[line width=0.55pt] (0.13,0.42) ellipse (0.105 and 0.087);
  \draw[line width=0.55pt] (-0.025,0.43) -- (0.025,0.43);
  \draw[line width=0.55pt] (-0.235,0.45) -- (-0.29,0.47);
  \draw[line width=0.55pt] (0.235,0.45) -- (0.29,0.47);
  \fill[pptInk] (-0.13,0.42) circle (0.018);
  \fill[pptInk] (0.13,0.42) circle (0.018);
  \draw[line width=0.4pt] (0,0.36) -- (0.025,0.28) -- (-0.015,0.28);
  \draw (-0.10,0.22) .. controls (-0.04,0.16) and (0.04,0.16) .. (0.10,0.22);
  \draw[pptTeal,line width=0.5pt] (-0.29,-0.32) -- (-0.28,-0.50);
  \draw[pptTeal,line width=0.5pt] (0.29,-0.32) -- (0.28,-0.50);
\end{scope}
\node[person name] at (7.95,1.09) {Bob};
\coordinate (bob-quantum) at (7.43,0);
\coordinate (bob-public) at (7.95,-0.52);

\node[channel] (phi) at (2.70,0)
  {{\fontsize{12}{14}\selectfont $\Phi$}\\[-0.3mm]
   {\fontsize{8}{9}\selectfont PPT}};
\node[channel] (psi) at (5.75,0)
  {{\fontsize{12}{14}\selectfont $\Psi$}\\[-0.3mm]
   {\fontsize{8}{9}\selectfont PPT}};
\draw[quantum] (alice-quantum) -- node[above=1mm] {$A$} (phi.west);
\draw[quantum] (phi.east) -- node[above=1mm] {$B$} (psi.west);
\draw[quantum] (psi.east) -- node[above=1mm] {$C$} (bob-quantum);

\draw[<->,draw=pptGray,line width=0.65pt,dashed,rounded corners=2pt]
  (alice-public) -- (0.50,-1.00) -- (7.95,-1.00) -- (bob-public);
\node[fill=white,inner xsep=1.4mm,inner ysep=0.7mm,
      font=\sffamily\fontsize{8}{9.5}\selectfont]
  at (4.225,-1.00) {unlimited two-way public communication};

\node[text=pptTeal,font=\sffamily\bfseries\fontsize{9}{10.5}\selectfont]
  at (4.225,-1.49) {Key-breaking PPT$^2$ theorem};

\draw[draw=pptTeal,line width=0.85pt,fill=pptTeal!4,
      rounded corners=3pt] (0.22,-3.15) rectangle (8.23,-1.76);
\node[text=pptTeal,font=\sffamily\bfseries\fontsize{10}{11.5}\selectfont]
  at (4.225,-2.04) {PPT $\circ$ PPT is always key breaking};
\node[font=\fontsize{14.4}{17}\selectfont] at (4.225,-2.51)
  {$P^{\leftrightarrow}(\Psi\circ\Phi)=0$};
\node[font=\sffamily\fontsize{8}{9.5}\selectfont]
  at (4.225,-2.95) {All finite dimensions; arbitrary adaptive protocols};

\node[font=\sffamily\fontsize{8}{9.5}\selectfont,align=center]
  at (4.225,-3.57)
  {The Choi state $J_{\Psi\circ\Phi}$ may still be entangled.};
\end{tikzpicture}%
}
\endgroup

\endgroup
\caption{Key-breaking PPT-squared theorem.
For arbitrary finite-dimensional PPT channels $\Phi:A\to B$ and
$\Psi:B\to C$, the serial composition
$\mathcal N=\Psi\circ\Phi$ is key breaking:
$P^{\leftrightarrow}(\mathcal N)=0$ (Theorem~\ref{thm:main}).
This holds under arbitrary adaptive uses and unlimited
two-way public communication, starting without shared entanglement or
secret key, with an exponential fidelity strong converse.
The intermediate system $B$ is an internal wire.
The Choi state $J_{\mathcal N}$ may still be entangled~\cite{OpenAI26}.}
\label{fig:scheme}
\end{figure}

The obstruction is quantitative and applies to every finite protocol. The fidelity of the final classical key to an ideal key with $K$ values is at most $(1+\sqrt K)/(2K)$, with Eve and the complete public transcript included. The bound holds on every nonzero heralded branch and for protocols using different PPT compositions at different calls. It gives an exponential fidelity strong converse at every positive key rate. The proof identifies a certificate for the composite channel and shows that its restriction on secrecy survives the full adaptive protocol.

We then examine how assistance, the number of uses, and small perturbations affect operational limitations. A single fixed PPT state on $\C^3\otimes\C^3$ activates entanglement distillation from every finite-dimensional state with negative partial transpose (NPT), with an input-dependent finite number of helper copies (Theorem~\ref{thm:fixed-qutrit}). An exact Schmidt-rank-two tensor minimum gives, for every prescribed $N$, a four-dimensional NPT channel with private information above $1/100$ bit per use, although no initially unassisted adaptive protocol using at most $N$ calls can produce entangled qubits (Theorem~\ref{thm:horizon}). Finally, both two-way quantum and secret-key capacities are continuous at their respective zero-capacity points and throughout the qubit-to-qubit channel set (Theorem~\ref{thm:cont}). Full proofs and additional results are in the Supplemental Material (SM).

\heading{Preliminaries}
All systems are finite dimensional, and logarithms are binary. For a bipartite state $\rho_{AB}$, write $\rho^{\PT}=({\id}_A\otimes T_B)(\rho)$, with transposition in a fixed local basis. The state is PPT when $\rho^{\PT}\ge0$ and NPT otherwise. Its distillable entanglement $\ED$ and distillable key $\KD$ are the optimal asymptotic rates of Bell pairs and secret bits under LOCC, with vanishing error. For key, Eve holds a purification and the complete public transcript. No shared entanglement or secret key is supplied initially unless stated.

The Schmidt rank $\SR(v)$ of a pure bipartite vector is the number of its nonzero Schmidt coefficients. A state is \emph{one-copy entanglement distillable} if a stochastic local filter applied to one copy produces an entangled two-qubit state with nonzero probability. Equivalently, some vector $v$ with $\SR(v)\le2$ satisfies $\langle v|\rho^{\PT}|v\rangle<0$~\cite{HHH98}. We call $\rho$ $n$-copy entanglement undistillable when no such vector exists for $(\rho^{\PT})^{\otimes n}$. This is a finite-copy criterion; $\ED(\rho)=0$ requires it for every $n$.

For a channel $\cN:A\to B$ with $\dim A=a$, let
$J_\cN=({\id}\otimes\cN)(\Phi_a)$ be its normalized Choi state, where $\Phi_a=|\phi_a\rangle\langle\phi_a|$ and $|\phi_a\rangle=a^{-1/2}\sum_i|ii\rangle$. A PPT channel has $J_\cN^{\PT}\ge0$, equivalently $T\circ\cN$ is completely positive (CP). A channel is entanglement breaking when its Choi state is separable~\cite{HSR03}. We denote its unassisted quantum and private capacities by $Q$ and $P$~\cite{Lloyd97,Devetak05}, and the capacities with unlimited two-way public classical communication by $\Qtw$ and $\Ptw$. The latter is the secret-key-agreement capacity. Channel uses may be interleaved with adaptive LOCC and arbitrary local memories. We call a channel \emph{key breaking} when $\Ptw=0$.

A private state with key dimension $K$ is
$\gamma_K=U(\Phi_K\otimes\vartheta_{A'B'})U^\dagger$,
where $U=\sum_{ij}|ij\rangle\langle ij|\otimes U_{ij}$ is a twisting unitary and $A'B'$ is the shield~\cite{HHHO09}. Its privacy test is
$\Pi_K=U(\Phi_K\otimes I_{A'B'})U^\dagger$~\cite{HHHO09}.
It accepts $\gamma_K$ with certainty. We use trace distance
$\delta(\rho,\sigma)=\frac12\|\rho-\sigma\|_1$ and fidelity
$F(\rho,\sigma)=\|\sqrt\rho\sqrt\sigma\|_1^2$; thus
$F(\omega,\gamma_K)\le\tr(\Pi_K\omega)$.

\heading{Key breaking under composition of two PPT channels}
We now consider transmission through two PPT channels in series. Although the composite channel is again PPT, this property alone does not rule out secret-key generation. The following theorem
establishes the stronger conclusion that the composition is key breaking, with a finite-block privacy-test bound valid under arbitrary adaptive use.
\begin{theorem}[Two PPT stages are key breaking]\label{thm:main}
Let $\Phi:A\to B$ and $\Psi:B\to C$ be PPT channels, with arbitrary finite input, intermediate, and output dimensions. Their composition has zero secret-key-agreement capacity:
\begin{equation}\label{eq:compcapacity}
 \Ptw(\Psi\circ\Phi)=0.
\end{equation}
Every normalized output $\omega$ of an initially unassisted adaptive protocol using these compositions satisfies
\begin{equation}\label{eq:PT}
 \tr(\Pi_K\omega)\le\beta_K:=\frac{1+\sqrt K}{2K}
\end{equation}
for every $K$-symbol privacy test, also on every nonzero heralded branch.
The same statement holds for protocols using different PPT compositions at different calls. For key dimension $K=2^{\lfloor nR\rfloor}$, privacy-test acceptance and squared private-state fidelity are at most $2^{-\lfloor nR\rfloor/2}$. The fidelity of the measured classical key to an ideal key, including Eve and the public transcript, obeys the same bound.
\end{theorem}

To prove the theorem, we use the certificate class $\cZ$ of Ref.~\cite{Blakaj26}. It consists of limits of normalized operators $R=(L\otimes M)(|\chi\rangle\langle\chi|)$ for which CP maps $L,M$ and a Hermiticity-preserving map $\cS$ satisfy
\begin{equation}\label{eq:cert}
 \cC\pm\cS\text{ are CP},\qquad \cS\circ T\text{ is CP},
 \qquad \cS(\chi\chi^\dagger)=R,
\end{equation}
where $\cC=L\otimes M$ and $T$ transposes the entire auxiliary input. The vector $\chi$ specifies a certificate, not a supplied resource. This class contains all separable states and is closed under mixing, tensor products, and normalized nonzero outputs of separable operations~\cite{Blakaj26}. The four-effect inequality of Ref.~\cite{Blakaj26} gives \eqref{eq:PT} for every $\omega\in\cZ$. Section~\ref{sec:certified-privacy-test} reproduces its proof by rescaling local effects and applying the certificate to tensor powers.

The estimate controls the shield coherences directly. Write
$X_{ij,kl}=\langle ij|\omega|kl\rangle$ for the shield blocks and
$p_{ij}=\tr X_{ij,ij}$. The optimized four-effect inequality is
\begin{equation}\label{eq:coherence-main}
 \|X_{ii,jj}\|_1\le(p_{ii}p_{ij}p_{ji}p_{jj})^{1/4}.
\end{equation}
For a privacy test, the twisting unitaries have operator norm one.
With $t=\sum_i p_{ii}$, summing \eqref{eq:coherence-main} and applying
Cauchy--Schwarz therefore gives
\begin{equation}\label{eq:privacy-sum-main}
 K\tr(\Pi_K\omega)
 \le t+\sqrt{(K-1)t(1-t)}
 \le\frac{1+\sqrt K}{2}.
\end{equation}
Thus \eqref{eq:PT} is uniform in the shield dimension and in the
twisting unitaries. This uniformity is essential for key distillation,
where the shield may grow with the block length. It also separates
the privacy obstruction from the usual absence of distillable
entanglement for a PPT state.

\begin{proof}
Write $\Phi(X)=\sum_j A_jXA_j^\dagger$ and define the CP map
\begin{equation}\label{eq:tk}
 \Phi^\top(Y)=\sum_jA_j^TY\overline{A_j}
             =T\circ\Phi^\dagger\circ T(Y).
\end{equation}
If $a=\dim A$ and $b=\dim B$, expansion in matrix units gives
\begin{equation}\label{eq:comp}
 J_{\Psi\circ\Phi}=\frac ba(\Phi^\top\otimes\Psi)(\Phi_b).
\end{equation}
Both local maps are CP and completely copositive. Thus $\cS=\cC=\Phi^\top\otimes\Psi$ satisfies \eqref{eq:cert}, and the Choi state belongs to $\cZ$.

To treat adaptation, replace a channel call by its Choi state and a Bell projection at the sender. Conditional on that projection, the call, including its environment, is reproduced exactly with input-independent probability $a^{-2}$. Replacing all calls in a fixed finite protocol therefore represents its output as a normalized separable-operation output of the Choi resources. Closure of $\cZ$ and \eqref{eq:PT} prove the assertion.
\end{proof}

The heralding probability may decrease exponentially with the number
of calls. This causes no loss in the bound: the certified privacy test
applies to every normalized nonzero branch, independently of its
probability. The substitution preserves the output state of the
chosen protocol, including its local memories and public record.
Consequently the argument covers adaptation and postselection without
requiring deterministic simulation of the channels from their Choi
states.

For the classical statement, retain local environments as shields and delay the key measurements. Uhlmann's theorem bounds the measured key's fidelity to every ideal key by the acceptance of a suitable privacy test on this coherent output~\cite{HHHO09,Blakaj26}. Thus its trace-distance error is at least $1-\sqrt{\beta_K}$ (Lemma~\ref{lem:classical-privacy-lift}), whereas its distance from a quantum private state is at least $1-\beta_K$. These distinct finite-block error conventions give the same zero capacity and an exponential fidelity strong converse. The other three capacities vanish as well, since $P,Q,\Qtw\le\Ptw$; vanishing $\Qtw$ already follows from the PPT property.

The certificate in \eqref{eq:comp} uses the local CP/co-CP construction of Ref.~\cite{OpenAI26} and the closure properties of Ref.~\cite{Blakaj26}. Related obstructions to key repetition through PPT links were established by Blakaj, Theurer, and Horodecki~\cite{BTH26} and He~\cite{He26}, extending earlier limitations on quantum key repeaters~\cite{BCHW15,CF17,CMH17,SHP26}. Those results concern key secret from the intermediate station, which is distinct from key relay through a trusted station. Grouping untrusted stations also treats networks whose endpoint-incident links are PPT (Sec.~\ref{sec:smcomp}), where we state separately the assumptions needed for all-copy and finite-copy repeater bounds.

An immediate consequence concerns repeated application of one PPT
channel $\Phi$. Its key-breaking index
$i_K(\Phi)=\min\{m\ge1:\Ptw(\Phi^m)=0\}$ is at most two,
and equals two whenever $\Ptw(\Phi)>0$. Entanglement can persist
longer: the explicit channels in Sec.~\ref{sec:smppt2} have
entanglement-breaking index exactly three. Their squares therefore
retain entangled Choi states while already having zero secret-key
capacity.

\heading{One fixed PPT helper activates every NPT state}
Let
\begin{align}\label{eq:qutrit-helper-main}
 \zeta_a&=\frac27\Phi_3+\frac a7\omega_+
                    +\frac{5-a}{7}\omega_-,\nonumber\\
 \omega_+&=\frac13\sum_{j=0}^2|j,j+1\rangle\langle j,j+1|,
\end{align}
where the indices are modulo three and $\omega_-$ reverses the two local factors of $\omega_+$. This is the Horodecki family~\cite{HHH99Activation}; it is PPT for $2\le a\le4$. The helper below is fixed once and for all, independently of the input and its dimension.

\begin{theorem}[Fixed qutrit helper]\label{thm:fixed-qutrit}
For $\eta=\zeta_4$ and also for $\eta=\zeta_4^{\PT}$, every finite-dimensional bipartite state satisfies
\begin{equation}\label{eq:fixed-qutrit}
 \rho\text{ is NPT}
 \quad\Longleftrightarrow\quad
 \ED(\rho\otimes\eta)>0.
\end{equation}
More explicitly, for every NPT $\rho$ there is a finite $m$ such that $\rho\otimes\eta^{\otimes m}$ is one-copy entanglement distillable. Both displayed helpers have positive distillable key.
\end{theorem}

The helper count can depend on the Schmidt rank and negative expectation of a witness for $\rho^{\PT}$; no uniform activation rate is asserted. The positive key of $\zeta_4$ is the result of Pauwels, Gisin, and Renner~\cite{PGR26}. For $\zeta_4^{\PT}$, our conversion to a positive-key member of that family and robustness of a fixed finite key protocol prove positivity. These key facts are separate from the activation proof.

The proof combines the original qutrit pumping mechanism~\cite{HHH99Activation} with a coherent local filter. That filter increases the Schmidt rank of an auxiliary entangled vector; finite repetitions approximate the entangled vectors needed to test any given NPT input. A contraction identity converts the auxiliary transformation into a Schmidt-rank-two negative expectation on the actual input and helpers. Consequently the activation protocol receives no free entangled seed. All filters, their nonzero success probabilities, and the passage to arbitrary finite dimension are given in Sec.~\ref{sec:qutrit-universal}.

Earlier PPT activation and stochastic increases of pure-state Schmidt rank~\cite{VW02,Ishizaka04} supply the underlying mechanisms. The present statement fixes the helper on $3\times3$ systems for all input dimensions. The known $4\times4$ Hadamard PPT key state $\tau_0$~\cite{HPHH08} is another universal helper, with the stronger explicit copy bound
$\min\{r-2,2\lceil\log_2r\rceil-2\}$ for a negative witness of Schmidt rank $r\ge3$ (Sec.~\ref{sec:smcandidate}). In particular, the reference state
\begin{equation}\label{eq:seed}
 \seed=\frac{23I_{64}-3F_8}{1448}
\end{equation}
of Faisal~\cite{Faisal26} satisfies: $\seed\otimes\tau_0$ is one-copy entanglement undistillable but four-copy entanglement distillable. It therefore does not provide an NPT bound-entangled state with positive key.

At the channel level, the qutrit helper gives a single PPT antidegradable channel with three-dimensional input and four-dimensional output whose parallel use with any channel having an NPT Choi state yields positive two-way quantum capacity (Sec.~\ref{sec:qutrit-universal}). Antidegradability means that the environment can simulate the receiver; it forces $Q=P=0$ and is preserved by tensor products~\cite{ML09}. Separately, explicit symmetric extensions of a compact activator establish robust two-way quantum-capacity superactivation inside the antidegradable channels (Sec.~\ref{sec:smact}). The zero-capacity NPT factors use the reference certificate of Refs.~\cite{Faisal26,Blakaj26}; general activation and nonadditivity were anticipated by Shor, Smolin, and Terhal~\cite{SST01}. Our additional statements specify the antidegradable factors and open neighborhoods of activating pairs. They do not establish superactivation of secret-key capacity.

\heading{Private communication before any entanglement-distillation test succeeds}
Finite-copy failure can persist for arbitrarily many copies, including at fixed dimension~\cite{DSSTT00,BR03,Watrous04}. Likewise, quantum capacity need not be detected by any prescribed finite list of unassisted tests~\cite{CEMOPS15}. We obtain a different operational separation: uniformly positive private information in local dimension four, together with an obstruction to \emph{all adaptive} entanglement-distillation protocols up to a prescribed number of uses.

Let $\sigma$ be the local rotation of the Hadamard PPT key state specified in Sec.~\ref{sec:smprivate}, chosen so that $\sigma^{\PT}|\phi_4\rangle=0$. Write $W_d(f)$ for the Werner state with swap expectation $\tr(F_dW_d(f))=f$, and set
\begin{equation}\label{eq:xi}
 \xi_p=(1-a-p)\sigma+aW_4(0)+pW_4(-4/29),
\end{equation}
where $a=1/12000$.
For $0<p\le a$, this full-rank state has marginal $I_4/4$ and exactly one negative partial-transpose eigenvalue, $-p/29$. It is therefore the Choi state of an NPT channel $\cM_p$.

\begin{theorem}[Finite entanglement horizon]\label{thm:horizon}
For every $d\ge3$ and $n\ge1$,
\begin{equation}\label{eq:mn}
 \min_{\substack{\|v\|=1\\\SR(v)\le2}}
 \langle v|(I-\Phi_d)^{\otimes n}|v\rangle
 =\left(1-\frac2d\right)\left(1-\frac1d\right)^{n-1}.
\end{equation}
For every $N\ge1$, let $p_N=(240000)^{-N}/(6N)$. Then
\begin{equation}\label{eq:private-gap-main}
 P(\cM_{p_N})\ge P^{(1)}(\cM_{p_N})
 >\frac{1549}{150000}>\frac1{100},
\end{equation}
where $P^{(1)}$ is the maximum of $I(X;B)-I(X;E)$ over input ensembles. Nevertheless, no initially unassisted adaptive LOCC protocol using at most $N$ calls to $\cM_{p_N}$ produces an entangled two-qubit state, even with postselection. Also
\begin{equation}\label{eq:transposition-main}
 \Qtw(\cM_p)\le\log(1+2p/29).
\end{equation}
\end{theorem}

The two-copy margin follows from the recent partial-trace inequalities~\cite{FHPV26,BGH26,SongChen26,FuGaoPark26,CostaRico25}. Our all-copy proof uses an input-dependent product decomposition of $I-\Phi_d$ and contractions that preserve rank two (Sec.~\ref{sec:smkernel}); it does not assume that partial trace preserves rank. The resulting positive margin at $p=0$ survives the perturbation $p_N$, and heralded Choi substitution transfers it to adaptive protocols. The private-information bound is attained by two equiprobable mixed inputs, $|x\rangle\langle x|\otimes I_2/2$. The exact norm $\|T\circ\cM_p\|_\diamond=1+2p/29$ gives \eqref{eq:transposition-main} and a quantum-capacity strong converse~\cite{HolevoWerner01,MRW16}.

The quantifiers are essential: for each $N$ there is a channel with that finite obstruction. We do not prove that any fixed $\cM_{p_N}$ eventually permits entanglement distillation, or that a fixed member has zero two-way quantum capacity. The private rate stays positive as $p\downarrow0$, while the upper bound on $\Qtw$ vanishes. This is consistent with the positive-private-capacity PPT endpoint. A rank-sensitive privacy test further shows that coherent private-state generation from one-copy entanglement-undistillable outputs requires shield entropy rate at least twice the key rate (Sec.~\ref{sec:smrank}); it does not preclude key distillation with growing shields.

\heading{Continuity of two-way capacities}
Continuity of the unassisted capacities~\cite{LeungSmith09} and the recent continuity theorem for $\ED$~\cite{SchmittSutter26} do not immediately settle the corresponding adaptive channel problem. We obtain the following bounds, with the diamond norm measuring channel distance.

\begin{theorem}[Capacity continuity]\label{thm:cont}\label{thm:qubit-continuity}
Let $\cN,\cM:A\to B$, $d=\min\{\dim A,\dim B\}$, and $\epsilon=\|\cM-\cN\|_\diamond$. Then
\begin{align}\label{eq:cont}
 \Qtw(\cN)=0&\ \Longrightarrow\ 
 \Qtw(\cM)\le\log(1+d\epsilon/2),\\
 \Ptw(\cN)=0&\ \Longrightarrow\ 
 \Ptw(\cM)\le2\log(1+d\epsilon/2).
 \label{eq:private-cont-main}
\end{align}
Both capacities are continuous on the entire qubit-input, qubit-output channel set. For states, $\KD(\sigma)=0$ and $\delta=\frac12\|\rho-\sigma\|_1$ imply
\begin{equation}\label{eq:state-cont-main}
 \KD(\rho)\le2\log(1+d\delta),
 \qquad d=\min\{\dim A,\dim B\}.
\end{equation}
\end{theorem}

The zero-point proof uses completely positive order: a nearby channel is dominated by $(1+d\epsilon/2)$ times a channel simulable from $\cN$ and LOCC. This comparison holds through the entire adaptive protocol. At a zero-quantum-capacity point, each reference output has Bell overlap at most $1/K$. At a zero-key point, we prove the bound $\beta_K$ by locally balancing the key registers and applying the established key-distillation criterion of Ref.~\cite{PankowskiHorodecki11}, with the security argument from advantage distillation~\cite{BaeAcin07,Bae10}. These give \eqref{eq:cont} and \eqref{eq:private-cont-main}. The proof is given in Sec.~\ref{sec:smcont} and requires no certificate assumption at a zero-key point.

At positive quantum capacity, we construct an exact nearby-channel simulation whenever the minimal complementary channel is injective or surjective as a linear map. Its distributed encoder costs $O_\cN(\epsilon^{1/4})$ ebits per use, using the small-rotation protocol of D\"ur and Cirac~\cite{DurCirac01}; an $O_{\cN}(\epsilon^{1/4})$ fraction of additional uses of $\cN$ supplies these ebits, and this fraction tends to zero as $\epsilon\to0$. For qubit channels, the exceptional complements reduce to dephasing channels, whose capacity and continuous upper bound are known~\cite{PLOB17,KaurWilde18}. This completes the qubit result. The argument does not establish global continuity in larger dimensions or at every point with $\Qtw=0<\Ptw$.

\heading{Consequences and scope}
The serial theorem excludes secrecy after two PPT stages, while the fixed-helper theorem shows that a low-dimensional PPT resource can unlock every NPT input in parallel. These statements involve different resource configurations and coexist with PPT states of positive key. The exact tensor margin gives a controlled finite-use separation without deciding the open existence of NPT bound entanglement with positive key.

The Bell-overlap bound for entanglement-undistillable states also determines what certified resources can add to a pure entangled input. We prove that an independent joint collection of certified states and channels cannot improve its optimal deterministic fidelity of entanglement concentration at any block length. Replacing the flagged failure branch of an erasure channel by a certified NPT channel therefore preserves its two-way quantum capacity and exact finite-block Bell-fidelity curve (Sec.~\ref{sec:pure-helper-immunity}). The pure-state optimization and ordinary erasure formulas are prior results~\cite{RegulaFangWangGu19,WildeTomamichelBerta17}; the extension concerns entangled certified assistance. Separate bounds for private-state targets follow from $\beta_K$.

The SM also gives explicit robust activation neighborhoods, exact Schmidt numbers and helper costs, shield-rank bounds, and distributed extensions. The Werner extendibility threshold is due to Johnson and Viola~\cite{JV13}, and the distributed-monogamy converse to Castro-Landolt, Ahmed, and Smith~\cite{CAS26}. General activation, certificate closure, and the original zero-key examples are not claimed anew.

\begin{acknowledgments}
\textit{Acknowledgments}. SD acknowledges funding from the National Quantum Mission, an initiative of the Department of Science and Technology, Govt of India. SD acknowledges support provided by the Foundation for QC Innovation (FQCI), DST-NQM T-Hub at IISc Bengaluru, in facilitating this project. SD also acknowledges support from the Ministry of Electronics and Information Technology (MeitY), Government of India, under Grant No. 4(3)/2024-ITEA. SB was supported by the BMFTR project QuantenRepeater.Net (QR.N). KH acknowledges National Science Centre grant Opus 25 no.~UMO-2023/49/B/ST2/02468.

The authors acknowledge the use of large language models for assistance with mathematical derivations, figure preparation, and manuscript drafting. The authors take full responsibility for the correctness of the results and the integrity of this work.

\textit{Note added}. The second version of arXiv:2611.34921 appeared in the same daily arXiv listing as the first version of our paper (arXiv:2612.02372).
\end{acknowledgments}

\ifrevtex
  \bibliographystyle{apsrev4-2}
\else
  \IfFileExists{apsmimic.bst}{\bibliographystyle{apsmimic}}{\bibliographystyle{unsrtnat}}
\fi
\bibliography{refs}

@article{HHH98,
  author  = {Horodecki, Micha{\l} and Horodecki, Pawe{\l} and Horodecki, Ryszard},
  title   = {Mixed-state entanglement and distillation: Is there a ``bound'' entanglement in nature?},
  journal = {Phys. Rev. Lett.},
  volume  = {80},
  pages   = {5239--5242},
  year    = {1998},
  doi     = {10.1103/PhysRevLett.80.5239}
}

@article{HHH97,
  author  = {Horodecki, Micha{\l} and Horodecki, Pawe{\l} and Horodecki, Ryszard},
  title   = {Inseparable two spin-1/2 density matrices can be distilled to a singlet form},
  journal = {Phys. Rev. Lett.},
  volume  = {78},
  pages   = {574--577},
  year    = {1997},
  doi     = {10.1103/PhysRevLett.78.574}
}

@article{HH99,
  author  = {Horodecki, Micha{\l} and Horodecki, Pawe{\l}},
  title   = {Reduction criterion of separability and limits for a class of distillation protocols},
  journal = {Phys. Rev. A},
  volume  = {59},
  pages   = {4206--4216},
  year    = {1999},
  doi     = {10.1103/PhysRevA.59.4206}
}

@article{HHH00,
  author  = {Horodecki, Pawe{\l} and Horodecki, Micha{\l} and Horodecki, Ryszard},
  title   = {Binding entanglement channels},
  journal = {J. Mod. Opt.},
  volume  = {47},
  pages   = {347--354},
  year    = {2000},
  doi     = {10.1080/09500340008244047}
}

@misc{Faisal26,
  author = {Faisal, Islam},
  title  = {Bound entanglement with negative partial transpose exists},
  year   = {2026},
  note   = {Version 1, 25 November 2026},
  howpublished = {\href{https://arxiv.org/abs/2611.34921v1}{arXiv:2611.34921v1}}
}

@misc{Blakaj26,
  author = {Blakaj, Vjosa and Horodecki, Karol and Poszwa, Szymon and Theurer, Thomas and Winczewski, Marek},
  title  = {{NPT} states with zero distillable secret key},
  year   = {2026},
  note   = {v1, 27 November 2026},
  howpublished = {\href{https://arxiv.org/abs/2611.37775}{arXiv:2611.37775}}
}

@misc{BTH26,
  author = {Blakaj, Vjosa and Theurer, Thomas and Horodecki, Karol},
  title  = {Secret key cannot be repeated through jointly undistillable states},
  year   = {2026},
  note   = {v1, 27 November 2026},
  howpublished = {\href{https://arxiv.org/abs/2611.37916}{arXiv:2611.37916}}
}

@misc{SchmittSutter26,
  author = {Schmitt, Lukas and Sutter, David},
  title  = {Distillable entanglement is continuous},
  year   = {2026},
  note   = {v1, 26 October 2026},
  howpublished = {\href{https://arxiv.org/abs/2610.35722}{arXiv:2610.35722}}
}

@misc{FHPV26,
  author = {Fraser, Thomas C. and Huber, Felix and Pozsgay, Bal{\'a}zs and Vona, Istv{\'a}n},
  title  = {On the two-copy distillability of {W}erner states and a new partial trace inequality},
  year   = {2026},
  howpublished = {\href{https://arxiv.org/abs/2607.24309}{arXiv:2607.24309}}
}

@misc{BGH26,
  author = {Bharti, Kishor and Gajjala, Rishikesh and Haug, Tobias},
  title  = {Two-copy nondistillability of {W}erner states: sharp partial-trace inequalities and finite-copy extensions},
  year   = {2026},
  howpublished = {\href{https://arxiv.org/abs/2607.24479}{arXiv:2607.24479}}
}

@misc{SongChen26,
  author = {Song, Zhiwei and Chen, Lin},
  title  = {A partial-trace matrix inequality and {W}erner-state distillability},
  year   = {2026},
  howpublished = {\href{https://arxiv.org/abs/2607.23416}{arXiv:2607.23416}}
}

@misc{FuGaoPark26,
  author = {Fu, Jinshi and Gao, Li and Park, Sang-Jun},
  title  = {A solution to 2-copy distillability of {W}erner states},
  year   = {2026},
  howpublished = {\href{https://arxiv.org/abs/2607.21367}{arXiv:2607.21367}}
}

@article{CostaRico25,
  author  = {Costa Rico, Pablo},
  title   = {New partial trace inequalities and distillability of {W}erner states},
  journal = {Lett. Math. Phys.},
  volume  = {115},
  pages   = {47},
  year    = {2025},
  doi     = {10.1007/s11005-025-01935-y}
}

@misc{TCH26,
  author = {Tabia, Gelo Noel M. and Chen, Kai-Siang and Hsieh, Min-Hsiu},
  title  = {Two-copy distillability of one-copy-undistillable negative-partial-transpose states in every dimension},
  year   = {2026},
  howpublished = {\href{https://arxiv.org/abs/2608.08836}{arXiv:2608.08836}}
}

@misc{CAS26,
  author = {Castro-Landolt, Camilo and Ahmed, Rabsan Galib and Smith, Graeme},
  title = {Optimal fidelity over zero-capacity erasure channels},
  year = {2026},
  eprint = {2611.30902},
  archivePrefix = {arXiv},
  primaryClass = {quant-ph},
  note = {Version 2}
}

@misc{AhmedSmith26,
  author = {Ahmed, Rabsan Galib and Smith, Graeme},
  title  = {Distributed monogamy of entanglement limits quantum channel simulation},
  year   = {2026},
  howpublished = {\href{https://arxiv.org/abs/2607.08591}{arXiv:2607.08591}}
}

@misc{TWMAH26,
  author = {Takagi, Ryuji and Watanabe, Kaito and Matsuura, Takaya and Arai, Hayato and Hayashi, Masahito},
  title  = {Universal distillation of quantum entanglement},
  year   = {2026},
  howpublished = {\href{https://arxiv.org/abs/2609.40215}{arXiv:2609.40215}}
}

@article{VW02,
  author  = {Vollbrecht, Karl Gerd H. and Wolf, Michael M.},
  title   = {Activating distillation with an infinitesimal amount of bound entanglement},
  journal = {Phys. Rev. Lett.},
  volume  = {88},
  pages   = {247901},
  year    = {2002},
  doi     = {10.1103/PhysRevLett.88.247901}
}

@article{SST01,
  author  = {Shor, Peter W. and Smolin, John A. and Terhal, Barbara M.},
  title   = {Nonadditivity of bipartite distillable entanglement follows from a conjecture on bound entangled {W}erner states},
  journal = {Phys. Rev. Lett.},
  volume  = {86},
  pages   = {2681--2684},
  year    = {2001},
  doi     = {10.1103/PhysRevLett.86.2681}
}

@article{HHHO05,
  author  = {Horodecki, Karol and Horodecki, Micha{\l} and Horodecki, Pawe{\l} and Oppenheim, Jonathan},
  title   = {Secure key from bound entanglement},
  journal = {Phys. Rev. Lett.},
  volume  = {94},
  pages   = {160502},
  year    = {2005},
  doi     = {10.1103/PhysRevLett.94.160502}
}

@article{HHHO09,
  author  = {Horodecki, Karol and Horodecki, Micha{\l} and Horodecki, Pawe{\l} and Oppenheim, Jonathan},
  title   = {General paradigm for distilling classical key from quantum states},
  journal = {IEEE Trans. Inf. Theory},
  volume  = {55},
  pages   = {1898--1929},
  year    = {2009},
  doi     = {10.1109/TIT.2008.2009798}
}

@article{HPHH08,
  author  = {Horodecki, Karol and Pankowski, {\L}ukasz and Horodecki, Micha{\l} and Horodecki, Pawe{\l}},
  title   = {Low-dimensional bound entanglement with one-way distillable cryptographic key},
  journal = {IEEE Trans. Inf. Theory},
  volume  = {54},
  pages   = {2621--2625},
  year    = {2008},
  doi     = {10.1109/TIT.2008.921709}
}

@article{JV13,
  author  = {Johnson, Peter D. and Viola, Lorenza},
  title   = {Compatible quantum correlations: Extension problems for {W}erner and isotropic states},
  journal = {Phys. Rev. A},
  volume  = {88},
  pages   = {032323},
  year    = {2013},
  doi     = {10.1103/PhysRevA.88.032323}
}

@article{KDWW21,
  author  = {Kaur, Eneet and Das, Siddhartha and Wilde, Mark M. and Winter, Andreas},
  title   = {Resource theory of unextendibility and nonasymptotic quantum capacity},
  journal = {Phys. Rev. A},
  volume  = {104},
  pages   = {022401},
  year    = {2021},
  doi     = {10.1103/PhysRevA.104.022401}
}

@article{DBWH21,
  title = {Universal Limitations on Quantum Key Distribution over a Network},
  author = {Das, Siddhartha and B{\"a}uml, Stefan and Winczewski, Marek and Horodecki, Karol},
  journal = {Phys. Rev. X},
  volume = {11},
  issue = {4},
  pages = {041016},
  numpages = {38},
  year = {2021},
  month = {Oct},
  publisher = {American Physical Society},
  doi = {10.1103/PhysRevX.11.041016},
  url = {https://link.aps.org/doi/10.1103/PhysRevX.11.041016}
}

@article{LeungSmith09,
  author  = {Leung, Debbie and Smith, Graeme},
  title   = {Continuity of quantum channel capacities},
  journal = {Commun. Math. Phys.},
  volume  = {292},
  pages   = {201--215},
  year    = {2009},
  doi     = {10.1007/s00220-009-0833-1}
}

@article{Shirokov17,
  author  = {Shirokov, M. E.},
  title   = {Tight uniform continuity bounds for the quantum conditional mutual information, for the {H}olevo quantity, and for capacities of quantum channels},
  journal = {J. Math. Phys.},
  volume  = {58},
  pages   = {102202},
  year    = {2017},
  doi     = {10.1063/1.4987135}
}

@article{Werner89,
  author  = {Werner, Reinhard F.},
  title   = {Quantum states with {E}instein--{P}odolsky--{R}osen correlations admitting a hidden-variable model},
  journal = {Phys. Rev. A},
  volume  = {40},
  pages   = {4277--4281},
  year    = {1989},
  doi     = {10.1103/PhysRevA.40.4277}
}

@article{Lloyd97,
  author  = {Lloyd, Seth},
  title   = {Capacity of the noisy quantum channel},
  journal = {Phys. Rev. A},
  volume  = {55},
  pages   = {1613--1622},
  year    = {1997},
  doi     = {10.1103/PhysRevA.55.1613}
}

@article{Devetak05,
  author  = {Devetak, Igor},
  title   = {The private classical capacity and quantum capacity of a quantum channel},
  journal = {IEEE Trans. Inf. Theory},
  volume  = {51},
  pages   = {44--55},
  year    = {2005},
  doi     = {10.1109/TIT.2004.839515}
}

@article{DW05,
  author  = {Devetak, Igor and Winter, Andreas},
  title   = {Distillation of secret key and entanglement from quantum states},
  journal = {Proc. R. Soc. A},
  volume  = {461},
  pages   = {207--235},
  year    = {2005},
  doi     = {10.1098/rspa.2004.1372}
}

@article{AF04,
  author = {Alicki, Robert and Fannes, Mark},
  title = {Continuity of quantum conditional information},
  journal = {J. Phys. A: Math. Gen.},
  volume = {37},
  number = {5},
  pages = {L55--L57},
  year = {2004},
  doi = {10.1088/0305-4470/37/5/L01},
  eprint = {quant-ph/0312081},
  archivePrefix = {arXiv}
}

@article{Winter16,
  author = {Winter, Andreas},
  title = {Tight uniform continuity bounds for quantum entropies: conditional entropy, relative entropy distance and energy constraints},
  journal = {Commun. Math. Phys.},
  volume = {347},
  number = {1},
  pages = {291--313},
  year = {2016},
  doi = {10.1007/s00220-016-2609-8},
  eprint = {1507.07775},
  archivePrefix = {arXiv},
  primaryClass = {quant-ph}
}

@article{BDSW96,
  author  = {Bennett, Charles H. and DiVincenzo, David P. and Smolin, John A. and Wootters, William K.},
  title   = {Mixed-state entanglement and quantum error correction},
  journal = {Phys. Rev. A},
  volume  = {54},
  pages   = {3824--3851},
  year    = {1996},
  doi     = {10.1103/PhysRevA.54.3824}
}

@article{BBPSSW96,
  author  = {Bennett, Charles H. and Brassard, Gilles and Popescu, Sandu and Schumacher, Benjamin and Smolin, John A. and Wootters, William K.},
  title   = {Purification of noisy entanglement and faithful teleportation via noisy channels},
  journal = {Phys. Rev. Lett.},
  volume  = {76},
  pages   = {722--725},
  year    = {1996},
  doi     = {10.1103/PhysRevLett.76.722}
}

@article{PLOB17,
  author  = {Pirandola, Stefano and Laurenza, Riccardo and Ottaviani, Carlo and Banchi, Leonardo},
  title   = {Fundamental limits of repeaterless quantum communications},
  journal = {Nat. Commun.},
  volume  = {8},
  pages   = {15043},
  year    = {2017},
  doi     = {10.1038/ncomms15043}
}

@article{ML09,
  author  = {Myhr, Geir Ove and L{\"u}tkenhaus, Norbert},
  title   = {Spectrum conditions for symmetric extendible states},
  journal = {Phys. Rev. A},
  volume  = {79},
  pages   = {062307},
  year    = {2009},
  doi     = {10.1103/PhysRevA.79.062307}
}

@article{SSW08,
  author  = {Smith, Graeme and Smolin, John A. and Winter, Andreas},
  title   = {The quantum capacity with symmetric side channels},
  journal = {IEEE Trans. Inf. Theory},
  volume  = {54},
  pages   = {4208--4217},
  year    = {2008},
  doi     = {10.1109/TIT.2008.928269}
}

@article{SmithYard08,
  author  = {Smith, Graeme and Yard, Jon},
  title   = {Quantum communication with zero-capacity channels},
  journal = {Science},
  volume  = {321},
  pages   = {1812--1815},
  year    = {2008},
  doi     = {10.1126/science.1162242}
}

@article{GB02,
  author  = {Gurvits, Leonid and Barnum, Howard},
  title   = {Largest separable balls around the maximally mixed bipartite quantum state},
  journal = {Phys. Rev. A},
  volume  = {66},
  pages   = {062311},
  year    = {2002},
  doi     = {10.1103/PhysRevA.66.062311}
}

@article{MRW16,
  author  = {M{\"u}ller-Hermes, Alexander and Reeb, David and Wolf, Michael M.},
  title   = {Positivity of linear maps under tensor powers},
  journal = {J. Math. Phys.},
  volume  = {57},
  pages   = {015202},
  year    = {2016},
  doi     = {10.1063/1.4927070}
}

@article{CMW19,
  author  = {Christandl, Matthias and M{\"u}ller-Hermes, Alexander and Wolf, Michael M.},
  title   = {When do composed maps become entanglement breaking?},
  journal = {Ann. Henri Poincar{\'e}},
  volume  = {20},
  pages   = {2295--2322},
  year    = {2019},
  doi     = {10.1007/s00023-019-00774-7}
}

@article{CYT19,
  author  = {Chen, Lin and Yang, Yu and Tang, Wai-Shing},
  title   = {Positive-partial-transpose square conjecture for $n=3$},
  journal = {Phys. Rev. A},
  volume  = {99},
  pages   = {012337},
  year    = {2019},
  doi     = {10.1103/PhysRevA.99.012337}
}

@article{Choi74,
  author  = {Choi, Man-Duen},
  title   = {A {S}chwarz inequality for positive linear maps on {$C^*$}-algebras},
  journal = {Illinois J. Math.},
  volume  = {18},
  pages   = {565--574},
  year    = {1974},
  doi = {10.1215/ijm/1256051007}
}

@article{CGL99,
  author  = {Cleve, Richard and Gottesman, Daniel and Lo, Hoi-Kwong},
  title   = {How to share a quantum secret},
  journal = {Phys. Rev. Lett.},
  volume  = {83},
  pages   = {648--651},
  year    = {1999},
  doi     = {10.1103/PhysRevLett.83.648}
}

@article{Masanes06,
  author  = {Masanes, Llu{\'\i}s},
  title   = {Asymptotic violation of {B}ell inequalities and distillability},
  journal = {Phys. Rev. Lett.},
  volume  = {97},
  pages   = {050503},
  year    = {2006},
  doi     = {10.1103/PhysRevLett.97.050503}
}

@article{Maurer93,
  author  = {Maurer, Ueli M.},
  title   = {Secret key agreement by public discussion from common information},
  journal = {IEEE Trans. Inf. Theory},
  volume  = {39},
  pages   = {733--742},
  year    = {1993},
  doi     = {10.1109/18.256484}
}

@article{VidalWerner02,
  author  = {Vidal, Guifr{\'e} and Werner, Reinhard F.},
  title   = {Computable measure of entanglement},
  journal = {Phys. Rev. A},
  volume  = {65},
  pages   = {032314},
  year    = {2002},
  doi     = {10.1103/PhysRevA.65.032314}
}

@article{HolevoWerner01,
  author  = {Holevo, Alexander S. and Werner, Reinhard F.},
  title   = {Evaluating capacities of bosonic {G}aussian channels},
  journal = {Phys. Rev. A},
  volume  = {63},
  pages   = {032312},
  year    = {2001},
  doi     = {10.1103/PhysRevA.63.032312}
}

@article{APE03,
  author  = {Audenaert, Koenraad and Plenio, Martin B. and Eisert, Jens},
  title   = {Entanglement cost under positive-partial-transpose-preserving operations},
  journal = {Phys. Rev. Lett.},
  volume  = {90},
  pages   = {027901},
  year    = {2003},
  doi     = {10.1103/PhysRevLett.90.027901}
}

@article{WangWilde23,
  author  = {Wang, Xin and Wilde, Mark M.},
  title   = {Exact entanglement cost of quantum states and channels under positive-partial-transpose-preserving operations},
  journal = {Phys. Rev. A},
  volume  = {107},
  pages   = {012429},
  year    = {2023},
  note    = {See also the authors' errata (Zenodo technical note, version 2, 2024)},
  doi     = {10.1103/PhysRevA.107.012429}
}

@article{Wilde18,
  author  = {Wilde, Mark M.},
  title   = {Entanglement cost and quantum channel simulation},
  journal = {Phys. Rev. A},
  volume  = {98},
  pages   = {042338},
  year    = {2018},
  doi     = {10.1103/PhysRevA.98.042338}
}

@article{AEJPVD01,
  author  = {Audenaert, Koenraad and Eisert, Jens and Jan{\'e}, Enric and Plenio, Martin B. and Virmani, Shashank and De Moor, Bart},
  title   = {Asymptotic relative entropy of entanglement},
  journal = {Phys. Rev. Lett.},
  volume  = {87},
  pages   = {217902},
  year    = {2001},
  doi     = {10.1103/PhysRevLett.87.217902}
}

@article{Watrous04,
  author  = {Watrous, John},
  title   = {Many copies may be required for entanglement distillation},
  journal = {Phys. Rev. Lett.},
  volume  = {93},
  pages   = {010502},
  year    = {2004},
  doi     = {10.1103/PhysRevLett.93.010502}
}

@article{CEMOPS15,
  author  = {Cubitt, Toby and Elkouss, David and Matthews, William and Ozols, Maris and P{\'e}rez-Garc{\'\i}a, David and Strelchuk, Sergii},
  title   = {Unbounded number of channel uses may be required to detect quantum capacity},
  journal = {Nat. Commun.},
  volume  = {6},
  pages   = {6739},
  year    = {2015},
  doi     = {10.1038/ncomms7739}
}

@phdthesis{Kretschmann07,
  author = {Kretschmann, Dennis},
  title  = {Information transfer through quantum channels},
  school = {Technische Universit{\"a}t Braunschweig},
  year   = {2007}
}

@article{HN09,
  author  = {Horodecki, Pawe{\l} and Nowakowski, Marcin L.},
  title   = {Simple test for quantum channel capacity},
  journal = {J. Phys. A: Math. Theor.},
  volume  = {42},
  pages   = {135306},
  year    = {2009},
  note    = {The arXiv version-2 comments withdraw the earlier channel-continuity claim},
  doi     = {10.1088/1751-8113/42/13/135306}
}

@article{BHHJS14,
  author  = {Badzi{\k{a}}g, Piotr and Horodecki, Karol and Horodecki, Micha{\l} and Jenkinson, Justin and Szarek, Stanis{\l}aw J.},
  title   = {Bound entangled states with extremal properties},
  journal = {Phys. Rev. A},
  volume  = {90},
  pages   = {012301},
  year    = {2014},
  doi     = {10.1103/PhysRevA.90.012301}
}

@article{SWRH20,
  author  = {Sakarya, Omer and Winczewski, Marek and Rutkowski, Adam and Horodecki, Karol},
  title   = {Hybrid quantum network design against unauthorized secret-key generation, and its memory cost},
  journal = {Phys. Rev. Research},
  volume  = {2},
  pages   = {043022},
  year    = {2020},
  doi     = {10.1103/PhysRevResearch.2.043022}
}

@article{ES16,
  author  = {Elkouss, David and Strelchuk, Sergii},
  title   = {Nonconvexity of private capacity and classical environment-assisted capacity of a quantum channel},
  journal = {Phys. Rev. A},
  volume  = {94},
  pages   = {040301},
  year    = {2016},
  doi     = {10.1103/PhysRevA.94.040301}
}

@misc{OpenAI26,
  author = {{OpenAI}},
  title  = {Entanglement with zero distillable secret key in local dimension ten},
  year   = {2026},
  note   = {Manuscript dated 27 September 2026; associated formalisation, family 272, covers the PPT-composition results},
  howpublished = {\href{https://github.com/openai/math/blob/main/preprints/Entanglement-with-zero-distillable-secret-key-in-local-dimension-ten-September-27-2026/paper.pdf}{OpenAI Math Release}}
}

@misc{Pullagurla26,
  author = {Pullagurla, Aditya Reddy},
  title  = {Trace-preserving {PPT} channels in dimensions 17 and 16 from the dimension-ten pair of {OpenAI}, with squares that are not entanglement breaking if {OpenAI}'s {T}heorem 1.2 holds},
  year   = {2026},
  note   = {Zenodo preprint, version 1, 28 November 2026},
  doi    = {10.5281/zenodo.24610879},
  url    = {https://zenodo.org/records/24610879}
}

@book{Cox12,
  author    = {Cox, David A.},
  title     = {Galois Theory},
  edition   = {2nd},
  publisher = {Wiley},
  address   = {Hoboken},
  year      = {2012}
}

@article{DSSTT00,
  author  = {DiVincenzo, David P. and Shor, Peter W. and Smolin, John A. and Terhal, Barbara M. and Thapliyal, Ashish V.},
  title   = {Evidence for bound entangled states with negative partial transpose},
  journal = {Phys. Rev. A},
  volume  = {61},
  pages   = {062312},
  year    = {2000},
  doi     = {10.1103/PhysRevA.61.062312}
}

@article{DCLB00,
  author  = {D{\"u}r, Wolfgang and Cirac, J. Ignacio and Lewenstein, Maciej and Bru{\ss}, Dagmar},
  title   = {Distillability and partial transposition in bipartite systems},
  journal = {Phys. Rev. A},
  volume  = {61},
  pages   = {062313},
  year    = {2000},
  doi     = {10.1103/PhysRevA.61.062313}
}

@misc{Christandl12,
  author = {Christandl, Matthias},
  title  = {{PPT} square conjecture},
  year   = {2012},
  howpublished = {Problem session, Banff International Research Station workshop ``Operator structures in quantum information theory''},
  note   = {Problem G}
}

@misc{He26,
  author = {He, Zixuan},
  title  = {Arbitrarily large link key, zero repeater key: two {PPT} barriers in quantum networks},
  year   = {2026},
  howpublished = {Zenodo preprint, \href{https://doi.org/10.5281/zenodo.23200366}{doi:10.5281/zenodo.23200366}},
  note   = {7 October 2026}
}

@article{BCHW15,
  author  = {B{\"a}uml, Stefan and Christandl, Matthias and Horodecki, Karol and Winter, Andreas},
  title   = {Limitations on quantum key repeaters},
  journal = {Nat. Commun.},
  volume  = {6},
  pages   = {6908},
  year    = {2015},
  doi     = {10.1038/ncomms7908}
}

@article{CF17,
  author  = {Christandl, Matthias and Ferrara, Roberto},
  title   = {Private states, quantum data hiding, and the swapping of perfect secrecy},
  journal = {Phys. Rev. Lett.},
  volume  = {119},
  pages   = {220506},
  year    = {2017},
  doi     = {10.1103/PhysRevLett.119.220506}
}

@article{Smith08,
  author  = {Smith, Graeme},
  title   = {Private classical capacity with a symmetric side channel and its application to quantum cryptography},
  journal = {Phys. Rev. A},
  volume  = {78},
  pages   = {022306},
  year    = {2008},
  doi     = {10.1103/PhysRevA.78.022306}
}

@article{leditzky2017useful,
  author = {Leditzky, Felix and Datta, Nilanjana and Smith, Graeme},
  title = {Useful states and entanglement distillation},
  journal = {IEEE Trans. Inf. Theory},
  volume = {64},
  number = {7},
  pages = {4689--4708},
  year = {2018},
  doi = {10.1109/TIT.2017.2776907},
  eprint = {1701.03081},
  archivePrefix = {arXiv},
  primaryClass = {quant-ph}
}

@misc{Faisal26v2,
  author = {Faisal, Islam},
  title  = {Bound Entanglement with Negative Partial Transpose Exists in Every Local Dimension at Least Three},
  year   = {2026},
  note   = {Version 2, 1 December 2026},
  howpublished = {\href{https://arxiv.org/abs/2611.34921v2}{arXiv:2611.34921v2}}
}

@article{BR03,
  author = {Bandyopadhyay, Somshubhro and Roychowdhury, Vwani},
  title = {New classes of {$n$}-copy undistillable quantum states with negative partial transposition},
  journal = {Phys. Rev. A},
  volume = {68},
  pages = {022319},
  year = {2003},
  doi = {10.1103/PhysRevA.68.022319},
  eprint = {quant-ph/0302093},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/quant-ph/0302093}
}

@article{TH00,
 author={Barbara M. Terhal and Pawe{\l} Horodecki},
 title={{Schmidt} number for density matrices},
 journal={Physical Review A}, volume={61}, pages={040301(R)}, year={2000},
 doi={10.1103/PhysRevA.61.040301}, url={https://arxiv.org/abs/quant-ph/9911117}}

@article{Ishizaka04,
 author={Satoshi Ishizaka},
 title={Bound Entanglement Provides Convertibility of Pure Entangled States},
 journal={Physical Review Letters}, volume={93}, pages={190501}, year={2004},
 doi={10.1103/PhysRevLett.93.190501}, url={https://arxiv.org/abs/quant-ph/0403016}}

@article{PianiMora07,
 author={Marco Piani and Caterina E. Mora},
 title={Class of positive-partial-transpose bound entangled states associated with almost any set of pure entangled states},
 journal={Physical Review A}, volume={75}, pages={012305}, year={2007},
 doi={10.1103/PhysRevA.75.012305}, url={https://arxiv.org/abs/quant-ph/0607061}}

@article{LamiHuber16,
 author={Ludovico Lami and Marcus Huber},
 title={Bipartite depolarizing maps},
 journal={Journal of Mathematical Physics}, volume={57}, pages={092201}, year={2016},
 doi={10.1063/1.4962339}, url={https://arxiv.org/abs/1603.02158}}

@article{HLLM18,
 author={Marcus Huber and Ludovico Lami and C{\'e}cilia Lancien and Alexander M{\"u}ller-Hermes},
 title={High-Dimensional Entanglement in States with Positive Partial Transposition},
 journal={Physical Review Letters}, volume={121}, pages={200503}, year={2018},
 doi={10.1103/PhysRevLett.121.200503}, url={https://arxiv.org/abs/1802.04975}}

@article{YueChitambar19,
 author={Qiuling Yue and Eric Chitambar},
 title={The zero-error entanglement cost is highly non-additive},
 journal={Journal of Mathematical Physics}, volume={60}, number={11}, pages={112204}, year={2019},
 doi={10.1063/1.5087815}, url={https://arxiv.org/abs/1808.10516}}

@article{HHT01,
 author={Patrick M. Hayden and Micha{\l} Horodecki and Barbara M. Terhal},
 title={The asymptotic entanglement cost of preparing a quantum state},
 journal={Journal of Physics A: Mathematical and General},
 volume={34}, number={35}, pages={6891--6898}, year={2001},
 doi={10.1088/0305-4470/34/35/314}, url={https://arxiv.org/abs/quant-ph/0008134}}

@article{HSR03,
 author={Micha{\l} Horodecki and Peter W. Shor and Mary Beth Ruskai},
 title={Entanglement Breaking Channels},
 journal={Reviews in Mathematical Physics}, volume={15}, pages={629--641}, year={2003},
 doi={10.1142/S0129055X03001709}, url={https://arxiv.org/abs/quant-ph/0302031},
 note={The arXiv version is titled General Entanglement Breaking Channels}}

@article{VW01,
 author={Karl Gerd H. Vollbrecht and Reinhard F. Werner},
 title={Entanglement measures under symmetry},
 journal={Physical Review A}, volume={64}, pages={062307}, year={2001},
 doi={10.1103/PhysRevA.64.062307}, url={https://arxiv.org/abs/quant-ph/0010095}}

@book{GodsilRoyle01,
  author = {Godsil, Chris and Royle, Gordon},
  title = {Algebraic Graph Theory},
  series = {Graduate Texts in Mathematics},
  volume = {207},
  publisher = {Springer},
  address = {New York},
  year = {2001},
  doi = {10.1007/978-1-4613-0163-9}
}

@article{EggelingWerner01,
  author = {Eggeling, Tilo and Werner, Reinhard F.},
  title = {Separability properties of tripartite states with {$U\otimes U\otimes U$} symmetry},
  journal = {Phys. Rev. A},
  volume = {63},
  number = {4},
  pages = {042111},
  year = {2001},
  doi = {10.1103/PhysRevA.63.042111},
  eprint = {quant-ph/0010096},
  archivePrefix = {arXiv}
}

@misc{Park26EB,
  author = {Park, Sang-Jun},
  title = {Every {PPT} channel has finite entanglement breaking index},
  year = {2026},
  note = {Version 2, 17 August 2026},
  howpublished = {\href{https://arxiv.org/abs/2608.13551v2}{arXiv:2608.13551v2}}
}

@unpublished{TurtureanBao26,
  author = {Turturean, David and Bao, Ning},
  title = {Entanglement Breaking after {$2(d-1)$} {PPT} Maps},
  year = {2026},
  note = {Preprint; repository snapshot of 23 October 2026},
  url = {https://github.com/physical-superintelligence/oqp-batch-2026/blob/7049357c42a8fe85262da08fdc10d57b4d9e67a0/ppt-composition-bound/paper/ppt-composition-bound.pdf}
}

@misc{WangWilde24Erratum,
  author = {Wang, Xin and Wilde, Mark M.},
  title = {Errata for ``Cost of quantum entanglement simplified'' and ``Exact entanglement cost of quantum states and channels under {PPT}-preserving operations''},
  year = {2024},
  note = {Technical note, version 2, 24 April 2024},
  publisher = {Zenodo},
  doi = {10.5281/zenodo.11061607},
  url = {https://zenodo.org/records/11061607}
}

@article{Brouwer11,
  author = {Brouwer, L. E. J.},
  title = {{\"U}ber Abbildung von Mannigfaltigkeiten},
  journal = {Math. Ann.},
  volume = {71},
  number = {1},
  pages = {97--115},
  year = {1911},
  doi = {10.1007/BF01456931}
}

@article{Choi75,
  author = {Choi, Man-Duen},
  title = {Completely positive linear maps on complex matrices},
  journal = {Linear Algebra Appl.},
  volume = {10}, number = {3}, pages = {285--290}, year = {1975},
  doi = {10.1016/0024-3795(75)90075-0}
}

@article{BaeAcin07,
  author = {Bae, Joonwoo and Ac{\'i}n, Antonio},
  title = {Key distillation from quantum channels using two-way communication protocols},
  journal = {Phys. Rev. A},
  volume = {75},
  pages = {012334},
  year = {2007},
  doi = {10.1103/PhysRevA.75.012334},
  eprint = {quant-ph/0610048},
  archivePrefix = {arXiv}
}

@article{Bae10,
  author = {Bae, Joonwoo},
  title = {Secret key distillation from shielded two-qubit states},
  journal = {Phys. Rev. A},
  volume = {81},
  pages = {052320},
  year = {2010},
  doi = {10.1103/PhysRevA.81.052320},
  eprint = {0803.0345},
  archivePrefix = {arXiv}
}

@article{PankowskiHorodecki11,
  author = {Pankowski, {\L}ukasz and Horodecki, Micha{\l}},
  title = {Low-dimensional quite noisy bound entanglement with cryptographic key},
  journal = {J. Phys. A: Math. Theor.},
  volume = {44},
  pages = {035301},
  year = {2011},
  doi = {10.1088/1751-8113/44/3/035301},
  eprint = {1008.1226},
  archivePrefix = {arXiv}
}

@article{Watrous09SDP,
  author = {Watrous, John},
  title = {Semidefinite programs for completely bounded norms},
  journal = {Theory Comput.},
  volume = {5},
  pages = {217--238},
  year = {2009},
  doi = {10.4086/toc.2009.v005a011},
  eprint = {0901.4709},
  archivePrefix = {arXiv}
}

@article{HCRS18,
  author = {Horodecki, Karol and {\'C}wikli{\'n}ski, Piotr and Rutkowski, Adam and Studzi{\'n}ski, Micha{\l}},
  title = {On distilling secure key from reducible private states and (non)existence of entangled key-undistillable states},
  journal = {New J. Phys.},
  volume = {20},
  pages = {083021},
  year = {2018},
  eprint = {1612.08938},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1612.08938},
  doi = {10.1088/1367-2630/aad75a}
}

@article{KSW08,
  author = {Kretschmann, Dennis and Schlingemann, Dirk and Werner, Reinhard F.},
  title = {The information-disturbance tradeoff and the continuity of {Stinespring}'s representation},
  journal = {IEEE Trans. Inf. Theory},
  volume = {54},
  number = {4},
  pages = {1708--1717},
  year = {2008},
  doi = {10.1109/TIT.2008.917696},
  eprint = {quant-ph/0605009},
  archivePrefix = {arXiv}
}

@article{DurCirac01,
  author = {D{\"u}r, Wolfgang and Cirac, J. Ignacio},
  title = {Nonlocal operations: Purification, storage, compression, tomography, and probabilistic implementation},
  journal = {Phys. Rev. A},
  volume = {64},
  pages = {012317},
  year = {2001},
  doi = {10.1103/PhysRevA.64.012317},
  eprint = {quant-ph/0012148},
  archivePrefix = {arXiv}
}

@article{BBPS96,
  author = {Bennett, Charles H. and Bernstein, Herbert J. and Popescu, Sandu and Schumacher, Benjamin},
  title = {Concentrating partial entanglement by local operations},
  journal = {Phys. Rev. A},
  volume = {53},
  pages = {2046--2052},
  year = {1996},
  doi = {10.1103/PhysRevA.53.2046},
  eprint = {quant-ph/9511030},
  archivePrefix = {arXiv}
}

@article{KaurWilde18,
  author = {Kaur, Eneet and Wilde, Mark M.},
  title = {Amortized entanglement of a quantum channel and approximately teleportation-simulable channels},
  journal = {J. Phys. A: Math. Theor.},
  volume = {51},
  number = {3},
  pages = {035303},
  year = {2018},
  doi = {10.1088/1751-8121/aa9da7},
  eprint = {1707.07721},
  archivePrefix = {arXiv},
  primaryClass = {quant-ph}
}

@article{Peres96,
  author = {Peres, Asher},
  title = {Separability criterion for density matrices},
  journal = {Phys. Rev. Lett.},
  volume = {77},
  pages = {1413--1415},
  year = {1996},
  doi = {10.1103/PhysRevLett.77.1413},
  eprint = {quant-ph/9604005},
  archivePrefix = {arXiv}
}

@article{HHH96,
  author = {Horodecki, Micha{\l} and Horodecki, Pawe{\l} and Horodecki, Ryszard},
  title = {Separability of mixed states: necessary and sufficient conditions},
  journal = {Phys. Lett. A},
  volume = {223},
  pages = {1--8},
  year = {1996},
  doi = {10.1016/S0375-9601(96)00706-2},
  eprint = {quant-ph/9605038},
  archivePrefix = {arXiv}
}

@article{WocjanElphickDarbari20,
  author = {Wocjan, Pawel and Elphick, Clive and Darbari, Parisa},
  title = {Spectral Lower Bounds for the Quantum Chromatic Number of a Graph---Part {II}},
  journal = {The Electronic Journal of Combinatorics},
  volume = {27},
  number = {4},
  pages = {P4.47},
  year = {2020},
  doi = {10.37236/9295},
  eprint = {1910.07336},
  archivePrefix = {arXiv},
  primaryClass = {math.CO},
  url = {https://arxiv.org/abs/1910.07336}
}

@article{HHH99Activation,
 author={Horodecki, Pawe{\l} and Horodecki, Micha{\l} and Horodecki, Ryszard},
 title={Bound entanglement can be activated},
 journal={Physical Review Letters},volume={82},pages={1056--1059},year={1999},
 doi={10.1103/PhysRevLett.82.1056},url={https://arxiv.org/abs/quant-ph/9806058}
}

@misc{PGR26,
 author={Pauwels, Jef and Gisin, Nicolas and Renner, Renato},
 title={Bipartite Bound Information Exists},year={2026},
 howpublished={\href{https://arxiv.org/abs/2607.25838v2}{arXiv:2607.25838v2}},
 note={Version 2, 8 September 2026; Corollary 3 and Appendix I.7}
}

@article{EVWW01,
  author = {Eggeling, Tilo and Vollbrecht, Karl Gerd H. and Werner, Reinhard F. and Wolf, Michael M.},
  title = {Distillability via Protocols Respecting the Positivity of Partial Transpose},
  journal = {Physical Review Letters},
  volume = {87},
  pages = {257902},
  year = {2001},
  doi = {10.1103/PhysRevLett.87.257902},
  eprint = {quant-ph/0104095},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/quant-ph/0104095}
}

@article{KLC02,
 author={Kraus, Barbara and Lewenstein, Maciej and Cirac, J. Ignacio},
 title={Characterization of distillable and activatable states using entanglement witnesses},
 journal={Physical Review A},volume={65},pages={042327},year={2002},
 doi={10.1103/PhysRevA.65.042327},url={https://arxiv.org/abs/quant-ph/0110174}
}

@article{Nielsen99,
  author = {Nielsen, Michael A.},
  title = {Conditions for a Class of Entanglement Transformations},
  journal = {Physical Review Letters},
  volume = {83},
  pages = {436--439},
  year = {1999},
  doi = {10.1103/PhysRevLett.83.436},
  eprint = {quant-ph/9811053},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/quant-ph/9811053}
}

@article{FvdG99,
 author={Fuchs, Christopher A. and van de Graaf, Jeroen},
 title={Cryptographic Distinguishability Measures for Quantum-Mechanical States},
 journal={IEEE Transactions on Information Theory}, volume={45}, pages={1216--1227}, year={1999},
 doi={10.1109/18.761271}, url={https://arxiv.org/abs/quant-ph/9712042}
}

@article{OSS14,
 author={Ozols, Maris and Smith, Graeme and Smolin, John A.},
 title={Bound Entangled States with a Private Key and Their Classical Counterpart},
 journal={Physical Review Letters},volume={112},pages={110502},year={2014},
 doi={10.1103/PhysRevLett.112.110502},url={https://arxiv.org/abs/1305.0848}
}

@article{RegulaFangWangGu19,
  author = {Regula, Bartosz and Fang, Kun and Wang, Xin and Gu, Mile},
  title = {One-shot entanglement distillation beyond local operations and classical communication},
  journal = {New J. Phys.},
  volume = {21},
  pages = {103017},
  year = {2019},
  doi = {10.1088/1367-2630/ab4732},
  eprint = {1906.01648},
  archivePrefix = {arXiv},
  primaryClass = {quant-ph}
}

@article{Beigi13,
  author = {Beigi, Salman},
  title = {Sandwiched {R\'enyi} Divergence Satisfies Data Processing Inequality},
  journal = {J. Math. Phys.},
  volume = {54},
  pages = {122202},
  year = {2013},
  doi = {10.1063/1.4838855},
  eprint = {1306.5920},
  archivePrefix = {arXiv},
  primaryClass = {quant-ph}
}

@article{WildeTomamichelBerta17,
  author = {Wilde, Mark M. and Tomamichel, Marco and Berta, Mario},
  title = {Converse bounds for private communication over quantum channels},
  journal = {IEEE Trans. Inf. Theory},
  volume = {63},
  number = {3},
  pages = {1792--1817},
  year = {2017},
  doi = {10.1109/TIT.2017.2648825},
  eprint = {1602.08898},
  archivePrefix = {arXiv},
  primaryClass = {quant-ph}
}

@misc{Zhang26,
  author = {Zhang, Qiwei},
  title = {Bound entanglement and minimum cuts in quantum key networks},
  year = {2026},
  note = {Research manuscript, version 1, 3 December 2026},
  doi = {10.5281/zenodo.24783197},
  howpublished = {\href{https://hexagonmath.org/pdf/2612.00316v1}{Hexagon 2612.00316v1}}
}

@article{WBHK20,
  author = {Wilde, Mark M. and Berta, Mario and Hirche, Christoph and Kaur, Eneet},
  title = {Amortized channel divergence for asymptotic quantum channel discrimination},
  journal = {Lett. Math. Phys.},
  volume = {110},
  pages = {2277--2336},
  year = {2020},
  doi = {10.1007/s11005-020-01297-7},
  eprint = {1808.01498},
  archivePrefix = {arXiv},
  primaryClass = {quant-ph}
}

@misc{ALBSK26,
  author = {Alhejji, Mohammad A. and Lordi, Noah and Baraskar, Omkar and Shlosberg, Ariel and Knill, Emanuel},
  title = {Constraints on recovering quantum information after erasure},
  year = {2026},
  eprint = {2607.17319},
  archivePrefix = {arXiv},
  primaryClass = {quant-ph},
  note = {Version 2, 7 August 2026},
  url = {https://arxiv.org/abs/2607.17319v2}
}

@article{QGWG24,
  author = {Qi, Si-Yuan and Gupur, Geni and Wu, Yu-Chun and Guo, Guo-Ping},
  title = {Nonpositive-transpose entanglement and bound entanglement: From distillability sets to inequalities and multivariable insights},
  journal = {Physical Review A},
  volume = {110},
  pages = {012406},
  year = {2024},
  doi = {10.1103/PhysRevA.110.012406}
}

@article{CMH17,
  author = {Christandl, Matthias and M{\"u}ller-Hermes, Alexander},
  title = {Relative Entropy Bounds on Quantum, Private and Repeater Capacities},
  journal = {Communications in Mathematical Physics},
  volume = {353},
  pages = {821--852},
  year = {2017},
  doi = {10.1007/s00220-017-2885-y},
  eprint = {1604.03448},
  archivePrefix = {arXiv},
  primaryClass = {quant-ph}
}

@misc{SHP26,
  author = {Sikorski, Leonard and Horodecki, Karol and Pawela, {\L}ukasz},
  title = {Limitations on quantum key repeaters for all key correlated states},
  year = {2026},
  eprint = {2206.00993},
  archivePrefix = {arXiv},
  primaryClass = {quant-ph},
  note = {Version 4, 9 March 2026},
  url = {https://arxiv.org/abs/2206.00993v4}
}

@misc{LiuQiao26,
  author = {Liu, Ao-Xiang and Qiao, Cong-Feng},
  title = {A Qubit Forbids Entanglement Swapping between {PPT} Links},
  year = {2026},
  note = {Research manuscript; repository version consulted 8 December 2026},
  url = {https://github.com/GLiuax/ppt-composition-conjecture}
}

@misc{TironeEtAl26,
  author = {Tirone, Salvatore and Mele, Francesco Anna and Giovannetti, Vittorio and Lami, Ludovico},
  title = {Universal Entanglement Distillation},
  year = {2026},
  eprint = {2609.40080},
  archivePrefix = {arXiv},
  primaryClass = {quant-ph},
  url = {https://arxiv.org/abs/2609.40080}
}
\SMstart
\begin{center}
{\large\bfseries Supplemental Material}\\[4pt]
{\bfseries The composition of any two PPT channels is key breaking}\\[2pt]
Siddhartha Das, Stefan B\"auml, Karol Horodecki
\end{center}
\medskip

\noindent This Supplemental Material gives complete proofs and further consequences of the four theorems in the Letter. Sections~\ref{sec:smprelim}--\ref{sec:smcomp} state the certificate assumptions, reproduce the attributed zero-key and certified privacy-test arguments, and prove the serial-channel and repeater conclusions. Sections~\ref{sec:smact}, \ref{sec:smcandidate} and \ref{sec:qutrit-universal} develop the activation results, including the fixed two-qutrit helper. The finite-horizon construction is in Sec.~\ref{sec:smprivate}, with its exact all-copy tensor margin proved in Sec.~\ref{sec:smkernel}. Section~\ref{sec:smcont} proves the continuity results. Other sections give shield constraints, certified NPT examples, exact limits on assistance by certified resources, and distributed-extendibility bounds. Results proved only here have numbers S1, S2, and so forth.

The certificate method and the original NPT reference state are from Refs.~\cite{Faisal26,Blakaj26}. The serial-channel proof uses the certified privacy-test bound $(1+\sqrt K)/(2K)$ already used in our first arXiv version. The activation, finite-horizon and continuity arguments are developed below, and Sec.~\ref{sec:concurrent-comparison} records related contemporaneous improvements without using them as premises. The explicit reference-state and PPT-composition matrices are accompanied by exact verification programs in the source bundle.

\section{Conventions and two tools}\label{sec:smprelim}

All Hilbert spaces are finite dimensional and logarithms are to base two; $\hb(x)=-x\log x-(1-x)\log(1-x)$. On $\C^d\otimes\C^d$ we write $\Fd$ for the swap operator, $\ket{u_d}=\sum_i\ket{ii}$, $\ket{\phi_d}=\ket{u_d}/\sqrt d$, $\Phi_d=\ketbra{\phi_d}{\phi_d}$, and $P^{\pm}_d=(I\pm\Fd)/2$ for the symmetric and antisymmetric projectors, of ranks $d(d\pm1)/2$. The partial transpose on Bob's systems is $X^{\PT}$; thus $\Fd^{\PT}=\ketbra{u_d}{u_d}=d\Phi_d$. A state is PPT if $\rho^{\PT}\ge0$ and NPT otherwise. The Schmidt rank of a vector is $\SR(v)$, and the Schmidt number $\SN(\tau)$ of a positive operator is the minimum over decompositions $\tau=\sum_j\ketbra{v_j}{v_j}$ of $\max_j\SR(v_j)$. A Hermitian operator $H$ is \emph{$r$-block positive} if $\bra vH\ket v\ge0$ whenever $\SR(v)\le r$. A map $\Lambda$ is \emph{$r$-positive} if $\id_r\otimes\Lambda$ preserves positive operators; it is completely positive if this holds for every $r$, and completely copositive if $\Lambda\circ T$ is completely positive. A separable operation is a completely positive map with product Kraus operators, $\sum_j(A_j\otimes B_j)(\cdot)(A_j\otimes B_j)^\dagger$. LOCC operations form a subclass. Trace, Hilbert--Schmidt, operator and diamond norms are $\norm\cdot_1,\norm\cdot_2,\norm\cdot_\infty,\norm\cdot_\diamond$; the trace distance is $\delta(\rho,\sigma)=\tfrac12\norm{\rho-\sigma}_1$, and diamond-norm distances carry no factor $\tfrac12$ unless stated. Fidelity is squared, $F(\rho,\sigma)=\norm{\sqrt\rho\sqrt\sigma}_1^2$; when root fidelity is used it is stated explicitly.

For channels $\cM,\cN\colon A\to B$, their diamond-norm distance is
\[
 \norm{\cM-\cN}_\diamond
 =\max_{\rho_{RA}}\norm{(\id_R\otimes(\cM-\cN))(\rho_{RA})}_1,
 \qquad \dim R=\dim A,
\]
where the maximum is over density operators on $R\otimes A$.

The quantum relative entropy is $D(\rho\|\sigma)=\tr[\rho(\log\rho-\log\sigma)]$ when $\supp\rho\subseteq\supp\sigma$, and $+\infty$ otherwise. The von Neumann entropy is $S(\rho)=-\tr(\rho\log\rho)$. Conditional entropy and mutual information use $S(A|B)=S(AB)-S(B)$ and $I(A;B)=S(A)+S(B)-S(AB)$; $H$ denotes the same quantities when the named variable is classical.

\paragraph{Werner states.} For $-1\le f\le1$,
\begin{equation}\label{eq:werner}
W_d(f)=\frac{1+f}{2}\,\frac{P^+_d}{d(d+1)/2}+\frac{1-f}{2}\,\frac{P^-_d}{d(d-1)/2}=\frac{(d-f)I+(df-1)\Fd}{d(d^2-1)},\qquad \tr(\Fd W_d(f))=f .
\end{equation}
Its partial transpose $W_d(f)^{\PT}=[(d-f)I+(df-1)d\Phi_d]/[d(d^2-1)]$ has eigenvalue $f/d$ on $\phi_d$; so $W_d(f)$ is NPT if and only if $f<0$, and separable if and only if $f\ge0$~\cite{Werner89}. In the parametrisation $W_d(\beta)=(I-\beta\Fd)/(d^2-d\beta)$ of~\cite{Faisal26}, $f=(1-d\beta)/(d-\beta)$. The reference state \eqref{eq:seed} is $W_8(-1/181)$; its eigenvalues are $20/1448$ (multiplicity $36$) and $26/1448$ (multiplicity $28$), it has full rank, and $\seed^{\PT}=(23I-24\Phi_8)/1448$ has the single negative eigenvalue $-1/1448$.

\paragraph{Distillation, key and private states.} $\ED(\rho)$ and $\KD(\rho)$ are the optimal asymptotic rates of ebits and of secret bits obtainable from $\rho^{\otimes n}$ by LOCC with vanishing error, where Eve holds a purification of the input and the public transcript. Measuring ebits yields secret bits, so $0\le\ED\le\KD$. A private state of key dimension $m$ is $\gamma_m=U(\Phi_m\otimes\sigma_S)U^\dagger$ with a twisting unitary $U=\sum_{a,b}\ketbra{ab}{ab}\otimes U_{ab}$ on the shield $S=S_AS_B$~\cite{HHHO05,HHHO09}; its privacy test is $\Pi_m=U(\Phi_m\otimes I_S)U^\dagger$, and $\KD$ equals the optimal rate of private-state distillation, with shields allowed to grow with the block length~\cite{HHHO09}. The entanglement-distillability criterion of~\cite{HHH98} reads
\begin{equation}\label{eq:distcrit}
\ED(\rho)>0\iff\exists\,n\ge1,\ \exists\,v\ \text{with}\ \SR(v)\le2:\ \bra v(\rho^{\PT})^{\otimes n}\ket v<0 .
\end{equation}
We call $\rho$ \emph{$n$-copy entanglement undistillable} if $(\rho^{\PT})^{\otimes n}$ is $2$-block positive. Local product filters and sums of product-Kraus branches preserve $n$-undistillability, because the adjoint of a product operator maps Schmidt-rank-two vectors to Schmidt-rank-two vectors.

\paragraph{Channels and capacities.} The normalised Choi state of $\cN\colon\cB(\C^a)\to\cB(\C^b)$ is $J_\cN=(\id\otimes\cN)(\Phi_a)$, with $\tr_BJ_\cN=I/a$ and $\cN(X)=a\tr_A[(X^T\otimes I)J_\cN]$. $Q$ and $P$ are the unassisted quantum and private capacities~\cite{Lloyd97,Devetak05}; $\Qtw$ and $\Ptw$ allow unlimited two-way public classical communication and no preshared entanglement or key, so that $\Ptw$ is the secret-key-agreement capacity. $Q^{(1)}(\cN)=\max_\rho[S(\cN(\rho))-S(\cN^c(\rho))]$ and $P^{(1)}(\cN)=\sup\{I(X;B)-I(X;E)\}$ are the one-letter quantities, with $Q\ge Q^{(1)}$ and $P\ge P^{(1)}$. A channel is antidegradable if its complement can simulate it; antidegradable channels have $Q=P=0$~\cite{Smith08}, and tensor products of antidegradable channels are antidegradable. A channel is PPT if $J_\cN$ is PPT, equivalently if $T\circ\cN$ is completely positive; PPT channels have $\Qtw=0$~\cite{HHH00}.

\begin{lemma}[Heralded Choi substitution]\label{lem:choi}
Let $U_\cN\colon A\to BE$ be a Stinespring isometry of $\cN$, let $a=\dim A$, and let $\ket{\Psi_\cN}=(\id\otimes U_\cN)\ket{\phi_a}$. For every state $\ket\psi_{RA}$,
\begin{equation}
(\bra{\phi_a}_{AA'}\otimes I_{RBE})\bigl(\ket\psi_{RA}\otimes\ket{\Psi_\cN}_{A'BE}\bigr)=a^{-1}(\id_R\otimes U_\cN)\ket\psi_{RA}.
\end{equation}
Hence a local Bell projection at the sender reproduces one channel use, including its environment, with input-independent probability $a^{-2}$. Replacing every use in a fixed $n$-use adaptive protocol by such a projection reproduces the exact global output of the protocol, conditioned on all projections succeeding, as the output of a separable operation applied to $J_\cN^{\otimes n}$ and the initial state, with success probability $a^{-2n}$.
\end{lemma}
\begin{proof}
Expand $\ket\psi=\sum_i\ket{r_i}\ket i$ and $\ket{\Psi_\cN}=a^{-1/2}\sum_k\ket k\,U_\cN\ket k$; the Bell contraction gives $a^{-1}\delta_{ik}$.
\end{proof}

The substitution is probabilistic, not a deterministic teleportation simulation; its success probability must be tracked whenever positive rates are compared, but it transfers every obstruction that holds on each nonzero branch, which is all that is needed below.
\section{From a finite certificate to zero key}\label{sec:smcertificates}

This section isolates the finite object behind the results of~\cite{Faisal26,Blakaj26} and derives its all-copy consequences in the shortest form we know. Later sections use it only through Theorem~\ref{thm:zerokey}, Proposition~\ref{prop:FE}, Corollary~\ref{cor:bell} and Theorems~\ref{thm:choi}--\ref{thm:adaptive}.

\subsection{Certificates and the family \texorpdfstring{$\cZ$}{Zcert}}

\begin{definition}[Certificate~\cite{Blakaj26}]\label{def:cert}
A \emph{certificate} for a positive operator $R\neq0$ on $A\otimes B$ consists of auxiliary spaces $A_0,B_0$, CP maps $L\colon\cB(A_0)\to\cB(A)$ and $M\colon\cB(B_0)\to\cB(B)$, a vector $\chi\in A_0\otimes B_0$ and a Hermiticity-preserving map $\cS\colon\cB(A_0\otimes B_0)\to\cB(A\otimes B)$ such that, with $\cC=L\otimes M$ and $T$ the transpose on $A_0\otimes B_0$,
\begin{equation}\label{eq:C}
\cC+\cS\ \text{and}\ \cC-\cS\ \text{are CP},\qquad \cS\circ T\ \text{is CP},\qquad \cS(\ketbra\chi\chi)=\cC(\ketbra\chi\chi)=R .
\end{equation}
The state $R/\tr R$ is then called \emph{represented}, and $\cZ$ is the trace-norm closure of the set of represented states.
\end{definition}

The transpose in \eqref{eq:C} acts on the whole auxiliary input, not on $B_0$ alone, and the vector $\chi$ is part of the representation rather than a resource available to the parties. For the auxiliary maps in the finite certificates we use the unnormalised, input-first Choi operator $J_\cA=\sum_{a,b}\ketbra ab\otimes\cA(\ketbra ab)$; the Choi states of channels elsewhere remain normalised as above. In this convention, condition \eqref{eq:C} reads
\begin{equation}\label{eq:CJ}
J_\cC\pm Q\ge0,\qquad Q^{\PT_{\mathrm{in}}}\ge0,\qquad (J_\cC-Q)(\ket{\bar\chi}\otimes I)=0 ,
\end{equation}
with $Q=J_\cS$; this is the form in which the certificate for $\seed$ is recorded in Sec.~\ref{sec:smcert}.

\begin{lemma}[Matching]\label{lem:matching}
Let $D=\cC-\cS=\sum_\mu K_\mu(\cdot)K_\mu^\dagger$. Then $K_\mu\chi=0$ for every $\mu$. Hence $D(\ketbra v\chi)=D(\ketbra\chi v)=0$ for every vector $v$, and for every decomposition $\chi=v+w$,
\begin{equation}\label{eq:match}
D(\ketbra vv)=D(\ketbra ww)=-D(\ketbra vw)=-D(\ketbra wv)=:Z\ge0 .
\end{equation}
\end{lemma}
\begin{proof}
$0=D(\ketbra\chi\chi)=\sum_\mu\ketbra{K_\mu\chi}{K_\mu\chi}$ forces $K_\mu\chi=0$. Expanding $0=D(\ketbra v\chi)=D(\ketbra vv)+D(\ketbra vw)$ and $0=D(\ketbra\chi w)=D(\ketbra vw)+D(\ketbra ww)$ gives \eqref{eq:match}.
\end{proof}

\begin{proposition}[Closure properties~\cite{Blakaj26}]\label{prop:closure}
$\cZ$ contains all separable states, is convex, is closed under tensor products, and contains every normalised nonzero output $\Lambda(\rho)/\tr\Lambda(\rho)$ of a separable CP map $\Lambda$ applied to $\rho\in\cZ$.
\end{proposition}
\begin{proof}
A product state $\ketbra aa\otimes\ketbra bb$ is represented with $A_0=B_0=\C$, $\chi=1$, $L(x)=x\ketbra aa$, $M(y)=y\ketbra bb$ and $\cS=\cC$. Given two certificates, put $\cA_i=(\cC_i+\cS_i)/2$ and $\cB_i=(\cC_i-\cS_i)/2$; then
\begin{equation}
\cC_1\otimes\cC_2+\cS_1\otimes\cS_2=2(\cA_1\otimes\cA_2+\cB_1\otimes\cB_2),\qquad
\cC_1\otimes\cC_2-\cS_1\otimes\cS_2=2(\cA_1\otimes\cB_2+\cB_1\otimes\cA_2)
\end{equation}
are CP, $(\cS_1\otimes\cS_2)\circ T$ is CP, and both sides of \eqref{eq:C} agree on $\chi_1\otimes\chi_2$; so represented operators are closed under tensor products. For nonnegative sums $\sum_it_iR_i$ take direct sums $A_0=\bigoplus_iA_0^{(i)}$, $B_0=\bigoplus_iB_0^{(i)}$ with inclusions $V_i,W_i$, and put $L=\sum_iL_i\circ\mathrm{Ad}_{V_i^\dagger}$, $M=\sum_iM_i\circ\mathrm{Ad}_{W_i^\dagger}$, $\cS=\sum_i\cS_i\circ\mathrm{Ad}_{(V_i\otimes W_i)^\dagger}$ and $\chi=\sum_i\sqrt{t_i}(V_i\otimes W_i)\chi_i$. On a matched sector $(i,i)$ the map $\cC\pm\cS$ equals $\cC_i\pm\cS_i$, on an unmatched sector $(i,j)$ it equals $L_i\otimes M_j$; all are CP, $\cS\circ T$ is CP, and $\cC(\ketbra\chi\chi)=\sum_it_iR_i=\cS(\ketbra\chi\chi)$ because the cross terms $\ketbra{\chi_i}{\chi_j}$ with $i\neq j$ are annihilated both by $\cS$ (block diagonal) and by $\cC=L\otimes M$ (which discards off-diagonal sectors). Convexity follows by normalisation. A product Kraus branch $X\mapsto(K_A\otimes K_B)X(K_A\otimes K_B)^\dagger$ composed after $L$, $M$ and $\cS$ gives a certificate for the branch output, and sums of branches use the cone property. Trace-norm limits preserve all statements proved below, since both sides of every inequality are continuous.
\end{proof}

\subsection{Block inequalities}

\begin{lemma}[Block Cauchy--Schwarz]\label{lem:blockCS}
If $\bigl(\begin{smallmatrix}A&Z\\Z^\dagger&B\end{smallmatrix}\bigr)\ge0$ and $P_0,P_1\ge0$, then $\norm{\sqrt{P_0}Z\sqrt{P_1}}_1\le\sqrt{\tr(P_0A)\tr(P_1B)}$.
\end{lemma}
\begin{proof}
Positivity gives $Z=UV^\dagger$ with $A=UU^\dagger$ and $B=VV^\dagger$, so $\sqrt{P_0}Z\sqrt{P_1}=(\sqrt{P_0}U)(\sqrt{P_1}V)^\dagger$, and $\norm{XY^\dagger}_1\le\norm X_2\norm Y_2$.
\end{proof}

\begin{lemma}[Reflected block inequality]\label{lem:reflected}
For every certificate and every decomposition $\chi=v+w$,
\begin{equation}\label{eq:RB}
\begin{pmatrix}\cC(\ketbra ww)&\cC(\ketbra vw)\\ \cC(\ketbra wv)&\cC(\ketbra vv)\end{pmatrix}\ge0 .
\end{equation}
\end{lemma}
\begin{proof}
Since $(\ketbra vw)^T=\ketbra{\bar w}{\bar v}$, complete positivity of $\cS\circ T$ applied to the positive block matrix with entries $\ketbra{\bar x}{\bar y}$, $x,y\in\{w,v\}$, gives $\bigl(\begin{smallmatrix}\cS(\ketbra ww)&\cS(\ketbra vw)\\ \cS(\ketbra wv)&\cS(\ketbra vv)\end{smallmatrix}\bigr)\ge0$. By \eqref{eq:match}, $\cC=\cS+D$ adds $\bigl(\begin{smallmatrix}Z&-Z\\-Z&Z\end{smallmatrix}\bigr)\ge0$.
\end{proof}

The diagonal blocks in \eqref{eq:RB} appear in the order opposite to the one given by ordinary complete positivity of $\cC$; this reversal is what the certificate provides.

\begin{lemma}[Four-effect bound, raw form]\label{lem:raw}
Let $\rho\in\cZ$ on $A\otimes B$, let $X_0,X_1\ge0$ on $A$ and $Y_0,Y_1\ge0$ on $B$, and put $D_{ij}=X_i\otimes Y_j$, $p_{ij}=\tr(D_{ij}\rho)$ and $x=\norm{\sqrt{D_{00}}\rho\sqrt{D_{11}}}_1$. Then
\begin{equation}\label{eq:raw}
x\le\sqrt{p_{00}p_{01}}+\sqrt{p_{10}p_{11}}+2\sqrt{p_{01}p_{10}} .
\end{equation}
\end{lemma}
The four-effect inequality originates in~\cite{OpenAI26} for local PPT maps and in~\cite[Lemma~5]{Faisal26}; the form for the whole family $\cZ$ is due to~\cite{Blakaj26}. We include a proof for completeness.
\begin{proof}
By continuity it suffices to treat a represented $R$, the inequality being homogeneous. Pull the effects back, $E_i=L^\dagger(X_i)$ and $G_j=M^\dagger(Y_j)$, so that $p_{ij}=\bra\chi E_i\otimes G_j\ket\chi$. Let $H=E_0+E_1$, let $N=H^{-1/2}$ on $\supp H$ and $N=I$ on $\ker H$, and put $E_i'=NE_iN$. The operators $E_0',E_1'$ are positive and sum to the support projection of $H$, so they commute; let $P$ be the spectral projector of $E_0'-E_1'$ onto $[0,\infty)$ and set
\begin{equation}
v=(NPN^{-1}\otimes I)\chi,\qquad w=(N(I-P)N^{-1}\otimes I)\chi .
\end{equation}
With $a_{ij}=\bra vE_i\otimes G_j\ket v$ and $b_{ij}=\bra wE_i\otimes G_j\ket w$, the cross terms $\bra vE_i\otimes G_j\ket w$ vanish because $NE_iN=E_i'$ commutes with $P$, and $P(E_0'-E_1')P\ge0\ge(I-P)(E_0'-E_1')(I-P)$ gives
\begin{equation}\label{eq:split}
p_{ij}=a_{ij}+b_{ij},\qquad a_{0j}\ge a_{1j},\qquad b_{0j}\le b_{1j}.
\end{equation}
Now $R=\cC(\ketbra vv)+\cC(\ketbra ww)+\cC(\ketbra vw)+\cC(\ketbra wv)$. Lemma~\ref{lem:blockCS}, applied to the positive block matrix with all four blocks equal to $\cC(\ketbra vv)$ (respectively $\cC(\ketbra ww)$), bounds the two diagonal terms by $\sqrt{a_{00}a_{11}}$ and $\sqrt{b_{00}b_{11}}$. Complete positivity of $\cC$ gives $\bigl(\begin{smallmatrix}\cC(\ketbra ww)&\cC(\ketbra wv)\\ \cC(\ketbra vw)&\cC(\ketbra vv)\end{smallmatrix}\bigr)\ge0$, which together with \eqref{eq:RB} bounds each of the cross terms $\cC(\ketbra wv)$ and $\cC(\ketbra vw)$ by $\sqrt{b_{00}a_{11}}$. The triangle inequality and \eqref{eq:split} give
$x\le\sqrt{a_{00}a_{11}}+\sqrt{b_{00}b_{11}}+2\sqrt{b_{00}a_{11}}\le\sqrt{p_{00}p_{01}}+\sqrt{p_{10}p_{11}}+2\sqrt{p_{10}p_{01}}$, using $a_{11}\le a_{01}\le p_{01}$, $b_{00}\le b_{10}\le p_{10}$, $a_{00}\le p_{00}$ and $b_{11}\le p_{11}$.
\end{proof}

\subsection{Zero key through Eve's conditional states}

\begin{theorem}[Direct zero-key proof with a fixed gap]\label{thm:zerokey}
Let $\rho\in\cZ$. For every finite LOCC protocol acting on $\rho^{\otimes n}$ whose output contains one candidate secret bit held by each party, with Eve holding a purification of $\rho^{\otimes n}$ and the public transcript, the output is at trace-norm distance at least $1/5$ (trace distance at least $1/10$) from every ideal secret bit $\tfrac12\sum_i\ketbra{ii}{ii}\otimes\omega_E$. Consequently $\KD(\rho)=\ED(\rho)=0$ for every $\rho\in\cZ$.
\end{theorem}
The same constant $1/5$ appears in~\cite{He26} for the endpoint outputs of PPT links through a repeater.
\begin{proof}
Write $\varrho=\rho^{\otimes n}\in\cZ$ and purify it canonically, $\ket\psi=\sum_k\sqrt\varrho\ket k\otimes\ket k_E$. For a fixed transcript $t$, the complete operations of the two parties are products of CP maps, so the overall effects producing the bit values $i,j$ are products $X_{it}\otimes Y_{jt}$ of positive operators, and Eve's unnormalised conditional state is
\begin{equation}
E_{ijt}=\tr_{AB}\bigl[(X_{it}\otimes Y_{jt}\otimes I)\ketbra\psi\psi\bigr]=\bigl(\sqrt\varrho(X_{it}\otimes Y_{jt})\sqrt\varrho\bigr)^T .
\end{equation}
Let $f(A,B)=\norm{\sqrt A\sqrt B}_1$ denote the root fidelity of positive operators. The polar decomposition $\sqrt\varrho\sqrt D=\sqrt{\sqrt\varrho D\sqrt\varrho}\,V$ gives $f(E_{00t},E_{11t})=\norm{\sqrt{D_{00t}}\,\varrho\,\sqrt{D_{11t}}}_1$, which Lemma~\ref{lem:raw} bounds by $\sqrt{p_{00t}p_{01t}}+\sqrt{p_{10t}p_{11t}}+2\sqrt{p_{01t}p_{10t}}$. The transcript is an orthogonal classical register in Eve's hands, so $E_{ij}=\bigoplus_tE_{ijt}$, and root fidelity is additive over direct sums. Summing over $t$ and applying Cauchy--Schwarz to each of the three sums gives, with $p_{ij}=\sum_tp_{ijt}$ and $c=p_{01}+p_{10}$,
\begin{equation}\label{eq:fbound}
f(E_{00},E_{11})\le\sqrt{p_{00}p_{01}}+\sqrt{p_{10}p_{11}}+2\sqrt{p_{01}p_{10}}\le\sqrt{(1-c)c}+c .
\end{equation}
Correctness requires $c\to0$, while secrecy requires $E_{00},E_{11}\to\omega_E/2$, whose root fidelity is $1/2$; this already proves $\KD(\rho)=0$. For the explicit gap, let the trace-norm error to the ideal bit be $\epsilon=a+b+c$ with $a=\norm{E_{00}-\omega_E/2}_1$ and $b=\norm{E_{11}-\omega_E/2}_1$. Since $\tr E_{00}+\tr E_{11}=1-c$, we have $a+b\ge c$, so $c\le\epsilon/2$. The Fuchs--van de Graaf inequality for positive operators, $f(A,B)\ge\tfrac12(\tr A+\tr B-\norm{A-B}_1)$ (apply $\abs{p-q}\ge(\sqrt p-\sqrt q)^2$ to the measurement attaining the Bhattacharyya form of $f$), gives $f(E_{00},E_{11})\ge(1-c-a-b)/2=(1-\epsilon)/2$. If $\epsilon\ge1/2$ there is nothing to prove; otherwise $c\le\epsilon/2\le1/4$, the right side of \eqref{eq:fbound} is increasing on $[0,1/4]$, and
\begin{equation}
\frac{1-\epsilon}{2}\le\sqrt{\frac\epsilon2\Bigl(1-\frac\epsilon2\Bigr)}+\frac\epsilon2\iff1-2\epsilon\le\sqrt{2\epsilon-\epsilon^2}\iff(5\epsilon-1)(\epsilon-1)\le0 ,
\end{equation}
hence $\epsilon\ge1/5$. The bound is uniform in $n$, in the transcript, in the shield dimensions and in all success branches, so no positive key rate is achievable; $\ED\le\KD$ gives the last claim.
\end{proof}

Theorem~\ref{thm:s7-zero-privacy} extends the privacy-test bound below to every state with $\KD=0$. Its quantum private-state and classical secret-key consequences use the distinct error conventions stated in Lemma~\ref{lem:classical-privacy-lift}.

\subsection{Certified privacy tests}\label{sec:certified-privacy-test}

The direct secret-bit argument above gives a fixed gap. Effect rescaling and tensor powers give the quantitative privacy-test bound of Ref.~\cite{Blakaj26}; we reproduce that argument here.

\begin{proposition}[Optimised four-effect inequality and privacy-test bound~\cite{Blakaj26}]\label{prop:FE}
In the setting of Lemma~\ref{lem:raw},
\begin{equation}\label{eq:FE}
\norm{\sqrt{D_{00}}\rho\sqrt{D_{11}}}_1\le(p_{00}p_{01}p_{10}p_{11})^{1/4}.
\end{equation}
Consequently every $\omega\in\cZ$ on key systems of dimension $m$ with arbitrary shields obeys the privacy-test bound \eqref{eq:PT} of the Letter, $\tr(\Pi_m\omega)\le(1+\sqrt m)/(2m)$, and, with $E_{\mathrm{cert}}(\rho)=\inf_{\sigma\in\cZ}D(\rho\|\sigma)$ and $E^\infty_{\mathrm{cert}}$ its regularisation, $\KD(\rho)\le2E^\infty_{\mathrm{cert}}(\rho)\le2E_{\mathrm{cert}}(\rho)$ for every state $\rho$.
\end{proposition}
\begin{proof}
Replacing $X_0,X_1$ by $tX_0,t^{-1}X_1$ in \eqref{eq:raw} leaves $x$ unchanged and multiplies $p_{0j},p_{1j}$ by $t,t^{-1}$; minimising over $t>0$ gives $x\le2g+2h$ with $g=(p_{00}p_{01}p_{10}p_{11})^{1/4}$ and $h=\sqrt{p_{01}p_{10}}$. Applying this to $\rho^{\otimes r}$ with effects $D_{ij}^{\otimes r}$ gives $x^r\le2g^r+2h^r$, hence $x\le\max(g,h)$. Ordinary positivity gives $x\le\sqrt{p_{00}p_{11}}=g^2/h$ when $h>0$; if $h\le g$ the first bound gives $x\le g$, and if $h>g$ the second gives $x<g$. Zero weights follow by limits.

For the privacy-test bound, write $X_{ab,ce}=\bra{ab}\omega\ket{ce}$ for the shield blocks and $p_{ab}=\tr X_{ab,ab}$. Taking $X_0=\ketbra ii\otimes I$, $X_1=\ketbra jj\otimes I$ and the same on Bob's side, \eqref{eq:FE} reads $\norm{X_{ii,jj}}_1\le(p_{ii}p_{ij}p_{ji}p_{jj})^{1/4}$. With $\Pi_m=\frac1m\sum_{i,j}\ketbra{ii}{jj}\otimes U_{ii}U_{jj}^\dagger$ and $t=\sum_ip_{ii}$,
\begin{equation}
m\tr(\Pi_m\omega)\le t+\sum_{i\neq j}(p_{ii}p_{ij}p_{ji}p_{jj})^{1/4}\le t+\sqrt{\Bigl(\sum_{i\neq j}\sqrt{p_{ii}p_{jj}}\Bigr)\Bigl(\sum_{i\neq j}\sqrt{p_{ij}p_{ji}}\Bigr)}\le t+\sqrt{(m-1)t(1-t)} ,
\end{equation}
using $(\sum_i\sqrt{p_{ii}})^2\le mt$ and $2\sqrt{p_{ij}p_{ji}}\le p_{ij}+p_{ji}$. Writing $t=(1+s)/2$, Cauchy--Schwarz gives $s+\sqrt{m-1}\sqrt{1-s^2}\le\sqrt m$, which is \eqref{eq:PT}.

For the last claim, let a protocol on $\rho^{\otimes n}$ reach privacy-test acceptance $p\ge1-\varepsilon$ for key dimension $m=2^{nR}$, with $\varepsilon\le1/2$. For any $\sigma_n\in\cZ$ the same protocol and test accept with probability $q\le(1+\sqrt m)/(2m)\le m^{-1/2}$, by Proposition~\ref{prop:closure} and \eqref{eq:PT}. Data processing gives $D(\rho^{\otimes n}\|\sigma_n)\ge D_{\mathrm{bin}}(p\|q)\ge p\log(1/q)-\hb(p)\ge\tfrac{1-\varepsilon}2nR-\hb(\varepsilon)$. Dividing by $n$ and letting $\varepsilon\to0$ proves $R\le2E^\infty_{\mathrm{cert}}(\rho)$; subadditivity of $E_{\mathrm{cert}}$ under tensor products (tensor closure of $\cZ$) gives the last inequality.
\end{proof}

\begin{lemma}[Classical key and a coherent privacy test]\label{lem:classical-privacy-lift}
Consider a finite LOCC protocol with a $K$-symbol candidate classical
key and an adversary holding the input purification and the public
transcript. Retain the parties' local environments as shields and delay
their final key measurements, obtaining a coherent output $\omega$.
For every ideal classical key state $\kappa_{K,E}$, there is a privacy
test on this output such that
\begin{equation}\label{eq:classical-privacy-lift}
 F(\omega_{K_AK_BE}^{\mathrm{ccq}},\kappa_{K,E})
 \le\tr(\Pi_K\omega).
\end{equation}
Consequently, if the coherent output belongs to $\cZ$, the left side
is at most $\beta_K=(1+\sqrt K)/(2K)$ and the classical-key trace distance is at least
$1-\sqrt{\beta_K}$.
\end{lemma}
\begin{proof}
This is the coherent privacy-test argument of
Refs.~\cite{HHHO09,Blakaj26}. Include the public transcript
in the adversary and a copy in an endpoint shield. A purification
before key readout has the form
$\sum_{ij}\ket{ij}\ket{v_{ij}}_{A'B'E}$; its endpoint marginal
is attainable by the extended LOCC protocol. Set
$H_i=\tr_{A'B'}\ketbra{v_{ii}}{v_{ii}}$.
If $\kappa_{K,E}=K^{-1}\sum_i\ketbra{ii}{ii}\otimes\zeta_E$,
its root fidelity with the measured output equals
$K^{-1/2}\sum_i\norm{\sqrt{H_i}\sqrt\zeta}_1$.
Choose a purification $z$ of $\zeta$. Uhlmann's theorem, with a
harmless enlargement of the shields, gives shield unitaries $V_i$
for which $\langle z|(V_i\otimes I_E)|v_{ii}\rangle
=\norm{\sqrt{H_i}\sqrt\zeta}_1$.
Cauchy--Schwarz bounds the squared root-fidelity expression by
\[
 \frac1K\left\|\sum_i(V_i\otimes I_E)v_{ii}\right\|^2
 =\tr(\Pi_K\omega),\qquad
 \Pi_K=\frac1K\sum_{ij}\ketbra{ii}{jj}\otimes V_i^\dagger V_j.
\]
This proves the claim. Proposition~\ref{prop:FE} and
$\delta\ge1-\sqrt F$ give the consequences. The same argument
applies after conditioning on any nonzero heralded branch.
\end{proof}

\begin{corollary}[Sharp Bell ceiling]\label{cor:bell}
Let $\ED(\rho)=0$ (in particular, $\rho\in\cZ$). Every normalised nonzero output $\omega$ of a separable operation applied to $\rho^{\otimes n}$, for any $n$, satisfies $\tr(\Phi_m\omega)\le1/m$ for every $m\ge2$; for a $k$-qubit target, $\tr(\Phi_{2^k}\omega)\le2^{-k}$. The value $1/m$ is attained by separable outputs.
\end{corollary}
\begin{proof}
Suppose $F=\tr(\Phi_m\omega)>1/m$ where $\omega$ is the result of a separable operation applied to $\rho^{\otimes n}$. Isotropic twirling (an LOCC operation with shared randomness) gives $\omega_F=aI+b\Phi_m$ with $a=(1-F)/(m^2-1)$ and $b=(m^2F-1)/(m^2-1)$, whose partial transpose $aI+(b/m)F_m$ has antisymmetric eigenvalue $a-b/m<0$ exactly when $F>1/m$. Projecting both parties onto two common basis coordinates gives, with nonzero probability, a two-qubit state with the same negative partial-transpose eigenvalue, and two-qubit NPT states are distillable~\cite{HHH97}. Let $\{A_j\otimes B_j\}_j$ be product Kraus operators for the resulting separable map to the two qubits, with its nonzero success probability retained. A negative partial-transpose expectation on a two-qubit vector $v$ is a sum of terms
\begin{equation*}
\bra{w_j}(\rho^{\PT})^{\otimes n}\ket{w_j},\qquad
\ket{w_j}=(A_j^\dagger\otimes B_j^T)\ket v .
\end{equation*}
At least one term is negative, and every $w_j$ has Schmidt rank at most two. This contradicts the all-copy criterion \eqref{eq:distcrit}. Equivalently, the corresponding product filter can be rescaled to a stochastic LOCC branch of positive probability and repeated to obtain a positive distillation rate. The product state $\ket{11}$ attains $1/m$.
\end{proof}

For $m=2$ this sharpens the uniform Bell ceiling $(1+\sqrt2)/4$ stated in~\cite{Faisal26} to $1/2$, as an operational consequence of all-copy entanglement undistillability (it is not an independent route to the certificate).

\subsection{Zero capacity is a Choi-state property}

\begin{theorem}[Zero-capacity Choi equivalences]\label{thm:choi}
For every channel $\cN$ with normalised Choi state $J_\cN$,
\begin{equation}
\Qtw(\cN)=0\iff\ED(J_\cN)=0,\qquad\Ptw(\cN)=0\iff\KD(J_\cN)=0 .
\end{equation}
If $\cN$ is teleportation covariant, so that its Choi state simulates it deterministically by teleportation, then $\Qtw(\cN)=\ED(J_\cN)$ and $\Ptw(\cN)=\KD(J_\cN)$.
\end{theorem}
\begin{proof}
Let $a$ be the input dimension of $\cN$. Alice can prepare a
maximally entangled state locally and send one subsystem through
$\cN$, thereby generating one copy of $J_\cN$ per channel use.
Applying entanglement- or key-distillation protocols to the
resulting Choi states gives
\begin{equation*}
\Qtw(\cN)\ge\ED(J_\cN),
\qquad
\Ptw(\cN)\ge\KD(J_\cN).
\end{equation*}
For the first inequality, distilled ebits can be used to
teleport quantum information, since classical communication
is free. These inequalities hold for every channel.

Conversely, suppose that $\Qtw(\cN)>0$. Fix a finite adaptive
protocol with $n$ channel uses whose two-qubit output $\zeta$
satisfies $\tr(\Phi_2\zeta)>1/2$. Lemma~\ref{lem:choi} replaces
each channel use by a local heralded Bell projection on a copy
of $J_\cN$. Together with the original LOCC operations and
public success announcements, this gives a heralded LOCC
protocol on $J_\cN^{\otimes n}$ that reproduces the exact output,
including its environment, with input-independent probability
$a^{-2n}$. The state $\zeta$ is entangled and therefore
distillable~\cite{HHH97}. Repeating this fixed block independently
and retaining the successful outputs gives
\begin{equation*}
\ED(J_\cN)
\ge \frac{a^{-2n}}{n}\,\ED(\zeta)>0.
\end{equation*}
This is the binding-channel argument of~\cite{HHH00}, expressed
for adaptive protocols.

Similarly, suppose that $\Ptw(\cN)>0$. Fix a sufficiently
accurate finite protocol with $m$ channel uses and retain one
output key bit. Denote its classical key registers by $X,Y$
and its joint output by $\omega_{XYE}$, where $E$ includes all
adversarial systems and the public transcript. For sufficiently
small $\varepsilon$, the protocol can be chosen so that
\begin{equation*}
\frac12
\norm{\omega_{XYE}-\tau_{XY}\otimes\sigma_E}_1
\le\varepsilon,
\qquad
\tau_{XY}=\frac12\sum_{x=0}^1\ketbra{xx}{xx},
\end{equation*}
for some state $\sigma_E$. Since $X$ is binary, continuity of
conditional entropy~\cite{AF04,Winter16} gives
\begin{equation*}
r:=I(X;Y)_\omega-I(X;E)_\omega
  =H(X|E)_\omega-H(X|Y)_\omega>0
\end{equation*}
when $\varepsilon$ is sufficiently small, with a continuity
bound independent of Eve's dimension.

The heralded LOCC substitution of Lemma~\ref{lem:choi}
reproduces this joint output on the successful branch with
probability $a^{-2m}$. Repeating the fixed block independently,
publicly selecting the successful outputs, and applying the
Devetak--Winter protocol~\cite{DW05} therefore gives
\begin{equation*}
\KD(J_\cN)\ge\frac{a^{-2m}}{m}\,r>0.
\end{equation*}
In both arguments, the finite block is fixed before the number
of repetitions tends to infinity, so its heralding probability
is a fixed positive constant. Together with the initial lower
bounds, these arguments prove both zero-capacity equivalences.

Finally, assume that $\cN$ is teleportation covariant.
Teleportation covariance provides an exact, trace-preserving
LOCC simulation using one copy of $J_\cN$ per channel
use~\cite{BDSW96,PLOB17,DBWH21}. Thus there is an LOCC map $\cT$ such
that
\begin{equation*}
(\id_R\otimes\cN)(\rho_{RA})
=
(\id_R\otimes\cT)(\rho_{RA}\otimes J_\cN)
\end{equation*}
for every reference system $R$ and every input state $\rho_{RA}$.
In particular, this identity remains valid when the input is
entangled with the memories of an adaptive protocol.

Replacing all channel uses in an arbitrary $n$-use protocol by
this simulation expresses its output as
\begin{equation*}
\omega_n=\Lambda_n(J_\cN^{\otimes n}),
\end{equation*}
where $\Lambda_n$ is a trace-preserving LOCC map incorporating
the initial local preparations and all adaptive operations.
The simulation consumes exactly $n$ Choi copies and succeeds
with probability one. Hence every entanglement-generation
rate achievable with the channel is achievable by distillation
of its Choi state. The same holds for key generation in the
equivalent private-state formulation, with the honest shield
systems retained and all public communication available to
Eve. The simulation preserves the full honest output state
and its approximation error in either formulation. Therefore,
\begin{equation*}
\Qtw(\cN)\le\ED(J_\cN),
\qquad
\Ptw(\cN)\le\KD(J_\cN).
\end{equation*}
Combining these upper bounds with the initial lower bounds
proves the claimed equalities.
\end{proof}

\begin{theorem}[Adaptive certificate closure]\label{thm:adaptive}
Let $\cN_1,\dots,\cN_n$ be channels whose normalised Choi states lie in $\cZ$, used in any order inside a finite adaptive protocol with local memories, public classical communication and postselection, starting from a state in $\cZ$ (for instance a product state). Then every normalised nonzero output of the protocol lies in $\cZ$; hence every such output has Bell overlap at most $1/m$ with $\Phi_m$ and satisfies \eqref{eq:PT}. Every candidate classical secret-bit output, including Eve and the public transcript, has trace distance at least $1/10$ from an ideal secret bit. In particular $\Qtw=\Ptw=0$ for every tensor product of such channels, and the same holds across any cut of a network all of whose crossing channels have certified Choi states.
\end{theorem}
\begin{proof}
Fix a nonzero branch of the protocol. By Lemma~\ref{lem:choi} the branch is reproduced exactly, conditioned on the heralded successes, by a separable operation acting on the product of the initial state and the Choi states of the channels used; this product lies in $\cZ$ by Proposition~\ref{prop:closure}, and separable outputs of certified states are certified. Branches whose transcripts are forgotten are convex combinations, and limits of finite protocols are trace-norm limits. The listed consequences are Corollary~\ref{cor:bell}, Proposition~\ref{prop:FE} and Theorem~\ref{thm:zerokey}.
\end{proof}
\section{Serial PPT compositions, repeaters and networks}\label{sec:smcomp}

\subsection{The transpose-Kraus map and the proof of Theorem~\ref{thm:main}}

For a channel $\Phi(X)=\sum_jA_jXA_j^\dagger$ the \emph{transpose-Kraus map} is
\begin{equation}\label{eq:transposeKraus}
\Phi^{\top}(Y)=\sum_jA_j^{T}\,Y\,\overline{A_j}=T\circ\Phi^\dagger\circ T(Y) .
\end{equation}
It is CP, with Kraus operators $A_j^T$, and its unnormalised Choi matrix is $aSJ_\Phi S$, where $a$ is the input dimension of $\Phi$, $J_\Phi$ is its normalised Choi state, and $S$ swaps the two Choi factors; in particular $\Phi$ is PPT if and only if $\Phi^\top$ is PPT. If $\Phi$ is PPT then $\Phi^\top\circ T=T\circ\Phi^\dagger$ is CP, because the Choi matrix of $\Phi^\dagger$ is PPT whenever that of $\Phi$ is, and $\Psi\circ T$ is CP for every PPT channel $\Psi$ because its Choi matrix is the input-partial-transpose of $J_\Psi$, which is the full transpose of $J_\Psi^{\PT}\ge0$.

\begin{restate}{Theorem~\ref{thm:main} (restated)}
Let $\Phi\colon\cB(\C^a)\to\cB(\C^b)$ and $\Psi\colon\cB(\C^b)\to\cB(\C^c)$ be PPT channels, with $b$ arbitrary. Then $J_{\Psi\circ\Phi}=\frac ba(\Phi^\top\otimes\Psi)(\Phi_b)\in\cZ$ and $\Ptw(\Psi\circ\Phi)=\Qtw(\Psi\circ\Phi)=P(\Psi\circ\Phi)=Q(\Psi\circ\Phi)=0$. Every normalised output of an initially unassisted adaptive protocol using such compositions (possibly different ones at different times) obeys \eqref{eq:PT}. Every candidate classical secret-bit output, including Eve and the public transcript, has trace distance at least $1/10$ from an ideal secret bit; for key dimension $2^{\lfloor nR\rfloor}$ the privacy-test acceptance decays at exponential rate at least $R/2$. For a PPT channel $\Phi$ on $\cB(\C^a)$ the index $\min\{m:\Ptw(\Phi^m)=0\}$ is $1$ or $2$, and it equals $2$ exactly when $\Ptw(\Phi)>0$.
\end{restate}
\begin{proof}
Expanding $\Phi(\ketbra ij)$ in matrix units,
\begin{equation}
\sum_{i,j}\ketbra ij\otimes\Psi\bigl(\Phi(\ketbra ij)\bigr)=\sum_{k,l}\Bigl[\sum_{i,j}\bra k\Phi(\ketbra ij)\ket l\,\ketbra ij\Bigr]\otimes\Psi(\ketbra kl)=\sum_{k,l}\Phi^\top(\ketbra kl)\otimes\Psi(\ketbra kl)=(\Phi^\top\otimes\Psi)(\ketbra{u_b}{u_b}),
\end{equation}
because $\sum_{i,j}\bra kA_m\ket i\bra jA_m^\dagger\ket l\,\ketbra ij=A_m^T\ketbra kl\overline{A_m}$. Dividing by $a$ gives the normalisation identity. Put $L=\Phi^\top$, $M=\Psi$, $\cC=L\otimes M$ and $\cS=\cC$: $\cC+\cS=2\cC$ and $\cC-\cS=0$ are CP, and $\cS\circ T=(L\circ T)\otimes(M\circ T)$ is CP because both factors are PPT. With $\chi=u_b$, Definition~\ref{def:cert} is satisfied, so $J_{\Psi\circ\Phi}\in\cZ$. Theorem~\ref{thm:zerokey} and Theorem~\ref{thm:choi} give the capacities ($P\le\Ptw$ and $Q\le\Qtw$); Theorem~\ref{thm:adaptive} and Proposition~\ref{prop:FE} give the adaptive bound and, with $(1+\sqrt K)/(2K)\le K^{-1/2}$, the exponential decay. For the index, note that $\Phi^2$ is a composition of two PPT channels.
\end{proof}

\subsection{Relation to the PPT-squared conjecture}

Christandl's PPT-squared conjecture~\cite{Christandl12} asked whether $\Psi\circ\Phi$ is always entanglement breaking. It holds in dimension three~\cite{CMW19,CYT19}, when a qubit occurs at any of the three positions~\cite{LiuQiao26}, and for several covariant classes, but it is false in general: OpenAI~\cite{OpenAI26} constructed two PPT maps $M_{10}\to M_6\to M_{10}$ whose composition has an entangled Choi matrix, and from them a trace-preserving PPT channel on $M_{21}$ whose square is not entanglement breaking; Sec.~\ref{sec:smppt2} reproduces the construction with an independent exact certificate. Since a composition of PPT maps is PPT, these Choi matrices are PPT entangled, and Theorem~\ref{thm:main} is the statement that survives in every dimension: two PPT stages may leave entanglement, but never two-way private capacity. The entangled composition of~\cite{OpenAI26} is in particular a PPT entangled state with $\KD=0$ against all LOCC protocols (Corollary~\ref{cor:ppt2key}); its local CP/co-CP mechanism is the case $\cS=\cC$ of Definition~\ref{def:cert}. The same separation between entanglement swapping and private connectivity was noted for link states in~\cite{He26}.

\subsection{Repeaters with arbitrary key dimension and PPT networks}

The endpoint obstruction for jointly entanglement-undistillable links
was established in Ref.~\cite{BTH26}; PPT network obstructions were
also obtained in Ref.~\cite{He26}. The following formulation uses the
four-effect inequality and its tensor-power argument. In the finite-copy
statement, the hypothesis concerns all the copies required by that
argument, across the joint station cut.

\begin{theorem}[Arbitrary-key repeater test and PPT networks]\label{thm:repeater}
\textup{(a)} Let $\rho_{AC_1}$ and $\sigma_{C_2B}$ be link states,
and suppose that their product has zero distillable entanglement
across $AB\colon C_1C_2$. For every finite number of link pairs,
every normalized nonzero endpoint output $\omega$ of a tripartite
separable operation satisfies
\begin{equation}\label{eq:repPT}
 \tr(\Pi_K\omega)\le\beta_K:=\frac{1+\sqrt K}{2K},
 \qquad \delta(\omega,\gamma_K)\ge1-\beta_K
\end{equation}
for every privacy test with arbitrary finite shields and every
$K$-symbol private state $\gamma_K$. In particular, the private-bit
trace-distance gap is $(3-\sqrt2)/4$. All PPT link pairs satisfy the
hypothesis.

More generally, let $N,r\ge1$ be integers and suppose that
$(\rho\otimes\sigma)^{\otimes Nr}$ is one-copy entanglement
undistillable across the same cut. Every such endpoint output using
at most $N$ link pairs then satisfies
\begin{equation}\label{eq:finiteRep}
 \tr(\Pi_K\omega)\le\beta_K^{(r)}
 :=\frac{1+\sqrt{1+c_r^2(K-1)}}{2K},
 \qquad c_r=(1+\sqrt3)^{1/r},
\end{equation}
and $\delta(\omega,\gamma_K)\ge1-\beta_K^{(r)}$.

\textup{(b)} Consider a finite memoryless network with endpoints
$A,B$, no direct edge between them, and PPT channels on every edge
joining an endpoint to an intermediate station, in either direction.
The intermediate stations may share arbitrary resources and communicate
freely. If they are included in the adversary, every normalized nonzero
endpoint output of any initially unassisted adaptive protocol belongs
to $\cZ$. The end-to-end secret-key capacity is zero, with the fidelity
strong converse of Theorem~\ref{thm:main}.
\end{theorem}
\begin{proof}
(a) Fix a protocol using $n$ link pairs. Regard $\rho^{\otimes n}$
and $\sigma^{\otimes n}$ as Choi operators of CP maps $L_n$ from
$C_1^n$ to $A^n$ and $M_n$ from $C_2^n$ to $B^n$. The Choi
operator of $(L_n\otimes M_n)\circ T$ is, up to the ordering of
registers, the partial transpose of the joint link state across
$AB\colon C_1C_2$. One-copy entanglement undistillability of that
joint state means that this Choi operator is $2$-block positive,
and hence that $(L_n\otimes M_n)\circ T$ is $2$-positive.

A product-Kraus branch $A_s\otimes B_s\otimes C_s$, followed by
tracing out the station, gives the endpoint operator
\[
 \bigl[(\mathrm{Ad}_{A_s}\circ L_n)\otimes
       (\mathrm{Ad}_{B_s}\circ M_n)\bigr]
       ((C_s^\dagger C_s)^T).
\]
Decompose $(C_s^\dagger C_s)^T$ as a sum of pure positive operators.
For each summand, put
$\cC=\cS=(\mathrm{Ad}_{A_s}\circ L_n)\otimes
(\mathrm{Ad}_{B_s}\circ M_n)$.
The reflected block inequality in Lemma~\ref{lem:reflected} uses
only $2$-positivity of $\cS\circ T$ on a $2\times2$ positive block
matrix; the correction $\cC-\cS$ is zero here. Thus the proof of
Lemma~\ref{lem:raw} applies to each summand. The triangle inequality
and Cauchy--Schwarz preserve its bound under the sum over pure
summands and Kraus branches, and under normalization. Consequently
the endpoint output obeys \eqref{eq:raw} for all positive product
effects.

To track the required number of copies, write
\[
 x=\norm{\sqrt{D_{00}}\omega\sqrt{D_{11}}}_1,
 \qquad g=(p_{00}p_{01}p_{10}p_{11})^{1/4},
 \qquad h=\sqrt{p_{01}p_{10}}.
\]
Replacing Alice's effects $X_0,X_1$ by $tX_0,t^{-1}X_1$ and
minimizing \eqref{eq:raw} over $t>0$ gives $x\le2g+2h$.
The output $\omega^{\otimes r}$ is obtained by independently
repeating the fixed protocol $r$ times, using $nr$ link pairs.
Whenever the joint state of those $nr$ pairs is one-copy entanglement
undistillable, the same argument with tensor-product effects gives
\[
 x^r\le2g^r+2h^r.
\]
Ordinary positivity also gives
$x\le\sqrt{p_{00}p_{11}}=g^2/h$ when $h>0$. For positive weights,
set $q=h/g$. The two bounds imply
\begin{equation}\label{eq:repeater-finite-coherence}
 \frac{x}{g}\le
 \min\left\{[2(1+q^r)]^{1/r},q^{-1}\right\}
 \le(1+\sqrt3)^{1/r}=c_r.
\end{equation}
The first expression inside the minimum increases with $q$, and
the second decreases; they agree at
$q^r=(\sqrt3-1)/2$. Zero weights follow by continuity.

For the finite-copy statement, $n\le N$ and the hypothesis on $Nr$
joint link pairs implies the required hypothesis for $nr$ pairs:
an entanglement-distillation filter on fewer pairs could discard
the additional ones. Under the all-copy hypothesis, $r$ is
arbitrary, so letting $r\to\infty$ gives $x\le g$.
This limiting step is not used under a one-copy hypothesis alone.

Finally let $X_{ij,kl}=\langle ij|\omega|kl\rangle$ be the shield
blocks and $p_{ij}=\tr X_{ij,ij}$. Applying
\eqref{eq:repeater-finite-coherence} to the effects selecting key
values $i,j$ gives
\[
 \norm{X_{ii,jj}}_1\le
 c_r(p_{ii}p_{ij}p_{ji}p_{jj})^{1/4}.
\]
Writing $t=\sum_i p_{ii}$, the privacy-test expansion and two
Cauchy--Schwarz inequalities give
\begin{align*}
 K\tr(\Pi_K\omega)
 &\le t+c_r\sum_{i\ne j}(p_{ii}p_{ij}p_{ji}p_{jj})^{1/4}\\
 &\le t+c_r\sqrt{(K-1)t(1-t)}\\
 &\le\frac{1+\sqrt{1+c_r^2(K-1)}}2.
\end{align*}
Here $\sum_{i\ne j}\sqrt{p_{ii}p_{jj}}\le(K-1)t$ and
$\sum_{i\ne j}\sqrt{p_{ij}p_{ji}}\le1-t$. The last line maximizes
over $0\le t\le1$. This proves \eqref{eq:finiteRep}; the all-copy
bound follows with $c_r\to1$. Testing $\omega-\gamma_K$ with
$\Pi_K$ gives the trace-distance estimates. Independent repetition
of a fixed nonzero success branch has nonzero probability, so the
same reasoning applies to conditional outputs.

(b) Group all stations into one party $C$ and fix a nonzero branch.
Apply Lemma~\ref{lem:choi} to every channel use and condition on the
successful Bell projections. The independent Choi resources regroup
as $\rho_{AC_1}\otimes\sigma_{C_2B}$, with both factors PPT,
irrespective of the channel directions. Any resource shared between
stations is local to the grouped party and is absorbed into its
operation. In the representation used above, $L_n$ and $M_n$ are
now CP and completely copositive. Each pure summand therefore has
a certificate with $\cS=\cC$. Closure under mixtures, separable
operations, and trace-norm limits places the endpoint output in
$\cZ$. Theorem~\ref{thm:main} gives the capacity and strong converse.
\end{proof}

The secrecy requirement includes the intermediate stations. A trusted
station that relays independently generated link keys implements a
different task. The path criterion of Ref.~\cite{He26} gives a broader
network formulation. Section~\ref{sec:smprivate} gives an NPT instance
of \eqref{eq:finiteRep} whose individual links have uniformly positive
distillable key.

\section{A privacy test from one-copy entanglement undistillability}\label{sec:smrank}

Let the key systems have dimension $m\ge2$, let $A'B'$ be an arbitrary shield, let $U_1,\dots,U_m$ be unitaries on $A'B'$, and for an orthogonal projector $Q$ of rank $r\ge1$ on the shield define
\begin{equation}\label{eq:PiQ}
\Pi_Q=\frac1m\sum_{i,j=1}^m\ketbra{ii}{jj}\otimes U_iQU_j^\dagger,\qquad P=\sum_{i=1}^m\ketbra{ii}{ii}\otimes I_{A'B'} .
\end{equation}
The isometry $V\ket\psi=m^{-1/2}\sum_i\ket{ii}\otimes U_i\ket\psi$ gives $\Pi_Q=VQV^\dagger$, so $\Pi_Q$ is a projector with $\Pi_Q\le P$. A private state $\gamma=\frac1m\sum_{ij}\ketbra{ii}{jj}\otimes U_i\vartheta U_j^\dagger$ with shield state $\vartheta$ satisfies $\tr(\Pi_Q\gamma)=1$ when $Q=\supp\vartheta$.

\begin{theorem}[Privacy test with a shield-rank constraint]\label{thm:rank}
If $\sigma$ on $AA'\colon BB'$ is one-copy entanglement undistillable, i.e.\ $\sigma^{\PT_{BB'}}$ is $2$-block positive, then
\begin{equation}\label{eq:rankPT}
\tr(\Pi_Q\sigma)\le\frac{\sqrt r}{m-1+\sqrt r}.
\end{equation}
Hence for every private state $\gamma$ with shield state $\vartheta$ of rank $r$, $F(\sigma,\gamma)\le\sqrt r/(m-1+\sqrt r)$ and $\delta(\sigma,\gamma)\ge(m-1)/(m-1+\sqrt r)$.
\end{theorem}
\begin{proof}
Write $\sigma_{ij,kl}=\bra{ij}\sigma\ket{kl}$ for the shield blocks, $p_{ij}=\tr\sigma_{ij,ij}$, and fix $i\neq j$. For shield basis indices $\alpha,\mu$ on $A'$ and $\beta,\nu$ on $B'$, every vector in the span of the two product vectors $\ket{i\alpha}_{AA'}\ket{j\nu}_{BB'}$ and $\ket{j\mu}_{AA'}\ket{i\beta}_{BB'}$ has Schmidt rank at most two, so the $2\times2$ compression of $\sigma^{\PT_{BB'}}$ to this span is positive. Its diagonal entries are $(\sigma_{ij,ij})_{\alpha\nu,\alpha\nu}$ and $(\sigma_{ji,ji})_{\mu\beta,\mu\beta}$, and its off-diagonal entry is $\bra{i\alpha,j\nu}\sigma^{\PT}\ket{j\mu,i\beta}=\bra{i\alpha,i\beta}\sigma\ket{j\mu,j\nu}=(X_{ij})_{\alpha\beta,\mu\nu}$ with $X_{ij}=\sigma_{ii,jj}$. The determinant condition, summed over all four indices, gives
\begin{equation}\label{eq:HSblock}
\norm{X_{ij}}_2^2\le p_{ij}p_{ji}.
\end{equation}
Since $\norm{U_jQU_i^\dagger}_2=\sqrt r$, Cauchy--Schwarz gives $\abs{\tr(U_iQU_j^\dagger\sigma_{jj,ii})}\le\sqrt r\sqrt{p_{ij}p_{ji}}$. With $t=\tr(\Pi_Q\sigma)$ and $p=\tr(P\sigma)=\sum_ip_{ii}$, the diagonal terms of $m\Pi_Q$ contribute at most $p$, so
\begin{equation}
mt\le p+\sqrt r\sum_{i\neq j}\sqrt{p_{ij}p_{ji}}\le p+\sqrt r\,(1-p)=\sqrt r+(1-\sqrt r)p\le\sqrt r+(1-\sqrt r)t ,
\end{equation}
using $r\ge1$ and $t\le p$. This is \eqref{eq:rankPT}. For $Q=\supp\vartheta$ the measurement $\{\Pi_Q,I-\Pi_Q\}$ accepts $\gamma$ with certainty, so monotonicity of fidelity and of trace distance under this measurement gives the last two bounds.
\end{proof}

Equivalently, the operator $W_Q=m\Pi_Q-P-\sqrt r(I-P)$, with spectrum $\{m-1,-1,-\sqrt r\}$, has nonpositive expectation on every one-copy entanglement-undistillable state and expectation $m-1$ on the private state.

\begin{corollary}[Shield rank and shield entropy]\label{cor:shield}
Let $\sigma$ be one-copy entanglement undistillable and $\delta(\sigma,\gamma)\le\epsilon$ with $0<\epsilon<1$ for a private state $\gamma$ with key dimension $m$ and shield state $\vartheta$. Then
\begin{equation}\label{eq:shieldrank}
\rank\vartheta\ge\Bigl(\frac{(m-1)(1-\epsilon)}{\epsilon}\Bigr)^2,\qquad
S(\vartheta)\ge2\bigl[\log m-\bar\epsilon\log(m-1)-\hb(\bar\epsilon)\bigr],\quad \bar\epsilon=\min\{\epsilon,1-1/m\}.
\end{equation}
Consequently, if all tensor powers of a state are one-copy entanglement undistillable, or all relevant tensor powers of a channel's Choi state have this property, and a protocol yields private states with $\liminf_n\frac1n\log m_n\ge R>0$ and error $\epsilon_n\to0$, then $\liminf_n\frac1nS(\vartheta_n)\ge2R$ and $\liminf_n\frac1n\log\rank\vartheta_n\ge2R$. The same holds for every $n$ within a finite undistillability horizon.
\end{corollary}
\begin{proof}
Separable operations preserve one-copy entanglement undistillability, since their adjoints map Schmidt-rank-two vectors to Schmidt-rank-two vectors term by term, and Lemma~\ref{lem:choi} converts an adaptive channel protocol into a separable operation on Choi states; so the output of any LOCC protocol is one-copy entanglement undistillable and \eqref{eq:rankPT} applies to it. The rank bound follows from $1-\epsilon\le\tr(\Pi_Q\sigma)\le\sqrt r/(m-1+\sqrt r)$. For the entropy, let $Q_r$ project onto the $r$ largest eigenvectors of $\vartheta$ and put $w_r=\tr(Q_r\vartheta)=\tr(\Pi_{Q_r}\gamma)$; then $w_r\le\epsilon+\sqrt r/(m-1+\sqrt r)$ for every $r$. Order the eigenvalues $\lambda_1\ge\lambda_2\ge\cdots$ and let $J$ be the random index with $\Pr(J=i)=\lambda_i$. Since $i\lambda_i\le1$, $S(\vartheta)\ge\mathbb E\log J=\int_0^\infty\Pr(\log J>t)\,dt$, and $\Pr(\log J>t)\ge1-\epsilon-2^{t/2}/(a+2^{t/2})$ with $a=m-1$. For $\epsilon\le a/(a+1)$ the bound is nonnegative up to $T=2\log[a(1-\epsilon)/\epsilon]$, and integrating gives $S(\vartheta)\ge(1-\epsilon)T-2\log\frac{a+2^{T/2}}{a+1}=2\log m-2\epsilon\log a-2\hb(\epsilon)$; for larger $\epsilon$ the stated bound is $0$. Finally $S(\gamma)=S(\vartheta)$ because $\gamma$ is unitarily equivalent to $\Phi_m\otimes\vartheta$; divide by $n$.
\end{proof}

For PPT states, dimension-dependent distance bounds from private states were obtained in~\cite{BHHJS14,SWRH20}; the bound above depends on the shield rank rather than its dimension and applies to NPT states. Corollary~\ref{cor:shield} is a memory constraint on coherent private-state generation. Since the shield may grow with the block length, it is compatible with positive key from PPT states and does not decide the fixed-state problem of Sec.~\ref{sec:smcandidate}. It does not require membership in $\cZ$.
\section{Explicit NPT channels with no quantum or private capacity}\label{sec:smwerner}

\subsection{The Werner family}

For $d\ge2$ and $-1\le f\le1$ define the Werner channel
\begin{equation}\label{eq:wchannel}
\cW_{d,f}(X)=\frac{(d-f)\tr(X)I_d+(df-1)X^{T}}{d^2-1},\qquad J_{\cW_{d,f}}=W_d(f).
\end{equation}
In the parametrisation $\cN_{d,\beta}(X)=[\tr(X)I-\beta X^T]/(d-\beta)$ of~\cite{Faisal26}, $\beta=(1-df)/(d-f)$. The reference channel is $\cN_\ast=\cW_{8,-1/181}$, $\cN_\ast(X)=(23\tr(X)I_8-3X^T)/181$, with $J_{\cN_\ast}=\seed$. 

By writing out an explicit extension, we now observe the following consequence of known extendibility results \cite{ML09,JV13,leditzky2017useful}.

\begin{lemma}[Werner channels are antidegradable]\label{lem:antideg}
For $d\ge3$ and every $f\in[-1,1]$, the state
\begin{equation}
\Omega_f=\frac{1+f}{2}\,\frac{P^{(3)}_{\mathrm{sym}}}{\binom{d+2}{3}}+\frac{1-f}{2}\,\frac{P^{(3)}_{\mathrm{asym}}}{\binom d3}
\end{equation}
on $(\C^d)^{\otimes3}$ has every two-party marginal equal to $W_d(f)$. Hence $W_d(f)$ has a symmetric extension to two Bob systems, $\cW_{d,f}$ is antidegradable, and $Q(\cW_{d,f}\otimes\cS)=P(\cW_{d,f}\otimes\cS)=0$ for every antidegradable channel $\cS$, in particular for every symmetric side channel and every erasure channel with erasure probability at least $1/2$.
\end{lemma}
\begin{proof}
A two-party marginal of the normalised three-party symmetric (antisymmetric) projector is $U\otimes U$ invariant and supported on $P^+_d$ (on $P^-_d$), hence equals $P^\pm_d/\rank P^\pm_d$. A symmetric extension of the Choi state is equivalent to antidegradability~\cite{ML09,leditzky2017useful}: in a Stinespring dilation of one marginal, the other Bob copy is obtained by processing the environment, so Eve can simulate Bob, and data processing gives $I(X;B)\le I(X;E)$ for every ensemble and every tensor power. Tensor products of antidegradable channels are antidegradable.
\end{proof}

\begin{theorem}[Channel consequences of the certified Werner interval]\label{thm:werner}
Let $d\ge8$ and $-1/181\le f<0$. Then $W_d(f)\in\cZ$ is NPT, $\cW_{d,f}$ is antidegradable, and $Q(\cW_{d,f})=P(\cW_{d,f})=\Qtw(\cW_{d,f})=\Ptw(\cW_{d,f})=0$, while $\ED(W_d(f))=\KD(W_d(f))=0$. In particular this holds for $\cN_\ast$ and $\seed$.
\end{theorem}
\begin{proof}
$\seed\in\cZ$ by the certificate of Sec.~\ref{sec:smcert} and Definition~\ref{def:cert}. For an isometry $V\colon\C^8\to\C^d$, the state $(V\otimes V)\seed(V\otimes V)^\dagger$ is a separable output of $\seed$ and has swap expectation $\tr(F_8\seed)=-1/181$, because $(V\otimes V)^\dagger F_d(V\otimes V)=F_8$. Its $U\otimes U$ twirl is a finite convex combination of local unitary images (Carath\'eodory), hence lies in $\cZ$, and equals $W_d(-1/181)$. Mixing with the separable state $W_d(0)$, the twirl of $\ket a\ket b$ with $\braket ab=0$, gives every $f\in[-1/181,0]$ by convexity. NPT for $f<0$ is the eigenvalue $f/d$ of $W_d(f)^{\PT}$ on $\phi_d$. Theorem~\ref{thm:zerokey} gives $\KD=\ED=0$, Theorem~\ref{thm:choi} the two-way capacities, and Lemma~\ref{lem:antideg} gives $Q=P=0$.
\end{proof}

\begin{remark}
Since $\cN_\ast\otimes\cS$ is antidegradable for every antidegradable $\cS$, the symmetric-side-channel-assisted capacity of the reference channel vanishes, $Q_{ss}(\cN_\ast)=0$~\cite{SSW08}, and this channel cannot play the role of the private PPT factor in the Smith--Yard construction~\cite{SmithYard08}. Section~\ref{sec:smact} shows that it can nevertheless be activated by a PPT channel for two-way capacities.
\end{remark}

\subsection{Full-dimensional balls and filtered families}

\begin{proposition}[Certified NPT balls]\label{prop:balls}
Let $d\ge8$, $\tau_d=W_d(-1/181)$, $0<p<1$, $\chi_p=p\tau_d+(1-p)I/d^2$ and $s_p=p/181-(1-p)/d$ (so that $\tr(F_d\chi_p)=-s_p$). Let $\Delta$ be a traceless Hermitian matrix and $\rho=\chi_p+\Delta$.
\begin{enumerate}
\item[(i)] If $\norm\Delta_2\le(1-p)/d^2$ and $d\norm\Delta_2<s_p$, then $\rho\in\cZ$ and $\rho$ is NPT. With $p=(d+362)/(2(d+181))$ this gives the Hilbert--Schmidt radius $R_d=1/(2d(d+181))$ about $W_d(-1/362)$; for $d=8$, $R_8=1/3024$.
\item[(ii)] If $\norm\Delta_1\le r$ with $r\le\sqrt2(1-p)/d^2$ and $r<s_p$, the same holds. With $D_d=3d(d+181)+1448$, $p=181(3d+8)/D_d$ and $r=4/D_d$ both conditions hold; for $d=8$ this is the trace-norm ball of radius $1/1496$ about $(181\seed+6I_{64}/64)/187$.
\end{enumerate}
In either case every channel $\cN$ with $\norm{\cN-\cN_{\chi_p}}_\diamond$ at most the stated radius, where $J_{\cN_{\chi_p}}=\chi_p$, has a certified NPT Choi state, $Q=P=\Qtw=\Ptw=0$, and $\EC(\cN)\ge\EC(J_\cN)\ge\ell_d(-s_p+d\norm\Delta_2)>0$ (respectively $\ell_d(r-s_p)$) with $\ell_d$ from Theorem~\ref{thm:cost}.
\end{proposition}
\begin{proof}
Write $\rho=p\tau_d+(1-p)\sigma$ with $\sigma=I/d^2+\Delta/(1-p)$. If $\norm{\Delta/(1-p)}_2\le1/d^2$ then $\sigma$ is separable by the Gurvits--Barnum ball theorem~\cite{GB02} (every $I+H$ with $\norm H_2\le1$ is separable), and convexity of $\cZ$ gives $\rho\in\cZ$. In case (ii), the positive and negative parts of $\Delta$ have equal trace, so $\norm\Delta_2\le\norm\Delta_1/\sqrt2$ and the same conclusion holds. For every PPT $\sigma'$, $\tr(F_d\sigma')=d\tr(\Phi_d\sigma'^{\PT})\ge0$, while $\tr(F_d\rho)=-s_p+\tr(F_d\Delta)$ with $\abs{\tr(F_d\Delta)}\le\min\{\norm{F_d}_2\norm\Delta_2,\norm{F_d}_\infty\norm\Delta_1\}=\min\{d\norm\Delta_2,\norm\Delta_1\}$; so $\rho$ is NPT under either hypothesis. For channels, $\norm{J_\cN-J_\cM}_2\le\norm{J_\cN-J_\cM}_1\le\norm{\cN-\cM}_\diamond$. The cost bound is Theorem~\ref{thm:cost} with $f=\tr(F_d\rho)$ and monotonicity of $\ell_d$. The arithmetic: in (i), $1-p=d/(2(d+181))$, $s_p=1/362$ and $s_p/d>R_d$; in (ii), $1-p=3d^2/D_d$, $\sqrt2(1-p)/d^2=3\sqrt2/D_d>4/D_d$ and $s_p=8/D_d=2r$.
\end{proof}

The state balls are full dimensional in the affine space of trace-one Hermitian matrices, and the channel balls are full dimensional relative to the set of channels with fixed dimensions. A much smaller ball centred at $\seed$, obtained by perturbing the certificate rather than by convexity, is given in Proposition~\ref{prop:seedball}.

\begin{theorem}[Filtered families]\label{thm:filter}
Let $\cN\colon\cB(\C^a)\to\cB(\C^b)$ have a full-rank NPT Choi state in $\cZ$, and let $G$ be invertible on $\C^b$. Put $H=\cN^\dagger(G^\dagger G)>0$ and $\cN_G(X)=G\,\cN(H^{-1/2}XH^{-1/2})\,G^\dagger$. Then $\cN_G$ is a channel with a full-rank NPT Choi state in $\cZ$, so all four capacities of $\cN_G$ vanish. For $d\ge8$ and $\cN_{d,\beta}$ with $1/d<\beta\le(d+181)/(181d+1)$ and $G=\diag(g_1,\dots,g_d)$, $g_i>0$, this is the explicit family
\begin{equation}\label{eq:filtered}
\bigl(\cN_{d,\beta,G}(X)\bigr)_{ij}=\frac1{d-\beta}\Bigl[\delta_{ij}g_i^2\sum_k\frac{X_{kk}}{h_k}-\frac{\beta g_ig_jX_{ji}}{\sqrt{h_ih_j}}\Bigr],\qquad h_i=\frac{\sum_jg_j^2-\beta g_i^2}{d-\beta},
\end{equation}
which has no Werner symmetry when the $g_i$ are unequal.
\end{theorem}
\begin{proof}
$G^\dagger G\ge bI$ for some $b>0$ and $\cN^\dagger(I)=I$, so $H\ge bI$. $\cN_G$ is CP and $\tr\cN_G(X)=\tr[HH^{-1/2}XH^{-1/2}]=\tr X$. With $A=(H^{-1/2})^T$ its Choi state is $J_{\cN_G}=(A\otimes G)J_\cN(A\otimes G)^\dagger$, which has trace one, is a normalised local-filter output (rescale $A$ and $G$ to contractions), hence lies in $\cZ$, and has full rank. Partial transposition turns the congruence by $A\otimes G$ into the congruence of $J_\cN^{\PT}$ by the invertible operator $A\otimes\overline G$, which preserves inertia (Sylvester), so $J_{\cN_G}$ is NPT. Formula \eqref{eq:filtered} is the direct evaluation with $\cN_{d,\beta}^\dagger(Y)=[\tr(Y)I-\beta Y^T]/(d-\beta)$. Rescaled inverse filters recover $J_\cN$ from $J_{\cN_G}$ with some fixed probability $s>0$. Repetition and typical success counts therefore give $\EC(J_{\cN_G})\ge s\EC(J_\cN)$: a cheaper formation protocol for the filtered state would, followed by this recovery, contradict the cost of $J_\cN$. Thus strictly positive formation cost is preserved for the Werner and ball families just constructed.
\end{proof}

\subsection{Locally orthogonal certified families}

Bandyopadhyay and Roychowdhury~\cite{BR03} constructed finite-copy entanglement-undistillable families using vectors supported on mutually orthogonal local Schmidt subspaces. The following observation gives an all-copy, zero-key conclusion whenever each matched block has a certificate of Definition~\ref{def:cert}. The certificate assumption is imposed separately on every active block; the negative expectation alone does not establish it.

\begin{proposition}[Locally orthogonal multiple-vector families]\label{prop:multivector}
Let $A_i\subseteq A$ and $B_i\subseteq B$, $1\le i\le m$, be mutually orthogonal local subspaces. Choose a basis adapted to these subspaces for the partial transpose, and unit vectors $\varphi_i\in A_i\otimes B_i$ of Schmidt rank at least three. Put $D=\dim A\dim B$ and $D_i=\dim A_i\dim B_i$. Let $\sigma_i$ be states supported on $A_i\otimes B_i$ with
\begin{equation}\label{eq:multivector-negative}
\bra{\varphi_i}\sigma_i^{\PT}\ket{\varphi_i}<0,
\qquad q_i\ge0,\qquad \sum_iq_i=1.
\end{equation}
Define
\begin{equation}\label{eq:multivector-family}
\pi=\frac{\bigl(I-\sum_i\ketbra{\varphi_i}{\varphi_i}\bigr)^{\PT}}{D-m},
\quad \sigma=\sum_iq_i\sigma_i,
\quad \rho_\epsilon=(1-\epsilon)\pi+\epsilon\sigma.
\end{equation}
For every active block choose $0<\delta_i\le1$ such that
\begin{equation}\label{eq:multivector-block}
(1-\delta)\pi_i+\delta\sigma_i\in\cZ\quad(0\le\delta\le\delta_i),
\qquad
\pi_i=\frac{\bigl(I_{A_iB_i}-\ketbra{\varphi_i}{\varphi_i}\bigr)^{\PT}}{D_i-1}.
\end{equation}
Assume these block certificates are available. With $b_i=(D_i-1)/(D-m)$, the state $\rho_\epsilon$ is NPT and satisfies $\ED(\rho_\epsilon)=\KD(\rho_\epsilon)=0$ whenever
\begin{equation}\label{eq:multivector-interval}
0<\epsilon\le\min_{i:q_i>0}
\frac{\delta_i b_i}{q_i(1-\delta_i)+\delta_i b_i}.
\end{equation}
\end{proposition}
\begin{proof}
Each $\pi_i$ is separable: the unnormalised operator $I_{A_iB_i}-(\ketbra{\varphi_i}{\varphi_i})^{\PT}$ is in the Gurvits--Barnum ball~\cite{GB02}, since the Hilbert--Schmidt norm of its perturbation from the identity is one. Let $P_i$ project onto $A_i\otimes B_i$. Orthogonality of the local subspaces gives
\begin{equation}
\pi=\sum_i b_i\pi_i+\frac{I-\sum_iP_i}{D-m}.
\end{equation}
The last term is separable: after completing the decompositions of $A$ and $B$, it is a sum of identity operators on crossed or unmatched product subspaces. In particular, $\pi$ is a separable state.

The unnormalised $i$th matched block of $\rho_\epsilon$ is
\begin{equation}
(1-\epsilon)b_i\pi_i+\epsilon q_i\sigma_i
=w_i[(1-\epsilon_i)\pi_i+\epsilon_i\sigma_i],
\quad w_i=(1-\epsilon)b_i+\epsilon q_i,
\quad \epsilon_i=\frac{\epsilon q_i}{w_i}.
\end{equation}
For every active block, $\epsilon_i\le\delta_i$ is exactly the corresponding inequality in \eqref{eq:multivector-interval}. Every normalised active block therefore belongs to the same class $\cZ$. Inactive and unmatched blocks are separable. Proposition~\ref{prop:closure}, including local embeddings and convexity of $\cZ$, now gives $\rho_\epsilon\in\cZ$, and Theorem~\ref{thm:zerokey} gives $\ED=\KD=0$. This uses convexity of the certificate class, without assuming convexity of the full zero-key or undistillable sets.

For every active $i$, the first term of $\rho_\epsilon^{\PT}$ annihilates $\varphi_i$, and the other noise blocks are orthogonal to it. Thus
\begin{equation}
\bra{\varphi_i}\rho_\epsilon^{\PT}\ket{\varphi_i}
=\epsilon q_i\bra{\varphi_i}\sigma_i^{\PT}\ket{\varphi_i}<0.
\end{equation}
This proves NPT. The proof requires orthogonality on both local sides and block-diagonal noise; it does not apply to arbitrary coherences between the matched blocks.
\end{proof}

For an unconditional example using the original reference certificate, take $m$ matched blocks of local dimension eight, so that $\dim A=\dim B=8m$. Let $\varphi_i$ be maximally entangled in its block, $\sigma_i=P^-_8/28$ there, and $q_i=1/m$. Then $\pi_i=W_8(0)$ and
\[
 (1-\delta)\pi_i+\delta\sigma_i=W_8(-\delta).
\]
Theorem~\ref{thm:werner} therefore supplies \eqref{eq:multivector-block} with $\delta_i=1/181$. Here $b_i=63/[m(64m-1)]$, and \eqref{eq:multivector-interval} becomes
\begin{equation}\label{eq:multivector-explicit}
 0<\epsilon\le\frac7{1280m-13}.
\end{equation}
The partial transpose has exactly $m$ negative eigenvalues, all equal to $-\epsilon/(8m)$. Writing $\alpha=(1-\epsilon)/(64m^2-m)$, the remaining eigenvalues are $\alpha+\epsilon/(56m)$ with multiplicity $63m$ and $\alpha$ with multiplicity $64m(m-1)$. In local dimension sixteen, for example, the interval is $0<\epsilon\le7/2547$ and there are two negative eigenvalues $-\epsilon/16$. For $m\ge2$ these are non-Werner certified families with several negative partial-transpose eigenvalues.

The following compression obstruction concerns only the original reference state \eqref{eq:seed}; it is not a restriction on all certified NPT states.

\begin{proposition}[Compression obstruction for the reference state]\label{prop:compression}
Let $\Lambda$ be a separable operation from $(\C^8)^{\otimes n}\otimes(\C^8)^{\otimes n}$ to $\C^{d_A}\otimes\C^{d_B}$ with $\min\{d_A,d_B\}\le7$. For $n\in\{1,2\}$, the (unnormalised) output $\Lambda(\seed^{\otimes n})$ is PPT. Quantitatively, for every unit vector $v$ of Schmidt rank at most $7$,
\begin{equation}
\bra v\seed^{\PT}\ket v\ge\frac2{1448},\qquad \bra v(\seed^{\PT})^{\otimes2}\ket v\ge\frac{40}{1448^2},
\end{equation}
while Schmidt-rank-eight vectors give the negative values $-1/1448$ and $-23/1448^2$.
\end{proposition}
\begin{proof}
If $\Lambda(\seed^{\otimes n})$ were NPT, some vector $w$ of Schmidt rank at most $7$ would give $\bra w\Lambda(\seed^{\otimes n})^{\PT}\ket w<0$; since $\Lambda(\cdot)^{\PT}=\sum_j(A_j\otimes\bar B_j)(\cdot)^{\PT}(A_j\otimes\bar B_j)^\dagger$, some branch gives $\bra v(\seed^{\PT})^{\otimes n}\ket v<0$ with $v=(A_j\otimes\bar B_j)^\dagger w$ of Schmidt rank at most $7$. For $n=1$, $\abs{\braket{u_8}v}^2\le7$ gives $(23-21)/1448$. For $n=2$, \eqref{eq:FHPV} with $r=7$ gives $[529-69\cdot7-(69/7-9)\cdot7]/1448^2=40/1448^2$; the rank-eight value is attained by $Z=I_8\otimes\ketbra01/\sqrt8$.
\end{proof}

\begin{proposition}[High-order positivity with no capacity]\label{prop:Td}
For $d\ge8$ let $\beta_d=8/(8d-1)$, $\cR_d=\cN_{d,\beta_d}$ and $\cT_d=T\circ\cR_d$. Then $J_{\cR_d}=W_d(f_d)$ with $f_d=-1/(8d^2-d-8)\in[-1/181,0)$, so $\cR_d$ has all four capacities zero; the map $\cT_d$ is completely copositive, $(d-1)$-positive but not $d$-positive, and $\cT_d^{\otimes n}$ is $2$-positive for every $n\ge1$.
\end{proposition}
\begin{proof}
The value of $f_d$ follows from \eqref{eq:wchannel}, and $-1/181\le f_d$ is $8d^2-d-189\ge0$. The Choi matrix of $\cT_d$ is $J_{\cR_d}^{\PT}=[I-\beta_dd\Phi_d]/[d(d-\beta_d)]$, and $k$-positivity of a map is $k$-block positivity of its Choi matrix. For a unit vector $v=\vect X$ of Schmidt rank at most $k$, $\abs{\braket{\phi_d}v}^2=\abs{\tr X}^2/d\le\rank(X)\norm X_2^2/d\le k/d$, so $\bra vJ_{\cR_d}^{\PT}\ket v\ge(1-\beta_dk)/[d(d-\beta_d)]$, which is positive for $k=d-1$ since $\beta_d(d-1)<1$, while $\phi_d$ gives the negative value $(1-\beta_dd)/[d(d-\beta_d)]$. Tensor-stable $2$-positivity is the $n$-copy undistillability of the certified Choi state, by the first part of Theorem~\ref{thm:werner} and \eqref{eq:distcrit}.
\end{proof}

For every fixed reference dimension $r$, choosing $d>r$ gives an NPT channel for which the transposed map remains $r$-positive. Thus no reference-dimension bound independent of $d$ detects the whole family; each individual channel is detected at reference dimension $d$. Their two-way quantum and private incapacity is certified. The maps $\cT_d$ are tensor-stable positive in the sense of~\cite{MRW16} but lie in the completely copositive class, which is why they do not yield new examples for the tensor-stable positivity problem (Sec.~\ref{sec:smcandidate}).

\subsection{Exact distances and a positive entanglement cost}

\begin{proposition}[Exact distances]\label{prop:distances}
For $f,g\in[-1,1]$, $\norm{\cW_{d,f}-\cW_{d,g}}_\diamond=\norm{W_d(f)-W_d(g)}_1=\abs{f-g}$. If $f<0$ then
\begin{equation}
\inf_{\cP\ \mathrm{PPT}}\norm{\cW_{d,f}-\cP}_\diamond=\inf_{\cE\ \mathrm{EB}}\norm{\cW_{d,f}-\cE}_\diamond=\inf_{\sigma\ \mathrm{PPT}}\norm{W_d(f)-\sigma}_1=\inf_{\sigma\in\SEP}\norm{W_d(f)-\sigma}_1=-f ,
\end{equation}
all attained by $\cW_{d,0}$ and $W_d(0)$.
\end{proposition}
\begin{proof}
$W_d(f)-W_d(g)=\tfrac{f-g}2(P^+_d/\rank P^+_d-P^-_d/\rank P^-_d)$ is a difference of two orthogonal Choi states with marginal $I/d$; so $\cW_{d,f}-\cW_{d,g}$ is $\tfrac{f-g}2$ times a difference of two channels, and the triangle inequality gives $\norm\cdot_\diamond\le\abs{f-g}$, attained on $\phi_d$. For PPT $\sigma$, $\tr(F_d\sigma)=d\tr(\Phi_d\sigma^{\PT})\ge0$ and $\norm{F_d}_\infty=1$ give $\norm{W_d(f)-\sigma}_1\ge-f$; Choi states transfer this to channels; $W_d(0)$ is separable (the twirl of two orthogonal product vectors) and $\cW_{d,0}$ is entanglement breaking.
\end{proof}

\begin{theorem}[Finite-error formation bound]\label{thm:cost}
Let $d\ge3$, let $\rho$ be any state on $\C^d\otimes\C^d$ with $f=\tr(F_d\rho)<0$, and for $-2/d\le c<0$ put $K_c=I+cF_d$ and $L_c(f)=\tfrac{1+f}2\log(1+c)+\tfrac{1-f}2\log(1-c)$. If an LOCC protocol converts $m$ ebits into $\omega_n$ with $\norm{\omega_n-\rho^{\otimes n}}_1\le\epsilon$, then $m/n\ge L_c(f)-\epsilon\norm{\log K_c}_\infty$. Consequently
\begin{equation}\label{eq:elld}
\EC(\rho)\ge\ell_d(f):=\begin{cases}1-\hb\bigl(\tfrac{1+f}2\bigr),&-2/d\le f<0,\\[2pt] \log\tfrac{d+2}{d}+\tfrac{1+f}{2}\log\tfrac{d-2}{d+2},&-1\le f<-2/d,\end{cases}
\end{equation}
which is strictly positive and decreasing in $f$ on $[-1,0)$. For $-2/d\le f<0$ the regularised PPT relative entropy of $W_d(f)$ equals $1-\hb(\tfrac{1+f}2)$. For channels, $\EC(\cW_{d,f})\ge\EC(W_d(f))\ge\ell_d(f)$, and for the reference channel $\cN_\ast$
\begin{equation}
\EC(\cN_\ast)\ge1-\hb(90/181)\ge\frac1{2\ln2\cdot181^2}>2.2\times10^{-5}\ \text{ebits per use}.
\end{equation}
\end{theorem}
\begin{proof}
$K_c^{\PT}=I+cd\Phi_d$ has spectrum in $[-1,1]$, so for every PPT $\sigma_n$ on $n$ copies, $\tr(\sigma_nK_c^{\otimes n})=\tr(\sigma_n^{\PT}(K_c^{\PT})^{\otimes n})\le1$. Measuring the spectral projectors of $F_d$ on each copy gives distributions $p,q$ on $\{\pm\}^n$ for $\omega_n$ and $\sigma_n$, and with $k_s>0$ the eigenvalues of $K_c^{\otimes n}$ the Gibbs variational inequality gives
$D(\omega_n\|\sigma_n)\ge D(p\|q)\ge\sum_sp_s\log k_s-\log\sum_sq_sk_s\ge\tr(\omega_n\log K_c^{\otimes n})$.
Run the formation protocol on the dephased state $2^{-m}\sum_i\ketbra{ii}{ii}$, whose relative entropy from $\Phi_2^{\otimes m}$ is $m$; its output $\sigma_n$ is separable, so data processing gives $m\ge D(\omega_n\|\sigma_n)$. Since $\log K_c^{\otimes n}=\sum_j\log K_c^{(j)}$ and each one-copy marginal of $\omega_n$ is within trace norm $\epsilon$ of $\rho$, $\tr(\omega_n\log K_c^{\otimes n})\ge nL_c(f)-n\epsilon\norm{\log K_c}_\infty$. Now $\partial_cL_c(f)=(f-c)/[(1-c^2)\ln2]$, so the best admissible $c$ is $\max\{f,-2/d\}$, which gives \eqref{eq:elld}; $L_f(f)=1-\hb(\tfrac{1+f}2)$. The matching upper bound for the PPT relative entropy is $D(W_d(f)^{\otimes n}\|W_d(0)^{\otimes n})=n[1-\hb(\tfrac{1+f}2)]$, which recovers the lower-bound side of~\cite{AEJPVD01}. For channels, producing Choi states shows $\EC(\cN)\ge\EC(J_\cN)$~\cite{Wilde18}. Finally $1-\hb(\tfrac12-x)\ge\frac{2x^2}{\ln2}$ with $x=1/362$.
\end{proof}

Throughout the certified interval, a strictly positive entanglement cost of channel simulation thus coexists with $\ED=\KD=Q=P=\Qtw=\Ptw=0$; by Proposition~\ref{prop:balls} this persists on a full-dimensional ball. This completes the proof of Theorem~\ref{thm:werner}.
\section{Robust activation inside the antidegradable channels}\label{sec:smact}

Vollbrecht and Wolf~\cite{VW02} showed that every NPT state becomes distillable when a suitable PPT state is added. The compact family below is related by local unitaries and partial transpose to the constructions of Ishizaka~\cite{Ishizaka04}, Piani and Mora~\cite{PianiMora07}, Lami and Huber~\cite{LamiHuber16}, and Huber et al.~\cite{HLLM18}. We give it an explicit symmetric extension and derive a robust two-way superactivation phenomenon inside the antidegradable channels, where the ordinary quantum and private capacities vanish even jointly. We then determine exact Schmidt numbers and activation resource bounds, its relative entropy of entanglement, and the entanglement-breaking square of its channel.

\subsection{The compact activator and its channel}

Let $A_1,B_1\simeq\C^d$ (shields) and $A_2,B_2\simeq\C^2$ (key qubits), with physical bipartition $A_1A_2\colon B_1B_2$. In the grouping $(A_1B_1)(A_2B_2)$ define, for $d\ge2$,
\begin{equation}\label{eq:etaSM}
Z_d=2(d+1)(3d-2),\qquad \eta_d=\frac{(I+F_d)\otimes I_4+\bigl[2I-(2+\tfrac4d)F_d\bigr]\otimes\Phi_2}{Z_d}.
\end{equation}
On the symmetric shield sector the numerator is $2I_4-\tfrac4d\Phi_2\ge0$, on the antisymmetric sector it is $(4+\tfrac4d)\Phi_2\ge0$, and its trace is $Z_d$; so $\eta_d$ is a state. Its partial transpose on $B_1B_2$ is
\begin{equation}\label{eq:etaPT}
\eta_d^{\PT}=\frac{(I-\Phi_d)\otimes(I_4+F_2)+(d+1)\Phi_d\otimes(I_4-F_2)}{Z_d}\ge0 ,
\end{equation}
so $\eta_d$ is PPT, and $\tr_{B_1B_2}\eta_d=I_{2d}/(2d)$. Hence $\eta_d$ is the Choi state of the channel
\begin{equation}\label{eq:Ad}
\cA_d(X)=\frac{2d}{Z_d}\Bigl[\tr(X)I_{2d}+(\tr_2X)^T\otimes I_2+I_d\otimes\tr_1X-\bigl(1+\tfrac2d\bigr)X^{T_1}\Bigr],
\end{equation}
where $\tr_1,\tr_2$ trace out the $d$-dimensional and the qubit factor of $X\in\cB(\C^d\otimes\C^2)$ and $T_1$ transposes the first factor; for $d=8$, $\cA_8(X)=[4\tr(X)I_{16}+4(\tr_2X)^T\otimes I_2+4I_8\otimes\tr_1X-5X^{T_1}]/99$. Since $\eta_d$ is PPT, $\Qtw(\cA_d)=0$.

\begin{theorem}[Symmetric extension of the activator]\label{thm:etaext}
For every $d\ge2$ the state $\eta_d$ has an explicit extension to two copies of $B_1B_2$ that is symmetric under their exchange. Consequently $\cA_d$ is antidegradable and $Q(\cA_d)=P(\cA_d)=0$.
\end{theorem}
\begin{proof}
Write $\sigma^\pm_d=P^\pm_d/\rank P^\pm_d$. Apply the real unitary $i\sigma_y$ to $B_2$, which maps $\Phi_2$ to $P^-_2$; expanding in the four orthogonal sectors $P^\pm_d\otimes P^\pm_2$ shows that the rotated state is
\begin{equation}\label{eq:etadecomp}
\begin{aligned}
\eta_d'&=\frac{2(d-1)}{3d-2}\,\rho_{\mathrm{corr}}+\frac{d}{3d-2}\,\sigma^+_d\otimes\omega_d,\\
\rho_{\mathrm{corr}}&=\frac12\sigma^+_d\otimes\frac{P^+_2}3+\frac12\sigma^-_d\otimes P^-_2,\qquad
\omega_d=\Bigl(\frac12-\frac1d\Bigr)P^-_2+\Bigl(\frac12+\frac1d\Bigr)\frac{P^+_2}3.
\end{aligned}
\end{equation}
Regard each of three parties as $\C^d\otimes\C^2$ and let $R=P_{\mathrm{Sym}^3(\C^{2d})}-P_{\mathrm{Sym}^3(\C^d)}\otimes P_{\mathrm{Sym}^3(\C^2)}$. The second range is contained in the first, so $R$ is a projector, of rank $2d(d^2-1)/3$. From $\tr_3P_{\mathrm{Sym}^3(\C^m)}=\tfrac{m+2}3P^+_m$ (unitary invariance, symmetric support and a dimension count) and $P^+_{2d}=P^+_d\otimes P^+_2+P^-_d\otimes P^-_2$,
\begin{equation}
\tr_3R=\frac{2(d-1)}9P^+_d\otimes P^+_2+\frac{2(d+1)}3P^-_d\otimes P^-_2 ,
\end{equation}
so $R/\tr R$ is permutation invariant with two-party marginal $\rho_{\mathrm{corr}}$. The normalised $P_{\mathrm{Sym}^3(\C^d)}$ extends $\sigma^+_d$, and $\omega_d$ is the qubit Werner state with swap expectation $2/d\ge0$, the twirl of $\ketbra00\otimes\ketbra vv$ with $\abs{\braket0v}^2=2/d$, for which the twirl of $\ketbra00\otimes\ketbra vv^{\otimes2}$ is a symmetric extension. Tensoring and mixing according to \eqref{eq:etadecomp}, then undoing the rotation on both $B_2$ copies, gives the extension. Its $A$-marginal is $I_{2d}/(2d)$, so it is the Choi state of a broadcast channel with two receivers each seeing $\cA_d$; Stinespring uniqueness yields a channel from the environment to the second receiver, i.e.\ antidegradability~\cite{ML09}, and antidegradable channels have $Q=P=0$.
\end{proof}

\subsection{Activation and its universality}

\begin{lemma}[Bell contraction]\label{lem:contraction}
Let $\rho$ be a state on $\C^d\otimes\C^d$ with $f=\tr(F_d\rho)$. Contracting the two systems of $\rho$ with the two shields of $\eta_d$ by the normalised Bell bras $\bra{\phi_d}$ gives the unnormalised two-qubit output
\begin{equation}\label{eq:Rrho}
R_\rho=\frac1{d^2}\tr_{A_1B_1}\bigl[(\rho^T\otimes I_4)\eta_d\bigr]=\frac{(1+f)I_4+\bigl[2-(2+\tfrac4d)f\bigr]\Phi_2}{d^2Z_d},
\end{equation}
whose partial transpose has expectation $2(1+\tfrac1d)f/(d^2Z_d)$ on the singlet. Thus every $f<0$ gives, with probability $\tr R_\rho>0$, an NPT (hence distillable) two-qubit state. For the reference state $\seed$, $R_{\seed}=(40I_4+81\Phi_2)/1019392$, the success probability is $241/1019392$, the Bell fidelity is $121/241$, and the singlet eigenvalue of the normalised partial transpose is $-1/482$.
\end{lemma}
\begin{proof}
$\bra{\phi_d}_{A_1A}(\rho_{AB}\otimes X_{A_1B_1K})\ket{\phi_d}_{A_1A}$, followed by the same contraction on $B_1B$, equals $d^{-2}\tr_{A_1B_1}[(\rho^T\otimes I)X]$; insert $\tr(F_d\rho^T)=f$ and $\tr\rho^T=1$. The singlet value is $\bigl\{(1+f)-\tfrac12[2-(2+\tfrac4d)f]\bigr\}/(d^2Z_d)=2(1+\tfrac1d)f/(d^2Z_d)$.
\end{proof}

\begin{theorem}[Two-way superactivation with jointly zero one-way capacities]\label{thm:activation}
For $d\ge8$ and $-1/181\le f<0$,
\begin{equation}
\Qtw(\cW_{d,f})=\Ptw(\cW_{d,f})=\Qtw(\cA_d)=0,\qquad Q(\cW_{d,f}\otimes\cA_d)=P(\cW_{d,f}\otimes\cA_d)=0,
\end{equation}
while $\Qtw(\cW_{d,f}\otimes\cA_d)>0$. For the reference channel $\cN_\ast$,
\begin{equation}\label{eq:rate}
\Qtw(\cN_\ast\otimes\cA_8)\ge\frac{241}{1019392}\Bigl(\frac5{18}\Bigr)^{120}\frac3{10}>0
\end{equation}
ebits per use of the product channel. More generally, the qualitative capacity conclusions hold for every $d\ge3$ and $f<0$ for which $W_d(f)\in\cZ$.
\end{theorem}
\begin{proof}
The zero two-way capacities follow from $W_d(f)\in\cZ$ and the PPT property of $\eta_d$; Lemma~\ref{lem:antideg} and Theorem~\ref{thm:etaext} give antidegradability. The product of antidegradable channels is antidegradable. One use of each factor distributes $W_d(f)\otimes\eta_d$, and Lemma~\ref{lem:contraction} gives a distillable two-qubit state with fixed probability, so $\Qtw>0$. For \eqref{eq:rate}, twirl the heralded output $\zeta_\ast=(40I_4+81\Phi_2)/241$ to a Werner state of fidelity $F_0=121/241$ and run the recurrence protocol of~\cite{BBPSSW96}: a round with input fidelity $F$ succeeds with probability $p(F)=(8F^2-4F+5)/9\ge5/9$ and outputs fidelity $g(F)=[F^2+(1-F)^2/9]/p(F)$, where $(g(F)-\tfrac12)/(F-\tfrac12)=(2F+1)/(3p(F))\ge\tfrac{21}{20}$ for $\tfrac12\le F\le\tfrac9{10}$. Since $F_0-\tfrac12=1/482$ and $(21/20)^{120}>(5/2)^6$, the fidelity exceeds $9/10$ within $120$ rounds, each round keeping at least $5/18$ of the pairs. At fidelity at least $9/10$, hashing~\cite{BDSW96} yields more than $1-\hb(9/10)-\tfrac1{10}\log3>3/10$ ebits per pair.
\end{proof}

The rate \eqref{eq:rate} is only a certificate of positivity; the point is that it is explicit and that it is obtained inside the antidegradable channels, where no one-way quantum or private information can be sent even jointly.

\begin{theorem}[Universality of the activator]\label{thm:universal}
Let $\rho$ be any NPT state on $\C^d\otimes\C^d$. There is a one-sided local filter $I\otimes G$ such that $\tr[F_d(I\otimes G)\rho(I\otimes G)^\dagger]<0$; hence $\ED(\rho\otimes\eta_d)>0$ for every NPT $\rho$, with the explicit two-qubit output \eqref{eq:Rrho}.
\end{theorem}
\begin{proof}
For a state $\sigma$, $\tr(F_d\sigma)=\bra{u_d}\sigma^{\PT}\ket{u_d}$, and $((I\otimes G)\rho(I\otimes G)^\dagger)^{\PT}=(I\otimes\bar G)\rho^{\PT}(I\otimes\bar G)^\dagger$. Thus $\tr(F_d\sigma)=\bra w\rho^{\PT}\ket w$ with $w=(I\otimes G^T)\ket{u_d}=\vect(G)$. Choosing $G$ as the matrix of a vector $w$ with $\bra w\rho^{\PT}\ket w<0$ gives the claim; Lemma~\ref{lem:contraction} then applies.
\end{proof}

\begin{theorem}[Structural equivalences]\label{thm:equiv}
The following are equivalent, and all three hold by~\cite{Faisal26}: \textup{(1)} some NPT state has $\ED=0$; \textup{(2)} there are channels with $\Qtw(\cN)=\Qtw(\cM)=0$ and $\Qtw(\cN\otimes\cM)>0$; \textup{(3)} the set of channels with $\Qtw=0$ is not convex (for suitable fixed dimensions). The following key statements are also equivalent to one another: there are states $\rho,\tau$ with $\KD(\rho)=\KD(\tau)=0$ and $\KD(\rho\otimes\tau)>0$; there are channels exhibiting the corresponding superactivation of $\Ptw$; and the zero set of $\Ptw$ is nonconvex. These key statements remain open. The existence of an NPT zero-key state alone does not establish them.
\end{theorem}
\begin{proof}
(1)$\Rightarrow$(2): by Theorem~\ref{thm:universal}, a one-sided filter of $\rho$ followed by $U\otimes U$ twirling is a Werner state $W_r(f)$ with $f<0$ and $\ED=0$ (LOCC preserves $\ED=0$); it is a Choi state (marginal $I/r$), and Lemma~\ref{lem:contraction} with $\eta_r$ gives $\ED(W_r(f)\otimes\eta_r)>0$; Theorem~\ref{thm:choi} converts both statements to channels. (2)$\Rightarrow$(1): if both Choi states were PPT, the product would be PPT and every output of an adaptive protocol from local resources would be PPT, with Bell overlap at most $1/m$ (Corollary~\ref{cor:bell} for PPT states); so one factor has an NPT Choi state with $\ED=0$. (2)$\Rightarrow$(3): with flag channels $\cC_0(X)=\cN(\tr_{A_\cM}X)\oplus0$ and $\cC_1(X)=0\oplus\cM(\tr_{A_\cN}X)$ on orthogonal output sectors, each has $\Qtw=0$, while $\cC_p=p\cC_0+(1-p)\cC_1$ distributes, after Bob announces the sector, Choi states of both types at rates $p$ and $1-p$, so $\Qtw(\cC_p)\ge\min\{p,1-p\}\ED(J_\cN\otimes J_\cM)>0$ by Theorem~\ref{thm:choi} applied to the product. (3)$\Rightarrow$(2): a product of two channels can implement any of their mixtures by public selection of the factor. The implications (1)$\Rightarrow$(2) and (1)$\Rightarrow$(3) are the conditional statements of Shor, Smolin and Terhal~\cite{SST01}, now unconditional. For the key statements, the Choi equivalence in Theorem~\ref{thm:choi} converts a channel pair into a state pair. Conversely, whiten each state by $\rho\mapsto r^{-1}(\rho_A^{-1/2}\otimes I)\rho(\rho_A^{-1/2}\otimes I)$ on the support of $\rho_A$, where $r=\rank\rho_A$. This invertible local filtering, and its inverse after rescaling to a contraction, preserve the distinction between zero and positive key, also for the tensor product. The whitened states are Choi states, so Theorem~\ref{thm:choi} gives the channel pair. The flagged-mixture argument and public selection of a factor prove equivalence with nonconvexity exactly as above.
\end{proof}

\subsection{Open sets of activation, nonconvexity and a CHSH witness}\label{S63}

Let $\chi=W_8(-1/362)=(2897I_{64}-370F_8)/182448$, $\delta=10^{-3}$ and $\zeta=(1-\delta)\eta_8+\delta I_{256}/256$, with channels $\cW^\circ$ and $\cA_\delta$.

\begin{theorem}[Open sets of assisted activation]\label{thm:open}
Let $\cW\colon\cB(\C^8)\to\cB(\C^8)$ and $\cA\colon\cB(\C^{16})\to\cB(\C^{16})$ have Choi states $\chi+H$ and $\zeta+K$ with $H,K$ Hermitian, $\tr_BH=\tr_BK=0$, $\norm H_2\le1/5000$ and $\norm K_2\le10^{-6}$. All such perturbations are channels; $\cW$ is NPT, $\cA$ is strictly PPT, both are antidegradable, and
\begin{equation}
\Ptw(\cW)=\Qtw(\cW)=0,\qquad\Qtw(\cA)=0,\qquad Q(\cW\otimes\cA)=P(\cW\otimes\cA)=0,\qquad \Qtw(\cW\otimes\cA)\ge r_\ast ,
\end{equation}
where $r_\ast:=\frac1{600000}\bigl(\frac5{18}\bigr)^{90}$. In particular these conclusions hold on diamond-norm balls of radii $1/5000$ and $10^{-6}$ around $\cW^\circ$ and $\cA_\delta$.
\end{theorem}
\begin{proof}
\emph{The Werner factor.} $\chi=p\tau_8+(1-p)I/64$ with $p=185/189$ and $s_p=1/362$, and $\norm H_2\le1/5000<1/3024=R_8$, so Proposition~\ref{prop:balls}(i) gives $\chi+H\in\cZ$, NPT, and the zeros. Antidegradability survives: $\Theta_\chi=wA^{(3)}_8/56+(1-w)I_{512}/512$ with $w=185/1629$ and $A^{(3)}_8$ the totally antisymmetric projector of $(\C^8)^{\otimes3}$ is a symmetric extension of $\chi$ (marginal swap expectation $-w+(1-w)/8=-1/362$). If $R_{ABB'}$ is a symmetric extension of a Choi state $J$ and $\tr_BL=0$, then $R+L_{AB}\otimes I_{B'}/b+L_{AB'}\otimes I_B/b$ is symmetric with marginal $J+L$ and differs from $R$ by at most $2\norm L_\infty/b$ in operator norm; here $(1-w)/512>(1/5000)/4$.

\emph{The activator factor.} $\zeta\ge\delta/256$ and $\zeta^{\PT}\ge\delta/256$ since $\eta_8^{\PT}\ge0$, while $\norm K_\infty,\norm{K^{\PT}}_\infty\le\norm K_2$; so $\zeta+K$ is a strictly PPT Choi state and $\Qtw(\cA)=0$. The extension $(1-\delta)\Theta_\eta+\delta I_{4096}/4096$ of $\zeta$ (Theorem~\ref{thm:etaext}) has minimum eigenvalue at least $\delta/4096$, and the lift with $L=K$, $b=16$ costs at most $2\cdot10^{-6}/16$; since $\delta/4096-1/(8\cdot10^6)=61/512000000>0$, $\cA$ is antidegradable. Products of antidegradable channels have $Q=P=0$.

\emph{A uniform rate.} With $B=I_4/2-\Phi_2$ and $R(\rho,\eta)$ the output \eqref{eq:Rrho}, which is linear in both arguments, put $q(\rho,\eta)=\tr[BR(\rho,\eta)]=\tfrac1{64}\tr[(\rho^T\otimes B)\eta]$ and $s=\tr R$. At the centres, $-q(\chi,\zeta)=\tfrac{1-\delta}{4077568}-\tfrac\delta{16384}=\tfrac{6001}{32620544000}$. The effect of $B$ on the Werner system for the centre activator is $(1-\delta)F_8/11264+\delta I_{64}/16384$, so, as $\tr H=0$, the perturbation of the Werner state changes $q$ by at most $(1-\delta)\norm H_1/11264\le(1-\delta)8\norm H_2/11264$; the activator perturbation changes it by at most $\norm{\chi+H}_\infty\norm K_1/128\le(3267/182448+1/5000)\,16\norm K_2/128$. Altogether $q(\chi+H,\zeta+K)<-1/(3\cdot10^7)$. Tracing out the key qubits, $\tr_{\mathrm{key}}\zeta=(1-\delta)(4I_{64}+F_8)/264+\delta I_{64}/64$, which gives $1/6000<s<1/3000$ for all admissible perturbations. The heralded output therefore has singlet fraction $F=\tfrac12-q/s>\tfrac12+10^{-4}$. Twirl to a Werner state and apply the recurrence protocol: for $\tfrac12\le F\le\tfrac{41}{50}$, $g(F)-\tfrac12\ge\tfrac{11}{10}(F-\tfrac12)$ (equivalent to $88F^2-104F+25\le0$), $p(F)\ge5/9$, and $(11/10)^{90}>3200$, so at most $90$ rounds reach fidelity $41/50$ with retained fraction at least $(5/18)^{90}$; there hashing gives more than $1-\hb(9/50)-\tfrac9{50}\log3>1/100$. Finally $\norm{J_\cN-J_\cM}_2\le\norm{J_\cN-J_\cM}_1\le\norm{\cN-\cM}_\diamond$ gives the diamond balls.
\end{proof}

\begin{corollary}[Nonconvexity inside antidegradability]\label{cor:nonconvex}
The zero set of $\Qtw$ is nonconvex within the antidegradable channels of fixed input and output dimensions: for any pair of Theorem~\ref{thm:open}, the flagged channels $\cF_0(X)=\ketbra00\otimes(\cW\otimes\cR_2)(X)$ and $\cF_1(X)=\ketbra11\otimes\cA(X)$ from $\C^{16}$ to $\C^{32}$ ($\cR_2$ a fixed replacement channel) are antidegradable with $\Qtw=0$, while $\cF_p=p\cF_0+(1-p)\cF_1$ is antidegradable with $Q=P=0$ and $\Qtw(\cF_p)\ge\min\{p,1-p\}\,r_\ast>0$ for $0<p<1$.
\end{corollary}
\begin{proof}
Antidegradability is convex (the environment keeps the flag and applies the corresponding antidegrading map); the flagged Choi states are sorted by the announced flag and paired as in Theorem~\ref{thm:equiv}.
\end{proof}

Nonconvexity of the unassisted private capacity was shown by Elkouss and Strelchuk~\cite{ES16}; the statement here concerns the two-way quantum capacity, holds on open sets, and stays inside the antidegradable channels.

\begin{corollary}[Uniform CHSH witness]\label{cor:chsh}
For every pair $(\cW,\cA)$ of Theorem~\ref{thm:open} with Choi states $\rho,\tau$: neither $\rho$ nor $\tau$ violates CHSH after any finite-copy stochastic LOCC preprocessing (including heralded filter branches), while one fixed LOCC protocol on $L=2^{90}$ copies of $\rho\otimes\tau$ prepares, on a heralded branch of probability at least $6000^{-L}(5/9)^{L-1}$, a two-qubit state whose expectation of the fixed CHSH operator $\sqrt2(Z\otimes Z+X\otimes X)$ exceeds $38\sqrt2/25>2$. The protocol, the copy number and the settings do not depend on the perturbations.
\end{corollary}
\begin{proof}
By Masanes~\cite{Masanes06}, a CHSH violation after stochastic local preprocessing of finitely many copies implies distillability, contradicting $\ED(\rho)=\ED(\tau)=0$. For the violation, apply the heralded filter and twirl to each of the $L$ copies, and run the recurrence protocol on a complete binary tree of $90$ levels with a twirl after every step; by Theorem~\ref{thm:open} the fidelity exceeds $41/50$ after at most $90$ levels and stays there, since $g(F)-F=(1-F)(4F-1)(2F-1)/(8F^2-4F+5)\ge0$. The joint success probability is at least $s^L\prod_jp(F_j)^{2^{89-j}}>6000^{-L}(5/9)^{L-1}$. The final isotropic state $v\Phi_2+(1-v)I/4$ has $v=(4F-1)/3>19/25$ and CHSH value $2\sqrt2v$. Keeping the flags and outputting $+1$ on failure gives a completed protocol with CHSH value $2+p_0(38\sqrt2/25-2)>2$, the form used in Masanes's equivalence.
\end{proof}

This proves Theorem~\ref{thm:activation}.

\subsection{What the activator is not, and an obstruction to PPT factorisation}

\begin{proposition}[The activator is far from the certified family]\label{prop:witness}
Let $Z=\seed^T/64\otimes(\Phi_2-I_4/2)$ on the shield and key systems of $\eta_8$. Then $\tr(Z\sigma)\le0$ for every $\sigma\in\cZ$ on these systems, while $\tr(Z\eta_8)=1/2038784$ and $\norm Z_\infty=13/92672$. Consequently $\eta_8\notin\cZ$,
\begin{equation}
\inf_{\sigma\in\cZ}\norm{\eta_8-\sigma}_1\ge\frac1{286},\qquad \inf_{J_\Lambda\in\cZ}\norm{\cA_8-\Lambda}_\diamond\ge\frac1{286},\qquad \norm{\cA_8-\Psi\circ\Phi}_\diamond\ge\frac1{286}
\end{equation}
for all PPT channels $\Phi\colon\cB(\C^{16})\to\cB(\C^c)$ and $\Psi\colon\cB(\C^c)\to\cB(\C^{16})$, with any intermediate dimension $c$. For $d\ge8$ the same construction with $W_d(-1/181)$ gives $\eta_d\notin\cZ$.
\end{proposition}
\begin{proof}
$\tr(Z\sigma)=\tr[(\Phi_2-I/2)R(\seed,\sigma)]$ equals $s(F-\tfrac12)$, where $R(\seed,\sigma)$ is a separable-operation output of $\seed\otimes\sigma\in\cZ$ with success probability $s$ and Bell fidelity $F\le1/2$ (Corollary~\ref{cor:bell}). The values at $\eta_8$ follow from Lemma~\ref{lem:contraction} and $\norm\seed_\infty=26/1448$. Trace duality gives $\norm{\eta_8-\sigma}_1\ge\tr[Z(\eta_8-\sigma)]/\norm Z_\infty\ge1/286$; the Choi trace norm is bounded by the diamond norm; Theorem~\ref{thm:main} puts every $J_{\Psi\circ\Phi}$ in $\cZ$.
\end{proof}

Thus the activator admits no approximate factorisation into two PPT stages, for any finite intermediate dimension, within diamond error $1/286$. Proposition~\ref{prop:witness} excludes one route to $\KD(\eta_8)=0$; it does not prove positive key. The next statement shows that the simplest key protocol on $\eta_d$ fails exactly.

\begin{proposition}[Immediate key measurement yields no key]\label{prop:immediate}
Measure the key qubits $A_2,B_2$ of $\eta_d$ in the computational basis and discard the shields; then allow arbitrary classical processing with private randomness and two-way public discussion. The resulting secret-key rate is zero for every $d\ge2$. Correspondingly, the privacy-squeezed Bell weights of $\eta_d$ are $(a+e/2,\ a-e/2,\ e/2,\ e/2)$ with $a=(d-1)/(3d-2)$ and $e=d/(3d-2)$, whose largest entry is exactly $1/2$.
\end{proposition}
\begin{proof}
In key-block order $00,01,10,11$ the diagonal blocks of $\eta_d$ are $A=2(I-F_d/d)/Z_d$ (twice) and $B=(I+F_d)/Z_d$ (twice), with $\tr A=a$ and $\tr B=e/2$, and the only off-diagonal pair is $X=[I-(1+\tfrac2d)F_d]/Z_d$ between $00$ and $11$, with $\norm X_1=e/2$; this gives the squeezed weights~\cite{HHHO09}. For the converse, take the spectral purification of $\eta_d$: in each symmetric shield sector the key qubits carry the Bell states $\Phi^\pm,\Psi^\pm$ with weights $2-\tfrac4d,2,2,2$, and in each antisymmetric sector only $\Phi^+$, with weight $4+\tfrac4d$. Eve measures her shield-label register. On the antisymmetric branch (probability $a$) the bits are equal and uniform and Eve's state is independent of them. On the symmetric odd-parity branch (probability $e$) Eve's conditional states are orthogonal, so she knows both bits. On the symmetric even-parity branch (probability $a$) Eve's conditional states $\ket{e_0},\ket{e_1}$ have overlap $-1/(d-1)$; unambiguous discrimination identifies the bit with probability $1-s$, $s=1/(d-1)$, and is inconclusive otherwise. Eve outputs $Z=x$ only for a conclusive discrimination outcome on the symmetric even-parity branch. She outputs $Z=\,?$ on the inconclusive, antisymmetric, and all odd-parity branches, discarding her information on the odd-parity branch. In the class $Z=\,?$ the weight of equal bits is $a+as=d/(3d-2)=e$, equal to the weight of unequal bits, and all bits are uniform, so $P_{AB\mid Z}=P_{A\mid Z}P_{B\mid Z}$ for every value of $Z$. Maurer's bound $S(A;B\|Z)\le I(A;B|Z)=0$~\cite{Maurer93} gives zero key for every classical protocol, and the construction is applied copywise.
\end{proof}

Coherent shield processing before measurement is outside Proposition~\ref{prop:immediate}; whether $\KD(\eta_8)>0$ remains open. Theorem~\ref{thm:eta-ER} below gives the upper bound $\KD(\eta_8)\le0.0763045224\ldots$. Replacing the activator by a PPT channel with positive private capacity gives a cleaner one-way statement.

\begin{proposition}[A PPT activator with positive private capacity]\label{prop:whitened}
Let $\tau_0$ be the four-dimensional PPT key state of Sec.~\ref{sec:smprivate} ($k_0=1-\hb(2-\sqrt2)>1/50$), embed it isometrically into the shields of $\eta_8$ with the key qubits fixed to $\ket{00}$ to obtain $\kappa$, and for $0<p<1$ let $\tilde\eta_p=p\eta_8+(1-p)\kappa$, $r_p=\tr_B\tilde\eta_p$ and $J_p=\tfrac1{16}(r_p^{-1/2}\otimes I)\tilde\eta_p(r_p^{-1/2}\otimes I)$, the Choi state of a PPT channel $\cB_p$. Then $\Qtw(\cB_p)=0$, $\Qtw(\cN_\ast\otimes\cB_p)>0$, and with $\delta_p=p/(4-3p)$,
\begin{equation}
P(\cB_p)\ge(1-\delta_p)k_0-\delta_p-2\hb(\delta_p),\qquad P(\cB_{1/1000})>\frac{1549}{150000}>\frac1{100},
\end{equation}
and $\Qtw(\cN_\ast\otimes\cB_{1/1000})\ge\frac1{4-3/1000}\cdot\frac1{5000}\bigl(\frac5{18}\bigr)^{280}\frac3{10}$.
\end{proposition}
\begin{proof}
Both summands of $\tilde\eta_p$ are PPT and local filtering preserves PPT, so $\Qtw(\cB_p)=0$. Restricting the input to the four-dimensional subspace $S$ carrying $\kappa$ gives the Choi state $\sigma_p=(1-\delta_p)\kappa+\delta_p\nu$ with $\nu=4(P_S\otimes I)\eta_8(P_S\otimes I)$ (the eigenvalue of $r_p$ on $S$ is $(4-3p)/16$). For the equiprobable inputs $\ketbra xx\otimes I_2/2$ on $S$, the receiver and environment outputs are those of a key measurement on a purification of $\sigma_p$, and $H(X|E)=S(\Delta\sigma_p)-S(\sigma_p)$ with $\Delta$ the pinching of the reference key. Concavity and the mixing bound give $H(X|E)_{\sigma_p}\ge(1-\delta_p)H(X|E)_\kappa-\hb(\delta_p)=(1-\delta_p)-\hb(\delta_p)$, while Bob's key measurement has $H(X|Y)\le\hb(\delta_p)+(1-\delta_p)\hb(2-\sqrt2)+\delta_p$; Devetak's coding theorem~\cite{Devetak05} gives the private-information bound, and $\delta_{1/1000}=1/3997$ with $\hb(\delta)\le\delta\log(e/\delta)<14/3000$ gives the number. Activation: the Bell contraction maps $\seed\otimes\kappa$ to $\alpha\ketbra{00}{00}$ with $\alpha=(23-\tfrac32q_0)/92672>0$, so the output on $\seed\otimes\tilde\eta_p$ is $pR_{\seed}+(1-p)\alpha\ketbra{00}{00}$, whose singlet partial-transpose expectation $-p/2038784$ is negative for every $p>0$; the inverse whitening filter $r_p^{1/2}/\norm{r_p}_\infty^{1/2}$ succeeds with probability $1/(4-3p)$. At $p=1/1000$ the normalised output has success probability above $1/5000$ and fidelity above $\tfrac12+\tfrac1{500000}$, and $280$ recurrence rounds reach $9/10$ since $(21/20)^{280}>(5/2)^{14}>2\cdot10^5$.
\end{proof}

Unlike $\cA_8$, the channel $\cB_p$ is not antidegradable, since its private capacity is positive. This is therefore two-way activation of an NPT zero-private-capacity channel by a PPT channel with positive private capacity, the two-way analogue of the Smith--Yard pairing~\cite{SmithYard08}, and not a superactivation of key.

\subsection{Exact Schmidt numbers and activation resources}
The state in \eqref{eq:etaPT}, after a local qubit rotation taking $P_2^-$ to $\Phi_2$, is the normalized $m=2$ instance of Ishizaka's construction~\cite[Eq.~(7)]{Ishizaka04}. It also occurs in the families studied in~\cite{PianiMora07,LamiHuber16,HLLM18}. In particular, the lower bound $\SN(\eta_d^{\PT})\ge\lceil d/2\rceil$ follows from~\cite[Theorem~III.2]{HLLM18}. We give matching decompositions, exact tensor-power Schmidt numbers in even dimension, and a sharp helper count for a single arbitrary input. We use convexity and monotonicity of Schmidt number under local filtering, and its submultiplicativity under tensor products~\cite{TH00}.

\paragraph{Schmidt number before partial transpose.}

\begin{theorem}
\label{thm:act-eta-sn}
For every $d>2$, $\SN(\eta_d)=2$. The state $\eta_2$ is separable.
\end{theorem}
\begin{proof}
Apply a local qubit rotation on Bob taking $\Phi_2$ to $P_2^-$, and call
the result $\eta'_d$. It is invariant under independent shared
$U\otimes U$ twirls on the shields and $V\otimes V$ twirls on the keys.
Let $\cT$ denote that local twirl. In the four sectors
$(++),(+-),(-+),(--)$, with signs denoting the shield and key swap
eigenvalues, its probabilities are
\begin{equation}
 (a_d,b_d,0,c_d)=
 \left(\frac{3d}{2(3d-2)},\frac{d-2}{2(3d-2)},0,
       \frac{d-1}{3d-2}\right).
 \label{eq:act-sector-probabilities}
\end{equation}
For such invariant states define the moments
$f_1=\langle F_d\otimes I\rangle$,
$f_2=\langle I\otimes F_2\rangle$, and
$g=\langle F_d\otimes F_2\rangle$.

Consider the normalized vector
\[
 |w\rangle=
 \frac{|0,0\rangle_A|1,1\rangle_B+
       |1,1\rangle_A|0,0\rangle_B}{\sqrt2}.
\]
It has Schmidt rank two and moments $(0,0,1)$, so its twirl has
sector probabilities $(1/2,0,0,1/2)$. Let $s_B$ be the twirl of
$|0,0\rangle_A|0,1\rangle_B$ and $s_D$ the twirl of
$|0,0\rangle_A|0,0\rangle_B$. They are separable, with sector
probabilities $(1/2,1/2,0,0)$ and $(1,0,0,0)$, respectively.
Direct comparison of the four probabilities gives
\begin{equation}
 \eta'_d=
 \frac{2(d-1)}{3d-2}\cT(|w\rangle\langle w|)
 +\frac{d-2}{3d-2}s_B+\frac2{3d-2}s_D.
 \label{eq:act-eta-sn-decomposition}
\end{equation}
All coefficients are nonnegative and sum to one. Local twirling and
mixing cannot raise Schmidt number, so $\SN(\eta_d)\le2$.

To prove entanglement, take any normalized local product vector and
write its two local coefficient matrices as $U,V\in M_{d,2}$.
Its moments satisfy
\[
 f_2=\|UV^{\dagger}\|_2^2,\qquad
 g=|\tr(U^{\dagger}V)|^2=|\tr(UV^{\dagger})|^2\le2\|UV^{\dagger}\|_2^2.
\]
Here $\|\cdot\|_2$ denotes the Hilbert--Schmidt norm and the last
inequality follows from $\rank(UV^{\dagger})\le2$ and
$|\tr M|\le\|M\|_1\le\sqrt{\rank M}\|M\|_2$.
Convexity preserves the linear inequality $g\le2f_2$ for all separable
states. But \eqref{eq:act-sector-probabilities} gives
\[
 g(\eta'_d)=\frac{2d}{3d-2},\qquad
 f_2(\eta'_d)=\frac2{3d-2}.
\]
Thus $g>2f_2$ for $d>2$, proving entanglement and equality of the
Schmidt number with two.

For $d=2$, let
$|u\rangle=(|0,0\rangle+|1,1\rangle)/\sqrt2$ within one laboratory.
The product $|u\rangle_A|u\rangle_B$ has moments $(1/2,1/2,1)$.
Its local twirl has probabilities $(3/4,0,0,1/4)$, equal to those of
$\eta'_2$. Hence $\eta_2$ is separable.
\end{proof}

\subsection{Exact Bell contraction and the matching Schmidt-number bound}

\begin{lemma}[Exact auxiliary conversion]
\label{lem:act-bell-contraction}
There are local contractions sending $\eta_d^{\PT}\otimes\Phi_2$ to
$p_d\Phi_d$, where
\begin{equation}
 p_d=\frac1{4(3d-2)}.
 \label{eq:act-probability}
\end{equation}
\end{lemma}
\begin{proof}
Let $\ket s=(\ket{01}-\ket{10})/\sqrt2$, label the extra qubits $A_v,B_v$, and use
\[
 L=I_d\otimes\langle\phi_2|_{A_2A_v},\qquad
 R=I_d\otimes\langle s|_{B_2B_v}.
\]
Both maps have operator norm one. Contracting the two bras with
$|\phi_2\rangle_{A_vB_v}$ induces the key bra
$-\langle s|_{A_2B_2}/2$. Therefore
\begin{align}
 (L\otimes R)(\eta_d^{\PT}\otimes\Phi_2)(L\otimes R)^{\dagger}
 &=\frac14\langle s|\eta_d^{\PT}|s\rangle
 =\frac1{4(3d-2)}\Phi_d.
 \label{eq:act-bell-contraction}
\end{align}
This also verifies directly the $m=2$ success probability in
\cite{Ishizaka04}.
\end{proof}

\begin{theorem}
\label{thm:act-Y-sn}
For every $d\ge2$,
\begin{equation}
 \SN(\eta_d^{\PT})=\left\lceil\frac d2\right\rceil.
 \label{eq:act-exact-sn}
\end{equation}
\end{theorem}
\begin{proof}
Lemma~\ref{lem:act-bell-contraction} and Schmidt-number monotonicity give
\[
 d\le\SN(\eta_d^{\PT}\otimes\Phi_2)\le2\SN(\eta_d^{\PT}).
\]
This recovers the lower bound of \cite{HLLM18}.

For the upper bound put $k=\lceil d/2\rceil$ and use the local order
\emph{key, shield}. We construct a real $d\times2k$ matrix
$U=[U_0\ U_1]$, with $U_0,U_1$ of size $d\times k$, satisfying
\begin{equation}
 UU^T=I_d,\qquad
 \tr(U_0^TU_1)=0,\qquad
 \tr(U_0^TU_0)=\tr(U_1^TU_1)=d/2.
 \label{eq:act-U-conditions}
\end{equation}
For even $d=2k$ take $U=I_{2k}$. For odd $d=2k-1\ge3$, let
$z=(e_1,e_2)\in\R^k\oplus\R^k$ and take the rows of
$U$ to be an orthonormal basis of $z^\perp$. Explicitly, retain all
standard basis rows of $\R^{2k}$ except $e_1^T,e_{k+2}^T$ and
add $(e_1-e_{k+2})^T/\sqrt2$. Then
$U^TU=I_{2k}-zz^T/2$. Its two diagonal blocks have equal traces
$k-1/2=d/2$, and its off-diagonal block has trace zero because
$e_1$ and $e_2$ are orthogonal. This proves
\eqref{eq:act-U-conditions} in both cases.

Use the row-major convention $\vect(M)=\sum_{i,j}M_{ij}\ket i_A\ket j_B$, with the local factor order just specified. Define the $2d\times2d$ coefficient matrix
\begin{equation}
 M=\begin{pmatrix}U_0\\U_1\end{pmatrix}
   \begin{pmatrix}-U_1^T&U_0^T\end{pmatrix}
 =\begin{pmatrix}
 -U_0U_1^T&U_0U_0^T\\-U_1U_1^T&U_1U_0^T
 \end{pmatrix}.
 \label{eq:act-M}
\end{equation}
This factorization gives rank at most $k$. Since
$U_0U_0^T+U_1U_1^T=I_d$, it also has the form
\begin{equation}
 M=\begin{pmatrix}A_0&B_0+I_d/2\\B_0-I_d/2&C_0\end{pmatrix},
 \qquad \tr A_0=\tr B_0=\tr C_0=0,
 \label{eq:act-M-support}
\end{equation}
where $A_0=-U_0U_1^T$, $C_0=U_1U_0^T$ and
$B_0=(U_0U_0^T-U_1U_1^T)/2$.
The three symmetric key components of $\vect(M)$ thus have traceless
shield coefficient matrices; its antisymmetric key component has
shield coefficient $I_d/2$. Consequently
\[
 \vect(M)\in
 \operatorname{ran}((I-\Phi_d)\otimes P_2^+)\oplus
 \operatorname{ran}(\Phi_d\otimes P_2^-).
\]
The squared norm of its second component is $d/2$.

For its total squared norm put $G=U_0^TU_0+U_1^TU_1$.
The left and right factors of \eqref{eq:act-M} have Gram matrix $G$,
so $\|M\|_2^2=\tr G^2$. For even $d$, $G=2I_k$ and the norm is
$2d$. For odd $d$,
\[
 G=2I_k-\tfrac12(e_1e_1^T+e_2e_2^T),\qquad
 \|M\|_2^2=2d-\tfrac32.
\]
In either case $G$ is invertible, so the rank is exactly $k$.

Normalize $\vect(M)$ and apply independent shared
$U\otimes\overline U$ twirling on the shield and $V\otimes V$
twirling on the key. The resulting state is
\begin{equation}
 \zeta_d=(1-w_d)\sigma_{QS}+w_d\Phi_d\otimes P_2^-,
 \qquad
 \sigma_{QS}=\frac{(I-\Phi_d)}{d^2-1}\otimes\frac{P_2^+}{3},
 \label{eq:act-Z}
\end{equation}
where
\begin{equation}
 w_d=\begin{cases}
 1/4,&d\text{ even},\\[2pt]
 d/(4d-3),&d\text{ odd}.
 \end{cases}
 \label{eq:act-w}
\end{equation}
The twirl is a mixture of local unitaries, so $\SN(\zeta_d)\le k$.
The state $\sigma_{QS}$ is separable: $(I-\Phi_d)/(d^2-1)$ is the
$U\otimes\overline U$ twirl of an orthogonal computational product
pair, and $P_2^+/3$ is the $V\otimes V$ twirl of an identical qubit
product pair.

Equation~\eqref{eq:etaPT} equals
\[
 \eta_d^{\PT}=(1-\beta_d)\sigma_{QS}+\beta_d\Phi_d\otimes P_2^-,
 \qquad \beta_d=\frac1{3d-2}.
\]
For even $d\ge2$, $\beta_d\le1/4$. For odd $d\ge3$,
$\beta_d\le d/(4d-3)$ is equivalent to $3(d-1)^2\ge0$.
Thus
\begin{equation}
 \eta_d^{\PT}=\frac{\beta_d}{w_d}\zeta_d+
     \left(1-\frac{\beta_d}{w_d}\right)\sigma_{QS}
 \label{eq:act-Y-decomposition}
\end{equation}
is a convex decomposition with Schmidt numbers at most $k$.
The continuous twirls may, in finite dimension, be replaced by finite
convex combinations. This proves the upper bound and the theorem.
\end{proof}

\subsection{Tensor powers and exact zero-error formation}

\begin{theorem}
\label{thm:act-tensor-sn}
For even $d=2k$ and every integer $m\ge1$,
\begin{equation}
 \SN((\eta_{2k}^{\PT})^{\otimes m})=k^m.
 \label{eq:act-tensor-sn}
\end{equation}
\end{theorem}
\begin{proof}
Submultiplicativity and Theorem~\ref{thm:act-Y-sn} give the upper
bound. For the lower bound start with a virtual $\Phi_2$ and apply
Lemma~\ref{lem:act-bell-contraction} using a fresh $(\eta_{2k}^{\PT})$, obtaining
$p_{2k}\Phi_{2k}$. Locally identify the output as
$\C^k\otimes\C^2$, so that
$\Phi_{2k}=\Phi_k\otimes\Phi_2$. Keep the $\Phi_k$ factor as a
spectator and repeat the same contraction on the qubit factor using
another helper. Inductively there is an exact product filtering branch
\begin{equation}
 \Phi_2\otimes (\eta_{2k}^{\PT})^{\otimes m}
 \longmapsto p_{2k}^{\,m}\Phi_{2k^m}.
 \label{eq:act-rank-growth}
\end{equation}
Its probability is strictly positive. Therefore
\[
 2k^m\le\SN(\Phi_2\otimes (\eta_{2k}^{\PT})^{\otimes m})
 \le2\SN((\eta_{2k}^{\PT})^{\otimes m}),
\]
which proves the matching lower bound.
\end{proof}

\begin{corollary}
\label{cor:act-exact-cost}
Let $E_{c,0}^{(1)}(\rho)$ be the minimum $\log_2s$ such that deterministic LOCC prepares $\rho$ exactly from $\Phi_s$, and let $E_{c,0}^{\infty}(\rho)=\lim_{n\to\infty}E_{c,0}^{(1)}(\rho^{\otimes n})/n$. Then
\begin{equation}
 E_{c,0}^{(1)}((\eta_{2k}^{\PT})^{\otimes m})=m\log_2k,
 \qquad E_{c,0}^{\infty}(\eta_{2k}^{\PT})=\log_2k.
 \label{eq:act-cost}
\end{equation}
In particular,
\begin{equation}
 \SN((\eta_8^\PT)^{\otimes m})=4^m,
 \qquad E_{c,0}^{\infty}(\eta_8^\PT)=2.
 \label{eq:act-eight-cost}
\end{equation}
\end{corollary}
\begin{proof}
The exact one-shot LOCC cost is $\log_2\SN$, as recalled in
\cite{TH00,YueChitambar19}. Here is the operational argument.
A state of Schmidt number $s$ has a finite ensemble of pure states
with ranks at most $s$. Alice and Bob sample its classical ensemble
label and deterministically convert $\Phi_s$ into the chosen vector.
For explicitness, pad its Schmidt probabilities $\lambda_i$ to length
$s$ and use Alice's measurement
\[
 A_\pi=\sqrt{\frac{s}{s!}}
 \sum_{i=1}^s\sqrt{\lambda_{\pi(i)}}|i\rangle\langle i|,
 \qquad \pi\in S_s.
\]
The sum of $A_\pi^{\dagger}A_\pi$ is identity. Each outcome has probability
$1/s!$ on $\Phi_s$ and produces the desired Schmidt coefficients in a
known permuted order. Local permutations and the desired local basis
changes finish the conversion. Conversely LOCC cannot increase
Schmidt number, so a smaller-rank maximally entangled input cannot
suffice. Apply Theorem~\ref{thm:act-tensor-sn} and divide by $m$.
\end{proof}

\begin{remark}
If one-shot resources are restricted to an integer number of Bell pairs,
replace the first expression in \eqref{eq:act-cost} by its ceiling;
the regularized rate is unchanged. These are \emph{zero-error LOCC}
costs, not costs with asymptotically vanishing error. Nor are they costs
under PPT operations: a PPT state can be prepared freely under that
larger operation class. The distinction matters because exact cost
need not be additive in general \cite{YueChitambar19}.
\end{remark}

\begin{corollary}[A quantitative separation from ordinary formation cost]
\label{cor:act-ordinary-cost}
For even $d=2k$, the usual entanglement cost, allowing asymptotically
vanishing error, satisfies
\begin{equation}
 \EC(\eta_{2k}^{\PT})\le E_F(\eta_{2k}^{\PT})
 \le\frac4{3d-2}\log_2 k.
 \label{eq:act-ordinary-cost}
\end{equation}
In particular,
\[
 \EC(\eta_8^\PT)\le\frac4{11},\qquad
 E_{c,0}^{\infty}(\eta_8^\PT)=2.
\]
The first inequality is an upper bound, not an evaluation of the
ordinary cost.
\end{corollary}
\begin{proof}
For even $d$, the two factors of $M$ in \eqref{eq:act-M} have Gram
matrices $2I_k$. Thus all $k$ nonzero singular values of $M$ equal two;
after normalization, its vectorization is maximally entangled of rank
$k$. Every pure state in its local-unitary twirl has entanglement
entropy $\log_2k$, giving $E_F(\zeta_d)\le\log_2k$. In
\eqref{eq:act-Y-decomposition}, the weight of $\zeta_d$ is
$\beta_d/w_d=4/(3d-2)$, and the remaining state is separable.
Convexity of entanglement of formation proves the second inequality.
The first follows from $E_C=E_F^\infty\le E_F$
\cite{HHT01}. The exact-cost equality was proved in
Corollary~\ref{cor:act-exact-cost}.
\end{proof}

\subsection{Filter--witness duality, including complex vectors}

The Bell pair in \eqref{eq:act-rank-growth} is an auxiliary mathematical variable. The following identity turns its filtered output into a physical distillation witness without an initially supplied Bell pair.

\begin{lemma}
\label{lem:act-filter-witness}
Let $Y\ge0$ act on $E_AE_B$ and let $H=H^{\dagger}$ act on $AB$.
For arbitrary complex matrices
$A_0:E_A\otimes\C^2\to A$ and
$B_0:E_B\otimes\C^2\to B$, set
\begin{equation}
 O=(A_0\otimes B_0)(Y^T\otimes\Phi_2)(A_0\otimes B_0)^{\dagger}.
 \label{eq:act-aux-output}
\end{equation}
Define
\[
 a_i=\sum_{x,\alpha}(A_0)_{x,\alpha i}|x,\alpha\rangle,
 \qquad
 b_i=\sum_{y,\beta}(B_0)_{y,\beta i}|y,\beta\rangle,
 \qquad v=\sum_{i=0}^1a_i\otimes b_i.
\]
Then $\SR(v)\le2$ on $AE_A:BE_B$, and
\begin{equation}
 \langle v|H\otimes Y|v\rangle=2\tr(HO).
 \label{eq:act-duality}
\end{equation}
\end{lemma}
\begin{proof}
The expression for $v$ proves the rank bound. In the stated product
bases the entries of $O$ are
\[
 O_{xy,x'y'}=\frac12
 \sum_{i,j,\alpha,\beta,\gamma,\delta}
 (A_0)_{x,\alpha i}(B_0)_{y,\beta i}
 Y_{\gamma\delta,\alpha\beta}
 \overline{(A_0)_{x',\gamma j}(B_0)_{y',\delta j}}.
\]
Substitute this expression in $\tr(HO)$ and exchange primed and
unprimed indices. The result is half of the quadratic form in
\eqref{eq:act-duality}. No reality condition on $H,A_0,B_0$, or the
negative vector has been used; the full transpose on $Y$ is essential.
\end{proof}

For clarity, suppose $H\otimes Y=\omega^\PT$ for a physical state
$\omega$ and the right side of \eqref{eq:act-duality} is negative.
Define actual local maps to qubits by
\[
 C_A^{\dagger}|i\rangle=a_i,\qquad C_B^T|i\rangle=b_i.
\]
Their output $\zeta=(C_A\otimes C_B)\omega(C_A\otimes C_B)^{\dagger}$ obeys
\begin{equation}
 \langle\phi_2|\zeta^\PT|\phi_2\rangle
 =\frac12\langle v|\omega^\PT|v\rangle<0.
 \label{eq:act-physical-filter}
\end{equation}
Rescale $C_A,C_B$ by any finite positive constants large enough to
make them contractions. This multiplies the expectation by a positive
number, preserving its sign. The output is nonzero because it is NPT,
so the branch has strictly positive success probability. This constructs
an unassisted NPT two-qubit output; no initially shared Bell pair is
required in this physical branch.

\subsection{The exact worst-case helper budget}

Fix $d=2k\ge4$. For $r\ge2$, let $m_*(r)$ be the smallest integer
$m\ge0$ such that every finite-dimensional state $\rho$ having a
negative partial-transpose vector of Schmidt rank at most $r$ admits
a successful LOCC branch from
\[
 \rho\otimes\eta_{2k}^{\otimes m}
\]
to an NPT two-qubit state. There is exactly \emph{one copy of the
arbitrary input} in this definition. The filters may depend on the
input and on its negative vector. No uniform success probability is
required.

\begin{theorem}[Sharp one-input activation cost]
\label{thm:act-helper-count}
For every integer $r\ge2$ and $k\ge2$,
\begin{equation}
 m_*(r)=\max\left\{0,\left\lceil\log_k\frac r2\right\rceil\right\}.
 \label{eq:act-helper-count}
\end{equation}
The lower bound remains valid if arbitrary separable operations replace
LOCC.
\end{theorem}
\begin{proof}
\emph{Sufficiency.}
Choose $m\ge0$ with $D=2k^m\ge r$. Let a normalized complex vector
$\psi$ satisfy
\[
 \langle\psi|\rho^\PT|\psi\rangle=-\nu<0,
 \qquad \SR(\psi)=s\le r.
\]
Write its Schmidt decomposition as
$|\psi\rangle=\sum_{j=1}^s\sqrt{\lambda_j}
 |u_j\rangle|v_j\rangle$, with arbitrary complex orthonormal Schmidt
vectors and $\sum_j\lambda_j=1$. Define local contractions by
\[
 S_A|j\rangle=\sqrt{\lambda_j}|u_j\rangle,
 \qquad S_B|j\rangle=|v_j\rangle\quad(1\le j\le s),
\]
and set their values to zero for $s<j\le D$. Then
\[
 (S_A\otimes S_B)|\phi_D\rangle=|\psi\rangle/\sqrt D.
\]
Compose these maps with the exact branch
\eqref{eq:act-rank-growth}. For $m=0$, that branch simply leaves the
virtual $\Phi_2$ unchanged. The auxiliary output is exactly
\begin{equation}
 O=\frac{p_{2k}^{\,m}}D|\psi\rangle\langle\psi|.
 \label{eq:act-negative-output}
\end{equation}
The helper $Y=(\eta_{2k}^{\PT})^{\otimes m}$ is a real symmetric matrix in the
chosen computational basis, hence $Y^T=Y$. The local maps just
constructed may be complex. Lemma~\ref{lem:act-filter-witness}, with
$H=\rho^\PT$, gives a vector of Schmidt rank at most two satisfying
\begin{equation}
 \langle v|\rho^\PT\otimes (\eta_{2k}^{\PT})^{\otimes m}|v\rangle
 =-\frac{2p_{2k}^{\,m}\nu}{D}<0.
 \label{eq:act-negative-witness}
\end{equation}
Because this operator is
$(\rho\otimes\eta_{2k}^{\otimes m})^\PT$,
\eqref{eq:act-physical-filter} supplies the required physical LOCC
branch, with no initial entanglement beyond the specified input and
helpers.

\emph{Necessity in the worst case.}
Suppose $r>2k^m$. Choose
\begin{equation}
 \rho_\beta=\frac{I-\beta F_r}{r(r-\beta)},
 \qquad \frac1r<\beta\le\frac1{2k^m}.
 \label{eq:act-lower-werner}
\end{equation}
This interval is nonempty. Since $0<\beta\le1/2$, the numerator is
positive, and its trace is the denominator. Its partial transpose is
proportional to $H_\beta=I-r\beta\Phi_r$, which has a negative
expectation on $|\phi_r\rangle$.

For a vector of Schmidt rank at most $t$,
$\langle w|\Phi_r|w\rangle\le(t/r)\|w\|^2$: vectorize its
coefficient matrix and use the rank-$t$ trace inequality.
Consequently
\[
 \langle w|H_\beta|w\rangle\ge(1-\beta t)\|w\|^2.
\]
Thus $H_\beta$ is $2k^m$-block positive. Theorem~\ref{thm:act-tensor-sn}
gives $\SN((\eta_{2k}^{\PT})^{\otimes m})=k^m$, with the convention that
the empty helper has Schmidt number one when $m=0$.
Lemma~\ref{lem:SNtensor} now shows that
\[
 (\rho_\beta\otimes\eta_{2k}^{\otimes m})^\PT
\]
is two-block positive. A product Kraus map followed by partial
transpose pulls a two-qubit test vector back to a vector of Schmidt
rank at most two. Hence it cannot produce a negative expectation;
summing product Kraus terms preserves the same conclusion. No
separable branch can therefore output an NPT two-qubit state from
this block. The input is an admissible NPT state with a negative
vector of rank $r$, so fewer helpers fail in the worst case. This
proves the claimed exact minimum.
\end{proof}

For $\eta_8$ the formula is
$m_*(r)=\max\{0,\lceil\log_4(r/2)\rceil\}$: one helper covers
negative-vector ranks through eight, two through 32, and three through
128. This counts helpers accompanying \emph{one} arbitrary input.
It is not the minimum helper count in an unrestricted asymptotic task.

\begin{corollary}
\label{cor:act-fixed-universal}
For every finite-dimensional state $\rho$ and each fixed $k\ge2$,
\begin{equation}
 \rho\text{ is NPT}\quad\Longleftrightarrow\quad
 \ED(\rho\otimes\eta_{2k})>0.
 \label{eq:act-fixed-universal}
\end{equation}
\end{corollary}
\begin{proof}
An NPT state has some finite-rank negative vector. Apply
Theorem~\ref{thm:act-helper-count} to obtain a finite helper count $m$.
From $\max\{1,m\}$ copies of $\rho\otimes\eta_{2k}$, discard all but
one input and any unused helper. The successful branch produces a fixed
entangled two-qubit state with nonzero probability. Repeating this
fixed block and distilling those two-qubit outputs gives a positive
rate. If $\rho$ is PPT, the paired state and every tensor power are PPT;
LOCC cannot distill Bell pairs from them.
\end{proof}

\subsection{The activator's relative entropy and a key upper bound}
Let $E_R(\rho)=\inf_{\sigma\in\mathrm{SEP}}D(\rho\Vert\sigma)$ be the relative entropy of entanglement, with binary logarithms. We apply the symmetry reduction of Vollbrecht and Werner~\cite{VW01} to the compact activator. This yields an exact single-copy value and a quantitative upper bound on $\KD(\eta_d)$; it does not decide whether that key rate is positive.

\paragraph{The separable symmetry region.}
Recall the locally rotated state $\eta'_d$ from \eqref{eq:etadecomp}, with $\Phi_2$ changed into $P_2^-$.
The independent $U\otimes U$ twirl on the shield pair and
$V\otimes V$ twirl on the qubit pair preserve $\eta'_d$.
Invariant states are determined by
\[
 f_1=\tr(F_d\rho),\quad
 f_2=\tr(F_2\rho),\quad
 g=\tr[(F_d\otimes F_2)\rho].
\]
The four sector probabilities are
$p_{st}=(1+sf_1+tf_2+stg)/4$ for $s,t\in\{+1,-1\}$.

\begin{proposition}[Separable invariant states]\label{prop:eta-separable-region}
For every $d\ge2$, the separable invariant states have moment
triples in exactly the convex hull of
\begin{equation}
 (0,0,0),\quad(1,0,0),\quad(0,1,0),\quad(1,1,1),
 \quad(1/2,1/2,1).
 \label{eq:eta-ER-1}
\end{equation}
Equivalently, besides $p_{st}\ge0$, the necessary and sufficient
inequalities are $f_1,f_2,g\ge0$ and $g\le2f_1,2f_2$.
\end{proposition}

\begin{proof}
For a pure product across the laboratories, express the normalized
local vectors by $d\times2$ coefficient matrices $U,V$. Then
\[
 f_1=\|U^\dagger V\|_2^2,\qquad
 f_2=\|UV^\dagger\|_2^2,\qquad
 g=|\tr(U^\dagger V)|^2.
\]
The matrices $U^\dagger V$ and $UV^\dagger$ both have rank at most
two. Thus $|\tr M|^2\le\rank(M)\|M\|_2^2$
gives $g\le2f_1,2f_2$. The other inequalities are immediate.

Conversely, put $s=\max\{0,f_1+f_2-1\}$. The coefficients of the five
vertices in the order displayed in \eqref{eq:eta-ER-1} can be chosen as
\[
 1-f_1-f_2+s,\quad f_1-(g+s)/2,\quad f_2-(g+s)/2,
 \quad s,\quad g-s.
\]
They sum to one. Their nonnegativity follows from the stated
inequalities and $p_{+-},p_{-+},p_{--}\ge0$.
Each vertex is separable: twirl the physical product vectors
\[
 \begin{array}{c|c|c}
 (f_1,f_2,g)&u_A&v_B\\\hline
 (0,0,0)&|0,0\rangle&|1,1\rangle\\
 (1,0,0)&|0,0\rangle&|0,1\rangle\\
 (0,1,0)&|0,0\rangle&|1,0\rangle\\
 (1,1,1)&|0,0\rangle&|0,0\rangle\\
 (1/2,1/2,1)&|\chi\rangle&|\chi\rangle
 \end{array}
 \quad |\chi\rangle=(|0,0\rangle+|1,1\rangle)/\sqrt2.
\]
Twirling is a random local operation and preserves separability.
\end{proof}

\paragraph{Exact relative entropy.}
The nonzero probabilities of $\eta'_d$, in the sector order
$(++),(+-),(--)$, are
\[
 a_d=\frac{3d}{2(3d-2)},\qquad
 b_d=\frac{d-2}{2(3d-2)},\qquad
 c_d=\frac{d-1}{3d-2}.
\]
The omitted $(-+)$ sector has zero probability.

\begin{theorem}[Relative entropy of the activator]\label{thm:eta-ER}
For $d>2$, define
\begin{equation}
 t_d=\frac{6-d+\sqrt{97d^2-172d+100}}{16(3d-2)}.
 \label{eq:eta-ER-2}
\end{equation}
Then the single-copy relative entropy of entanglement is exactly
\begin{equation}
 E_R(\eta_d)=
 a_d\log\frac{a_d}{1/2+t_d}
 +b_d\log\frac{b_d}{1/2-2t_d}
 +c_d\log\frac{c_d}{t_d}.
 \label{eq:eta-ER-3}
\end{equation}
The state $\eta_2$ is separable and $E_R(\eta_2)=0$.
\end{theorem}

\begin{proof}
Relative-entropy data processing under the symmetry twirl restricts
the minimization to invariant separable states. All such states
commute, so the minimization becomes a classical relative-entropy
problem on the five-vertex polytope in \eqref{eq:eta-ER-1}.

Consider the edge joining $(1/2,1/2,1)$ to $(1,0,0)$.
Its sector probabilities in the full order $(++),(+-),(-+),(--)$ are
\begin{equation}
 q(t)=(1/2+t,\ 1/2-2t,\ 0,\ t),\qquad0\le t\le1/4.
 \label{eq:eta-ER-4}
\end{equation}
This is an explicit separable state: it is the mixture with weights
$4t$ and $1-4t$ of the last and second twirled products in \eqref{eq:eta-ER-1}.
Differentiating $D((a_d,b_d,0,c_d)\|q(t))$ gives the stationary equation
\begin{equation}
 8(3d-2)t^2+(d-6)t-(d-1)=0.
 \label{eq:eta-ER-5}
\end{equation}
Its positive root is \eqref{eq:eta-ER-2}. Evaluating the polynomial in \eqref{eq:eta-ER-5} at
$1/(3d-2)$ and $1/4$ shows
\begin{equation}
 \frac1{3d-2}\le t_d<\frac14\qquad(d>2).
 \label{eq:eta-ER-6}
\end{equation}

It remains to prove that no other edge or interior point improves
the answer. Put
\[
 z_0=\frac{a_d}{1/2+t_d},\quad
 z_1=\frac{b_d}{1/2-2t_d},\quad
 z_3=\frac{c_d}{t_d},\quad z_2=0.
\]
Stationarity and normalization imply
$z_0+z_1=2$ and $3z_0+z_3=4$.
Moreover $2/3\le z_0\le1$: the lower bound follows from
$a_d\ge1/2$ and $t_d\le1/4$, while the upper bound is \eqref{eq:eta-ER-6}.
The five vertex probability vectors, in the same order as \eqref{eq:eta-ER-1}, are
\[
 (1/4,1/4,1/4,1/4),\ (1/2,1/2,0,0),\
 (1/2,0,1/2,0),\ (1,0,0,0),\ (3/4,0,0,1/4).
\]
Their scalar products with $z$ are respectively
$(6-3z_0)/4$, $1$, $z_0/2$, $z_0$, and $1$, all at most one.
Since $z\cdot q(t_d)=1$, these inequalities are exactly the
first-order optimality conditions for maximizing the concave
function $\sum_i p_i\log q_i$ on this convex polytope.
This proves global optimality and \eqref{eq:eta-ER-3}. At $d=2$, the probabilities
are $(3/4,0,0,1/4)$, the last separable vertex itself.
\end{proof}

In dimension eight,
\begin{equation}
 t_8=\frac{3\sqrt{137}-1}{176},\qquad
 E_R(\eta_8)=0.0763045224269190867\ldots.
 \label{eq:eta-ER-7}
\end{equation}
The distillable-key upper bound $K_D\le E_R^\infty\le E_R$ is from
Horodecki, Horodecki, Horodecki, and Oppenheim~\cite{HHHO09}.
Consequently
\begin{equation}
 0\le \KD(\eta_8)\le0.0763045224269190867\ldots,
 \label{eq:eta-ER-8}
\end{equation}
The exact entanglement value is positive and does not establish a
positive achievable key rate, nor does it prove the rate vanishes.

\paragraph{Channel consequence.}
Equation~\eqref{eq:Ad} gives the covariance
\[
 \cA_d((U\otimes V)X(U\otimes V)^\dagger)
 = (\overline U\otimes V)\cA_d(X)
   (\overline U\otimes V)^\dagger.
\]
The product Weyl operators on the $d$-dimensional factor and Pauli
operators on the qubit provide a complete teleportation basis.
Thus the channel has deterministic LOCC simulation using its Choi
state, and one use prepares that state. The two resource conversions
give $P^{\leftrightarrow}(\cA_d)=\KD(\eta_d)$, by the standard
teleportation simulation argument \cite{BDSW96,PLOB17}.
Equation \eqref{eq:eta-ER-8} is therefore also a quantitative upper bound on the
two-way secret-key-agreement capacity of $\cA_8$.

\subsection{The activator channel becomes entanglement breaking after two uses}
The serial square of \eqref{eq:Ad} belongs to the bipartite depolarizing class studied by Lami and Huber~\cite[Theorems~5 and~6]{LamiHuber16}. The following explicit decomposition into entanglement-breaking product channels identifies its exact serial index. This is a statement about channel composition and does not determine $\KD(\eta_d)$.

\begin{theorem}[Exact serial entanglement-breaking index]
\label{thm:act-channel-square}
For every integer $d\ge2$, the channel $\cA_d^2$ is
entanglement breaking. Its entanglement-breaking index is exactly two
when $d>2$, and exactly one when $d=2$.
\end{theorem}

\begin{proof}
Put $C=(d+1)(3d-2)$. Equation~\eqref{eq:Ad} determines the channel on the scalar and traceless subspaces of its two local factors.

For traceless operators $X\in M_d$ and $Y\in M_2$, this formula
implies
\begin{align}
 \cA_d(I_d\otimes I_2)&=I_d\otimes I_2,\notag\\
 \cA_d(X\otimes I_2)&=aX^T\otimes I_2,
 &a&=\frac{d-2}{C},\notag\\
 \cA_d(I_d\otimes Y)&=bI_d\otimes Y,
 &b&=\frac{d-2}{3d-2},\notag\\
 \cA_d(X\otimes Y)&=cX^T\otimes Y,
 &c&=-\frac{d+2}{C}.
 \label{eq:act-channel-multipliers}
\end{align}
These four subspaces span the full operator algebra. Since transposition squares to the identity, the square has multipliers $1,a^2,b^2,c^2$ on them.

Let $\cD_s(X)=\tr(X)I_s/s$. Define the one-system depolarizing channels
\[
 \cD_s(t)=t\id_s+(1-t)\cD_s
\]
and their two entanglement-breaking endpoints
\begin{equation}
 \cE_s^+=\cD_s\!\left(\frac1{s+1}\right),
 \qquad
 \cE_s^-=\cD_s\!\left(-\frac1{s^2-1}\right).
 \label{eq:act-channel-endpoints}
\end{equation}
For completeness, their normalized Choi states are
\[
 J(\cE_s^+)=\frac{I+s\Phi_s}{s(s+1)},
 \qquad
 J(\cE_s^-)=\frac{I-\Phi_s}{s^2-1}.
\]
They are respectively the $U\otimes\overline U$ twirls of the
product projectors onto $|0,0\rangle$ and $|0,1\rangle$. The twirl
preserves separability, so both Choi states are separable.
The Choi characterization of entanglement-breaking channels
therefore applies~\cite{HSR03}. The same endpoint interval is
recalled in~\cite[Section~I]{LamiHuber16}.

Set $Z=(d+1)(3d-2)^2$ and
\begin{equation}
 \begin{array}{ll}
 w_{++}=\dfrac{4d(2d-1)}Z,
 &w_{+-}=\dfrac{2d(d-2)}Z,\\[2mm]
 w_{-+}=\dfrac{2(d-2)(d-1)(3d+2)}Z,
 &w_{--}=\dfrac{(d-1)(3d^2+4d+4)}Z.
 \end{array}
 \label{eq:act-channel-weights}
\end{equation}
All four weights are nonnegative for $d\ge2$ and sum to one. We claim
\begin{equation}
 \boxed{\cA_d^2=
 \sum_{\epsilon,\zeta\in\{+,-\}}
 w_{\epsilon\zeta}
 \cE_d^\epsilon\otimes\cE_2^\zeta.}
 \label{eq:act-channel-eb-decomposition}
\end{equation}
To check the identity, put
\[
 t_+=\frac1{d+1},\quad t_-=-\frac1{d^2-1},
 \qquad u_+=\frac13,\quad u_-=-\frac13.
\]
Direct substitution in \eqref{eq:act-channel-weights} gives
\begin{equation}
 \begin{split}
 \sum_{\epsilon,\zeta}w_{\epsilon\zeta}t_\epsilon&=a^2,\\
 \sum_{\epsilon,\zeta}w_{\epsilon\zeta}u_\zeta&=b^2,\\
 \sum_{\epsilon,\zeta}w_{\epsilon\zeta}
       t_\epsilon u_\zeta&=c^2.
 \end{split}
 \label{eq:act-channel-weight-identities}
\end{equation}
The product channel $\cE_d^\epsilon\otimes
\cE_2^\zeta$ has multipliers
$1,t_\epsilon,u_\zeta,t_\epsilon u_\zeta$ on the four subspaces in
\eqref{eq:act-channel-multipliers}. Normalization and
\eqref{eq:act-channel-weight-identities} prove
\eqref{eq:act-channel-eb-decomposition} on a spanning set, and hence
as an equality of channels. Tensor products and convex mixtures of
entanglement-breaking channels are entanglement breaking. This
proves the asserted property of the square.

For $d>2$, Theorem~\ref{thm:act-eta-sn} proves that $\eta_d$ is
entangled, so $\cA_d$ itself is not entanglement breaking.
Its index is therefore exactly two. For $d=2$, the same theorem
identifies $\eta_2$ as separable, so $\cA_2$ is already
entanglement breaking and has index one.
\end{proof}

\section{Private information before a prescribed entanglement-distillation horizon}\label{sec:smprivate}

Watrous~\cite{Watrous04} proved that entanglement-distillable states can require arbitrarily many copies before any protocol produces an entangled pair of qubits. His examples already have fixed local dimension nine, independently of the prescribed horizon. Cubitt et al.~\cite{CEMOPS15} established a corresponding obstruction to detecting positive quantum capacity from any prescribed number of channel uses. Here we construct a family in local dimension four whose private information stays uniformly positive while every adaptive protocol through a prescribed finite horizon fails to produce an entangled two-qubit state. The quantitative ingredient is an exact formula for the Schmidt-rank-two margins $m_n(d)$ in \eqref{eq:mn}. We do not assume or establish that an individual member of this family eventually permits entanglement distillation.

\subsection{The Hadamard key state and the family \texorpdfstring{$\xi_p$}{xi\_p}}

Each party holds a key qubit and a shield qubit, with bipartition $A_kA_s\colon B_kB_s$. On the two shields, in the basis $00,01,10,11$, let $P=\diag(1,0,0,1)$, $V=\ketbra{00}{00}+\ketbra{01}{10}+\ketbra{10}{01}-\ketbra{11}{11}$, $H=(\ketbra{00}{00}+\ketbra{00}{11}+\ketbra{11}{00}-\ketbra{11}{11})/\sqrt2$, $q_0=2-\sqrt2$, $X=V/4$ and $Y=H/2$. In joint-key block order $00,01,10,11$ the Hadamard PPT key state of Horodecki, Pankowski, Horodecki and Horodecki~\cite{HPHH08} is
\begin{equation}\label{eq:tau0}
\tau_0=\frac12\begin{pmatrix}q_0I_4/4&0&0&q_0X\\0&(1-q_0)P/2&(1-q_0)Y&0\\0&(1-q_0)Y&(1-q_0)P/2&0\\q_0X&0&0&q_0I_4/4\end{pmatrix}.
\end{equation}
The identities $V^2=I$, $H^2=P$, $X^{\PT_{B_s}}=Y/\sqrt2$, $Y^{\PT_{B_s}}=\sqrt2X$ and $q_0/\sqrt2=1-q_0$ show that $\tau_0\ge0$, $\tr\tau_0=1$ and $\tau_0^{\PT}=\tau_0$. Its nonzero eigenvalues are $q_0/4$ (four times) and $(1-q_0)/2$ (twice), both marginals are $I_4/4$, and $\ket{\Phi^+}_{A_kB_k}\ket{\Psi^-}_{A_sB_s}\in\ker\tau_0$ because $V\ket{\Psi^-}=-\ket{\Psi^-}$. Measuring the key qubits gives, with Eve holding a purification, $H(X|E)=S(\Delta_{A_k}\tau_0)-S(\tau_0)=1$ and $H(X|Y)=\hb(q_0)$, so the one-way key of $\tau_0$ is at least
\begin{equation}
k_0:=1-\hb(q_0)\ge\frac{2(q_0-\tfrac12)^2}{\ln2}>\frac{289}{14000}>\frac1{50}
\end{equation}
by~\cite{DW05}. Let $J=\bigl(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\bigr)$ act on $B_s$ and $\sigma=(I\otimes J)\tau_0(I\otimes J)^T$; this real rotation gives $\sigma^{\PT}=\sigma$ and preserves the marginals and sends the kernel vector to $-\ket{\phi_4}$, so $\sigma\ket{\phi_4}=0$ in the ordering $A_kA_s\colon B_kB_s$.  Put
\begin{equation}\label{eq:xip}
a=\frac1{12000},\qquad\theta=\frac{4I_{16}-F_4}{60}=W_4(0),\qquad\nu=\frac{8I_{16}-3F_4}{116}=W_4\bigl(-\tfrac4{29}\bigr),
\end{equation}
\begin{equation}\label{eq:xip2}
\xi_p=(1-a-p)\sigma+a\theta+p\nu\qquad(0\le p\le a).
\end{equation}
All three summands have marginal $I_4/4$, so $\xi_p$ is the Choi state of the channel $\cM_p=(1-a-p)\cS+a\Theta+p\cV$ on $\cB(\C^4)$, with $\cV(Z)=(8\tr(Z)I-3Z^T)/29$ and $\cS,\Theta$ the PPT channels with Choi states $\sigma,\theta$.

\begin{lemma}[Exact spectrum at the NPT boundary]\label{lem:xispec}
For $0<p\le a$, $\xi_p\ge(a/20)I$ is positive definite, and
\begin{equation}\label{eq:xiPT}
\xi_p^{\PT}=(1-a-p)\sigma+\frac a{15}(I-\Phi_4)+\frac p{116}(8I-12\Phi_4)
\end{equation}
has exactly one negative eigenvalue, $-p/29$ on $\phi_4$; thus $\norm{\xi_p^{\PT}}_1=1+2p/29$, and $\xi_0^{\PT}\ge A(I-\Phi_4)$ with $A=a/15=1/180000$.
\end{lemma}
\begin{proof}
$\theta\ge1/20$. In \eqref{eq:xiPT}, $\phi_4$ is annihilated by the first two terms and is an eigenvector of the third with eigenvalue $-4p/116$; on $\phi_4^\perp$ the second term is at least $a/15$ and the others are positive.
\end{proof}

\subsection{Schmidt-rank-two margins}\label{sec:margins}

Recall \eqref{eq:mn}: for $d\ge3$ and $n\ge1$, $m_n(d)=\min\{\bra v(I-\Phi_d)^{\otimes n}\ket v:\norm v=1,\SR(v)\le2\}$, with Schmidt rank taken across $A^n\colon B^n$. Under the vectorisation $v=\vect Z$, $Z\in\cB(\C^d)^{\otimes n}$, Schmidt rank is matrix rank and $\bra v(I-\Phi_d)^{\otimes n}\ket v=\sum_{S\subseteq[n]}(-d)^{-\abs S}\norm{\tr_SZ}_2^2$; the cases $n=1$ and $n=2$ read
\begin{equation}\label{eq:m12}
\norm Z_2^2-\frac{\abs{\tr Z}^2}d,\qquad \norm Z_2^2-\frac{\norm{\tr_1Z}_2^2+\norm{\tr_2Z}_2^2}d+\frac{\abs{\tr Z}^2}{d^2}.
\end{equation}

\begin{theorem}[Sharp margins for every number of copies]\label{thm:twocopy}
For every $d\ge3$ and $n\ge1$,
\begin{equation}\label{eq:sharp-margins}
m_n(d)=\Bigl(1-\frac2d\Bigr)\Bigl(1-\frac1d\Bigr)^{n-1}.
\end{equation}
More generally, for $d\ge2$ and every complex operator $Z\in\cB(\C^d)^{\otimes n}$ of rank at most two,
\begin{equation}\label{eq:sharp-trace-norm}
\sum_{S\subseteq[n]}(-d)^{-\abs S}\norm{\tr_SZ}_2^2
\ge\Bigl(1-\frac1d\Bigr)^{n-1}
\Bigl(\norm Z_2^2-\frac{\norm Z_1^2}d\Bigr).
\end{equation}
For each prescribed pair of singular values $s_1,s_2\ge0$, equality in \eqref{eq:sharp-trace-norm} is attained by
\begin{equation}\label{eq:margin-extremizer}
Z=(s_1\ketbra00+s_2\ketbra11)\otimes\ketbra00^{\otimes(n-1)}.
\end{equation}
\end{theorem}
\begin{proof}
The proof of \eqref{eq:sharp-trace-norm} is given in Sec.~\ref{sec:smkernel}. Since $\norm Z_1^2\le2\norm Z_2^2$ for rank at most two, it implies the lower bound in \eqref{eq:sharp-margins}. Equation~\eqref{eq:margin-extremizer} gives equality directly; taking $s_1=s_2=1/\sqrt2$ proves the stated minimum. In particular, a Schmidt-rank-two vector that is entangled on one copy and a product on the remaining copies attains the optimum.
\end{proof}

The two-copy case is also an immediate consequence of the partial-trace inequality of Fraser, Huber, Pozsgay and Vona~\cite[Theorem A]{FHPV26}; its rank-two case was obtained concurrently in~\cite{BGH26,SongChen26,FuGaoPark26}, building on~\cite{CostaRico25,QGWG24}. We retain the general-rank form for later use: for $Z\in\cB(\C^d\otimes\C^d)$ of rank at most $r$,
\begin{equation}\label{eq:FHPV}
\norm{\tr_1Z}_2^2+\norm{\tr_2Z}_2^2\le r\norm Z_2^2+\frac{\abs{\tr Z}^2}r.
\end{equation}
The proof for arbitrary $n$ does not apply a rank-two inequality to partial traces, since a partial trace can increase matrix rank. Instead it decomposes $I-\Phi_d$ into product projections chosen for the input operator and controls the trace norms of the resulting contractions, each of which still has rank at most two. This resolves the tensor-margin question at the PPT boundary. It does not establish the corresponding formula for an NPT Werner operator. One-copy entanglement undistillability need not imply two-copy entanglement undistillability for general NPT states~\cite{TCH26}; the construction below therefore controls every $n\le N$ explicitly.

\subsection{No entanglement distillation through a prescribed number of uses}

\begin{theorem}[Entanglement-distillation obstruction in fixed dimension]\label{thm:horizonSM}
For $N\ge1$ let $p_N=A^Nm_N(4)/(4N)=(240000)^{-N}/(6N)$ with $A=1/180000$; thus $p_1=1/1440000$ and $p_2=3\cdot(180000)^{-2}/64$. The full-rank NPT state $\xi_{p_N}$ satisfies
\begin{equation}\label{eq:horizon}
\bra v(\xi_{p_N}^{\PT})^{\otimes n}\ket v\ge\tfrac12A^nm_n(4)=\tfrac13(240000)^{-n}>0\qquad(1\le n\le N,\ \norm v=1,\ \SR(v)\le2),
\end{equation}
so no stochastic LOCC protocol on at most $N$ copies produces an NPT two-qubit state. Consequently, for the channel $\cM_{p_N}$: $Q^{(1)}(\cM_{p_N}^{\otimes n})=\max_\rho I_c(\rho,\cM_{p_N}^{\otimes n})=0$ for $1\le n\le N$; every adaptive protocol with at most $N$ uses, two-way classical communication and an initially separable state has output Bell overlap at most $1/m$ with $\Phi_m$ for every $m\ge2$, also on every nonzero success branch; and every such output obeys the shield bounds of Theorem~\ref{thm:rank} and Corollary~\ref{cor:shield}.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:xispec}, $(\xi_0^{\PT})^{\otimes n}\ge A^n(I-\Phi_4)^{\otimes n}$, so $\bra v(\xi_0^{\PT})^{\otimes n}\ket v\ge A^nm_n(4)$. Since $\norm{\xi_p^{\PT}}_\infty\le1$ and $\norm{\xi_p^{\PT}-\xi_0^{\PT}}_\infty=p\norm{\nu^{\PT}-\sigma}_\infty\le2p$, telescoping gives $\norm{(\xi_p^{\PT})^{\otimes n}-(\xi_0^{\PT})^{\otimes n}}_\infty\le2np$, and $2np_N\le\tfrac12A^Nm_N(4)\le\tfrac12A^nm_n(4)$ for $n\le N$, because $A^nm_n(4)=\tfrac23(240000)^{-n}$ decreases in $n$. A product-Kraus branch producing an NPT two-qubit state would pull its negative vector back to a Schmidt-rank-two vector violating \eqref{eq:horizon}, and a sum of branches with negative expectation has a negative summand~\cite{HHH98}. For the channel statements, the joint reference--output state of $\cM_p^{\otimes n}$ for any input purification is a local filter of $\xi_p^{\otimes n}$, so its partial transpose is $2$-block positive; the reduction map $R(Z)=\tr(Z)I-Z=\sum_{i<j}K_{ij}Z^TK_{ij}^\dagger$ with rank-two $K_{ij}=\ketbra ij-\ketbra ji$ shows that $2$-block positivity of $\omega^{\PT}$ implies $\omega\le I\otimes\omega_B$~\cite{HH99}, hence $S(\omega)\ge S(\omega_B)$ by operator monotonicity of the logarithm, so every coherent information is nonpositive and a pure input attains zero. Adaptive protocols are handled by Lemma~\ref{lem:choi} (heralded substitution with probability $16^{-n}$), and the Bell ceiling by the twirl-and-project argument of Corollary~\ref{cor:bell}, which only used that the output cannot be converted into an NPT two-qubit state. Separable operations preserve one-copy entanglement undistillability, which gives the shield bounds.
\end{proof}

\subsection{Uniformly positive private information}

\begin{proposition}[Positive private information]\label{prop:private}
For every $0<p\le a$,
\begin{equation}
P(\cM_p)\ge P^{(1)}(\cM_p)\ge(1-\epsilon)k_0-\epsilon-2\hb(\epsilon)>\frac{1549}{150000}>\frac1{100},\qquad\epsilon=a+p\le\frac1{6000},
\end{equation}
attained on the ensemble $p_x=\tfrac12$, $\rho_x=\ketbra xx\otimes I_2/2$, $x\in\{0,1\}$, without any backward communication.
\end{proposition}
\begin{proof}
Undoing the rotation $J$ writes $\xi_p$ as $(1-\epsilon)\tau_0+\epsilon\zeta$ for some state $\zeta$. With Eve holding a purification and $X$ the measured reference key, $H(X|E)=S(\Delta_{A_k}\rho)-S(\rho)$, because conditional on the projective outcome the remaining systems are jointly pure. Concavity of entropy and the mixing bound $S(\rho)\le(1-\epsilon)S(\tau_0)+\epsilon S(\zeta)+\hb(\epsilon)$ give $H(X|E)\ge(1-\epsilon)\cdot1+\epsilon[S(\Delta\zeta)-S(\zeta)]-\hb(\epsilon)\ge1-\epsilon-\hb(\epsilon)$, since dephasing does not decrease entropy. Bob rotates back and measures his key: $H(X|Y)\le(1-\epsilon)\hb(q_0)+\epsilon+\hb(\epsilon)$. The reference marginal of $\xi_p$ is $I_4/4$, so measuring the reference key is the stated prepare-and-measure ensemble and the environment states are the complementary outputs; data processing gives $\chi(X;B)-\chi(X;E)\ge H(X|E)-H(X|Y)$. Finally $\epsilon<1/3000$ and $\hb(1/3000)<14/3000$ give $(2999/3000)(1/50)-1/3000-28/3000=1549/150000$; Devetak's theorem~\cite{Devetak05} gives $P\ge P^{(1)}$.
\end{proof}

\begin{theorem}[Half-erasure superadditivity and separation from zero private capacity]\label{thm:erasure}
Let $\cE_{1/2,4}$ be the erasure channel on $\C^4$ with erasure probability $1/2$, so that $Q(\cE_{1/2,4})=0$. For every $0<p\le a$,
\begin{equation}
Q^{(1)}(\cM_p\otimes\cE_{1/2,4})>\frac{1549}{300000},\qquad Q(\cM_p\otimes\cE_{1/2,4})-Q(\cM_p)-Q(\cE_{1/2,4})>0.00515,
\end{equation}
and every channel $\cL\colon\cB(\C^4)\to\cB(\C^4)$ with $\norm{\cM_p-\cL}_\diamond\le1/20000$ has $P(\cL)>319/150000$; in particular $\inf\{\norm{\cM_p-\cL}_\diamond:P(\cL)=0\}>1/20000$, while $\Qtw(\cM_p)\le\log(1+2p/29)\to0$.
\end{theorem}
\begin{proof}
With an auxiliary $C\simeq\C^4$ and $\ket{\psi_x}_{AC}=2^{-1/2}\sum_s\ket{x,s}_A\ket{x,s}_C$ purifying $\rho_x$, the Smith--Yard computation~\cite{SmithYard08} gives $I_c(\varrho_{AC},\cM_p\otimes\cE_{1/2,4})=\tfrac12[\chi(X;B)-\chi(X;E)]$ for $\varrho=\tfrac12\sum_x\ketbra{\psi_x}{\psi_x}$, since the flagged erasure branches send $C$ to Bob or to Eve with equal probability and the flag entropies cancel. Here the private-information difference is evaluated on the two-state ensemble in Proposition~\ref{prop:private}, whose two rank-two inputs admit the displayed orthogonal purifications in dimension four. Its proved lower bound gives the stated coherent information; no optimisation over larger ensembles is needed. Moreover, $Q(\cM_p)\le\log(1+1/174000)<10^{-5}$ by Proposition~\ref{prop:PTnorm} below. For the separation, the Leung--Smith continuity bound~\cite{LeungSmith09} for output dimension four reads $\abs{P(\cM_p)-P(\cL)}\le32\varepsilon+8\hb(\varepsilon)$ with $\varepsilon=\norm{\cM_p-\cL}_\diamond$; at $\varepsilon=1/20000$, $\hb(\varepsilon)<33/40000$ and the right side is below $41/5000$, so $P(\cL)>1549/150000-41/5000=319/150000$. The zero set of $P$ is compact, so the distance is attained and the inequality is strict.
\end{proof}

Hence no constant $C$ satisfies $P(\cM)\le C\,\Qtw(\cM)$ for all full-rank NPT channels on $\C^4$, and the family separates private communication from any prescribed finite list of quantum tests. The limit $p\to0$ is the PPT channel $\cM_0$ with positive private capacity; the construction does not determine whether a fixed member has $\Qtw(\cM_p)=0$ or $\Qtw(\cM_p)>0$. In particular, the quantifiers are $\forall N\,\exists p_N>0$, and do not provide one fixed positive parameter with an all-copy entanglement-distillation obstruction.

\subsection{Exact transposition norm, strong converse and simulation costs}

\begin{proposition}[Exact transposition norm and two-way strong converse]\label{prop:PTnorm}
For $0\le p\le a$, $\norm{T\circ\cM_p}_\diamond=\norm{\cM_p\circ T}_\diamond=1+2p/29$. Every adaptive protocol with $n$ uses of $\cM_p$, two-way classical communication and an initially separable state has completed output $\omega$ with $\norm{\omega^{\PT}}_1\le(1+2p/29)^n$ and Bell overlap $\tr(\Phi_m\omega)\le(1+2p/29)^n/m$; hence $Q(\cM_p)\le\Qtw(\cM_p)\le\log(1+2p/29)$.
\end{proposition}
\begin{proof}
The normalised Choi matrices of $T\circ\cV$ and $\cV\circ T$ both equal $\nu^{\PT}=\tfrac2{29}(I-\Phi_4)-\tfrac1{29}\Phi_4$, whose positive and negative parts have traces $30/29$ and $1/29$ and scalar marginals, so both maps are differences of multiples of channels and have diamond norm $31/29$, attained on $\phi_4$; $T\circ\cS$, $T\circ\Theta$ (and the reversed orders) are channels since $\sigma,\theta$ are PPT. The triangle inequality gives $\le1+2p/29$, and $\phi_4$ gives $\ge$ by Lemma~\ref{lem:xispec}. LOCC does not increase $\norm{\omega^{\PT}}_1$~\cite{VidalWerner02}, and a channel use in either direction multiplies it by at most $\norm{T\circ\cM_p}_\diamond$ or $\norm{\cM_p\circ T}_\diamond$, because moving the transmitted system across the cut composes the Bob-partial-transposed state with $T\circ\cM_p$ or $\cM_p\circ T$ on that system. Then $\tr(\Phi_m\omega)=\tr(\Phi_m^{\PT}\omega^{\PT})\le\norm{\omega^{\PT}}_1/m$, and $m=2^{nR}$ with $R>\log(1+2p/29)$ forces exponential decay; The channel transposition bound originates in Ref.~\cite{HolevoWerner01}; its two-way strong-converse form was proved in Ref.~\cite{MRW16}.
\end{proof}

\begin{proposition}[Exact PPT simulation cost versus LOCC cost]\label{prop:pptcost}
Let $\cN$ have normalised Choi state $C$ with input dimension $d$, let $H=C^{\PT}$, $t=\norm H_1$, and suppose $(\abs{H})^{\PT}\ge0$ with $\tr_B(\abs{H})^{\PT}=tI/d$. Then the exact PPT entanglement cost of $C$ and the exact parallel and sequential PPT simulation costs of $\cN$ all equal $\log t$. For $\xi_p$ this gives
\begin{equation}
E^{\mathrm{PPT}}_{C,0}(\xi_p)=E^{\mathrm{PPT,par}}_{C,0}(\cM_p)=E^{\mathrm{PPT,seq}}_{C,0}(\cM_p)=\log\Bigl(1+\frac{2p}{29}\Bigr),
\end{equation}
while the LOCC costs satisfy $\EC(\xi_p)\ge\KD(\xi_p)>1549/150000$ and $E^{\mathrm{LOCC}}_C(\cM_p)\ge P(\cM_p)>1549/150000$; for $p>0$ the ratio of LOCC to exact PPT cost is at least $29\ln2\cdot1549/(2p\cdot150000)$ and diverges as $p\to0$ at fixed dimension.
\end{proposition}
\begin{proof}
$B=(\abs{H})^{\PT}/t$ is the Choi state of a PPT channel $\cS$ with $J_\cS^{\PT}=\abs{J_\cN^{\PT}}/t$. For $K\ge t+1$, the bipartite operation that measures $\{\Phi_K,I-\Phi_K\}$ on the shared resource and applies $\cN$ or $\cS$ accordingly is completely PPT preserving: on the symmetric and antisymmetric eigenspaces of $\Phi_K^{\PT}=F_K/K$ its partially transposed Choi matrix is $[J_\cN^{\PT}+(K-1)J_\cS^{\PT}]/K$ and $[-J_\cN^{\PT}+(K+1)J_\cS^{\PT}]/K$, both positive because $-\abs H\le H\le\abs H$. The hypotheses tensorise ($t^n$, $\cS^{\otimes n}$), so $K_n=\lceil t^n+1\rceil$ suffices in parallel; sequentially, $\cN\otimes\id_L$ satisfies the hypothesis with parameter $tL$ and comparison channel $\cS\otimes\cD_L$ ($\cD_L$ completely depolarising), so choosing $K_{j-1}=\lceil tK_j+1\rceil$ backwards from $K_n=1$ gives $K_0\le t^n+2(t^n-1)/(t-1)$ and rate $\log t$ for $t>1$. If $t=1$, then $H\ge0$, the channel is PPT, and it can be implemented freely within the completely PPT-preserving class; alternatively the same recursion uses at most $2n+1$ resource dimension and has zero asymptotic rate. Conversely, feeding halves of maximally entangled states into any simulator prepares $C^{\otimes n}$ from $\Phi_{K_n}$ by PPT operations, under which $\norm{\cdot^{\PT}}_1$ is monotone, so $t^n\le K_n$. For $\xi_p$: $\abs{\xi_p^{\PT}}^{\PT}=\xi_p+\tfrac p{58}F_4=(1-a-p)\sigma+a\tfrac{4I-F_4}{60}+p\tfrac{8I-F_4}{116}\ge\tfrac a{20}+\tfrac{7p}{116}$, with marginal $(1+2p/29)I_4/4$. The LOCC bounds are $\KD\le\EC$~\cite{HHHO09}, Proposition~\ref{prop:private}, and the fact that $k$ input ebits with public communication cannot yield more than $k$ secret bits.
\end{proof}

The exact PPT state cost under positive binegativity is due to Audenaert, Plenio and Eisert~\cite{APE03}, and channel simulation with sequential recycling to Wang and Wilde~\cite{WangWilde23}; the balanced criterion is proved directly above and does not use the general additivity statement withdrawn in~\cite{WangWilde24Erratum}. Theorem~\ref{thm:horizon} of the Letter collects Theorem~\ref{thm:twocopy}, Proposition~\ref{prop:private}, Theorem~\ref{thm:horizonSM} and Propositions~\ref{prop:PTnorm}--\ref{prop:pptcost}.

\subsection{An NPT repeater obstruction through a finite horizon}

The finite-copy privacy test in Theorem~\ref{thm:repeater} also applies to NPT links. Its $r=2$ instance uses two independent repetitions of the endpoint protocol. We therefore choose the state so that twice the complete joint input remains one-copy entanglement undistillable across the station cut.

\begin{corollary}[Private links with no finite-block key repetition]\label{cor:nptrepeater}
Fix $N\ge1$ and let $\xi=\xi_{p_{4N}}$. Give Charlie the registers $C_1C_2$ of two oriented links $\xi_{AC_1}$ and $\xi_{C_2B}$. Each link has one-way distillable key, and its associated channel has private capacity, greater than $1549/150000>1/100$. Nevertheless, every normalized endpoint output $\omega_{AB}$ of a tripartite separable operation on at most $N$ link pairs, after Charlie's remaining systems are assigned to Eve, satisfies
\begin{equation}\label{eq:finitehorizon-sharp-repeater}
 \tr(\Pi_K\omega_{AB})\le\beta_K^{(2)}
 =\frac{1+\sqrt{1+(1+\sqrt3)(K-1)}}{2K}
\end{equation}
for every private-state test of key dimension $K\ge2$ and every finite shield. In particular, for every private bit $\gamma_2$,
\begin{equation}
 F(\omega_{AB},\gamma_2)\le\frac{1+\sqrt{2+\sqrt3}}4,
 \qquad \frac12\norm{\omega_{AB}-\gamma_2}_1
 \ge\frac{3-\sqrt{2+\sqrt3}}4>0.
\end{equation}
The statements hold on every success branch of nonzero probability. They also hold for adaptive protocols making at most $N$ calls to each of two channels $\cM_{p_{4N}}$ directed toward Charlie, with initially separable ancillary systems.
\end{corollary}
\begin{proof}
Across the partition $AB:C_1C_2$, the joint state of $n\le N$ link pairs is $\xi^{\otimes n}\otimes(S\xi S)^{\otimes n}$ up to a relabeling of registers, where $S$ exchanges the two parties of one link. These reversed factors are locally unitarily equivalent to $\xi$. Indeed, let $U=I_2\otimes J$ on one party, so $U^2=-I_4$. The blocks in \eqref{eq:tau0} give $S\tau_0S=\tau_0$, and hence
\[
 S\sigma S=(U\otimes I)\tau_0(U^\dagger\otimes I)
 =(U\otimes U)\sigma(U^\dagger\otimes U^\dagger).
\]
Both Werner summands in \eqref{eq:xip2} are invariant under $U\otimes U$. Thus the same identity holds for $\xi$, and the joint input of $n$ link pairs is locally unitarily equivalent to $\xi^{\otimes2n}$. Two independent repetitions consume $2n$ link pairs, whose joint state is therefore locally unitarily equivalent to $\xi^{\otimes4n}$. Theorem~\ref{thm:horizonSM}, applied with horizon $4N$, makes this state one-copy entanglement undistillable for every $n\le N$. The $r=2$ instance of Theorem~\ref{thm:repeater} now gives \eqref{eq:finitehorizon-sharp-repeater} on each normalized nonzero branch. Measuring the privacy projector of $\gamma_2$ gives the fidelity and trace-distance bounds. The private-information argument in Proposition~\ref{prop:private} is also a one-way key-distillation protocol on each link. Finally, heralded Choi substitution converts any adaptive channel protocol into a nonzero separable branch on the same number of oriented Choi states, so the same argument applies to the channels.
\end{proof}

\section{A fixed PPT key state activates every NPT state}\label{sec:smcandidate}
The state $\Omega=\seed\otimes\tau_0$ on $\C^{32}\otimes\C^{32}$ is NPT and satisfies $\KD(\Omega)\ge k_0>1/50$. Nevertheless, it is not an NPT bound entangled state: it is one-copy entanglement undistillable but four-copy entanglement distillable. We prove this by explicit local filters and then show that the same fixed four-dimensional PPT key state $\tau_0$ activates every finite-dimensional NPT state. The argument uses only the explicit matrices of $\seed$ and $\tau_0$, and does not require an all-copy entanglement undistillability certificate for $\seed$. The underlying PPT activation and stochastic Schmidt-rank-increase mechanisms were developed in~\cite{VW02,Ishizaka04}; the helper and its positive key rate are from~\cite{HPHH08}.

\subsection{Exact Schmidt number and one-copy entanglement undistillability}

\begin{lemma}[Block positivity under tensoring with a bounded-Schmidt-number state]\label{lem:SNtensor}
If $X$ on $A_1B_1$ is $rs$-block positive and $Y\ge0$ on $A_2B_2$ has Schmidt number at most $s$, then $X\otimes Y$ is $r$-block positive across $A_1A_2\colon B_1B_2$.
\end{lemma}
\begin{proof}
Write $Y=\sum_m\ketbra{t_m}{t_m}$ with $\SR(t_m)\le s$. For $v=\sum_{k=1}^ra_k\otimes b_k$, contraction of the helper systems against $\bra{t_m}$ gives a vector $v_m$ that is a sum of at most $rs$ product vectors. Hence $\bra vX\otimes Y\ket v=\sum_m\bra{v_m}X\ket{v_m}\ge0$. This contraction principle is also used in~\cite[Sec.~IX]{PianiMora07}.
\end{proof}

\begin{proposition}[The Hadamard key state has Schmidt number two]\label{prop:SNtau}
The PPT key state in \eqref{eq:tau0} satisfies $\SN(\tau_0)=2$.
\end{proposition}
\begin{proof}
Use row-major vectorization $\vect(R)=\sum_{i,j}R_{ij}\ket i_A\ket j_B$, with local basis $i=2i_k+i_s$ as in \eqref{eq:tau0}. Let $E_{ij}=\ketbra ij$ on $\C^4$ and put $h=1-q_0=\sqrt2-1$. Define
\begin{align}
 R_0&=E_{00}+E_{22},&R_1&=E_{11}-E_{33},\notag\\
 R_2&=E_{01}+E_{32},&R_3&=E_{10}+E_{23},\notag\\
 R_a&=E_{02}+(E_{20}+E_{31})/\sqrt2,&
 R_b&=E_{13}+(E_{20}-E_{31})/\sqrt2.
 \label{eq:tau-matrices}
\end{align}
Expansion of \eqref{eq:tau0} gives the spectral decomposition
\begin{equation}\label{eq:tau-spectral}
 \tau_0=\frac{q_0}{8}\sum_{j=0}^3\ketbra{\vect(R_j)}{\vect(R_j)}
 +\frac h4\left[\ketbra{\vect(R_a)}{\vect(R_a)}+\ketbra{\vect(R_b)}{\vect(R_b)}\right].
\end{equation}
The six vectors are orthogonal and each has squared norm two. Put $t=2^{-1/4}$, $R_{a,\pm}=R_a\pm tR_0$ and $R_{b,\pm}=R_b\pm tR_1$. Each of these four matrices has rank two. For $R_{a,\pm}$, the block on rows and columns $0,2$ is $\bigl(\begin{smallmatrix}\pm t&1\\1/\sqrt2&\pm t\end{smallmatrix}\bigr)$, of rank one because $t^2=1/\sqrt2$, and its remaining entry $E_{31}/\sqrt2$ has disjoint row and column support. For $R_{b,\pm}$ the block on indices $1,3$ is $\bigl(\begin{smallmatrix}\pm t&1\\-1/\sqrt2&\mp t\end{smallmatrix}\bigr)$, again of rank one, with the disjoint entry $E_{20}/\sqrt2$.
Summing the two signs cancels the cross terms. Since $ht^2/4=q_0/8$,
\begin{equation}\label{eq:taudecomp}
\begin{split}
 \tau_0={}&\frac h8\sum_{\epsilon\in\{+,-\}}\left[
 \ketbra{\vect(R_{a,\epsilon})}{\vect(R_{a,\epsilon})}
 +\ketbra{\vect(R_{b,\epsilon})}{\vect(R_{b,\epsilon})}\right]\\
 &+\frac{q_0}{8}\left[\ketbra{\vect(R_2)}{\vect(R_2)}+
 \ketbra{\vect(R_3)}{\vect(R_3)}\right].
\end{split}
\end{equation}
Every vector in this decomposition has Schmidt rank two, proving $\SN(\tau_0)\le2$. Since $\KD(\tau_0)>0$~\cite{HPHH08}, the state is entangled and its Schmidt number is not one.
\end{proof}

\begin{theorem}[The product is one-copy entanglement undistillable]\label{thm:omega1}
If $\rho^{\PT}$ is $4$-block positive, then $\rho\otimes\tau_0$ is one-copy entanglement undistillable. In particular, $\Omega=\seed\otimes\tau_0$ is NPT and one-copy entanglement undistillable, has $\KD(\Omega)\ge k_0>1/50$, and every one-copy LOCC output obeys Theorem~\ref{thm:rank}. In fact, $\Omega^{\PT}$ is $3$-block positive.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:SNtensor} with $r=s=2$ and Proposition~\ref{prop:SNtau}. For the reference state, $\seed^{\PT}=(23I-24\Phi_8)/1448$ has minimum expectation $(23-3r)/1448$ on normalized vectors of Schmidt rank at most $r$, so it is $7$-block positive. Applying the same lemma with $r=3$, $s=2$ proves the stronger claim for $\Omega$. More generally, for an NPT Werner state $W_d(f)$, where $f<0$, $r$-block positivity of its partial transpose is equivalent to $r\le(d-f)/(1-df)$. Thus the one-copy conclusion also holds whenever this threshold is at least four, including the original interval $d\ge8$, $-1/181\le f<0$.
\end{proof}

\subsection{Tensor powers of the Hadamard key state}

The Schmidt number of the helper grows at every tensor power. This gives an exact formation cost and explains a limitation of extending the preceding one-copy test by a low-Schmidt-number decomposition.

Let \(\mathcal V\subset M_4(\C)\) be the coefficient-matrix space of \(\operatorname{ran}\tau_0\), in the vectorization of \eqref{eq:tau-matrices}. Since all six weights in \eqref{eq:tau-spectral} are positive,
\begin{equation}\label{eq:s7-helper-range}
\mathcal V=\left\{
\begin{pmatrix}
a&c&e&0\\
d&b&0&f\\
(e+f)/\sqrt2&0&a&d\\
0&(e-f)/\sqrt2&c&-b
\end{pmatrix}:a,b,c,d,e,f\in\C\right\}.
\end{equation}

\begin{lemma}\label{lem:s7-helper-minrank}
Let \(\mathcal T\) be a nonzero complex matrix space, possibly rectangular, in which every nonzero matrix has rank at least \(r\). Every nonzero element of \(\mathcal V\otimes\mathcal T\) has rank at least \(2r\).
\end{lemma}
\begin{proof}
First replace \(a,b,c,d,e,f\) in \eqref{eq:s7-helper-range} by matrices \(A,B,C,D,E,F\) of the same size. We show that the nonzero blocks of a nonzero matrix with this pattern cannot occupy a complete rectangle \(I\times J\) of block positions. Number the block rows and columns from zero.

Suppose that they form a rectangle. If \(A\ne0\), positions \(00,22\) force \(E\ne0\) at \(02\). The fixed zero at \(21\) excludes column \(1\), so \(E-F=0\); the nonzero block \(F\) at \(13\) then contradicts the zero at \(03\). If \(B\ne0\), positions \(11,33\) force \(F\ne0\). The zero at \(30\) excludes column \(0\), giving \(E+F=0\); the nonzero \(E\) at \(02\) contradicts the zero at \(12\). If \(C\ne0\), positions \(01,32\) force \(E\ne0\), and the zero at \(30\) gives \(E+F=0\); the resulting block \(F\) at \(13\) contradicts the zero at \(03\). If \(D\ne0\), positions \(10,23\) force \(F\ne0\), and the zero at \(21\) gives \(E-F=0\); the resulting block \(E\) at \(02\) contradicts the zero at \(12\).

Thus \(A=B=C=D=0\). If \(E\ne0\), then \(E+F\ne0\) at \(20\) would force a nonzero block at \(00\), so \(F=-E\ne0\). Positions \(02,13\) now contradict the zero at \(03\). If \(E=0\) and \(F\ne0\), positions \(13,20\) would force a nonzero block at \(10\). This proves the assertion about rectangles.

Now suppose \(0\ne M\in\mathcal V\otimes\mathcal T\) has rank \(s<2r\), and factor \(M=UV^\dagger\) with \(U,V\) having \(s\) columns. Partition their rows into the four block rows \(U_i,V_j\). Every nonzero block \(M_{ij}=U_iV_j^\dagger\) has rank at least \(r\). Consequently a nonzero block row gives \(\operatorname{rank}U_i\ge r\), and a nonzero block column gives \(\operatorname{rank}V_j\ge r\). If their intersection were zero, then
\[
\operatorname{ran}V_j^\dagger\subseteq\ker U_i,
\qquad
\operatorname{rank}U_i+\operatorname{rank}V_j\le s<2r,
\]
a contradiction. Hence all intersections of nonzero block rows and nonzero block columns are nonzero, contrary to the rectangle obstruction.
\end{proof}

\begin{theorem}[Exact Schmidt numbers of the helper tensor powers]\label{thm:s7-helper-tensor-sn}
For every \(n\ge1\),
\begin{equation}\label{eq:s7-helper-tensor-sn}
\min_{0\ne M\in\mathcal V^{\otimes n}}\operatorname{rank}M
=\SN(\tau_0^{\otimes n})=2^n.
\end{equation}
In the exact-cost notation of Corollary~\ref{cor:act-exact-cost},
\begin{equation}\label{eq:s7-helper-exact-cost}
E_{c,0}^{(1)}(\tau_0^{\otimes n})=n,
\qquad E_{c,0}^{\infty}(\tau_0)=1.
\end{equation}
\end{theorem}
\begin{proof}
Starting with the scalar matrix space, apply Lemma~\ref{lem:s7-helper-minrank} inductively. The lower bound \(2^n\) is attained by \(R_0^{\otimes n}\), since \(R_0=E_{00}+E_{22}\) has rank two. Every vector in a positive pure-state ensemble of \(\tau_0^{\otimes n}\) lies in its range: a vector orthogonal to the range has zero expectation in the state, so positivity forces its overlap with every ensemble vector to vanish. The coefficient-matrix space of that range is \(\mathcal V^{\otimes n}\), after grouping all of Alice's and all of Bob's factors. Thus the minimum-rank result gives \(\SN(\tau_0^{\otimes n})\ge2^n\). Tensoring the rank-two ensemble \eqref{eq:taudecomp} gives the reverse inequality. Finally the exact deterministic cost is \(\log_2\SN\), by the argument in Corollary~\ref{cor:act-exact-cost} and \cite{TH00,YueChitambar19}. These are zero-error costs; \eqref{eq:s7-helper-exact-cost} does not evaluate the ordinary asymptotic cost \(\EC(\tau_0)\).
\end{proof}

In particular, \(\SN(\tau_0^{\otimes2})=4\), which excludes a proposed strengthening of the one-copy argument based on a Schmidt-number-three ensemble for this helper square. To see the relevance, put \(H=I-24\Phi_8/23\). For a normalized vector of Schmidt rank at most \(r\), with coefficient matrix \(X\), \eqref{eq:FHPV} gives, for \(1\le r\le7\),
\begin{align}\label{eq:s7-helper-two-werner}
\bra vH^{\otimes2}\ket v
&=1-\frac3{23}\bigl(\norm{\tr_1X}_2^2+\norm{\tr_2X}_2^2\bigr)
+\frac9{529}|\tr X|^2 \nonumber\\
&\ge\left(1-\frac3{23}\right)\left(1-\frac{3r}{23}\right)>0.
\end{align}
Indeed the cited inequality bounds the sum of partial-trace terms by \(r+|\tr X|^2/r\); the remaining coefficient of \(|\tr X|^2\) is negative, and \(|\tr X|^2\le r\). A Schmidt-number-three decomposition of \(\tau_0^{\otimes2}\), together with \(r=6\), would therefore imply two-copy entanglement undistillability of \(\Omega\) by Lemma~\ref{lem:SNtensor}. Theorem~\ref{thm:s7-helper-tensor-sn} rules out that premise. It does not decide whether \(\Omega^{\otimes2}\) or \(\Omega^{\otimes3}\) is distillable.

\subsection{Explicit local filters for the fixed helper}
Throughout the following filtering calculation, $h=1-q_0=\sqrt2-1$, and $P_{ij}^{(d)}=\ketbra{i,j}{i,j}$ denotes a computational-basis projector on $\C^d\otimes\C^d$. All maps include their success probabilities. Appending a copy of $\tau_0$ is part of each map's realization; the resulting operation on the incoming pair alone need not be local.

\paragraph{The initial rank increase.}
\label{sec:tau-initial}
For $0<u\le1$, define the raw $3\times8$ matrices
\begin{gather}
 A_u=\begin{pmatrix}
 0&1&0&0&0&0&0&0\\
 0&0&0&\sqrt2&-1&0&1&0\\
 0&0&0&0&u/\sqrt2&0&u/\sqrt2&0
 \end{pmatrix},\notag\\[4pt]
 B_u=\begin{pmatrix}
 0&0&0&0&0&u&0&0\\
 -u/\sqrt2&0&u/\sqrt2&0&0&0&0&0\\
 1&0&1&0&0&0&0&1
 \end{pmatrix}.
 \label{eq:tau-initialmatrices}
\end{gather}
Columns have order $(\alpha,k)$: helper index $\alpha=0,1,2,3$ first, incoming Schmidt index $k=0,1$ second.
Their row Gram matrices are
\begin{equation}
 A_uA_u^{\dagger}=\operatorname{diag}(1,4,u^2),\qquad
 B_uB_u^{\dagger}=\operatorname{diag}(u^2,u^2,3).
 \label{eq:tau-initialnorms}
\end{equation}
Hence $A_u/2$ and $B_u/\sqrt3$ are physical local success operators.
Let $\mathcal I_u$ denote their successful map after appending one fresh copy of $\tau_0$.

\begin{lemma}[Exact initial output]
\label{lem:tau-initial}
The unnormalized output is
\begin{equation}
 \mathcal I_u(\Phi_2)
 =\frac{hu^2}{32}\Phi_3+\frac{hu^4}{192}P_{21}^{(3)}.
 \label{eq:tau-initialoutput}
\end{equation}
Its success probability and normalized state are
\begin{equation}
 p(u)=\frac{hu^2(6+u^2)}{192}>0,\qquad
 \omega_3(u)=\frac{6\Phi_3+u^2P_{21}^{(3)}}{6+u^2}.
 \label{eq:tau-initialsuccess}
\end{equation}
\end{lemma}
\begin{proof}
The matrix-vector identity for a product filter is
$(A\otimes B)\vect(R)=\vect(ARB^T)$.
Multiplying the displayed sparse matrices gives
\begin{align}
 A_u(R_j\otimes I_2)B_u^T&=0 &&(0\le j\le3),\notag\\
 A_u(R_a\otimes I_2)B_u^T&=uI_3,&
 A_u(R_b\otimes I_2)B_u^T&=-u^2E_{21}/\sqrt2.
 \label{eq:tau-initialidentities}
\end{align}
The factor from the normalized $\Phi_2$ is $1/\sqrt2$, and the two physical filter normalizations contribute $1/\sqrt{12}$. Substitution in~\eqref{eq:tau-spectral} gives~\eqref{eq:tau-initialoutput}, whose trace yields~\eqref{eq:tau-initialsuccess}.
\end{proof}

\paragraph{Exact increments above rank two.}
\label{sec:tau-increment}
For $r\ge3$, use local input order $(k,\alpha)$, with incoming Schmidt index first. This is the reverse of the order in~\eqref{eq:tau-initialmatrices}; the required local permutation is explicit. Define
\begin{align}
 C_r={}&\ket0(\bra{0,0}+\bra{1,2})
       +\ket1(\bra{0,1}+\bra{2,2})
       +\ket2\bra{1,3}+\ket3\bra{2,3}\notag\\
       &+\sum_{k=3}^{r-1}\ket{k+1}(\bra{k,0}+\bra{k,1}),\notag\\
 D_r={}&\ket0(\sqrt2\bra{0,2}-\bra{1,0})
       +\ket1(-\sqrt2\bra{0,3}+\bra{2,0})
       +\ket2\bra{1,1}+\ket3\bra{2,1}\notag\\
       &+\frac1{\sqrt2}\sum_{k=3}^{r-1}\ket{k+1}(\bra{k,2}-\bra{k,3}).
 \label{eq:tau-incrementmatrices}
\end{align}
Empty sums vanish. The rows have disjoint supports, with
$\norm{C_r}_\infty^2=2$ and $\norm{D_r}_\infty^2=3$.
Let $\cL_r$ append a fresh $\tau_0$ and apply $C_r/\sqrt2,D_r/\sqrt3$.

\begin{lemma}[Exact rank increment]
\label{lem:tau-increment}
For every $r\ge3$,
\begin{equation}
 \cL_r(\Phi_r)=\frac{h(r+1)}{24r}\Phi_{r+1}.
 \label{eq:tau-increment}
\end{equation}
\end{lemma}
\begin{proof}
The four even support matrices give
$C_r(I_r\otimes R_j)D_r^T=0$.
For the odd pair,
\begin{equation}
 C_r(I_r\otimes R_a)D_r^T=I_{r+1}/\sqrt2,
 \qquad
 C_r(I_r\otimes R_b)D_r^T=-I_{r+1}/\sqrt2.
 \label{eq:tau-incrementidentities}
\end{equation}
On the first four output coordinates the contributions are
$\sqrt2E_{00}+(-E_{00}+E_{11}+E_{22}+E_{33})/\sqrt2$
and
$-\sqrt2E_{11}+(-E_{00}+E_{11}-E_{22}-E_{33})/\sqrt2$.
Every additional index $k$ contributes its own diagonal entry $\pm1/\sqrt2$.
The normalized input and physical filters contribute $1/\sqrt{6r}$.
Each odd support vector has weight $h/4$ in~\eqref{eq:tau-spectral}. Their sum is
$h\ketbra{\vect(I_{r+1})}{\vect(I_{r+1})}/(24r)$, proving the formula.
\end{proof}
In particular, successive exact increments from dimension three to $r$ have ideal success probability
\begin{equation}
 s_{3,r}=\frac r3\left(\frac h{24}\right)^{r-3}.
 \label{eq:tau-incrementsuccess}
\end{equation}

\subsection{An exact four-copy distillation certificate}
\begin{theorem}[Four-copy distillability]\label{thm:omega4}
The state $\Omega=\seed\otimes\tau_0$ is four-copy entanglement distillable. Hence $\ED(\Omega)>0$. The construction uses one copy of $\seed$ and four copies of $\tau_0$.
\end{theorem}

\label{sec:tau-four}
Combine one initial filter and one exact increment into the two-helper map
$\cD_u=\cL_3\circ\mathcal I_u$.
Direct multiplication in the same six-vector decomposition gives
\begin{equation}
 \cL_3(P_{21}^{(3)})
 =\frac h{24}(P_{10}^{(4)}+P_{32}^{(4)}).
 \label{eq:tau-incrementnoise}
\end{equation}
Together with Lemmas~\ref{lem:tau-initial} and~\ref{lem:tau-increment}, this proves
\begin{equation}
 \cD_u(\Phi_2)=c_u\left[
 \Phi_4+\frac{u^2}{8}(P_{10}^{(4)}+P_{32}^{(4)})\right],
 \qquad c_u=\frac{h^2u^2}{576}>0.
 \label{eq:tau-doubling}
\end{equation}
One additional noise identity is needed:
\begin{equation}
 \tr\cD_v(P_{10}^{(2)})=\frac{h(v^2+2)}{576}.
 \label{eq:tau-noisetrace}
\end{equation}
It can be checked without forming a large tensor power. First,
\begin{equation}
 \mathcal I_v(P_{10}^{(2)})=\frac{q_0}{96}\left[
 v^2P_{01}^{(3)}+2P_{02}^{(3)}+2v^2P_{11}^{(3)}+4P_{12}^{(3)}\right].
 \label{eq:tau-initialnoise}
\end{equation}
Applying the sparse matrices~\eqref{eq:tau-incrementmatrices} at $r=3$ and taking the trace gives~\eqref{eq:tau-noisetrace}.

Identify each four-dimensional output as a spectator qubit and an active qubit by $i=2i_s+i_a$. Under local regrouping,
\begin{equation}
 \Phi_4=\Phi_2^{(s)}\otimes\Phi_2^{(a)},\qquad
 P_{10}^{(4)}+P_{32}^{(4)}
 =(P_{00}^{(s)}+P_{11}^{(s)})\otimes P_{10}^{(a)}.
 \label{eq:tau-regroup}
\end{equation}
Apply $\cD_u$, followed by $\id_s\otimes\cD_v$. Four fresh helpers are consumed. The unnormalized output is exactly
\begin{align}
 O={}&c_uc_v\left[\Phi_8+
 \frac{v^2}{8}\Phi_2^{(s)}\otimes
 (P_{10}^{(4)}+P_{32}^{(4)})\right]\notag\\
 &+\frac{c_uu^2}{8}(P_{00}^{(s)}+P_{11}^{(s)})
 \otimes\cD_v(P_{10}^{(2)}).
 \label{eq:tau-O}
\end{align}
All terms after $c_uc_v\Phi_8$ are positive. Their traces, including the success probabilities, give
\begin{equation}
 f_8:=\frac{\tr(\Phi_8O)}{\tr O}
 \ge\left[1+\frac{v^2}{4}
 +\frac{u^2(v^2+2)}{4hv^2}\right]^{-1}.
 \label{eq:tau-F8}
\end{equation}
This is an estimate on the conditioned state obtained by propagating unnormalized noise; it does not omit error amplification from postselection.

Take the finite dyadic parameters
\begin{equation}
 u=\frac1{32},\qquad v=\frac14.
 \label{eq:tau-parameters}
\end{equation}
Since $h=\sqrt2-1>2/5$,
\begin{equation}
 \frac{v^2}{4}+\frac{u^2(v^2+2)}{4hv^2}
 =\frac1{64}+\frac{33}{4096h}
 <\frac{293}{8192}.
 \label{eq:tau-rationalnoise}
\end{equation}
Therefore
\begin{equation}
 f_8>\frac{8192}{8485}>\frac{23}{24},
 \qquad24\cdot8192-23\cdot8485=1453>0.
 \label{eq:tau-certificate}
\end{equation}
Also $\tr O\ge c_uc_v>0$. 

\begin{proof}[Proof of Theorem~\ref{thm:omega4}]
The composition of the four local filtering stages in Sec.~\ref{sec:tau-four}, including the spectator permutations, is a single product filter $A_0\otimes B_0$ on $\tau_0^{\otimes4}\otimes\Phi_2$.
Take $Y=\tau_0^{\otimes4}$ and
\begin{equation}
 H=\seed^{\PT}=\frac{23I_{64}-24\Phi_8}{1448}.
 \label{eq:tau-H}
\end{equation}
The identity $Y^T=Y$ permits Lemma~\ref{lem:act-filter-witness} to be applied to the output already constructed. Equations~\eqref{eq:tau-certificate} and~\eqref{eq:act-duality} imply
\begin{equation}
 \langle v|\seed^{\PT}\otimes\tau_0^{\otimes4}|v\rangle
 =\frac{2\tr O}{1448}(23-24f_8)<0.
 \label{eq:tau-negative}
\end{equation}
Since $\tau_0^{\PT}=\tau_0$, this is a Schmidt-rank-two negative witness for $(\seed\otimes\tau_0^{\otimes4})^{\PT}$.
The standard entanglement-distillability criterion~\cite{HHH98} gives an NPT two-qubit output with nonzero probability.

There is no initially supplied Bell pair in this distillation protocol. Explicitly, define actual local filters by
$C_A^{\dagger}\ket i=a_i$ and $C_B^T\ket i=b_i$, as in Lemma~\ref{lem:act-filter-witness}.
Their two-qubit output $\zeta$ satisfies
\begin{equation}
 \langle\phi_2|\zeta^{\PT}|\phi_2\rangle
 =\tfrac12\langle v|\seed^{\PT}\otimes\tau_0^{\otimes4}|v\rangle<0
 \label{eq:tau-actualfilter}
\end{equation}
before positive rescaling. Both $A_0,B_0$ are contractions with eight-dimensional outputs, so their squared Frobenius norms are at most eight. Reshaping preserves these norms; hence $C_A/\sqrt8,C_B/\sqrt8$ are guaranteed contractions. This multiplies the expectation by $1/64$ and preserves its sign.

Starting with four copies of $\Omega$, locally discard three Werner factors and use~\eqref{eq:tau-actualfilter}. Alternatively, append $\ket0_A\ket1_B$ on each unused Werner factor to the vector $v$. The resulting vector $V$ has Schmidt rank at most two and obeys
\begin{equation}
 \langle V|(\Omega^{\PT})^{\otimes4}|V\rangle
 =\left(\frac{23}{1448}\right)^3
 \frac{2\tr O}{1448}(23-24f_8)<0.
 \label{eq:tau-fourwitness}
\end{equation}
Repeating this fixed successful block yields a positive fraction of identical entangled two-qubit states. Their positive distillable entanglement~\cite{HHH97} implies $\ED(\Omega)>0$.
The normalized Choi matrix of
$\cP_8(X)=(23\tr(X)I_8-3X)/181$ is $\seed^{\PT}$.
If $\cN_\tau$ is the channel with Choi state $\tau_0$, then~\eqref{eq:tau-fourwitness} is precisely a violation of two-block positivity of the fourth tensor-power Choi matrix. This proves~\eqref{eq:OPSM}.

The one-copy assertion is Theorem~\ref{thm:omega1}.
\end{proof}

\subsection{Universal activation with the same fixed key state}
\label{sec:tau-universal}
\begin{theorem}[A fixed positive-key PPT helper characterizes NPT]\label{thm:tau-universal}
For every finite-dimensional bipartite state $\rho$,
\begin{equation}\label{eq:tau-universal}
 \rho\text{ is NPT}\quad\Longleftrightarrow\quad\ED(\rho\otimes\tau_0)>0.
\end{equation}
If $\rho^{\PT}$ has a negative-expectation vector of Schmidt rank $r\ge3$, one copy of $\rho$ and at most
\begin{equation}\label{eq:tau-helper-count}
 \min\{r-2,\ 2\lceil\log_2r\rceil-2\}
\end{equation}
copies of $\tau_0$ suffice to produce an NPT two-qubit state with nonzero probability. A rank-two negative vector requires no helper. The displayed helper bound is sufficient; its optimality is not asserted.
\end{theorem}
We first establish the linear bound and then the logarithmic bound.

\paragraph{The linear bound.}
Let $\psi$ be a normalized vector of Schmidt rank $r\ge3$ such that
\begin{equation}
 \langle\psi|\rho^{\PT}|\psi\rangle=-\nu<0,
 \qquad M=\norm{\rho^{\PT}}_\infty.
 \label{eq:tau-negvector}
\end{equation}
Write its Schmidt coefficients as $\sqrt{\lambda_i}$, with
$\lambda_{\max}=\max_i\lambda_i$.
Local contractions map $\Phi_r$ to
$\ket\psi\bra\psi/(r\lambda_{\max})$.
Apply this after the $r-3$ exact increments in~\eqref{eq:tau-incrementsuccess}.
The resulting trace-nonincreasing map $\cF$ sends $\Phi_3$ to
$s_{3,r}\ket\psi\bra\psi/(r\lambda_{\max})$.
On the normalized initial output~\eqref{eq:tau-initialsuccess}, its unnormalized output has the form
\begin{equation}
 \omega(u)=\frac{6s_{3,r}\ket\psi\bra\psi/(r\lambda_{\max})+u^2E}{6+u^2},
 \qquad E\ge0,\quad\tr E\le1.
 \label{eq:tau-universalerror}
\end{equation}
The initial success probability, a positive scalar, is suppressed in this equation only; it cannot change the following sign.
Thus $\tr(\rho^{\PT}\omega(u))<0$ whenever
\begin{equation}
 0<u\le1,\qquad
 u^2<\frac{2(h/24)^{r-3}\nu}{\lambda_{\max}M}.
 \label{eq:tau-explicituniversalparameter}
\end{equation}
Every quantity on the right is strictly positive. Fixing any such finite $u$, Lemma~\ref{lem:act-filter-witness} gives one-copy entanglement distillability of
$\rho\otimes\tau_0^{\otimes(r-2)}$.

\paragraph{The logarithmic bound.}
Set
\begin{equation}
 c=\frac{h^2}{576},\qquad b=\frac h{192}.
 \label{eq:tau-bc}
\end{equation}
Equations~\eqref{eq:tau-initialoutput}--\eqref{eq:tau-doubling} imply the conservative decomposition
\begin{equation}
 \cD_u(\Phi_2)=cu^2\Phi_4+bu^4N,
 \qquad N\ge0,\quad\tr N\le1.
 \label{eq:tau-coarsedouble}
\end{equation}
One application on a qubit factor doubles the Schmidt rank of an ideal maximally entangled state; all other qubit factors are spectators.
For $\ell$ such doublings, consuming $2\ell$ helpers, choose
\begin{equation}
 u_j=\varepsilon^{\,2^{\ell-j}},\qquad
 0<\varepsilon\le1,\quad 1\le j\le\ell.
 \label{eq:tau-nestedparameters}
\end{equation}
Complete positivity and trace nonincrease give a final unnormalized state
\begin{equation}
 O_\ell=S_\ell\Phi_{2^{\ell+1}}+E_\ell,
 \quad S_\ell=c^\ell\prod_{j=1}^\ell u_j^2>0,
 \quad E_\ell\ge0,
 \label{eq:tau-doublingchain}
\end{equation}
with
\begin{equation}
 \frac{\tr E_\ell}{S_\ell}
 \le b\sum_{j=1}^{\ell}
 \frac{u_j^2}{c^{\ell-j+1}\prod_{k=j+1}^{\ell}u_k^2}
 =b\varepsilon^2\sum_{j=1}^{\ell}c^{-j}
 =\frac{b\varepsilon^2(c^{-\ell}-1)}{1-c}.
 \label{eq:tau-logerror}
\end{equation}
For completeness, the term indexed by $j$ is the noise introduced at that stage. Later trace-nonincreasing maps can only decrease its trace. Dividing its bound by the final ideal weight yields the first sum. The exponent choice~\eqref{eq:tau-nestedparameters} makes every remaining ratio of $u$-powers equal to $\varepsilon^2$.

Take $D=2^{\lceil\log_2r\rceil}$ and
$\ell=\lceil\log_2r\rceil-1$. Local contractions map $\Phi_D$ to
$\ket\psi\bra\psi/D$: use the Schmidt coefficients of $\psi$ on its $r$ occupied basis vectors and annihilate the others.
The transformed noise has trace at most $\tr E_\ell$. Therefore the negative expectation in~\eqref{eq:tau-negvector} is preserved by choosing
\begin{equation}
 \frac{b\varepsilon^2(c^{-\ell}-1)}{1-c}
 <\frac{\nu}{DM}.
 \label{eq:tau-epsilonchoice}
\end{equation}
This is an explicit strictly positive upper bound on a finite parameter.
Lemma~\ref{lem:act-filter-witness} now proves one-copy entanglement distillability of
$\rho\otimes\tau_0^{\otimes2\ell}$.

\begin{proof}[Completion of Theorem~\ref{thm:tau-universal}]
If a negative vector has rank two, $\rho$ is already one-copy entanglement distillable. Otherwise the two constructions prove~\eqref{eq:tau-helper-count}.
For $r\ge3$, given $m$ copies of $\rho\otimes\tau_0$, discard $m-1$ copies of $\rho$ and use the successful filter on the remaining $\rho$ and all $m$ helpers. Repetition of the fixed block gives $\ED(\rho\otimes\tau_0)>0$. For $r=2$, simply discard the helper and distill $\rho$.
Conversely, if $\rho$ is PPT, then $\rho\otimes\tau_0$ and all its tensor powers are PPT. LOCC preserves this property, so their distillable entanglement is zero~\cite{HHH98}.
\end{proof}

\paragraph{Uniformity over the eight-dimensional Werner family.}
For
\begin{equation}
 \rho_\beta=\frac{I-\beta F_8}{8(8-\beta)},
 \qquad \frac18<\beta\le1,
 \label{eq:tau-wernerfamily}
\end{equation}
the partial transpose is proportional to $I-8\beta\Phi_8$.
Hence the activation threshold is $f_8>1/(8\beta)$.
Set $u=v^2/2$ and $0<v\le1/2$ in~\eqref{eq:tau-F8}. Since $h>2/5$,
\begin{equation}
 \frac{v^2}{4}+\frac{u^2(v^2+2)}{4hv^2}
 <\frac{77}{128}v^2.
 \label{eq:tau-familyerror}
\end{equation}
Any finite dyadic $v$ satisfying $(77/128)v^2<8\beta-1$ therefore proves one-copy entanglement distillability of $\rho_\beta\otimes\tau_0^{\otimes4}$.
The helper-copy count stays four throughout this NPT family, although the success probability may tend to zero at the PPT boundary. This statement does not assume that every member is bound entangled.

\subsection{A fixed antidegradable PPT helper channel}
The state result has a channel form with fixed input and output dimensions. Let $\cN_\tau$ have Choi state $\tau_0$, and let $\cE_{1/2,4}$ be the four-dimensional half-erasure channel, with an orthogonal output flag $\ket e$. Define
\begin{equation}\label{eq:tau-helper-channel}
 \cH=\cE_{1/2,4}\circ\cN_\tau,\qquad
 J_\cH=\frac12\tau_0+\frac12\frac{I_4}{4}\otimes\ketbra ee.
\end{equation}
Here the two terms occupy orthogonal output subspaces. The channel $\cH\colon\cB(\C^4)\to\cB(\C^5)$ is PPT and antidegradable, and therefore $Q(\cH)=P(\cH)=\Qtw(\cH)=0$.

\begin{corollary}[Fixed helper for all NPT channels]\label{cor:tau-helper-channel}
For every finite-dimensional channel $\cN$,
\begin{equation}\label{eq:tau-channel-universal}
 J_\cN\text{ is NPT}\quad\Longleftrightarrow\quad
 \Qtw(\cN\otimes\cH)>0.
\end{equation}
If $\cN$ is antidegradable, then $Q(\cN\otimes\cH)=P(\cN\otimes\cH)=0$ as well.
\end{corollary}
\begin{proof}
The displayed Choi state is PPT. A symmetric broadcast extension of $\cH$ sends $\cN_\tau(X)$ to one of two receivers, chosen uniformly, and sends $\ketbra ee\tr X$ to the other. Both marginals equal $\cH$; hence $\cH$ is antidegradable~\cite{ML09}. If $J_\cN$ is NPT, channel uses prepare independent copies of $J_\cN\otimes J_\cH$. Bob's nonerasure flags reveal copies of $\tau_0$ with probability $1/2$. A finite block in which the required flags all succeed has positive probability and supplies the inputs of Theorem~\ref{thm:tau-universal}; unused copies of $J_\cN$ may be discarded. Repeating that block gives a positive distillable-entanglement rate and therefore a positive two-way quantum capacity. If $J_\cN$ is PPT, both factors are PPT channels, and every adaptive LOCC-assisted output is PPT. Finally, tensor products of antidegradable channels are antidegradable.
\end{proof}

\subsection{Positive maps: tensor-stable two-positivity and the positive-key problem}

The Choi correspondence identifies $r$-positivity of a linear map with $r$-block positivity of its Choi matrix, so every statement above about Schmidt-rank-two vectors is a statement about $2$-positivity of maps. The product example gives a concrete failure of tensor stability despite one-copy positivity.

\begin{proposition}[A tensor-stable two-positive, Schwarz, completely copositive map]\label{prop:schwarz}
Let $\cP_8=T\circ\cN_\ast$, i.e.\ $\cP_8(X)=(23\tr(X)I_8-3X)/181$. Then $\cP_8$ is unital, trace preserving and completely copositive; it is $7$-positive but not $8$-positive; every tensor power $\cP_8^{\otimes n}$ is $2$-positive and therefore satisfies the Kadison--Schwarz inequality $\cP_8^{\otimes n}(X^\dagger X)\ge\cP_8^{\otimes n}(X)^\dagger\cP_8^{\otimes n}(X)$; and
\begin{equation}
\norm{\cP_8^{\otimes n}}_{\infty\to\infty}=1,\qquad\norm{\cP_8^{\otimes n}}_\diamond=\Bigl(1+\frac1{724}\Bigr)^n .
\end{equation}
\end{proposition}
\begin{proof}
The normalised Choi matrix of $\cP_8$ is $\seed^{\PT}=(23I-24\Phi_8)/1448$. A unit vector of Schmidt rank at most $k$ has $\abs{\braket{\phi_8}v}^2\le k/8$, with equality attainable, so the minimal expectation is $(23-3k)/1448$: positive for $k\le7$, negative for $k=8$. $T\circ\cP_8=\cN_\ast$ is CP. All-copy undistillability of $\seed$~\cite{Faisal26} is exactly $2$-block positivity of $(\seed^{\PT})^{\otimes n}$, i.e.\ $2$-positivity of $\cP_8^{\otimes n}$; a $2$-positive unital map is Schwarz by Choi's theorem~\cite{Choi74} (apply $2$-positivity to $\bigl(\begin{smallmatrix}X^\dagger X&X^\dagger\\X&I\end{smallmatrix}\bigr)\ge0$ and take the Schur complement). Positive unital maps have $\infty\to\infty$ norm one. With $t=1/1448$ and the channel $\cE(X)=(8\tr(X)I-X)/63$ (Choi state $(I-\Phi_8)/63$), $\cP_8=(1+t)\cE-t\,\id$, so $\norm{\cP_8^{\otimes n}}_\diamond\le(1+2t)^n$, and the maximally entangled input gives $\norm{(\seed^{\PT})^{\otimes n}}_1=(1+2t)^n$.
\end{proof}

Since $\cP_8$ is completely copositive, it is not a nontrivial tensor-stable positive map in the sense of M\"uller-Hermes, Reeb and Wolf~\cite{MRW16}, who showed that a tensor-stable positive map that is neither CP nor co-CP would yield NPT bound entanglement and a counterexample to the PPT-squared conjecture. Both of these consequences are now known to hold (Faisal~\cite{Faisal26}; OpenAI~\cite{OpenAI26}, Sec.~\ref{sec:smppt2}) without producing such a map, and whether the converse implication holds remains open.

\begin{lemma}[Tensoring with a bounded-Schmidt-number CP map]\label{lem:maptensor}
If $\Phi$ is $rs$-positive and $\Psi$ is CP with a Choi matrix of Schmidt number at most $s$, then $\Phi\otimes\Psi$ is $r$-positive.
\end{lemma}
\begin{proof}
This is Lemma~\ref{lem:SNtensor} read through the Choi correspondence.
\end{proof}

\begin{theorem}[Failure of the proposed tensor-stability condition]\label{thm:OP}
Let $\cN_\tau$ be the PPT channel with normalized Choi state $\tau_0$. The identity
\begin{equation}\label{eq:OPSM}
 \ED(\seed\otimes\tau_0)=0\iff
 (\cP_8\otimes\cN_\tau)^{\otimes n}\text{ is $2$-positive for every }n\ge1
\end{equation}
is valid, but both sides are false: $\cP_8\otimes\cN_\tau$ is $3$-positive, whereas $(\cP_8\otimes\cN_\tau)^{\otimes4}$ is not $2$-positive.
\end{theorem}
\begin{proof}
The normalized Choi matrix of the $n$th tensor power is $(\seed^{\PT}\otimes\tau_0)^{\otimes n}$, up to regrouping, because $\tau_0^{\PT}=\tau_0$. The entanglement-distillability criterion \eqref{eq:distcrit} proves the equivalence. Theorem~\ref{thm:omega1} proves the $n=1$ assertion, and the negative Schmidt-rank-two witness in \eqref{eq:tau-fourwitness} proves the fourth-copy failure.
\end{proof}

Thus the concrete product cannot settle the general existence question $\ED=0<\KD$ for NPT states. Theorem~\ref{thm:tau-universal} rules out every product $\rho_{\mathrm{NPT}}\otimes\tau_0$ for that purpose, independently of whether the NPT factor is distillable. The exact minimum number of copies needed to distill $\Omega$ lies between two and four; the two-copy and three-copy cases are not determined by these proofs. Proposition~\ref{prop:SNtau} also shows why PPT and Schmidt number two alone cannot imply zero distillable key. This completes the activation analysis of Theorem~\ref{thm:omega4}.

\section{A fixed two-qutrit resource for all NPT states}\label{sec:qutritactivation}\label{sec:qutrit-universal}

The helper can be chosen on $\C^3\otimes\C^3$, independently of the input dimension. This strengthens the fixed-resource statement of Sec.~\ref{sec:smcandidate}; the four-dimensional helper there retains the advantage of an explicit logarithmic bound on its copy count. The qutrit family and the original entanglement-pumping protocol are due to Horodecki, Horodecki, and Horodecki~\cite{HHH99Activation}. General PPT-assisted activation and its witness formulation were established in~\cite{EVWW01,KLC02,VW02}, and stochastic increases of pure-state Schmidt rank in~\cite{Ishizaka04}. The construction below uses copies of one specified two-qutrit state for every finite input dimension. In Ref.~\cite{VW02}, the displayed universal activators are instead chosen in spaces whose dimensions depend on the input dimension.

Put $\Xi_d=d\Phi_d=\ketbra{u_d}{u_d}$, where $\ket{u_d}=\sum_{i=0}^{d-1}\ket{ii}$. For qutrit indices modulo three, define
\begin{equation}\label{eq:qa-sectors}
 D_3=\sum_i\ketbra{ii}{ii},\quad
 C_+=\sum_i\ketbra{i,i+1}{i,i+1},\quad
 C_-=\sum_i\ketbra{i+1,i}{i+1,i},\quad
 E_3=\sum_{i\ne j}\ketbra{ij}{ji}.
\end{equation}
The Horodecki family is
\begin{equation}\label{eq:qa-family}
 \zeta_a=\frac27\Phi_3+\frac a{21}C_++\frac{5-a}{21}C_-.
\end{equation}
For $3<a\le4$ these states are PPT and entangled. We use
\begin{equation}\label{eq:qa-helper}
 \zeta_\star=\zeta_4=\frac{2\Xi_3+4C_++C_-}{21},\qquad
 T_\star=\zeta_\star^{\PT}=\frac{2D_3+2E_3+4C_++C_-}{21}.
\end{equation}
Pauwels, Gisin, and Renner proved $\KD(\zeta_a)>0$ for $3<a\le5$, including security against a purifying quantum eavesdropper~\cite[Corollary~3 and Appendix~I.7]{PGR26}. This positive-key statement is an input from the literature. Positive-key two-qutrit PPT states were already constructed by Ozols, Smith, and Smolin~\cite{OSS14}; the novelty here is the activation property of the fixed helpers in Eq.~\eqref{eq:qa-helper}.

\begin{theorem}[Fixed two-qutrit activation]\label{thm:qa-universal}
For $\eta=\zeta_\star$ and for $\eta=T_\star$, every finite-dimensional NPT state $\rho$ admits a finite integer $n\ge1$ such that $\rho\otimes\eta^{\otimes n}$ is one-copy entanglement distillable. Consequently
\begin{equation}\label{eq:qa-iff}
 \ED(\rho\otimes\eta)>0\quad\Longleftrightarrow\quad \rho^{\PT}\not\ge0.
\end{equation}
Both helpers have positive distillable key. The required number of helper copies and the success probability may depend on $\rho$.
\end{theorem}

\subsection{Local filtering and the partial-transpose orientation}

The local contraction $L_{d,m}=\sum_i\ket i\bra i^{\otimes(m+1)}$, applied by both parties, maps $X\otimes Y^{\otimes m}$ to the entrywise product $X\circ Y^{\circ m}$. Its rows are orthonormal. If an LOCC success map has product Kraus leaves $A_j\otimes B_j$, then conjugating every Bob instrument gives another physical LOCC success map,
\begin{equation}\label{eq:qa-conjugation}
 [\Lambda(X^{\PT})]^{\PT}
 =\sum_j(A_j\otimes\overline B_j)X(A_j\otimes\overline B_j)^\dagger.
\end{equation}
This identity transfers a known protocol between the two orientations of a PPT resource without implementing partial transpose as a physical operation.

Define $R_r=\Xi_3+rC_++r^{-1}C_-$ for $r\ge1$. Equality filtering on $k$ copies of $\zeta_\star$ produces the unnormalized operator $(2/21)^kR_{2^k}$. On two copies of $R_r$ use the local contractions $A_r=A_r^{(0)}/\sqrt{2r}$ and $B_r=B_r^{(0)}/\sqrt{2r}$, where
\begin{align}\label{eq:qa-filters}
 A_r^{(0)}={}&\ket0(\bra{00}+\bra{21})
 +\sqrt r\ket1(\bra{10}+\bra{22})+\sqrt r\ket2\bra{01},\nonumber\\
 B_r^{(0)}={}&\ket0(\bra{02}+\bra{11})
 +\sqrt r\ket1\bra{01}+\sqrt r\ket2(\bra{10}+\bra{22}).
\end{align}
Their unscaled row Gram matrices are $\diag(2,2r,r)$ and $\diag(2,r,2r)$, respectively, which proves the contraction property. Average the output over $U\otimes U$, where the three diagonal entries of $U$ are independent cube roots of unity, and over simultaneous cyclic permutations. This finite LOCC average, denoted by $\mathcal T$, gives
\begin{equation}\label{eq:qa-filteridentity}
 \mathcal T[(A_r\otimes B_r)R_r^{\otimes2}(A_r\otimes B_r)^\dagger]
 =\frac12 W_r,
 \qquad W_r=\alpha_rD_3+\frac53C_++\gamma_rC_-+E_3,
\end{equation}
where
\begin{equation}\label{eq:qa-coefficients}
 \alpha_r=1+\frac1{3r^3},\qquad
 \gamma_r=\frac56+\frac2{3r^3},\qquad
 Z_r:=\tr W_r=\frac{21}{2}+\frac3{r^3}.
\end{equation}
Here is an entry calculation verifying the full identity. Replace the two appearances of $\sqrt r$ associated with the two-term rows by $b$, and those associated with the one-term rows by $c$. Before normalization, the four coefficients after averaging are
\begin{equation}\label{eq:qa-coefficientcheck}
 \left(
 \frac{2(2b^2c^2r+r^3+1)}{3r},\quad
 \frac{2(3b^4+2c^2r)}3,\quad
 \frac{4b^2r^3+4b^2+c^4r^2}{3r^2},\quad
 \frac{2bc(bc+2r)}3
 \right).
\end{equation}
These correspond to $D_3,C_+,C_-,E_3$. The phase average removes all other entries. Substitution of $b=c=\sqrt r$ gives $2r^2(\alpha_r,5/3,\gamma_r,1)$, while the two local normalizations divide the density operator by $4r^2$.

It follows that $2k$ copies of $\zeta_\star$ produce $W_r/Z_r$, with $r=2^k$, with success probability
\begin{equation}\label{eq:qa-genprob}
 p_k=\left(\frac2{21}\right)^{2k}\frac{Z_r}{2}>0.
\end{equation}
By Eq.~\eqref{eq:qa-conjugation}, $2k$ copies of $T_\star$ produce
\begin{equation}\label{eq:qa-H}
 \widehat H_r=H_r/Z_r,\qquad
 H_r=W_r^{\PT}=\Xi_3+(\alpha_r-1)D_3+\frac53C_++\gamma_r C_-.
\end{equation}
The approximation to a familiar PPT key state is exact:
\begin{equation}\label{eq:qa-mixture}
 \widehat H_r=(1-e_r)\zeta_{10/3}+e_r\nu,
 \qquad e_r=\frac2{7r^3+2},\qquad \nu=\frac{D_3+2C_-}{9}.
\end{equation}
Thus $\norm{\widehat H_r-\zeta_{10/3}}_1\le2e_r\to0$, with a strictly positive probability at every finite $k$.

\subsection{Amplification from one auxiliary Bell pair}

We next construct, using copies of $T_\star$, a successful approximate conversion from $\Phi_{d-1}$ to $\Phi_d$ for every $d\ge3$. Let
\begin{equation}\label{eq:qa-cycle}
 S_d=\sum_i\ket i\bra{i+1},\qquad
 C_d=\sum_i\ketbra{i,i+1}{i,i+1},\qquad
 \omega_d=\frac{\Xi_d+C_d}{2d},
\end{equation}
with indices modulo $d$. The coefficient matrix $I_d-S_d$ has rank $d-1$ and squared Hilbert--Schmidt norm $2d$. Its normalized vectorization can therefore be prepared from $\Phi_{d-1}$ by local filtering~\cite{Nielsen99}. An explicit choice is as follows: let $U_d$ contain the first $d-1$ columns of $I_d-S_d$, and let $V_d=[I_{d-1}\mid-\mathbf1]$. Then $U_dV_d=I_d-S_d$, $\norm{U_d}_\infty\le2$, and $\norm{V_d}_\infty=\sqrt d$. The filters $U_d/2$ and $V_d^T/\sqrt d$ prepare that vector with probability $1/[2(d-1)]$. Averaging over independent diagonal cube-root phases in $U\otimes\overline U$ produces $\omega_d$.

To encode the directed cycle into qutrit strings, define $x_i\in\{0,1,2\}^d$ by
\begin{equation}\label{eq:qa-code}
 x_i(c)=\begin{cases}
 2,&c=i-1\pmod d,\\
 1,&c=i-2\pmod d,\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
The words are distinct. From $x_i$ to $x_{i+1}$ exactly three coordinates change, each by $-1$ modulo three; this also holds for $d=3$. Apply $P_d=\sum_i\ket i\bra{x_i}$ on both sides of $H_r^{\otimes d}$, obtaining $G_{d,r}$. If $h(x_i,x_j)$ denotes Hamming distance, the entries needed below are
\begin{equation}\label{eq:qa-codeentries}
 \bra{ii}G_{d,r}\ket{jj}=\alpha_r^{d-h(x_i,x_j)},\qquad
 \bra{i,i+1}G_{d,r}\ket{i,i+1}=\alpha_r^{d-3}\gamma_r^3.
\end{equation}
Both identities follow by multiplying the corresponding entries of $H_r$ coordinate by coordinate. All other entries are removed by equality filtering with $\omega_d$.

Equality filtering $\omega_d$ with $m$ independently generated copies of $G_{d,r}/\tr G_{d,r}$ gives
\begin{equation}\label{eq:qa-amplified}
 X_{d,m,r}=
 \frac{\displaystyle\sum_{i,j}\alpha_r^{-m h(x_i,x_j)}\ketbra{ii}{jj}
       +(\gamma_r/\alpha_r)^{3m}C_d}
 {d[1+(\gamma_r/\alpha_r)^{3m}]}.
\end{equation}
Its maximally entangled overlap obeys
\begin{equation}\label{eq:qa-fidelity}
 \tr(\Phi_dX_{d,m,r})\ge
 \frac{\alpha_r^{-md}}{1+(\gamma_r/\alpha_r)^{3m}}.
\end{equation}
For $r\ge2$, $(\gamma_r/\alpha_r)=(5r^3+4)/(6r^3+2)\le22/25$. Given $0<\epsilon<1$, choose a finite $m$ with $(22/25)^{3m}\le\epsilon/4$, and then choose $r=2^k$ so that $r^3\ge4md/(3\epsilon)$. The inequality $(1+x)^{-N}\ge1-Nx$ yields $\alpha_r^{-md}\ge1-\epsilon/4$, so the overlap in Eq.~\eqref{eq:qa-fidelity} exceeds $1-\epsilon$.

Every stage is a physical success branch. Including the seed preparation, helper generation and code projections, its probability on an exact $\Phi_{d-1}$ is
\begin{equation}\label{eq:qa-stageprob}
 \frac1{2(d-1)}
 \left[\frac{\alpha_r}{2}\left(\frac2{21}\right)^{2k}\right]^{dm}
 \frac{1+(\gamma_r/\alpha_r)^{3m}}2>0.
\end{equation}
This follows by multiplying Eq.~\eqref{eq:qa-genprob}, the code-projection probabilities and the final equality-filter probability; all intermediate normalization factors cancel.

\begin{lemma}[Finite composition of the amplification stages]\label{lem:qa-amplification}
For every finite $d$ and every $\delta>0$, one $\Phi_2$ and finitely many copies of $T_\star$ admit a successful LOCC conversion to a state within trace norm $\delta$ of $\Phi_d$. The same is true with $T_\star$ replaced by $\zeta_\star$.
\end{lemma}
\begin{proof}
For a trace-nonincreasing completely positive map $\Lambda$, write $p=\tr\Lambda(\omega)>0$. If $\norm{\rho-\omega}_1< p$, then $q=\tr\Lambda(\rho)>0$ and
\begin{equation}\label{eq:qa-successcontinuity}
 \left\|\frac{\Lambda(\rho)}q-\frac{\Lambda(\omega)}p\right\|_1
 \le\frac{2\norm{\rho-\omega}_1}{p}.
\end{equation}
Indeed, trace-norm contraction gives both $\norm{\Lambda(\rho)-\Lambda(\omega)}_1\le\norm{\rho-\omega}_1$ and $|p-q|\le\norm{\rho-\omega}_1$; expand the normalized difference with denominator $p$.

For $T_\star$, use stages $2\to3\to\cdots\to d$. First fix the final stage and its positive ideal success probability. Equation~\eqref{eq:qa-successcontinuity} specifies an admissible input error. Choose the previous stage to achieve that accuracy, and continue backwards through the finitely many dimensions. The pure-target trace-norm bound $\norm{X-\Phi_d}_1\le2\sqrt{1-\tr(\Phi_dX)}$~\cite{FvdG99} and Eq.~\eqref{eq:qa-fidelity} permit every choice. This argument propagates the errors through postselection and requires only one initial Bell pair.

For $\zeta_\star$, use the same code directly on $R_2$. Its maximally correlated entries equal one and each encoded cycle entry equals $2^{-3}$. Equality filtering with $\omega_d$ gives exactly $(\Xi_d+2^{-3m}C_d)/[d(1+2^{-3m})]$, whose overlap with $\Phi_d$ tends to one. The same finite-stage argument applies.
\end{proof}

\subsection{Entanglement distillation without a supplied Bell pair}

The Bell pair in Lemma~\ref{lem:qa-amplification} is auxiliary to the witness proof. To see this directly, let $Q\ge0$ and let $A,B$ map a local qubit and a helper register to the input spaces of $\rho$. Define
\begin{equation}\label{eq:qa-contraction}
 Y=(A\otimes B)(\Phi_2\otimes Q)(A\otimes B)^\dagger,\qquad
 \ket\psi=\frac1{\sqrt2}\sum_{u=0}^1
 \left(\sum_{i,a}\overline{A_{i;ua}}\ket{i,a}\right)
 \otimes\left(\sum_{j,b}\overline{B_{j;ub}}\ket{j,b}\right).
\end{equation}
The vector $\psi$ has Schmidt rank at most two, and expansion of matrix entries gives
\begin{equation}\label{eq:qa-contractionidentity}
 \tr(WY)=\bra\psi(W^T\otimes Q)\ket\psi.
\end{equation}
This is the witness form of PPT activation~\cite{KLC02}. In particular, the full transpose in Eq.~\eqref{eq:qa-contractionidentity} is necessary when the negative vector is complex.

\begin{proof}[Proof of Theorem~\ref{thm:qa-universal}]
Let $\rho$ be NPT and choose a normalized vector $v$ with $\bra v\rho^{\PT}\ket v=-\lambda<0$. Its Schmidt rank is a finite integer $r$. Put $W=(\rho^{\PT})^T$, so $\overline v$ has expectation $-\lambda$ in $W$. Take first $\eta=\zeta_\star$, hence $\eta^{\PT}=T_\star$. Lemma~\ref{lem:qa-amplification}, followed by the local filtering that prepares $\overline v$ from $\Phi_r$, gives a finite success map on $\Phi_2\otimes T_\star^{\otimes n}$ whose normalized output is sufficiently close to $\ketbra{\overline v}{\overline v}$ to have negative $W$ expectation. Equation~\eqref{eq:qa-successcontinuity} justifies the final filtering step. Among the product Kraus leaves of this finite LOCC map, at least one has negative expectation. For that leaf, Eq.~\eqref{eq:qa-contractionidentity} gives a Schmidt-rank-two vector with
\begin{equation}\label{eq:qa-negative}
 \bra\psi[\rho^{\PT}\otimes T_\star^{\otimes n}]\ket\psi<0.
\end{equation}
The operator is $(\rho\otimes\zeta_\star^{\otimes n})^{\PT}$, so the standard criterion proves one-copy entanglement distillability~\cite{HHH98}. The physical input contains no Bell pair; Eq.~\eqref{eq:qa-negative} is a local two-qubit distillation witness for the stated resources. For $\eta=T_\star$, interchange the two helper orientations and use the other assertion of Lemma~\ref{lem:qa-amplification}.

From $n$ copies of $\rho\otimes\eta$, discard $n-1$ copies of $\rho$ and apply this successful finite protocol. Repeating the block produces an entangled two-qubit state with a positive frequency. Every such state has positive distillable entanglement~\cite{HHH97}, establishing the forward direction of Eq.~\eqref{eq:qa-iff}. If $\rho$ is PPT, then $\rho\otimes\eta$ and all of its tensor powers are PPT; LOCC cannot distill Bell pairs. Unequal input dimensions cause no change: the preparation of $v$ takes place in its two local Schmidt subspaces.

Positive key of $\zeta_\star$ is the prior result~\cite{PGR26}. To prove positive key of $T_\star$, use Eq.~\eqref{eq:qa-mixture} and $\KD(\zeta_{10/3})>0$. A fixed state with positive key has a finite protocol whose classical output has a strictly positive Devetak--Winter expression $H(K_A|EC)-H(K_A|K_BC)$, with Eve holding the purification and $C$ the public transcript~\cite{DW05}. Nearby input states admit nearby purifications. For this fixed finite protocol, conditional-entropy continuity preserves the strict positive expression~\cite{AF04,Winter16}. Some finite $k$ therefore gives $\KD(\widehat H_{2^k})>0$. Independent application of Eq.~\eqref{eq:qa-genprob} to blocks of $2k$ copies proves
\begin{equation}\label{eq:qa-keyrate}
 \KD(T_\star)\ge\frac{p_k}{2k}\KD(\widehat H_{2^k})>0.
\end{equation}
This uses continuity of a fixed finite protocol, not an assumption of global continuity of $\KD$.
\end{proof}

The direct amplification proof also shows that $\zeta_a^{\PT}$ is a universal helper for every $3<a\le4$: replace the cycle coefficient $1/2$ by $(5-a)/2<1$. The reverse orientation $\zeta_a$ for $3<a<4$ does not follow from this argument, and no positive-key assertion for $\zeta_a^{\PT}$ in that interval is used here.

\subsection{A fixed qutrit input channel}

Let $\Delta$ denote qutrit dephasing and $S\ket i=\ket{i+1}$, with indices modulo three. The channel
\begin{equation}\label{eq:qa-channel}
 \mathcal N_\sigma(X)=\frac27X+\frac47S\Delta(X)S^\dagger
                         +\frac17S^\dagger\Delta(X)S
\end{equation}
has normalized Choi state $\zeta_\star$. It is PPT and has $\Qtw(\mathcal N_\sigma)=0$. Let $\mathcal H_3=\mathcal E_{1/2,3}\circ\mathcal N_\sigma$, where the half-erasure channel has a flag orthogonal to its qutrit output. Then $\mathcal H_3$ maps a qutrit to a four-dimensional output, with
\begin{equation}\label{eq:qa-flaggedchoi}
 J_{\mathcal H_3}=\tfrac12\zeta_\star+\tfrac12(I_3/3)\otimes\ketbra ee.
\end{equation}
It is PPT and antidegradable. A symmetric broadcast extension sends $\mathcal N_\sigma(X)$ to one randomly chosen receiver and the erasure flag to the other. Both marginal channels equal $\mathcal H_3$, giving antidegradability~\cite{ML09}.

\begin{corollary}[Fixed antidegradable qutrit helper]\label{cor:qa-channel}
For every finite-dimensional channel $\mathcal M$,
\begin{equation}\label{eq:qa-channeliff}
 \Qtw(\mathcal M\otimes\mathcal H_3)>0
 \quad\Longleftrightarrow\quad J_{\mathcal M}^{\PT}\not\ge0.
\end{equation}
Also $Q(\mathcal H_3)=P(\mathcal H_3)=\Qtw(\mathcal H_3)=0$. If $\mathcal M$ is antidegradable, the joint unassisted quantum and private capacities vanish as well.
\end{corollary}
\begin{proof}
Channel uses prepare independent Choi states. The erasure flags identify copies of $\zeta_\star$; every prescribed finite set of nonerasure outcomes has positive probability. Theorem~\ref{thm:qa-universal} gives an entanglement-distillation protocol for an NPT $J_{\mathcal M}$. If $J_{\mathcal M}$ is PPT, both channels are completely copositive, and every output of an adaptive protocol starting from separable resources remains PPT. Thus the two-way quantum capacity vanishes. Finally, products of antidegradable channels are antidegradable.
\end{proof}

\section{Certified assistance for entanglement and key generation}
\label{sec:pure-helper-immunity}

We use here only the privacy-test bound already established in
Proposition~\ref{prop:FE},
\[
 \beta_K=\frac{1+\sqrt K}{2K},
 \qquad \tr(\Pi_K\omega)\le \beta_K\quad(\omega\in\cZ),
\]
and the Bell-overlap bound $\tr(\Phi_K\omega)\le1/K$ from
Corollary~\ref{cor:bell}. These bounds have different consequences
for assistance with entanglement and with key generation.

Let $\mathcal B$ be a fixed auxiliary resource comprising any finite
collection of states in $\cZ$ and calls to channels whose Choi states
belong to $\cZ$. The supplied resource is independent of the direct
input state. Tensor closure and heralded Choi substitution imply that
any initially unassisted finite protocol using only $\mathcal B$
has a certified output, also after a normalized nonzero success branch.
The assumption concerns the entire collection: individual statements
that separate resources have zero distillable key would not suffice.

Use fidelity. Write $F_K^{\rm Bell}(\psi\mid\mathcal B)$
for the optimal fidelity to $\Phi_K$ of a completed, deterministic
LOCC protocol supplied with $\mathcal B$ and the pure state
$\ket\psi=\sum_i\sqrt{\lambda_i}\ket{ii}$.
Define $F_K^{\rm priv}(\psi\mid\mathcal B)$ similarly, with optimization
over private states of key dimension $K$ and arbitrary finite shields.
Failure branches are retained in the completed output.

\begin{theorem}[Pure-state entanglement fidelity and a private-state bound]
\label{thm:pure-helper-immunity}
For every $K\ge1$,
\begin{equation}\label{eq:pure-helper-immunity}
 F_K^{\rm Bell}(\psi\mid\mathcal B)
 =F_K^{\rm Bell}(\psi)
 =\left[\max_{\substack{0\le z_i\le K^{-1/2}\\\sum_i z_i^2\le1}}
       \sum_i\sqrt{\lambda_i}z_i\right]^2.
\end{equation}
For private-state targets,
\begin{equation}\label{eq:pure-helper-private-bound}
 F_K^{\rm Bell}(\psi)
 \le F_K^{\rm priv}(\psi\mid\mathcal B)
 \le\left[\max_{\substack{0\le z_i\le\sqrt{\beta_K}\\\sum_i z_i^2\le1}}
       \sum_i\sqrt{\lambda_i}z_i\right]^2.
\end{equation}
The last expression also bounds the acceptance probability of each fixed
privacy test. In particular, for a maximally entangled direct input
$\Phi_D$, the private-state fidelity is at most
$\min\{1,D\beta_K\}$, whereas the optimal Bell-state fidelity is
exactly $\min\{1,D/K\}$.
\end{theorem}
\begin{proof}
Fix the protocol and its target test, and absorb the auxiliary resource
into its effective channel $\mathcal L$ from the direct input to the
output. Put $M=\mathcal L^*(\Pi)$, where $\Pi$ is the fixed privacy
projector or the Bell-state projector, with unused local registers
traced out. Then $0\le M\le I$. On a product input, the protocol
uses only $\mathcal B$ and local resources. Its output is therefore
certified. Proposition~\ref{prop:FE} gives
$\bra{ii}M\ket{ii}\le \beta_K$ for a privacy test, and
Corollary~\ref{cor:bell} gives
$\bra{ii}M\ket{ii}\le1/K$ for a Bell-state test.

For either case, denote this diagonal bound by $b$. Set
$p=\bra\psi M\ket\psi$. If $p>0$, define
$\ket v=M\ket\psi/\sqrt p$. The rank-one operator
$\ketbra vv$ is bounded by $M$: it is the image under $M^{1/2}$
of the projector onto $M^{1/2}\ket\psi/\sqrt p$.
Consequently $\|v\|^2\le1$ and
$|\braket{ii}{v}|\le\sqrt b$. Thus
\[
 \sqrt p=\braket\psi v
 \le\sum_i\sqrt{\lambda_i}|\braket{ii}{v}|
 \le\max_{\substack{0\le z_i\le\sqrt b\\\sum_i z_i^2\le1}}
       \sum_i\sqrt{\lambda_i}z_i.
\]
The case $p=0$ is immediate. The fidelity to a private target
is at most its privacy-test acceptance. For a Bell target the two
quantities coincide. This proves both upper bounds.

For completeness, the Bell upper bound is attained without the
auxiliary resource. Order the Schmidt probabilities decreasingly and
choose $r<K$ such that $\lambda_r\ge t\ge\lambda_{r+1}$, where
$t=\sum_{i>r}\lambda_i/(K-r)$ and $\lambda_0=+\infty$.
The vector
$(\lambda_1,\ldots,\lambda_r,t,\ldots,t,0,\ldots)$, with $K-r$
copies of $t$, majorizes $\lambda$. Nielsen's theorem~\cite{Nielsen99}
therefore gives a deterministic conversion to the corresponding pure
state. Its Bell overlap is
\[
 \frac1K\left[\sum_{i\le r}\sqrt{\lambda_i}
       +\sqrt{(K-r)\sum_{i>r}\lambda_i}\right]^2,
\]
which is the optimization in \eqref{eq:pure-helper-immunity}.
If the input Schmidt rank is below $K$, take $r$ equal to that rank
and $t=0$. The pure-state fidelity formula is established in
Ref.~\cite[Theorems~14 and~15]{RegulaFangWangGu19}.
Since a Bell state is a private state with a trivial shield, the same
protocol proves the lower bound in \eqref{eq:pure-helper-private-bound}.
For $\lambda_i=1/D$, maximizing the sum of the $z_i$ gives the
stated special cases.
\end{proof}

The exact Bell-state fidelity is unchanged by certified assistance.
The bounds above do not assert the corresponding equality for arbitrary
private-state targets.

\subsection{Mixed inputs and relative-entropy converses}

\begin{proposition}\label{prop:mixed-helper-relative-entropy}
Let $\tau$ be an arbitrary independent direct input, $\zeta$ a
separable reference state, and $\alpha>1$. Every completed protocol
using the jointly certified resource satisfies
\begin{align}\label{eq:mixed-helper-renyi}
 p_{\rm Bell}&\le
 2^{-\frac{\alpha-1}{\alpha}
 [\log K-\widetilde D_\alpha(\tau\Vert\zeta)]},\\
 p_{\rm priv}&\le
 2^{-\frac{\alpha-1}{\alpha}
 [\log(1/\beta_K)-\widetilde D_\alpha(\tau\Vert\zeta)]}.
 \label{eq:mixed-helper-private-renyi}
\end{align}
Here $p_{\rm priv}$ is the acceptance probability of any fixed privacy
test, and $p_{\rm Bell}$ is the overlap with $\Phi_K$.
The sandwiched R\'enyi relative entropy is
\[
 \widetilde D_\alpha(\tau\Vert\zeta)
 =\frac1{\alpha-1}\log\tr\left[
 (\zeta^{(1-\alpha)/(2\alpha)}\tau
  \zeta^{(1-\alpha)/(2\alpha)})^\alpha\right],
\]
with value $+\infty$ when the support condition fails. Define
$E_R(\tau)=\inf_{\zeta\in\SEP}D(\tau\Vert\zeta)$ and
$E_R^\infty(\tau)=\lim_n E_R(\tau^{\otimes n})/n$.
For $n$ copies of $\tau$, with arbitrary jointly certified auxiliary
resources at each block length, the assisted entanglement rate is at
most $E_R^\infty(\tau)$ and the assisted key rate is at most
$2E_R^\infty(\tau)$. Every rate strictly above the corresponding
bound has exponentially vanishing squared target fidelity.
\end{proposition}
\begin{proof}
Let $M$ be the effective effect for the chosen test. For the separable
reference, linearity and the product-input bounds in the previous proof
give $q=\tr(M\zeta)\le b$, with $b=1/K$ for a Bell test and
$b=\beta_K$ for a privacy test. Put $p=\tr(M\tau)$.
Data processing for the sandwiched R\'enyi relative entropy under the
binary measurement~\cite{Beigi13} gives
\[
 \widetilde D_\alpha(\tau\Vert\zeta)
 \ge\frac1{\alpha-1}\log\!\left[
 p^\alpha q^{1-\alpha}+(1-p)^\alpha(1-q)^{1-\alpha}\right]
 \ge\frac\alpha{\alpha-1}\log p+\log(1/b).
\]
The support convention treats $q=0$ by a limit. Rearranging proves
both finite-block inequalities.

For an entanglement rate $R>E_R^\infty(\tau)$, choose a finite $m$
and a full-rank separable $\zeta_m$ with
$D(\tau^{\otimes m}\Vert\zeta_m)/m<R$.
A fixed $\alpha>1$ sufficiently close to one preserves this strict
inequality for $\widetilde D_\alpha$.
For $n=km+r$, $0\le r<m$, use the separable reference
$\zeta_m^{\otimes k}\otimes\zeta_r$, where each $\zeta_r$ is
fixed and full rank. Additivity of $\widetilde D_\alpha$ gives
$k\widetilde D_\alpha(\tau^{\otimes m}\Vert\zeta_m)+O(1)$.
Equation~\eqref{eq:mixed-helper-renyi} now proves exponential decay.
For a key rate $R>2E_R^\infty(\tau)$, make the same choice with
$D(\tau^{\otimes m}\Vert\zeta_m)/m<R/2$ and use
$\beta_K\le K^{-1/2}$ in
\eqref{eq:mixed-helper-private-renyi}. The regularized limit exists
by subadditivity of $E_R$, obtained by taking product separable
reference states. The equivalence of vanishing-error key generation
and private-state generation gives the key-rate bound~\cite{HHHO09}.
\end{proof}

For a maximally correlated input
$\tau=\sum_{ij}a_{ij}\ketbra{ii}{jj}$, put
$c=H(\{a_{ii}\})-S(\tau)$.
The diagonal separable reference has relative entropy $c$, and the
hashing inequality~\cite{DW05} achieves $c$ as an entanglement rate.
The assisted entanglement rate is therefore exactly $c$.
The preceding argument bounds the assisted key rate between $c$ and
$2c$; it does not prove equality of the two assisted rates.
For a pure input this specializes to exact assisted entanglement rate
$S(\psi_A)$ and an assisted key rate between $S(\psi_A)$ and
$2S(\psi_A)$.

\subsection{A flagged channel with certified entangled noise}

Let $\cC$ be a channel on $\C^d$ whose Choi state belongs to $\cZ$,
and define
\begin{equation}\label{eq:flagged-certified-noise}
 \cH_q(X)=qX\otimes\ketbra11
 +(1-q)\cC(X)\otimes\ketbra00,\qquad0\le q\le1.
\end{equation}
The receiver may announce the flag publicly. The branch at each call
is sampled independently of the input and of earlier calls.
Let $F_{n,K}^{\rm Bell}$ and $F_{n,K}^{\rm priv}$ be the optimal
squared target fidelities of completed, initially unassisted protocols
with $n$ adaptive calls and two-way classical communication.

\begin{corollary}[Exact Bell fidelity and private-state bounds]
\label{cor:flagged-certified-fidelity}
The exact Bell-state fidelity is
\begin{equation}\label{eq:flagged-certified-fidelity}
 F_{n,K}^{\rm Bell}(\cH_q)
 =\sum_{j=0}^n\binom njq^j(1-q)^{n-j}\min\{1,d^j/K\}.
\end{equation}
For private-state targets,
\begin{equation}\label{eq:flagged-certified-private-bounds}
 F_{n,K}^{\rm Bell}(\cH_q)
 \le F_{n,K}^{\rm priv}(\cH_q)
 \le\sum_{j=0}^n\binom njq^j(1-q)^{n-j}\min\{1,d^j\beta_K\}.
\end{equation}
Consequently,
\begin{equation}\label{eq:flagged-certified-capacities}
 \Qtw(\cH_q)=q\log d,
 \qquad q\log d\le\Ptw(\cH_q)\le2q\log d.
\end{equation}
Bell-state fidelity decays exponentially above rate $q\log d$,
and private-state fidelity decays exponentially above rate $2q\log d$.
\end{corollary}
\begin{proof}
Condition on the complete flag sequence, containing $j$ identity calls.
Because the branch probabilities are input independent, the conditioned
protocol is a completed protocol for that fixed sequence of channels.
Teleportation simulates the identity calls with the direct pure resource
$\Phi_{d^j}$; the remaining channel calls form a joint certified
resource. Theorem~\ref{thm:pure-helper-immunity} therefore bounds
Bell overlap by $\min\{1,d^j/K\}$ and acceptance of a fixed global
privacy test by $\min\{1,d^j\beta_K\}$ on this branch.
Averaging these linear test acceptances over the binomially distributed
flags proves the upper bounds, including the bound on private-state
fidelity.

For attainment of the Bell value, transmit halves of $n$ maximally
entangled states, retain the identity outcomes, and discard the other
outputs. On a branch with $j$ successes the retained state is
$\Phi_{d^j}$. Convert it deterministically to $\Phi_K$ when
$d^j\ge K$, and otherwise embed it into the target space. The squared
overlap is $\min\{1,d^j/K\}$. This overlap with the fixed pure
target averages linearly, giving equality in
\eqref{eq:flagged-certified-fidelity} and the lower private-fidelity
bound.

The law of large numbers gives achievable rate $q\log d$.
For any Bell rate $R>q\log d$, split the binomial sum into
$j\le n(q+\eta)$ and its complement, with
$(q+\eta)\log d<R$. The first contribution is exponentially small
by the displayed formula, and the complementary binomial tail is
exponentially small. For private-state fidelity use the same argument
with $\beta_K\le K^{-1/2}$ and
$(q+\eta)\log d<R/2$. The deterministic cases $q=0,1$ follow
directly from the formulas. This proves the converses and
\eqref{eq:flagged-certified-capacities}.
\end{proof}

The Bell-fidelity expression for an ordinary erasure channel is prior
work~\cite[Proposition~23]{WildeTomamichelBerta17}. Here the same
quantum-transmission curve remains exact when the flagged failure
branch has a certified, possibly NPT, entangled Choi state.
The private-state bounds use only the earlier estimate $\beta_K$ and do
not identify an exact private-capacity or private-fidelity curve.

\section{Continuity of two-way capacities and distillable key}\label{sec:smcont}

Continuity of a state measure and continuity of a channel capacity are different statements. For the unassisted capacities $Q$ and $P$, continuity in the diamond norm is due to Leung and Smith~\cite{LeungSmith09} (sharpened in~\cite{Shirokov17}); for distillable entanglement of states it is the theorem of Schmitt and Sutter~\cite{SchmittSutter26}. Leung and Smith also establish continuity of classically assisted quantum capacities in the interior of the positive-capacity region. Their mutual-simulation argument uses a neighbourhood contained in the channel set and does not by itself treat rank-deficient boundary channels. A direct replacement of $n$ channel uses gives an error bound proportional to $n$, whereas a heralded Choi simulation succeeds only with probability $a^{-2n}$. Neither observation alone controls the asymptotic two-way capacities.

We first extend the privacy-test bound to every zero-key state, using an established arbitrary-shield key criterion. Operator comparison then proves quantitative continuity of $\Qtw$ and $\Ptw$ at their respective zero points. We next construct a causal simulation under a condition on the minimal complement and use it to prove continuity throughout the qubit-channel set. Finally, we prove continuity of $\KD$ at all zero-key states and wherever $\ED>0$, retaining a sharper estimate for certified states. These results leave the positive-key bound-entangled state case and specified higher-dimensional channel cases open.

\subsection{Privacy tests for all states with zero distillable key}

The privacy-test estimate of Proposition~\ref{prop:FE} holds beyond the certificate class. Its extension follows from the established key-distillation criterion for arbitrary shielded two-bit states of Pankowski and Horodecki~\cite[Proposition~2 and Eq.~(68)]{PankowskiHorodecki11}, using the advantage-distillation analyses of Bae and Ac\'in~\cite{BaeAcin07} and Bae~\cite{Bae10}. We give the local balancing and the security argument because the shield need not be locally untwisted. The numerical privacy-test constant and its summation argument are already present for the certified family in~\cite{Blakaj26}; the statement below removes the certificate assumption. No optimality of the constant over the whole zero-key set is asserted.

\begin{lemma}[A balanced key-distillation criterion]\label{lem:s7-zero-balanced}
Let $\omega$ be a state on two key qubits and arbitrary finite local shields. Write $\omega_{ij,kl}=\bra{ij}\omega\ket{kl}$, $p_{ij}=\tr\omega_{ij,ij}$ and $x=\norm{\omega_{00,11}}_1$. If
\begin{equation}\label{eq:s7-zero-fourth}
x^4>p_{00}p_{11}p_{01}p_{10},
\end{equation}
then $\KD(\omega)>0$.
\end{lemma}
\begin{proof}
Suppose first that all $p_{ij}$ are positive. On their key qubits, Alice and Bob apply diagonal filters with amplitude ratios
\begin{equation}\label{eq:s7-zero-balancing}
\frac{\alpha_0}{\alpha_1}=\left(\frac{p_{11}p_{10}}{p_{00}p_{01}}\right)^{1/4},
\qquad
\frac{\beta_0}{\beta_1}=\left(\frac{p_{11}p_{01}}{p_{00}p_{10}}\right)^{1/4}.
\end{equation}
After rescaling both filters to contractions, the joint success probability is positive. The normalised successful output has $p'_{00}=p'_{11}=a_0$, $p'_{01}=p'_{10}=b_0$ and $2(a_0+b_0)=1$. The quantities $a_0,b_0,x'$ are a common positive multiple of $\sqrt{p_{00}p_{11}},\sqrt{p_{01}p_{10}},x$, respectively. Thus \eqref{eq:s7-zero-fourth} is equivalent to $(x')^2>a_0b_0$, precisely a sufficient instance of~\cite[Eq.~(68)]{PankowskiHorodecki11}.

Here is the corresponding security proof. Polar decompositions choose a twisting whose $00,11$ and $01,10$ shield blocks have nonnegative traces $x'$ and $y$, with $0\le y\le b_0$. Tracing out the shield and applying the bilateral Pauli twirl gives a Bell-diagonal key state with eigenvalues
\begin{equation}\label{eq:s7-zero-bellweights}
a_0+x',\quad a_0-x',\quad b_0+y,\quad b_0-y.
\end{equation}
This twisting is only a mathematical operation in the security proof. Physically the parties apply the bilateral twirl with its outcome retained in local flags and also announced publicly, then measure the key qubits. Twisting preserves the joint state of those basis outcomes and Eve; each bilateral Pauli merely relabels the basis outcomes or adds phases. Equality therefore holds separately for each public twirl outcome. Equivalently, one can first perform the flagged twirl of~\cite[Sec.~VII]{PankowskiHorodecki11} and include its flag in the shield before privacy squeezing. The actual measured key--Eve--flag state is obtained by a channel on a purifying system of the Bell-diagonal marginal in \eqref{eq:s7-zero-bellweights}. It suffices to prove security when that entire purifying system is given to Eve.

Put $q=b_0/a_0$ and $z=x'/a_0$. Positivity gives $z\le1$, and the strict criterion gives $z^2>q$, hence $q<1$. In the classical advantage-distillation protocol on $N$ measured pairs, Alice masks all her bits by one uniform bit; Bob accepts when his reconstructed bits agree. Its acceptance probability and conditional error are
\begin{equation}\label{eq:s7-zero-advantage}
\Pr(\mathrm{accept})=(2a_0)^N+(2b_0)^N,
\qquad e_N=\frac{q^N}{1+q^N}.
\end{equation}
In the correct branch, the two conditional pure states of Eve have overlap $z^N$. Giving Eve the correct/error branch flag, the Devetak--Winter bound~\cite{DW05} per accepted block is at least
\begin{equation}\label{eq:s7-zero-DW}
(1-e_N)\left[1-\hb\left(\frac{1+z^N}{2}\right)\right]-\hb(e_N).
\end{equation}
This is the advantage-distillation mechanism of~\cite{BaeAcin07,Bae10}. The first bracket is at least $z^{2N}/(2\ln2)$. For $0<q<1$ and all sufficiently large $N$, the error term is at most $q^N[N\log(1/q)+\log e]$. Since $z^2>q$, \eqref{eq:s7-zero-DW} is positive for some finite $N$. If $q=0$, it is positive immediately. Repetition of that fixed block gives a positive key rate, including its positive acceptance and filtering probabilities.

If a $p_{ij}$ vanishes while \eqref{eq:s7-zero-fourth} is strict, the parties first replace the state with a separable maximally mixed state with an arbitrarily small public probability. All key probabilities then become positive and the strict inequality persists. This is an LOCC operation, so the original state also has positive key.
\end{proof}

\begin{theorem}[Universal zero-key privacy-test bound]\label{thm:s7-zero-privacy}
If $\KD(\omega)=0$, then for every privacy test of key dimension $K\ge2$, with arbitrary finite shields,
\begin{equation}\label{eq:s7-zero-privacy}
\tr(\Pi_K\omega)\le\frac{1+\sqrt K}{2K}.
\end{equation}
The same bound holds for every normalised output of a finite LOCC or separable operation on any number of copies of $\omega$.
\end{theorem}
\begin{proof}
For each $i\ne j$, locally project the key registers onto their $i,j$ subspaces. A positive-key successful output would give positive key from $\omega$ by repeating that positive-probability filter. Lemma~\ref{lem:s7-zero-balanced}, with the normalisation cancelled, therefore implies
\begin{equation}\label{eq:s7-zero-block}
\norm{\omega_{ii,jj}}_1\le(p_{ii}p_{jj}p_{ij}p_{ji})^{1/4}.
\end{equation}
Let $P=\sum_i p_{ii}$. Expanding the privacy test, applying the trace-norm duality, and using Cauchy--Schwarz gives
\begin{align}
K\tr(\Pi_K\omega)
&\le P+\sum_{i\ne j}\norm{\omega_{ii,jj}}_1\nonumber\\
&\le P+\sqrt{\left(\sum_{i\ne j}\sqrt{p_{ii}p_{jj}}\right)
                    \left(\sum_{i\ne j}\sqrt{p_{ij}p_{ji}}\right)}\nonumber\\
&\le P+\sqrt{(K-1)P(1-P)}
\le\frac{1+\sqrt K}{2}.\label{eq:s7-zero-summation}
\end{align}
Here $(\sum_i\sqrt{p_{ii}})^2-P\le(K-1)P$ and $\sum_{i\ne j}\sqrt{p_{ij}p_{ji}}\le1-P$. The scalar maximum occurs at $P=(1+K^{-1/2})/2$. This proves the inequality, without asserting that a zero-key state attains the scalar maximum.

Every finite LOCC output of $\omega^{\otimes n}$ has zero key, since otherwise block repetition followed by key distillation would give positive key from $\omega$. For a finite separable operation, its product Kraus operators can be implemented with a common nonzero heralded probability by sampling a Kraus label publicly and applying rescaled local filters. Hence a positive-key separable output would also imply positive key of the input. This uses only positivity of the attainable rate and does not identify optimal LOCC and separable rates.
\end{proof}

The theorem also gives a dimension-dependent separation from private states:
\begin{equation}\label{eq:s7-zero-private-distance}
\frac12\norm{\omega-\gamma_K}_1\ge1-\frac{1+\sqrt K}{2K}
\quad\text{if }\KD(\omega)=0,
\end{equation}
because the privacy test of $\gamma_K$ accepts it with probability one. A universal separation of key-undistillable states from private states was already studied in~\cite{HCRS18}; \eqref{eq:s7-zero-privacy} additionally decays with the key dimension and yields the rate converses below.

\begin{corollary}[Ebit assistance and helper cost at zero key]\label{cor:s7-zero-assistance}
If $\KD(\rho)=0$ and $\Lambda$ is a trace-preserving LOCC map, then the output $\omega=\Lambda(\rho^{\otimes n}\otimes\Phi_D)$ satisfies
\begin{equation}\label{eq:s7-zero-ebit}
\tr(\Pi_K\omega)\le D\frac{1+\sqrt K}{2K}\le\frac D{\sqrt K}.
\end{equation}
If $\omega$ is at trace distance at most $\eta<1$ from a private state of key dimension $K$, then
\begin{equation}\label{eq:s7-zero-budget}
\log K\le2\log D+2\log\frac1{1-\eta}.
\end{equation}
Consequently $\KD(\rho\otimes\Phi_D)\le2\log D$ and, for any finite-dimensional helper $\sigma$,
\begin{equation}\label{eq:s7-zero-helper-cost}
\KD(\rho\otimes\sigma)\le2\EC(\sigma).
\end{equation}
Sublinear consumed ebit assistance cannot generate positive key rate from a zero-key state.
\end{corollary}
\begin{proof}
The separable state $\Delta_D=D^{-1}\sum_j\ketbra{jj}{jj}$ obeys $\Phi_D\le D\Delta_D$. Thus $\omega\le D\Lambda(\rho^{\otimes n}\otimes\Delta_D)$, and the comparison output has zero key. Theorem~\ref{thm:s7-zero-privacy} proves \eqref{eq:s7-zero-ebit}; testing the private target gives \eqref{eq:s7-zero-budget}. In an asymptotic protocol with $k_n$ initial ebits and $K_n\ge2^{nR}$, the acceptance is at most $2^{k_n-nR/2}$, proving the assistance statement and an exponential converse when $k_n\le nc+o(n)$ and $R>2c$. For the helper bound, prepare $n$ copies of $\sigma$ by entanglement dilution with $n(\EC(\sigma)+\eta)+o(n)$ ebits~\cite{HHT01}, append a key-distillation protocol, and let $\eta\downarrow0$. The two approximation errors add under this concatenation.
\end{proof}

\subsection{Completely positive comparison of adaptive protocols}

Write $\cM\le_{\CP}c\,\cN$ when $c\cN-\cM$ is completely positive, equivalently $J_\cM\le cJ_\cN$. The associated quantity is the standard channel max-relative entropy~\cite[Proposition~10, Lemma~12 and Remark~13]{WBHK20},
\begin{equation}
D_{\max}(\cM\|\cN)=\log\inf\{c:J_\cM\le cJ_\cN\}.
\end{equation}
For $J_\cN>0$ it equals $\log\lambda_{\max}(J_\cN^{-1/2}J_\cM J_\cN^{-1/2})$. We use its completely positive order formulation to compare complete adaptive outputs, including their memories and public transcripts, and combine it with the Bell and privacy-test bounds at zero capacity.

\begin{theorem}[Adaptive comparison converse]\label{thm:CPcompare}
Let $\cM\le_{\CP}c\,\cN$ with $c\ge1$, and consider any adaptive protocol with $n$ uses of $\cM$, two-way classical communication, an initial maximally entangled state $\Phi_k$ (possibly $k=1$) and otherwise local resources, with normalised complete output $\Omega$.
\begin{enumerate}
\item[(a)] If $\Qtw(\cN)=0$ then $\tr(\Phi_m\Omega)\le kc^n/m$ for every $m$; hence $\Qtw(\cM)\le\log c$, with exponentially vanishing fidelity at every rate above $\log c$.
\item[(b)] If $\Ptw(\cN)=0$ then $\tr(\Pi_m\Omega)\le kc^n(1+\sqrt m)/(2m)$ for every privacy test with arbitrary finite shields; hence $\Ptw(\cM)\le2\log c$. In particular, $o(n)$ initial ebits cannot generate positive key rate from $n$ uses of any zero-key-capacity channel.
\end{enumerate}
Consequently $\Qtw(\cM)\le\inf\{D_{\max}(\cM\|\cN):\Qtw(\cN)=0\}$ and $\Ptw(\cM)\le2\inf\{D_{\max}(\cM\|\cN):\Ptw(\cN)=0\}$. If the map used at slot $j$ is dominated by $c_j\cN$ for the same comparison channel $\cN$, the factor $c^n$ is replaced by $\prod_jc_j$. More generally the output-order comparison holds across a network cut whenever each slot has the stated CP domination; the corresponding rate conclusion requires that the entire comparison process have zero entanglement or key, respectively.
\end{theorem}
\begin{proof}
Replace the initial $\Phi_k$ by $\zeta_k=k^{-1}\sum_i\ketbra{ii}{ii}$, for which $\Phi_k\le k\zeta_k$, and replace every use of $\cM$ by $\cN$ while retaining the local operations, memories and public messages. Let $\Omega_0$ be the resulting normalised output. Complete positivity of every channel-order difference and every intermediate operation gives $\Omega\le kc^n\Omega_0$ by induction.

If $\Qtw(\cN)=0$, every finite unassisted output is undistillable: a positive distillable rate from any such output, repeated in independent blocks, would give positive channel capacity. Its Bell overlap is therefore at most $1/m$, since an isotropic state with larger overlap is distillable~\cite{HH99}. This proves (a). The same repetition argument shows that $\KD(\Omega_0)=0$ when $\Ptw(\cN)=0$. Applying Theorem~\ref{thm:s7-zero-privacy} proves (b).

Take $k=1$ and $m=2^{nR+o(n)}$ to obtain the rates. For an output at trace distance $e_n$ from a private state, its own privacy test accepts with probability at least $1-e_n$. For operational classical key, the coherent lift of the protocol retains local purification systems as shields, and the private-state equivalence and privacy-test formulation~\cite{HHHO09,WildeTomamichelBerta17}, with the coherent-lift inequality of~\cite[Appendix~B]{Blakaj26}, gives $e_n\ge1-\sqrt{\tr(\Pi_m\Omega)}$. Thus the exponentially vanishing acceptance bounds give strong converses in both conventions. Failure branches remain part of the normalised completed output.
\end{proof}

\subsection{Continuity at every zero-capacity channel}

\begin{lemma}[A channel cover from diamond distance]\label{lem:s7-zero-diamond-cover}
For channels $\cM,\cN\colon\cB(\C^a)\to\cB(\C^b)$, put $\epsilon=\norm{\cM-\cN}_\diamond$. If $\epsilon>0$, there is a channel $\cP$ such that $\cM\le_{\CP}\cN+(\epsilon/2)\cP$. Every channel $\cP$ admits an entanglement-breaking channel $\cE$ with
\begin{equation}\label{eq:s7-zero-EBcover}
\cP\le_{\CP}d\cE,\qquad d=\min\{a,b\}.
\end{equation}
\end{lemma}
\begin{proof}
To use Watrous's diamond-distance SDP~\cite[Sec.~4]{Watrous09SDP}, write $C_\Delta=a(J_\cM-J_\cN)$ for the unnormalised Choi operator of $\Delta=\cM-\cN$ in the input-reference-first convention. Since $\tr_BC_\Delta=0$, that SDP gives
\begin{equation}\label{eq:s7-zero-diamondSDP}
\frac\epsilon2=\min_{Z\ge0,\ Z\ge C_\Delta}\norm{\tr_BZ}_\infty.
\end{equation}
Choose an optimum $Z$, put $G=\tr_BZ\le(\epsilon/2)I_A$, and choose an output state $\tau_B$. Then
\begin{equation}
W=Z+\left(\frac\epsilon2I_A-G\right)\otimes\tau_B
\end{equation}
satisfies $W\ge0$, $W\ge C_\Delta$ and $\tr_BW=(\epsilon/2)I_A$. Thus $2W/\epsilon$ is the unnormalised Choi operator of a channel $\cP$, proving the first assertion.

For the second, let $\cD_m$ be dephasing in a fixed basis and $Z_m=\sum_{j=0}^{m-1}e^{2\pi i j/m}\ketbra jj$. The identity
\begin{equation}
m\cD_m-\id=\sum_{r=1}^{m-1}\mathrm{Ad}_{Z_m^r}
\end{equation}
shows that $m\cD_m-\id$ is CP. Therefore $\cP\le_{\CP}a(\cP\circ\cD_a)$ and $\cP\le_{\CP}b(\cD_b\circ\cP)$. The first covering channel measures an input basis and prepares $\cP(\ketbra ii)$; the second measures a POVM and outputs its classical outcome. Both are entanglement breaking. Choose the smaller coefficient. This argument is the pinching inequality with the trace-preserving normalisation retained.
\end{proof}

\begin{restate}{Zero-capacity bounds from Theorem~\ref{thm:cont}}
Let $\cN,\cM\colon\cB(\C^a)\to\cB(\C^b)$, $d=\min\{a,b\}$ and $\epsilon=\norm{\cM-\cN}_\diamond$. If $\Qtw(\cN)=0$, then
\begin{equation}\label{eq:zerocont}
\Qtw(\cM)\le\min\left\{\log d,\ \log\left(1+\frac{d\epsilon}{2}\right)\right\},
\end{equation}
and every completed $n$-use unassisted protocol has Bell overlap at most $(1+d\epsilon/2)^n/m$. If $\Ptw(\cN)=0$, then
\begin{equation}\label{eq:s7-zero-private-channel}
\Ptw(\cM)\le\min\left\{\log d,\ 2\log\left(1+\frac{d\epsilon}{2}\right)\right\},
\end{equation}
and its privacy-test acceptance is at most $(1+d\epsilon/2)^n(1+\sqrt m)/(2m)$. No rank or certificate assumption is imposed. For $\cN=\cN_\ast$, these bounds give $\Qtw(\cM)\le\log(1+4\epsilon)$ and $\Ptw(\cM)\le2\log(1+4\epsilon)$.
\end{restate}
\begin{proof}
The case $\epsilon=0$ is immediate. Otherwise Lemma~\ref{lem:s7-zero-diamond-cover} yields an entanglement-breaking channel $\cE$ with $\cM\le_{\CP}\cN+s\cE=(1+s)\widetilde\cN$, where
\begin{equation}
s=\frac{d\epsilon}{2},\qquad
\widetilde\cN=\frac{\cN+s\cE}{1+s}.
\end{equation}
Each use of $\widetilde\cN$ can be simulated with at most one use of $\cN$ and LOCC: choose the branch publicly; for $\cE$, Alice measures its POVM and Bob prepares the indicated output. Hence $\Qtw(\widetilde\cN)=0$ if $\Qtw(\cN)=0$, and likewise for $\Ptw$. This is an explicit free simulation, not an assumption that the relevant zero-capacity set is convex. In the key case the honest output is reproduced exactly, and closeness to a private state guarantees secrecy against every extension, including all simulation flags. Theorem~\ref{thm:CPcompare} now gives the claims. The dimension bound is the standard teleportation bound for quantum capacity and secret-key-agreement capacity~\cite{HHHO09,DBWH21}.
\end{proof}

The earlier elementary comparison remains useful if the Choi matrices are given explicitly: with $t=\norm{J_\cM-J_\cN}_\infty$, one has $\cM\le_{\CP}\cN+ab t\cD$ for the completely depolarising replacement channel $\cD$. Thus $1+d\epsilon/2$ may alternatively be replaced by $1+ab t$, taking the smaller available comparison factor.

These estimates extend the private-capacity conclusion from certified channels to every zero-key-capacity channel, and improve the dimension factor in both capacity bounds. An earlier claimed Choi-based transfer of zero-boundary continuity~\cite[Prop.~8.28]{Kretschmann07} relied on a comparison $Q_k(\cN)/a^2\le D_k(J_\cN)$ whose channel-continuity consequence was withdrawn in~\cite{HN09}; the present adaptive CP comparison does not use it.

\subsection{Interior points, erasure helpers and obstructions}

\begin{lemma}[Net yield with borrowed ebits]\label{lem:borrow}
If a sequence of protocols uses $n$ calls to $\cN$, starts with $nc+o(n)$ ebits and outputs $nd-o(n)$ ebits with vanishing error, then $d\le\Qtw(\cN)+c$.
\end{lemma}
\begin{proof}
If $q=\Qtw(\cN)>0$, fix $r<q$; an additional $nc/r+o(n)$ calls prepare the initial ebits, giving an unassisted rate $d/(1+c/r)\le q$, and let $r\uparrow q$. If $q=0$, Theorem~\ref{thm:CPcompare}(a) with $c=1$, $\log k=nc+o(n)$ and $\log m=nd-o(n)$ forces the fidelity to zero when $d>c$.
\end{proof}

\begin{proposition}[Mixtures, full-rank Lipschitz bound, erasure additivity]\label{prop:interior}
Let $\ell=\log\min(a,b)$.
\begin{enumerate}
\item[(a)] $\Qtw((1-p)\cN+p\cR)\le(1-p)\Qtw(\cN)+p\ell$ for all channels $\cN,\cR$ and $0\le p\le1$.
\item[(b)] If $J_\cN\ge\lambda I$ with $\lambda>0$ and $t=\norm{J_\cM-J_\cN}_\infty\le\lambda$, then $\abs{\Qtw(\cM)-\Qtw(\cN)}\le\tfrac t\lambda\bigl(\ell-\Qtw(\cN)\bigr)\le\tfrac\ell{2\lambda}\norm{\cM-\cN}_\diamond$.
\item[(c)] For the $d$-dimensional erasure channel $\cE_{\lambda,d}$ with transmission probability $\lambda$ and every channel $\cN$,
\begin{equation}\label{eq:erasureadd}
\Qtw(\cN\otimes\cE_{\lambda,d})=\Qtw(\cN)+\lambda\log d ;
\end{equation}
in particular $\Qtw(\cM_p\otimes\cE_{1/2,4})=\Qtw(\cM_p)+1$ for the family of Sec.~\ref{sec:smprivate}, so an erasure helper never superactivates $\Qtw$, in contrast with the unassisted superadditivity of Theorem~\ref{thm:erasure}.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Simulate $n$ calls to the mixture by sampling the branches; a typical sequence needs $(1-p)n+o(n)$ uses of $\cN$ and $pn+o(n)$ uses of $\cR$, each of the latter implementable by teleporting the smaller system with $\ell$ ebits; an $n^{2/3}$ reserve makes the abort probability vanish, and Lemma~\ref{lem:borrow} applies. (b) With $u=t/\lambda$ the Choi inequalities $J_\cM-(1-u)J_\cN\ge0$ and $(1+u)J_\cN-J_\cM\ge0$ give exact decompositions $\cM=(1-u)\cN+u\cR$ and $\cN=\frac1{1+u}\cM+\frac u{1+u}\cS$ into channels; apply (a) both ways, and use $t\le\tfrac12\norm{J_\cM-J_\cN}_1\le\tfrac12\norm{\cM-\cN}_\diamond$. (c) The flagged Choi state $\omega_{\lambda,d}=\lambda\Phi_d+(1-\lambda)\tfrac Id\otimes\ketbra ee$ simulates $\cE_{\lambda,d}$ by teleportation; $n$ copies are prepared from $n\lambda\log d+o(n)$ ebits (sample the flags and allocate a $\Phi_d$ to each transmitted branch, with an $n^{2/3}$ reserve), up to vanishing trace distance, which perturbs the output of any adaptive protocol by a vanishing amount. Lemma~\ref{lem:borrow} gives $\le$; using the two factors separately gives $\ge$.
\end{proof}

The argument in (a)--(b) is the interior-point simulation of~\cite[Sec.~VI]{LeungSmith09}; together with Theorem~\ref{thm:cont} it establishes continuity of $\Qtw$ at all zero points and all full-rank Choi points. The subsequent complementary-channel construction covers further rank-deficient positive-capacity points. Two direct transfers from state entanglement, however, remain invalid.

\begin{proposition}[Two obstructions]\label{prop:obstructions}
\textup{(a)} There is no identity $\Qtw(\cN)=\ED(J_\cN)$: with $a=4$ and $b=5$, the erasure channel of transmission $1/4$ has $\ED(J)=\Qtw=1/2$, while the channel $\cS(X)=VPXPV^\dagger+\tr((I-P)X)\ketbra ee$ ($P$ a rank-two input projector, $V$ an isometry into $\ket e^\perp$) has $\ED(J_\cS)=1/2$ and $Q(\cS)=\Qtw(\cS)=1$. For teleportation-covariant channels the identity holds, and then~\cite[Theorem 1.2]{SchmittSutter26} gives $\abs{\Qtw(\cN)-\Qtw(\cM)}\le4\sqrt\delta\log\min(a,b)+4\hb(\sqrt\delta)$ for $\delta=\tfrac12\norm{\cN-\cM}_\diamond<1/16$; for Werner channels $\tfrac12\norm{W_d(f)-W_d(g)}_1=\abs{f-g}/2$ makes this explicit. \textup{(b)} Amortised distillable entanglement does not vanish at zero capacity: with $E^{\mathrm{am}}_D(\cN)=\sup_\omega[\ED(A'\colon BB')_{(\id\otimes\cN)(\omega)}-\ED(A'A\colon B')_\omega]$ over arbitrary finite shared inputs,
\begin{equation}
\Qtw(\cN_\ast)=0,\qquad E^{\mathrm{am}}_D(\cN_\ast)\ge\frac{241}{1019392}\Bigl(\frac5{18}\Bigr)^{120}\frac3{10}>0 ,
\end{equation}
so a continuity argument that telescopes $\ED$ over channel uses with arbitrary shared states cannot work.
\end{proposition}
\begin{proof}
(a) The flagged Choi state of $\cS$ has a maximally entangled qubit branch of probability $1/2$ and a separable branch, giving $\ED(J_\cS)=1/2$ (distil the flagged branch; the entanglement of formation is at most $1/2$), while $Q(\cS)\ge1$ on the good subspace and $\Qtw(\cS)\le1$ by measuring the subspace and teleporting one qubit. The covariant case is Theorem~\ref{thm:choi} with the exact Choi simulation and resource recovery, under which the state theorem transfers. (b) Take $\omega=\Phi_8^{RA}\otimes\eta_8^{A_0B_0}$: across $RAA_0\colon B_0$ the input has $\ED=0$ (the first factor is local, the second PPT), and the output $\seed^{RB}\otimes\eta_8^{A_0B_0}$ has the distillable rate \eqref{eq:rate} across $RA_0\colon BB_0$.
\end{proof}

\subsection{Adaptive simulation near a channel}\label{sec:s7-adaptive-simulation}

The full-rank Choi assumption in Proposition~\ref{prop:interior} can be replaced at many boundary points by a condition on the complementary channel. Let $V\colon A\to B\otimes E$ be a minimal Stinespring isometry of $\cN$, put $a=\dim A$, $r=\dim E$, and write $\cN^c\colon\cB(A)\to\cB(E)$ for its complement. The condition used below is that $\cN^c$ is injective or surjective as a linear map, equivalently that its linear rank is $\min(a^2,r^2)$. This is different from full rank of $J_\cN$. The proof constructs an exact channel identity and then implements its encoder causally at a vanishing entanglement rate.

Put $\sigma=\cN^c(I_A/a)$. Minimality gives $\sigma>0$: in a linearly independent Kraus representation of $\cN$, it is the Hilbert--Schmidt Gram matrix of the Kraus operators divided by $a$. For a state $\omega$ write $\cR_\omega(X)=\tr(X)\omega$ in this subsection.

\begin{proposition}[Complementary-channel factorization]\label{prop:s7-adaptive-factorization}
Suppose that $\cN^c$ is injective or surjective. For every sufficiently close channel $\cM\colon\cB(A)\to\cB(B)$, one can choose a complement $\cM^c\colon\cB(A)\to\cB(\widetilde E)$ and channels $\cC\colon\cB(\widetilde E)\to\cB(E)$, $\cD\colon\cB(E)\to\cB(E)$ and $\cF\colon\cB(A)\to\cB(A)$ such that
\begin{equation}\label{eq:s7-adaptive-factorization}
\cN^c\circ\cF=\cD\circ\cC\circ\cM^c,
\qquad
\norm{\cF-\id}_\diamond=O_\cN\!\left(\sqrt{\norm{\cM-\cN}_\diamond}\right).
\end{equation}
The channel $\cD$ also tends to the identity.
\end{proposition}
\begin{proof}
Stinespring continuity~\cite[Theorem~1]{KSW08} gives dilations of $\cN$ and $\cM$ on a common environment whose isometries differ by $O(\sqrt\epsilon)$, where $\epsilon=\norm{\cM-\cN}_\diamond$. Pad $V$ by zero on the additional environment directions, let $P$ project onto its original environment, and set
\begin{equation}\label{eq:s7-adaptive-compression}
\cC(Y)=PYP+\tr[(I-P)Y]\sigma,
\qquad \cU=\cC\circ\cM^c,
\end{equation}
identifying $P\widetilde E$ with $E$. This is a channel, and $\norm{\cU-\cN^c}_\diamond=O(\sqrt\epsilon)$.

All inverses below are chosen Hermiticity preserving, by using real bases of Hermitian matrices. For an auxiliary linear map $L$, write its unnormalised Choi operator as $C_L=\sum_{ij}\ketbra ij\otimes L(\ketbra ij)$; thus $C_{\id}=\ketbra{u_s}{u_s}$ in input dimension $s$, where $u_s=\sum_i\ket{ii}$.

If $\cN^c$ is injective, then so is $\cU$ for sufficiently small $\epsilon$. Choose a bounded left inverse $L$ with $L\circ\cU=\id$; the Moore--Penrose inverse varies continuously in this neighbourhood. Set
\begin{equation}\label{eq:s7-adaptive-injective}
K=(\cN^c-\cU)\circ L,\quad
\cD_0=\id+K,\quad
\xi=\norm{C_K}_\infty,\quad
\mu=\lambda_{\min}(\sigma),\quad
p=\frac{\xi}{\mu+\xi}.
\end{equation}
The map $K$ is trace annihilating, so $\cD_0$ preserves trace, and $\cD_0\circ\cU=\cN^c$. Define
\begin{equation}
\cD=(1-p)\cD_0+p\cR_\sigma,
\qquad
\cF=(1-p)\id+p\cR_{I_A/a}.
\end{equation}
The first map is completely positive because
\begin{equation}
C_{\cD}\ge(1-p)\ketbra{u_r}{u_r}
+[p\mu-(1-p)\xi]I\ge0.
\end{equation}
Both maps are channels. Since $\cN^c\circ\cR_{I_A/a}=\cR_\sigma$ and $\cR_\sigma\circ\cU=\cR_\sigma$, they satisfy \eqref{eq:s7-adaptive-factorization}. Here $\xi,p=O_\cN(\sqrt\epsilon)$.

If $\cN^c$ is surjective, fix a bounded right inverse $R$ with $\cN^c\circ R=\id$. It preserves trace, since $\tr R(Y)=\tr\cN^c(R(Y))=\tr Y$. Put
\begin{equation}\label{eq:s7-adaptive-surjective}
H=R\circ(\cU-\cN^c),\quad
\cF_0=\id+H,\quad
\xi=\norm{C_H}_\infty,\quad
p=\frac{a\xi}{1+a\xi},
\end{equation}
and define
\begin{equation}
\cF=(1-p)\cF_0+p\cR_{I_A/a},
\qquad
\cD=(1-p)\id+p\cR_\sigma.
\end{equation}
The map $\cF_0$ is Hermiticity preserving and trace preserving, and $\cN^c\circ\cF_0=\cU$. Moreover,
\begin{equation}
C_{\cF}\ge(1-p)\ketbra{u_a}{u_a}
+[p/a-(1-p)\xi]I\ge0.
\end{equation}
Thus $\cF,\cD$ are channels satisfying the required identity, with $\norm{\cF-\id}_\diamond=O_\cN(\sqrt\epsilon)$. In both cases the formulas include $\xi=0$ by taking $p=0$, and $\cD\to\id$.
\end{proof}

\begin{lemma}[An exact encoder and decoder]\label{lem:s7-adaptive-decoder}
Let $V_\cF\colon A\to A\otimes C$ be a Stinespring isometry of the channel $\cF$ in Proposition~\ref{prop:s7-adaptive-factorization}. There is a channel $\cR\colon\cB(B\otimes C)\to\cB(B)$ such that
\begin{equation}\label{eq:s7-adaptive-simulator}
\cM(X)=\cR\!\left[(\cN\otimes\id_C)(V_\cF X V_\cF^\dagger)\right].
\end{equation}
Alice retains the $A$ output of the encoder, and Bob receives its $C$ output.
\end{lemma}
\begin{proof}
The channel before $\cR$ has complement $\cN^c\circ\cF$. By \eqref{eq:s7-adaptive-factorization}, this complement is obtained by postprocessing $\cM^c$. Dilate $\cD\circ\cC$ isometrically and compose it with a dilation of $\cM$. This is another dilation of $\cN^c\circ\cF$ whose complementary output contains the output of $\cM$. Stinespring uniqueness, with an ancilla if necessary, supplies a channel from the original complementary output $B\otimes C$ to this output. Discarding the extra dilation environment gives $\cR$. No access to the environment of a supplied use of $\cN$ is required.
\end{proof}

It remains to implement the distributed encoder uniformly over adaptive uses. The following argument makes the resource accounting explicit for the angle-doubling construction of D\"ur and Cirac~\cite[Sec.~III]{DurCirac01}.

\begin{lemma}[Causal implementation of small bipartite unitaries]
\label{lem:s7-adaptive-unitaries}
On fixed finite-dimensional local spaces, every unitary $W$
sufficiently close to $I$ can be implemented at $n$ prescribed adaptive
slots by LOCC and $nc(W)+o(n)$ initial ebits, with vanishing total
error uniformly over the intervening operations and their reference
systems. One may choose
\begin{equation}\label{eq:s7-adaptive-unitary-cost}
c(W)=O\bigl(\norm{W-I}_\infty\bigr).
\end{equation}
\end{lemma}
\begin{proof}
We use the angle-doubling protocol of D\"ur and Cirac~\cite[Sec.~III]{DurCirac01},
keeping the entanglement budget and the adaptive error explicit.
First consider $W=\exp(i\theta P_A\otimes P_C)$, where $P_A,P_C$
are Hermitian unitaries and $0<|\theta|\le1/4$. Share
\[
\ket{\chi_\alpha}=\cos\alpha\ket{00}+i\sin\alpha\ket{11}.
\]
Each party applies its $P$ controlled by its resource qubit, then
measures that qubit in the $X$ basis. For outcomes $s,t\in\{1,-1\}$,
the data Kraus operator is
\begin{equation}\label{eq:s7-adaptive-branch}
\tfrac12(\cos\alpha I+ist\sin\alpha P_A\otimes P_C)
=\tfrac12\exp(ist\alpha P_A\otimes P_C).
\end{equation}
Every pair of outcomes has probability $1/4$, independently of the
input and every reference. If the sign is wrong at angle $\theta$,
try a correction at $2\theta$, then $4\theta$, and so on. Put
$J=\lfloor\log_2(1/|\theta|)\rfloor$. After $J$ unsuccessful attempts,
implement the remaining correction exactly by teleporting Alice's
system to Bob and back, at cost
$K_0=2\lceil\log_2\dim A\rceil$ ebits. The probability of reaching
level $j$ is $2^{-j}$, so the mean entropy cost is
\begin{equation}\label{eq:s7-adaptive-angle-cost}
e(\theta)=\sum_{j=0}^{J-1}2^{-j}
\hb\bigl(\sin^2(2^j\theta)\bigr)+K_0 2^{-J}
\le(8+2K_0)|\theta|.
\end{equation}
To check the linear estimate, let $q=2^J|\theta|\in(1/2,1]$ and
$k=J-j$. Since $t=q2^{-k}\le1/2$,
\[
\hb(\sin^2t)\le\hb(t^2)\le t^2\log_2(\mathrm e/t^2).
\]
Consequently,
\begin{align*}
\sum_{j=0}^{J-1}2^{-j}\hb\bigl(\sin^2(2^j\theta)\bigr)
&\le |\theta|q\sum_{k=1}^{J}2^{-k}
  [\log_2\mathrm e+2k-2\log_2q]\\
&\le |\theta|\sum_{k=1}^{\infty}2^{-k}
  [\log_2\mathrm e+2k+2]
<8|\theta|,
\end{align*}
and $2^{-J}<2|\theta|$ bounds the fallback term.

For $n$ slots, prepare
$\lceil n2^{-j}+n^{2/3}\rceil$ resources of every type, including
the fallback. The input-independent outcomes in
\eqref{eq:s7-adaptive-branch} imply that the number of resources
needed at each level is binomial, even if later data inputs depend
on previous public outcomes. A union bound and Hoeffding's
inequality bound the exhaustion probability by
$(J+1)\exp(-2n^{1/3})$. On exhaustion output a fixed state.
For each fixed $\theta$, pure-state entanglement dilution~\cite{BBPS96}
prepares all resource states with vanishing joint trace error from
$ne(\theta)+o(n)$ ebits. The reserves have sublinear cost. The whole
adaptive experiment is one channel acting on this initial resource
state, so its preparation error bounds the final error, uniformly in
all intervening operations. Adding the exhaustion probability proves
the claimed uniform approximation.

For general $W$, embed the local spaces into fixed numbers of qubits
and extend $W$ by identity. Choose a Hermitian Pauli-product basis
$P_1,\ldots,P_L$. The derivative at the origin of
\[
(\theta_1,\ldots,\theta_L)\longmapsto
\prod_{j=1}^{L}\exp(i\theta_jP_j)
\]
is invertible. The inverse function theorem therefore gives an exact
factorization with a fixed number of factors and
$\theta_j=O(\norm{W-I}_\infty)$; this local-coordinate argument is
also used in~\cite[Remark~1.1 and footnote~2]{SchmittSutter26}.
Each Pauli product factors between Alice and Bob. Local factors are
free, and the preceding protocol implements the others. Summing their
rates and uniform errors proves \eqref{eq:s7-adaptive-unitary-cost}.
\end{proof}

\begin{theorem}[Nearby adaptive simulation]\label{thm:s7-adaptive-simulation}
Suppose that the minimal complement of $\cN$ is injective or surjective. Every sufficiently close $\cM$ admits a simulation of any $n$-use adaptive protocol using exactly $n$ calls to $\cN$, LOCC and $nc(\cM\mid\cN)+o(n)$ ebits, with vanishing error uniformly over all adaptive interactions. For $0<\epsilon=\norm{\cM-\cN}_\diamond$ sufficiently small,
\begin{equation}\label{eq:s7-adaptive-channel-cost}
c(\cM\mid\cN)\le C_\cN\epsilon^{1/4}
\end{equation}
for a constant $C_\cN<\infty$ depending on the reference channel and the fixed dimensions.
\end{theorem}
\begin{proof}
Proposition~\ref{prop:s7-adaptive-factorization} and Lemma~\ref{lem:s7-adaptive-decoder} give the exact identity \eqref{eq:s7-adaptive-simulator} with $\norm{\cF-\id}_\diamond=O_\cN(\sqrt\epsilon)$. Stinespring continuity~\cite{KSW08} supplies an encoder $V_\cF$ at distance $O_\cN(\epsilon^{1/4})$ from $\ket\psi\mapsto\ket\psi\ket0$, on an ancilla of fixed dimension depending only on $a$. Completing its columns by Gram--Schmidt near the standard basis gives a unitary extension $W_\cF$ at the same order of distance from $I$. Initialize the ancilla at Bob and apply Lemma~\ref{lem:s7-adaptive-unitaries} to $W_\cF$. Alice sends her remaining $A$ register through $\cN$, after which Bob applies $\cR$. The encoder needs no future channel output. Equation~\eqref{eq:s7-adaptive-unitary-cost} gives \eqref{eq:s7-adaptive-channel-cost}.

With exact encoders the channel identity holds also on inputs entangled with all protocol memories. The resource-state and exhaustion estimates apply to the complete interleaved protocol, so their errors do not acquire a factor proportional to the number of slots. The ideal public branch probabilities in \eqref{eq:s7-adaptive-branch} are input independent. Stinespring uniqueness for the exact channel identity, and purification of the approximate resource preparation, give the same operational simulation for secret-key protocols.
\end{proof}

\begin{corollary}[Continuity at positive quantum capacity]\label{cor:s7-adaptive-continuity}
If the minimal complement of $\cN$ has maximal linear rank and $q=\Qtw(\cN)>0$, then both $\Qtw$ and $\Ptw$ are continuous at $\cN$. More precisely, for sufficiently close $\cM$,
\begin{align}\label{eq:s7-adaptive-capacity-bounds}
\Qtw(\cM)&\le q+c(\cM\mid\cN),\\
\Ptw(\cM)&\le\left(1+\frac{c(\cM\mid\cN)}q\right)\Ptw(\cN).
\end{align}
No full-rank Choi assumption is required.
\end{corollary}
\begin{proof}
Fix $0<q'<q$. Before the target protocol, distil its $nc(\cM\mid\cN)+o(n)$ simulation ebits from $nc(\cM\mid\cN)/q'+o(n)$ additional calls to $\cN$. Concatenating this vanishing-error distillation with Theorem~\ref{thm:s7-adaptive-simulation} yields
\begin{equation}
\frac{\Qtw(\cM)}{1+c(\cM\mid\cN)/q'}\le q,
\qquad
\frac{\Ptw(\cM)}{1+c(\cM\mid\cN)/q'}\le\Ptw(\cN).
\end{equation}
Let $q'\uparrow q$. These are upper-semicontinuity bounds because $c(\cM\mid\cN)\to0$.

Both capacities are lower semicontinuous in fixed dimensions. To see this, fix a sufficiently accurate finite protocol at the reference channel before perturbing it. Its output changes continuously under a diamond-norm perturbation. Repeating the fixed block and applying hashing to an approximately maximally entangled output gives a quantum rate arbitrarily close to the chosen finite rate~\cite{DW05}. For key, coherently retain local systems as a shield, measure the approximate private-state output, and apply one-way key distillation~\cite{HHHO09,DW05}; conditional-entropy continuity on the fixed key systems bounds the rate loss. The blocklength and all output dimensions are fixed before the perturbation tends to zero. This proves the required lower semicontinuity.
\end{proof}

\subsection{Continuity for all qubit channels}\label{sec:s7-adaptive-qubits}

\begin{lemma}[The exceptional qubit channels]\label{lem:s7-adaptive-qubit-classification}
If a qubit-input, qubit-output channel has a minimal complement that is neither injective nor surjective as a linear map, then it is unitarily equivalent to a dephasing channel.
\end{lemma}
\begin{proof}
Noninjectivity of the Hermiticity-preserving, trace-preserving map $\cN^c$ gives a nonzero traceless Hermitian $H\in\ker\cN^c$. Rotate the input basis and rescale to obtain $H=\operatorname{diag}(1,-1)$. For a minimal Kraus family $K_1,\ldots,K_r$ of $\cN$, this says
\begin{equation}\label{eq:s7-adaptive-isotropic-kraus}
\tr(K_iHK_j^\dagger)=0\qquad(1\le i,j\le r).
\end{equation}
Their span is totally isotropic for the Hermitian form $\tr(KHL^\dagger)$ on $2\times2$ matrices, whose signature is $(2,2)$. It therefore has dimension at most two. Directly, projection onto the first column is injective on this span: if that column vanishes, form zero forces the second column to vanish. Thus $r\le2$. If $r=1$ the complement has scalar output and is surjective, so $r=2$.

The normalised Choi state of $\cN^c$ consequently has the form
\begin{equation}\label{eq:s7-adaptive-complement-choi}
J_{\cN^c}=\frac12\begin{pmatrix}\sigma&X\\X^\dagger&\sigma\end{pmatrix},
\qquad \sigma=\cN^c(I/2)>0.
\end{equation}
Its partial transpose on the input is conjugation by the input Pauli $X$, and is positive. The two-qubit PPT criterion~\cite{Peres96,HHH96} makes it separable. Its rank is at most two because $\cN$ has a two-dimensional output; both marginals have rank two, so its rank is exactly two.

A separable rank-two two-qubit state with full-rank marginals is a mixture of two product directions with independent local factors. Indeed, choose two linearly independent product vectors in its support. Sharing a local factor would make one marginal of the whole support rank one. An invertible local change of basis therefore takes their span to $\operatorname{span}\{\ket{00},\ket{11}\}$, whose only product directions are the displayed ones. Every product decomposition uses those two directions. The input marginal $I/2$ then forces their normalised input vectors to be orthogonal and their weights to be $1/2$. Consequently, in a suitable input basis,
\begin{equation}\label{eq:s7-adaptive-pure-preparation}
\cN^c(\rho)=\bra0\rho\ket0\ketbra{\beta_0}{\beta_0}
+\bra1\rho\ket1\ketbra{\beta_1}{\beta_1}.
\end{equation}
A complement of this channel maps $\ketbra ij$ to $\braket{\beta_j}{\beta_i}\ketbra ij$. Stinespring uniqueness identifies $\cN$ with this channel up to an output unitary. Removing the phase of $\braket{\beta_1}{\beta_0}$ gives a dephasing channel.
\end{proof}

\begin{theorem}[Continuity on the qubit-channel set]\label{thm:s7-adaptive-qubit-continuity}
The capacities $\Qtw$ and $\Ptw$ are continuous on the entire set of channels $\cB(\C^2)\to\cB(\C^2)$, including rank-deficient Choi points of positive capacity.
\end{theorem}
\begin{proof}
If $\Qtw(\cN)=0$, its two-qubit Choi state must be separable: every entangled two-qubit state is distillable~\cite{HHH97}, and one use of $\cN$ distributes its Choi state. Thus $\cN$ is entanglement breaking, so its amortised relative entropy of entanglement vanishes. The capacity bound and uniform continuity theorem of Kaur and Wilde~\cite[Theorems~12 and~14]{KaurWilde18} give, for $\varepsilon=\tfrac12\norm{\cM-\cN}_\diamond$,
\begin{equation}\label{eq:s7-adaptive-qubit-zero}
0\le\Qtw(\cM)\le\Ptw(\cM)
\le2\varepsilon+(1+\varepsilon)\hb\!\left(\frac\varepsilon{1+\varepsilon}\right).
\end{equation}

If $\Qtw(\cN)>0$ and its complement has maximal linear rank, apply Corollary~\ref{cor:s7-adaptive-continuity}. Otherwise Lemma~\ref{lem:s7-adaptive-qubit-classification} reduces $\cN$ to a dephasing channel, with phase-flip probability $p$. Exact Choi simulation and matching hashing and relative-entropy bounds give~\cite{PLOB17,KaurWilde18}
\begin{equation}\label{eq:s7-adaptive-dephasing-value}
q=\Qtw(\cN)=\Ptw(\cN)=E_R^{\mathrm{am}}(\cN)=1-\hb(p),
\end{equation}
where $E_R^{\mathrm{am}}$ is the amortised relative entropy of entanglement. Here the equality with its Choi-state value follows also from~\cite[Proposition~10]{KaurWilde18}. Since $\tfrac12\norm{J_\cM-J_\cN}_1\le\varepsilon$, conditional-entropy continuity~\cite[Lemma~2]{Winter16} and hashing give
\begin{equation}\label{eq:s7-adaptive-qubit-sandwich}
q-2\varepsilon-(1+\varepsilon)\hb\!\left(\frac\varepsilon{1+\varepsilon}\right)
\le\Qtw(\cM)\le\Ptw(\cM)
\le q+2\varepsilon+(1+\varepsilon)\hb\!\left(\frac\varepsilon{1+\varepsilon}\right),
\end{equation}
where the last bound is~\cite[Theorems~12 and~14]{KaurWilde18}. These estimates permit arbitrary qubit-channel perturbations, not only dephasing perturbations. They treat all remaining cases.
\end{proof}

\subsection{Fixed complementary rank and a limitation of the factorization}\label{sec:s7-adaptive-limitation}

The factorization also applies along perturbations that keep the linear rank of the minimal complement fixed. This supplies an additional restricted continuity statement, but does not remove the hypothesis from Theorem~\ref{thm:s7-adaptive-simulation} for arbitrary perturbations.

\begin{proposition}[Continuity at fixed complementary rank]\label{prop:s7-adaptive-fixed-rank}
Suppose $\Qtw(\cN)>0$. Along channels $\cM\to\cN$ whose minimal complements have the same linear rank as $\cN^c$, both $\Qtw(\cM)\to\Qtw(\cN)$ and $\Ptw(\cM)\to\Ptw(\cN)$.
\end{proposition}
\begin{proof}
Choose the compressed complement $\cU$ in \eqref{eq:s7-adaptive-compression}. Compression cannot raise its linear rank, and closeness to $\cN^c$ prevents that rank from falling below the rank of $\cN^c$. Hence their ranks agree for sufficiently close channels. In real Hermitian trace/trace-zero bases, write
\begin{equation}
\cN^c=\begin{pmatrix}1&0\\t&A\end{pmatrix},
\qquad \cU=\begin{pmatrix}1&0\\u&B\end{pmatrix}.
\end{equation}
The matrices $A,B$ have the same rank. There are invertible real $P,Q\to I$ with $AP=QB$. To see this, make fixed coordinate changes taking $A$ to $\operatorname{diag}(I_k,0)$, allowing rectangular blocks. For $B$ close to $A$, $B_{11}$ is invertible and the rank condition gives $B_{22}=B_{21}B_{11}^{-1}B_{12}$. Thus
\begin{equation}\label{eq:s7-adaptive-rank-factorization}
B=\begin{pmatrix}B_{11}&0\\B_{21}&I\end{pmatrix}
A\begin{pmatrix}I&B_{11}^{-1}B_{12}\\0&I\end{pmatrix}.
\end{equation}
Take $Q$ to be the inverse of the left factor and $P$ the right factor, and undo the fixed coordinate changes. Set
\begin{equation}
\cF_0=\begin{pmatrix}1&0\\0&P\end{pmatrix},
\qquad
\cD_0=\begin{pmatrix}1&0\\t-Qu&Q\end{pmatrix}.
\end{equation}
These maps preserve Hermiticity and trace, approach the corresponding identities, and obey $\cN^c\circ\cF_0=\cD_0\circ\cU$. With
\begin{equation}
\xi_F=\norm{C_{\cF_0-\id}}_\infty,\quad
\xi_D=\norm{C_{\cD_0-\id}}_\infty,\quad
k=\max\{a\xi_F,\xi_D/\lambda_{\min}(\sigma)\},\quad
p=\frac{k}{1+k},
\end{equation}
the simultaneous mixtures $\cF=(1-p)\cF_0+p\cR_{I_A/a}$ and $\cD=(1-p)\cD_0+p\cR_\sigma$ are CP by the Choi estimates in Proposition~\ref{prop:s7-adaptive-factorization}. They remain trace preserving and preserve the factorization. Since $p\to0$, the encoder simulation and resource-funding proofs apply.
\end{proof}

The following obstruction shows why a general proof cannot simply omit the rank condition from this one-call exact factorization.

\begin{proposition}[A positive-capacity obstruction]\label{prop:s7-adaptive-obstruction}
There are channels $\cN\colon\cB(\C^2)\to\cB(\C^4)$ with $\Qtw(\cN)>0$ and nearby $\cN_\epsilon$ for which
\begin{equation}\label{eq:s7-adaptive-impossible-factorization}
\cN^c\circ\cF_\epsilon=\cD_\epsilon\circ\cN_\epsilon^c
\end{equation}
cannot hold with channels $\cF_\epsilon\to\id$ and arbitrary channels $\cD_\epsilon$.
\end{proposition}
\begin{proof}
Take $\cN^c$ to be the qubit Pauli channel with Bloch multipliers $(1/4,1/4,0)$, or probabilities $(3/8,1/4,1/4,1/8)$, and take $\cN$ to be its complement with four-dimensional output, constructed from the Kraus operators $\sqrt{p_j}\sigma_j$. Its output on $I/2$ has eigenvalues $p_j$, whereas the complementary output is $I/2$. Hashing therefore gives~\cite{DW05}
\begin{equation}
\Qtw(\cN)\ge H(p)-1\ge-\log(3/8)-1=\log(4/3)>0.
\end{equation}
The Choi rank of $\cN$ is two, and the linear rank of $\cN^c$ is three. For $0<\epsilon<1/4$, change the Bloch multipliers to $(1/4,1/4,\epsilon)$. The probabilities become
\begin{equation}\label{eq:s7-adaptive-pauli-perturbation}
\left(\frac38+\frac\epsilon4,\frac14-\frac\epsilon4,
\frac14-\frac\epsilon4,\frac18+\frac\epsilon4\right).
\end{equation}
The resulting channel $\cN_\epsilon^c$ has linear rank four; its complement $\cN_\epsilon$ on the same output space tends to $\cN$, by continuity of these Kraus coefficients.

Every channel $\cD$ satisfying $\cD\circ\cN^c=\cN^c$ is the identity. Indeed, it fixes $I,X,Y$. For Kraus operators $L_j$ of $\cD$, unitality gives
\begin{equation}
\sum_j(L_jX-XL_j)(L_jX-XL_j)^\dagger
=2I-\cD(X)X-X\cD(X)=0.
\end{equation}
Every $L_j$ commutes with $X$, and similarly with $Y$, so every $L_j$ is scalar and $\cD=\id$.

If \eqref{eq:s7-adaptive-impossible-factorization} held along $\epsilon\downarrow0$ with $\cF_\epsilon\to\id$, compactness of the qubit-channel set would make every subsequential limit of $\cD_\epsilon$ fix $\cN^c$. Thus $\cD_\epsilon\to\id$. For sufficiently small $\epsilon$, both correction maps would be invertible as linear maps, giving
\begin{equation}
3=\operatorname{rank}_{\mathrm{lin}}(\cN^c\circ\cF_\epsilon)
=\operatorname{rank}_{\mathrm{lin}}(\cD_\epsilon\circ\cN_\epsilon^c)=4,
\end{equation}
a contradiction. This excludes the stated factorization; it does not exclude other block or adaptive simulations and does not establish a capacity discontinuity.
\end{proof}

Consequently, continuity is proved at positive-$\Qtw$ points with maximal complementary linear rank, along fixed complementary-rank perturbations, and on the whole qubit-to-qubit channel set. General rank-deficient positive-capacity points in larger dimensions remain to be treated. A reference channel with $\Qtw=0<\Ptw$ also lacks the entanglement-funding step used in Corollary~\ref{cor:s7-adaptive-continuity}.

\subsection{Continuity of key at every zero-key state}

The state analogue of the channel comparison uses a separable cover of the positive part of a perturbation. It does not require the comparison state to have a certificate.

\begin{lemma}[A separable cover of a positive operator]\label{lem:s7-zero-separable-cover}
If $P\ge0$ acts on $\C^a\otimes\C^b$ and $d=\min\{a,b\}$, there is an unnormalised separable operator $S\ge P$ with $\tr S\le d\tr P$.
\end{lemma}
\begin{proof}
For a normalised vector $\ket\psi=\sum_{j=1}^r s_j\ket{u_jv_j}$ in Schmidt form, $r\le d$, put $c_\psi=\sum_j s_j$. Weighted Cauchy--Schwarz gives
\begin{equation}\label{eq:s7-zero-pure-cover}
\ketbra\psi\psi\le c_\psi\sum_j s_j\ketbra{u_jv_j}{u_jv_j}=:S_\psi.
\end{equation}
Indeed, testing on any vector reduces this to $|\sum_js_jz_j|^2\le(\sum_js_j)\sum_js_j|z_j|^2$. The cover is separable and $\tr S_\psi=c_\psi^2\le r\le d$. Sum these covers in a spectral decomposition of $P$.
\end{proof}

\begin{theorem}[State-key continuity at every zero point]\label{thm:s7-zero-state}
Let $\rho,\sigma$ act on $\C^a\otimes\C^b$, with $\KD(\sigma)=0$, $d=\min\{a,b\}$ and $\delta=\tfrac12\norm{\rho-\sigma}_1$. Then
\begin{equation}\label{eq:s7-zero-state}
\KD(\rho)\le\min\{\log d,\ 2\log(1+d\delta)\}.
\end{equation}
For every trace-preserving LOCC protocol on $\rho^{\otimes n}$, its complete output $\omega_n$ obeys
\begin{equation}\label{eq:s7-zero-state-exponent}
\tr(\Pi_K\omega_n)\le(1+d\delta)^n\frac{1+\sqrt K}{2K}
\end{equation}
for every privacy test, yielding an exponential strong converse above rate $2\log(1+d\delta)$. If $\sigma$ has full rank and $\mu=\lambda_{\min}(\sigma)$, one also has $\KD(\rho)\le2\log(1+\delta/\mu)$.
\end{theorem}
\begin{proof}
The positive part $P=(\rho-\sigma)_+$ has trace $\delta$. Choose $S\ge P$ as in Lemma~\ref{lem:s7-zero-separable-cover} and set $s=\tr S\le d\delta$. If $s=0$ the states coincide. Otherwise
\begin{equation}
\rho\le\sigma+P\le\sigma+S=(1+s)\sigma_s,
\qquad \sigma_s=\frac{\sigma+S}{1+s}.
\end{equation}
The parties obtain $\sigma_s$ from $\sigma$ by replacing it with the separable state $S/s$ with public probability $s/(1+s)$, and discarding the flag from their output. Hence $\KD(\sigma_s)=0$. Only a mixture with a freely preparable state is used, not convexity of the full zero-key set. Tensoring the operator inequality and applying the same LOCC protocol gives $\omega_n\le(1+s)^n\widetilde\omega_n$, with $\KD(\widetilde\omega_n)=0$. Theorem~\ref{thm:s7-zero-privacy} proves \eqref{eq:s7-zero-state-exponent}. For $K\ge2^{nR}$ its right-hand side is at most $2^{-n[R/2-\log(1+d\delta)]}$; the private-state and classical-key error conclusions follow as in Theorem~\ref{thm:CPcompare}. The standard bound $\KD\le\log d$ follows, for example, from the regularised relative-entropy upper bound~\cite{HHHO09}. For full-rank $\sigma$, the inequality $\rho\le(1+\delta/\mu)\sigma$ gives the final assertion by the same argument.
\end{proof}

\begin{corollary}[A bound logarithmic in the local dimension]\label{cor:s7-zero-state-logarithmic}
Under the assumptions of Theorem~\ref{thm:s7-zero-state}, if $\delta<1/16$, then
\begin{equation}\label{eq:s7-zero-state-combined}
\KD(\rho)\le\min\left\{\log d,\ 2\log(1+d\delta),\
8\sqrt\delta\log d+8\hb(\sqrt\delta)\right\}.
\end{equation}
\end{corollary}
\begin{proof}
The first two bounds have been proved. The LOCC state-conversion lemma of Schmitt and Sutter~\cite[Lemma~2.1]{SchmittSutter26} converts $n+o(n)$ copies of $\sigma$ into $n-o(n)$ copies of $\rho$ with vanishing error, consuming $n\kappa_\delta+o(n)$ ebits. Alternatively, one party prepares $\rho$ locally and teleports its smaller subsystem, at cost $\log d$ ebits per copy. Their Lemma~A.4 gives
\begin{equation}\label{eq:s7-zero-conversion-modulus}
\min\{\log d,\kappa_\delta\}\le
g_d(\delta):=4\sqrt\delta\log d+4\hb(\sqrt\delta).
\end{equation}
Use the cheaper conversion, append key distillation from $\rho$, and apply Corollary~\ref{cor:s7-zero-assistance} to the zero-key source $\sigma$. The key rate is at most $2g_d(\delta)$. All block lengths have asymptotic ratio one and the composed errors vanish.
\end{proof}

\begin{corollary}[State-key continuity at positive distillable entanglement]\label{cor:s7-zero-positiveED}
Let $e=\ED(\sigma)>0$, $\delta=\tfrac12\norm{\rho-\sigma}_1<1/16$ and $d=\min\{\dim A,\dim B\}$. With $g_d$ from \eqref{eq:s7-zero-conversion-modulus}, whenever $g_d(\delta)<e$ one has
\begin{equation}\label{eq:s7-zero-positiveED}
\abs{\KD(\rho)-\KD(\sigma)}
\le\frac{g_d(\delta)\log d}{e-g_d(\delta)}.
\end{equation}
Thus $\KD$ is continuous at every state with $\ED>0$, including rank-deficient states.
\end{corollary}
\begin{proof}
The conversion in the preceding proof consumes at most $g_d(\delta)$ ebits per target copy. For any $r<e$, an additional $ng_d(\delta)/r+o(n)$ copies of $\sigma$ supply these ebits by entanglement distillation. Concatenating the conversion and key distillation from $\rho$, then taking $r\uparrow e$, yields
\begin{equation}\label{eq:s7-zero-funding}
\KD(\rho)\le\left(1+\frac{g_d(\delta)}e\right)\KD(\sigma).
\end{equation}
Theorem~1.2 of~\cite{SchmittSutter26} gives $e_\rho:=\ED(\rho)\ge e-g_d(\delta)>0$. Reversing the conversion and funding it from additional copies of $\rho$ gives $\KD(\sigma)\le[1+g_d(\delta)/e_\rho]\KD(\rho)$. Use $\KD\le\log d$ in both inequalities to obtain \eqref{eq:s7-zero-positiveED}. Each concatenation is first carried out with positive rate slack and vanishing error; the rate limits are taken afterwards.
\end{proof}

Theorem~\ref{thm:s7-zero-state} and Corollary~\ref{cor:s7-zero-positiveED} leave possible discontinuities of state key only at states with $\ED=0<\KD$. The argument does not prove an ebit-assistance inequality with additive cost for arbitrary positive-key bound entangled states.

\subsection{A sharper continuity bound at certified states}

The original certificate method provides a different quantitative refinement. Let $E_{\mathrm{cert}}(\rho)=\inf_{\sigma\in\cZ}D(\rho\|\sigma)$ and $d=\min\{\dim A,\dim B\}$.

\begin{lemma}[Continuity of $E_{\mathrm{cert}}$]\label{lem:Ecertcont}
For states $\rho,\sigma$ with $\delta=\tfrac12\norm{\rho-\sigma}_1$, $\abs{E_{\mathrm{cert}}(\rho)-E_{\mathrm{cert}}(\sigma)}\le\delta\log d+(1+\delta)\hb\bigl(\tfrac\delta{1+\delta}\bigr)$.
\end{lemma}
\begin{proof}
We use the Alicki--Fannes method~\cite{AF04} in Winter's form for relative-entropy distances~\cite[Lemma~7]{Winter16}. Joint convexity of relative entropy and convexity of $\cZ$ make $E_{\mathrm{cert}}$ convex. Moreover $0\le E_{\mathrm{cert}}\le\log d$, by comparison of a pure state with its separable Schmidt dephasing and then convexity. The identity
\begin{equation}
\sum_i p_iD(\rho_i\|\tau)-D\left(\sum_i p_i\rho_i\middle\|\tau\right)
=S\left(\sum_i p_i\rho_i\right)-\sum_i p_iS(\rho_i)\le H(p)
\end{equation}
gives $E_{\mathrm{cert}}(\sum_i p_i\rho_i)\ge\sum_i p_iE_{\mathrm{cert}}(\rho_i)-H(p)$. For $\delta>0$, put $\gamma_\pm=(\rho-\sigma)_\pm/\delta$. Apply this lower mixture bound to $(\rho+\delta\gamma_-)/(1+\delta)$ and convexity to its equal representation $(\sigma+\delta\gamma_+)/(1+\delta)$. The difference is bounded by $\delta[E_{\mathrm{cert}}(\gamma_+)-E_{\mathrm{cert}}(\gamma_-)]+(1+\delta)\hb(\delta/(1+\delta))$. The range bound and symmetry prove the claim; $\delta=0$ is immediate.
\end{proof}

\begin{theorem}[Private continuity at the certified zero set]\label{thm:privcont}
If $\sigma\in\cZ$ and $\delta=\tfrac12\norm{\rho-\sigma}_1$, then
\begin{equation}\label{eq:privcont}
\KD(\rho)\le2\delta\log d+2(1+\delta)\hb\left(\frac\delta{1+\delta}\right)
\end{equation}
for every rank of $\sigma$ and $0\le\delta\le1$. If moreover $\sigma$ has full rank with $\mu=\lambda_{\min}(\sigma)$, then $\KD(\rho)\le2\log(1+\delta/\mu)$ and $\ED(\rho)\le\log(1+\delta/\mu)$; the latter only needs $\ED(\sigma)=0$.
\end{theorem}
\begin{proof}
Proposition~\ref{prop:FE} gives $\KD\le2E_{\mathrm{cert}}$, and Lemma~\ref{lem:Ecertcont} with $E_{\mathrm{cert}}(\sigma)=0$ proves \eqref{eq:privcont}. The full-rank key bound is included in Theorem~\ref{thm:s7-zero-state}. For entanglement, tensor $\rho\le(1+\delta/\mu)\sigma$ and use the Bell ceiling for an undistillable comparison state, exactly as in Theorem~\ref{thm:CPcompare}(a).
\end{proof}

Equation~\eqref{eq:privcont} is retained as a certified-state refinement of the general zero-key bounds. Merely assuming $\ED(\sigma)=0$ would not justify any zero-key modulus at $\sigma$, since PPT states can have positive key~\cite{HHHO05}.

\subsection{Uniform finite-block approximation}

For a finite LOCC protocol $\Lambda$ on $n$ copies let $r_{n,\Lambda}(\rho)=\frac1n\max\{0,I_c(A'\rangle B')_{\Lambda(\rho^{\otimes n})}\}$ and $f_n(\rho)=\sup_\Lambda r_{n,\Lambda}(\rho)$; hashing~\cite{DW05} gives $f_n\le\ED$, and a sufficiently accurate finite protocol gives $\ED=\sup_nf_n$.

\begin{theorem}[Uniform finite-block approximation]\label{thm:uniform}
For fixed local dimensions and every $\eta>0$ there is a finite $N$ with $0\le\ED(\rho)-f_N(\rho)\le\eta$ for every state $\rho$, and $f_n\to\ED$ uniformly. For fixed channel dimensions, $\sup_\cN[Q(\cN)-\frac1nQ^{(1)}(\cN^{\otimes n})]\to0$. Consequently a sequence of fixed-dimensional states undistillable through an increasing number of copies has $\ED\to0$, and a sequence of channels with $Q^{(1)}(\cN_j^{\otimes n})=0$ for all $n\le N_j\to\infty$ has $Q(\cN_j)\to0$.
\end{theorem}
\begin{proof}
By~\cite{SchmittSutter26}, $\ED$ is continuous on the compact state space; for each $\rho$ choose a finite protocol with $r_{n_\rho,\Lambda_\rho}(\rho)>\ED(\rho)-\eta/3$, which exceeds $\ED-\eta$ on a neighbourhood by continuity of both sides; extract a finite subcover and let $N$ be a common multiple of the block lengths; repeat protocols and pad remainders using $\ED\le\log d$. For channels use~\cite{LeungSmith09}. For the last claims, a finite-block output with positive coherent information violates the reduction inequality and is one-copy entanglement distillable~\cite{HH99}.
\end{proof}

This strengthens the compactness argument of~\cite{TWMAH26,TironeEtAl26} to the whole state space, and explains why the finite-use obstructions of Sec.~\ref{sec:smprivate} cannot by themselves yield a positive quantum rate bounded away from zero, compatibly with~\cite{CEMOPS15}. It gives no finite test separating zero from arbitrarily small positive capacity.

\section{Extendibility}\label{sec:smext}

Extendibility is the natural finite-copy counterpart of the antidegradability used in Sec.~\ref{sec:smwerner}. We give a self-contained proof, with an explicit extension, of the Werner threshold of Johnson and Viola, compute exact distances to the extendible sets, determine the distributed $(p,q)$-extendibility regions of isotropic states, two-qubit Werner states and depolarising channels exactly, and obtain stronger constructive and converse bounds for Werner states in higher dimensions.

\subsection{Ordinary \texorpdfstring{$k$}{k}-extendibility of Werner states}

A state $\rho_{AB}$ is $k$-extendible if there is a state $\Omega_{AB_1\cdots B_k}$, invariant under permutations of the $B_i$, with every $AB_i$ marginal equal to $\rho$.

\begin{theorem}[Werner threshold~\cite{JV13}, with an explicit extension]\label{thm:JV}
For $d\ge2$ and $k\ge1$, $W_d(f)$ is $k$-extendible if and only if $f\ge-\min\{1,(d-1)/k\}$. Writing $r=\min\{k,d-1\}$, an explicit extension at the threshold is $\Omega_{\min}=P_{\min}/\tr P_{\min}$, where
\begin{equation}\label{eq:Pmin}
H_{d,k}=\sum_{i=1}^kF_{AB_i},\qquad P_{\min}=\prod_{j=-r+1}^{k}\frac{jI-H_{d,k}}{j+r}
\end{equation}
is the spectral projector of $H_{d,k}$ onto its least eigenvalue $-r$; for $-r/k\le f\le1$, $\Omega_f=\theta\,\Omega_{\min}+(1-\theta)P_{\mathrm{Sym}^{k+1}}/\tr P_{\mathrm{Sym}^{k+1}}$ with $\theta=(1-f)/(1+r/k)$ is a symmetric extension of $W_d(f)$.
\end{theorem}
\begin{proof}
Order the factors as $B_1,\dots,B_k,A$. Then $H_{d,k}$ is the Jucys--Murphy element $J_{k+1}=\sum_{i\le k}(i,k{+}1)$ of $S_{k+1}$ in the tensor representation. By Schur--Weyl duality the representation decomposes into Young shapes with at most $d$ rows, and in the Young basis $J_{k+1}$ acts diagonally with eigenvalue the content (column minus row) of the box containing $k+1$; this follows by induction from $J_{j+1}=s_jJ_js_j+s_j$ and the $2\times2$ form $s_j=\bigl(\begin{smallmatrix}1/t&\sqrt{1-1/t^2}\\\sqrt{1-1/t^2}&-1/t\end{smallmatrix}\bigr)$ of an adjacent transposition on a pair of standard tableaux with content difference $t$. Contents in shapes with at most $d$ rows are at least $1-d$, and at least $-k$ since $\abs{J_{k+1}}\le k$; the hook shape $(k+1-r,1^r)$ with $k+1$ in the bottom box of its first column attains $-r$. Hence $\lambda_{\min}(H_{d,k})=-r$, all eigenvalues are integers in $[-r,k]$, and \eqref{eq:Pmin} is the spectral projector. If $\Omega$ is any $k$-extension of $W_d(f)$ then $kf=\tr(H_{d,k}\Omega)\ge-r$, which proves necessity. For sufficiency, $H_{d,k}$ commutes with $U^{\otimes(k+1)}$ and with permutations of the $B_i$, so every $AB_i$ marginal of $\Omega_{\min}$ is the same Werner state, with swap expectation $-r/k$; the symmetric projector extends $W_d(1)$; mix.
\end{proof}

For $f<0$ the largest extension order is $k_{\max}=\lfloor(d-1)/(-f)\rfloor$; the reference state $\seed=W_8(-1/181)$ is $1267$-extendible but not $1268$-extendible, and $\Omega_{\min}$ with $r=7$ and $k=1267$ has exactly $\seed$ as its marginal. Along the certified interval $f\in[-1/181,0)$ the index diverges as $f\uparrow0$; every member is $2$-extendible, so no member has one-way distillable key or entanglement~\cite{ML09}, and only two-way protocols are relevant to their (zero) key.

\begin{proposition}[Exact distances to the $k$-extendible set]\label{prop:extdist}
Let $a=(1-f)/2$ be the antisymmetric weight of $W_d(f)$ and $b_k=\min\{1,\tfrac12(1+\tfrac{d-1}k)\}$. Over the $k$-extendible states $\mathrm{EXT}_k$, all three distances vanish when $a\le b_k$, and for $a>b_k$
\begin{align}
\inf_{\sigma\in\mathrm{EXT}_k}D(W_d(f)\|\sigma)&=a\log\frac a{b_k}+(1-a)\log\frac{1-a}{1-b_k},\\
\inf_{\sigma\in\mathrm{EXT}_k}D_{\max}(W_d(f)\|\sigma)&=\log\frac a{b_k},\qquad
\inf_{\sigma\in\mathrm{EXT}_k}\tfrac12\norm{W_d(f)-\sigma}_1=a-b_k .
\end{align}
\end{proposition}
\begin{proof}
The Werner twirl maps $k$-extensions to $k$-extensions (apply the sampled unitary to every register) and fixes $W_d(f)$, so by data processing the references may be taken Werner. The two spectral sectors are orthogonal and normalised within themselves, so each optimisation is binary classical in the antisymmetric weight $b\le b_k$ (Theorem~\ref{thm:JV}), and all three functionals are monotone in $b$ on $[0,a]$.
\end{proof}

This recovers the Werner specialisation of~\cite[Proposition 1]{KDWW21}. Fixed-$k$ regularisation is not a rate bound: $\sigma=\tfrac1k\rho+\tfrac{k-1}k\rho_A\otimes\rho_B$ is $k$-extendible with $\rho\le k\sigma$, so $\frac1nE_{R,k}(\rho^{\otimes n})\to0$ for every state; the finite-$n$ inequalities of~\cite{KDWW21} retain the dimension dependence.

\subsection{Distributed \texorpdfstring{$(p,q)$}{(p,q)}-extendibility}\label{sec:pq}

Following Ahmed and Smith~\cite{AhmedSmith26,ALBSK26}, with $N=p+q$, $p\ge q\ge1$ and $\lambda=q/N$, a state $\rho_{AB}$ is $(p,q)$-extendible if there is a finite-dimensional state $\Omega_{AC_1\cdots C_N}$ such that for every $q$-subset $S$ a channel $\cR_S\colon C_S\to B$ satisfies $(\id_A\otimes\cR_S)(\Omega_{AC_S})=\rho_{AB}$; it is symmetrically extendible if $\Omega$ can be taken permutation invariant with identical shares. Castro-Landolt, Ahmed and Smith~\cite[Theorem~3]{CAS26} proved the converse bound
\begin{equation}\label{eq:CAS}
\tr(\Phi_d\rho)\le\lambda+\frac{1-\lambda}d=\frac{1+(d-1)\lambda}d\qquad\text{for every $(p,q)$-extendible $\rho$ on $\C^d\otimes\C^d$},
\end{equation}
through the approximate Lov\'asz theta function of the Kneser graph. We show that this bound is attained exactly by a finite extension.

\begin{theorem}[Exact isotropic region]\label{thm:iso}
Let $\rho_F=F\Phi_d+\frac{1-F}{d^2-1}(I-\Phi_d)$. Then $\rho_F$ is symmetrically $(p,q)$-extendible if and only if $F\le[1+(d-1)q/(p+q)]/d$, and the endpoint is attained by an extension with shares of dimension at most $d^5$.
\end{theorem}
\begin{proof}
Necessity is \eqref{eq:CAS}. For sufficiency give each share a $d$-level register, let $\ket{W^{(j)}_N}=N^{-1/2}\sum_{i=1}^N\ket{0\cdots0\,j_i\,0\cdots0}$ for $1\le j\le d-1$, $L=1+(d-1)\lambda$, and
\begin{equation}\label{eq:Wcode}
\ket\Psi_{AC_1\cdots C_N}=\frac1{\sqrt L}\Bigl[\ket0_A\ket0^{\otimes N}+\sqrt\lambda\sum_{j=1}^{d-1}\ket j_A\ket{W^{(j)}_N}\Bigr].
\end{equation}
For a $q$-subset $S$, decode the orthonormal vectors $\ket0^{\otimes q},\ket{W^{(1)}_q},\dots,\ket{W^{(d-1)}_q}$ of $C_S$ to $\ket0,\dots,\ket{d-1}$ by a partial isometry $D_S$ and send everything else to $\ket0$: $\cR_S(X)=D_SXD_S^\dagger+\tr[(I-D_S^\dagger D_S)X]\ketbra00$. The identity $\ket{W^{(j)}_N}=\sqrt\lambda\ket{W^{(j)}_q}_S\ket0_{S^c}+\sqrt{1-\lambda}\ket0_S\ket{W^{(j)}_{N-q}}_{S^c}$ gives the same decoded state for every $S$,
\begin{equation}
\omega_{AB}=\frac1L\Bigl[\ketbra vv+\lambda(1-\lambda)\sum_{j=1}^{d-1}\ketbra{j0}{j0}\Bigr],\qquad \ket v=\ket{00}+\lambda\sum_{j=1}^{d-1}\ket{jj},\qquad \tr(\Phi_d\omega)=\frac Ld .
\end{equation}
Apply the isotropic $U\otimes\bar U$ twirl: Alice rotates her register by $U$, a classical copy of the label is appended to every share, and every decoder applies $\bar U$ after $\cR_S$. The Haar average lies in the convex hull of the compact orbit, so by Carath\'eodory at most $d^4$ labels give the exact twirl (Lemma~\ref{lem:twirl} gives an explicit ensemble), and the shares stay finite. The output is $\rho_{L/d}$ with a permutation-invariant extension. Since the fidelity-zero isotropic state is the twirl of a product state, flag mixtures give every $F\le L/d$.
\end{proof}

\begin{lemma}[Explicit finite twirl]\label{lem:twirl}
Let $G_d$ be the monomial unitaries $DP$ with $P$ a permutation matrix and $D$ diagonal with cube-root-of-unity entries, $g=\abs{G_d}=3^dd!$, and $H_d$ the discrete Fourier matrix. The ensemble $\{U\in G_d$ with weight $1/[(d+1)g]\}\cup\{U_1H_dU_2$ with weight $d/[(d+1)g^2]\}$ implements the isotropic twirl exactly under $U\otimes\bar U$, and the Werner twirl under $U\otimes U$.
\end{lemma}
\begin{proof}
Averaging over cube roots of unity kills every matrix unit $\ketbra{ij}{kl}$ except those with $i=j,k=l$ or $i=k,j=l$, and permutation averaging then leaves $\mathrm{span}\{I,\Phi_d,D_0\}$ with $D_0=\sum_i\ketbra{ii}{ii}$. Flatness of $H_d$ gives $T_{G_d}[(H_d\otimes\bar H_d)D_0(H_d\otimes\bar H_d)^\dagger]=(I+d\Phi_d-D_0)/d$, so $\tfrac1{d+1}T_{G_d}+\tfrac d{d+1}T_{G_d}\circ\mathrm{Ad}_{H_d\otimes\bar H_d}\circ T_{G_d}$ maps into $\mathrm{span}\{I,\Phi_d\}$ while preserving trace and $\Phi_d$-overlap, which determine the isotropic twirl. Partial transposition of the second factor gives the Werner statement.
\end{proof}

\begin{corollary}[Depolarising channels and two-qubit Werner states]\label{cor:depol}
\textup{(a)} The depolarising channel $\cD_s(X)=sX+(1-s)\tr(X)I/d$, $-1/(d^2-1)\le s\le1$, is $(p,q)$-extendible (its Choi state is) if and only if $s\le[1+dq/(p+q)]/(d+1)$; the endpoint extension is the Choi state of an explicit broadcast channel to $N$ shares from which every $q$-subset recovers $\cD_s$. \textup{(b)} The two-qubit Werner state $W_2(f)$ is $(p,q)$-extendible if and only if $f\ge-q/(p+q)$. \textup{(c)} $\max\{\tr(\Phi_d\rho):\rho\ (p,q)\text{-extendible}\}=[1+(d-1)q/(p+q)]/d$, attained with $\rho_A=I/d$.
\end{corollary}
\begin{proof}
(a) The Choi state of $\cD_s$ is isotropic with $F=s+(1-s)/d^2$; the extension \eqref{eq:Wcode} has Alice marginal $I/d$ after twirling, hence is a Choi state. (b) A fixed Bob unitary maps $W_2(f)$ to the isotropic state with $F=(1-f)/2$. (c) is \eqref{eq:CAS} with Theorem~\ref{thm:iso}.
\end{proof}

This proves Theorem~\ref{thm:iso} for isotropic states, depolarising channels and two-qubit Werner states. For $d\ge3$, the swap expectation is not determined by the singlet-fraction bound \eqref{eq:CAS}. We next give stronger constructions and two complementary converses. They substantially reduce the unresolved region without determining it for all parameters.

\subsubsection{Constructive bounds for Werner states}

\begin{proposition}[Finite symmetric extensions of Werner states]\label{prop:wernerpq}
Let $d\ge2$, $N=p+q$ and $p\ge q\ge1$. Then
\begin{equation}\label{eq:coherentwerner}
f\ge-1+\frac{\binom{N-d+1}{q}}{\binom Nq}
\quad\Longrightarrow\quad
W_d(f)\ \text{is symmetrically $(p,q)$-extendible},
\end{equation}
where the numerator is defined to be zero when $N-d+1<q$. At the endpoint the shares have dimension at most $Nd^5$. Combining this construction with a quantum threshold code gives
\begin{equation}\label{eq:wernersuff}
f\ge-\min\left\{1,\max\left\{\frac{d-1}{p-q+2},\,
1-\frac{\binom{N-d+1}{q}}{\binom Nq}\right\}\right\}
\quad\Longrightarrow\quad
W_d(f)\ \text{is symmetrically $(p,q)$-extendible}.
\end{equation}
\end{proposition}
\begin{proof}
First suppose $m=N-d+2\ge q$. Reserve $d-2$ shares $H_1,\ldots,H_{d-2}$, and use the remaining $m$ as encoded shares. On the $d$ registers $AH_1\cdots H_{d-2}D$ take the normalised determinant state
\begin{equation}
\ket{\epsilon_d}=\frac1{\sqrt{d!}}\sum_{\pi\in S_d}\operatorname{sgn}(\pi)
\ket{\pi(0),\ldots,\pi(d-1)}.
\end{equation}
Put $u=q/m$, $M=u^{-1/2}\ketbra00+\sum_{j=1}^{d-1}\ketbra jj$, and $Z=u^{-1}+d-1$. Define the isometry $V\colon D\to C_1\cdots C_m$ by
$V\ket0=\ket0^{\otimes m}$ and $V\ket j=\ket{W_m^{(j)}}$ for $j>0$, using the single-excitation vectors from \eqref{eq:Wcode}. Prepare
\begin{equation}\label{eq:werner-determinant-source}
\ket\Psi=\sqrt{d/Z}\,(I_{AH_1\cdots H_{d-2}}\otimes VM)\ket{\epsilon_d}.
\end{equation}
This vector is normalised because the $D$ marginal of the determinant is $I/d$. The filter is part of the source preparation, so every recovery channel below is trace preserving.

A recovery subset containing a reserved share outputs one such share. Swapping $A$ with any $H_i$ negates \eqref{eq:werner-determinant-source}, so its decoded swap expectation is $-1$. A subset consisting only of encoded shares maps $\ket0^{\otimes q},\ket{W_q^{(1)}},\ldots,\ket{W_q^{(d-1)}}$ coherently to $\ket0,\ldots,\ket{d-1}$ and sends their orthogonal complement to $\ket0$. On the virtual register $D$ this induces the amplitude-damping channel with Kraus operators
\begin{equation}
K_0=\ketbra00+\sqrt u\sum_{j>0}\ketbra jj,\qquad
K_j=\sqrt{1-u}\ketbra0j\quad(j>0).
\end{equation}
Before decoding, its $AD$ marginal is
\begin{equation}
\rho_{AD}=\frac{(I\otimes M)(I-F_d)(I\otimes M)}{(d-1)Z}.
\end{equation}
The unnormalised antisymmetric vector for a pair $0<j$ is $\ket{0j}-u^{-1/2}\ket{j0}$ and contributes $-1-u$ to the decoded swap numerator. Each pair $0<i<j$ contributes $-2u$. Thus the decoded swap expectation when no reserved share is present is
\begin{equation}
\frac{-(d-1)(1+u)-(d-1)(d-2)u}{(d-1)Z}=-u.
\end{equation}

Attach each share's original index as a local classical label, then average over permutations of the full labelled shares. The source is now permutation invariant, and every recovery subset can identify its available roles from its local labels. The probability that a fixed $q$-subset contains only encoded shares is $P_0=\binom mq/\binom Nq$, giving the same averaged output for each subset and the swap expectation
\begin{equation}\label{eq:werner-determinant-swap}
-(1-P_0)-P_0q/m=-1+\frac{\binom{m-1}q}{\binom Nq}.
\end{equation}
Apply a finite Werner twirl to this common output by rotating Alice and copying the unitary label to each share; each decoder performs the corresponding output rotation. Carath\'eodory's theorem applied to the output-state orbit gives at most $d^4$ labels. Every share therefore has dimension at most $d\cdot N\cdot d^4=Nd^5$, and the output is the Werner state in \eqref{eq:coherentwerner}. If $m<q$, repeat the construction in dimension $d'=N-q+2\le d$, where $m'=q$ and $u=1$, then embed into dimension $d$ and twirl. This gives $f=-1$, as specified by the binomial convention. Flag mixtures with $W_d(1)$ give all larger values of $f$.

For the other sufficient condition in \eqref{eq:wernersuff}, take an ordinary $k=p-q+2$ extension from Theorem~\ref{thm:JV}. Place $B_1,\ldots,B_{k-1}$ in separate shares and encode $B_k$ in the remaining $2q-1$ shares using a $(q,2q-1)$ quantum threshold code~\cite{CGL99}. Every $q$-subset contains a plain share or is an authorised subset of that code. Local role labels and permutation averaging make the extension symmetric. This gives $f\ge-\min\{1,(d-1)/(p-q+2)\}$. The two constructions need not dominate one another for all parameters, so \eqref{eq:wernersuff} retains both.
\end{proof}

For fixed $d$ and $\lambda=q/N\to0$, these constructions determine the leading behaviour of the most negative admissible Werner parameter. Indeed, setting $r=d-1$, the probability of selecting at least one of $r$ fixed positions gives
\begin{equation}
r\lambda-\binom r2\lambda^2
\le1-\frac{\binom{N-r}q}{\binom Nq}\le r\lambda.
\end{equation}
The lower estimate is the two-term inclusion--exclusion bound, since the probability of selecting a specified pair is $q(q-1)/[N(N-1)]\le\lambda^2$. Conversely, simultaneous recovery on $\lfloor N/q\rfloor$ disjoint subsets gives an ordinary extension, so Theorem~\ref{thm:JV} bounds the magnitude of a negative admissible $f$ by $r/\lfloor N/q\rfloor\le r\lambda/(1-\lambda)$. The infimum of the admissible $f$ is consequently $-(d-1)\lambda+O_d(\lambda^2)$. This fixes the leading coefficient without asserting the exact finite-parameter threshold $-(d-1)q/N$.

\subsubsection{A converse from the ordinary swap spectrum and the disjointness graph}

We use the standard spectrum of the Kneser graph~\cite[Sec.~9.4]{GodsilRoyle01}, also underlying the distributed-recovery approach of~\cite{AhmedSmith26,CAS26}. We record the needed form and its proof to specify precisely what is used.

\begin{lemma}\label{lem:pq-kneser}
Let $N\ge2q$. The graph whose vertices are the $q$-subsets of $[N]$ and whose edges join disjoint subsets has degree $\Delta=\binom{N-q}q$ and least adjacency eigenvalue $-\eta\Delta$, where $\eta=q/(N-q)$. Consequently, for vectors $y_S$ in a common complex Hilbert space,
\begin{equation}\label{eq:pq-kneser}
\frac1{\binom Nq\Delta}\sum_{S\cap T=\varnothing}\operatorname{Re}\braket{y_S}{y_T}
\ge-\frac\eta{\binom Nq}\sum_S\norm{y_S}^2,
\end{equation}
with the edge sum over ordered disjoint pairs.
\end{lemma}
\begin{proof}
For a $j$-subset $T$, let $h_T(S)=\mathbf1_{T\subseteq S}$ and let $\mathcal V_j$ be the span of these inclusion functions on the $q$-subsets. Summing $h_{T\cup\{a\}}$ over $a\notin T$ shows that $\mathcal V_{j-1}\subseteq\mathcal V_j$. Counting disjoint $q$-subsets containing $T$ and using inclusion--exclusion gives
\begin{equation}
(A_Gh_T)(S)=\binom{N-q-j}{q-j}\mathbf1_{S\cap T=\varnothing}
=\binom{N-q-j}{q-j}\sum_{R\subseteq T}(-1)^{|R|}h_R(S).
\end{equation}
The adjacency operator therefore acts on $\mathcal V_j/\mathcal V_{j-1}$ as $(-1)^j\binom{N-q-j}{q-j}$. Self-adjointness makes the orthogonal differences invariant, and they exhaust the function space at $j=q$. The binomial magnitudes are nonincreasing in $j$, since their consecutive ratio is $(q-j)/(N-q-j)\le1$. The least eigenvalue is the $j=1$ value, $-\binom{N-q-1}{q-1}=-\eta\Delta$; its eigenspace is nonzero because the degree-one inclusion functions are not all constant. Apply $A_G+\eta\Delta I\ge0$ to the vector-valued function $S\mapsto y_S$ to obtain \eqref{eq:pq-kneser}.
\end{proof}

\begin{theorem}[A converse for arbitrary subset decoders]\label{thm:pq-star-converse}
Let $d\ge2$ and $N=p+q\ge2q\ge2$, and set $k=\lfloor N/q\rfloor$, $r=\min\{d-1,k\}$ and $\lambda=q/N$. For any source with Alice's system $\C^d$ and channels recovering states on $\C^d\otimes\C^d$ $\omega^S_{AB}$, which need not be identical, let $\overline f=\binom Nq^{-1}\sum_S\tr(F_d\omega^S)$. Then
\begin{equation}\label{eq:pq-star-converse}
\overline f\ge-\lambda-\frac{(r-1)(1-\lambda)}{k-1}.
\end{equation}
In particular, $(p,q)$-extendibility of $W_d(f)$ requires this lower bound for $f$. It holds also for limits in which the finite share dimensions vary.
\end{theorem}
\begin{proof}
Give each recovery subset its own private pure ancilla, dilate its channel to a unitary $U_S$ with a $d$-dimensional output factor, and purify the enlarged common source to $\ket\psi$. The pulled-back output matrix units and swaps are
\begin{equation}\label{eq:pq-dilated-swaps}
e^S_{ij}=U_S^\dagger(E^{B_S}_{ij}\otimes I)U_S,\qquad
V_S=\sum_{i,j}E^A_{ij}\otimes e^S_{ji}.
\end{equation}
Thus $V_S^\dagger=V_S$, $V_S^2=I$ and $\bra\psi V_S\ket\psi=f_S=\tr(F_d\omega^S)$. Output algebras for disjoint subsets commute because their physical supports and ancillas are disjoint. They can be decoded simultaneously; no such commutation is assumed for overlapping subsets.

For a clique $\mathcal C$ of $k$ pairwise disjoint subsets, $H_{\mathcal C}=\sum_{S\in\mathcal C}V_S$ is unitarily equivalent to the ordinary swap star tensored with unused factors. Its spectrum lies in $[-r,k]$ by the calculation in Theorem~\ref{thm:JV}, and functional calculus gives
\begin{equation}
H_{\mathcal C}^2\le(k-r)H_{\mathcal C}+krI.
\end{equation}
Let $z$ be the average of $\operatorname{Re}\bra\psi V_SV_T\ket\psi$ over ordered disjoint pairs. Average this inequality over all $k$-cliques. Permutations of $[N]$ act transitively on vertices and on ordered edges, so
\begin{equation}\label{eq:pq-edge-upper}
k+k(k-1)z\le k(k-r)\overline f+kr,
\qquad z\le\frac{(k-r)\overline f+r-1}{k-1}.
\end{equation}
For $y_S=V_S\ket\psi-\overline f\ket\psi$, the average squared norm is $1-\overline f^{\,2}$ and the average ordered-edge inner product is $z-\overline f^{\,2}$. Equation~\eqref{eq:pq-kneser} therefore gives
\begin{equation}\label{eq:pq-edge-lower}
z\ge(1+\eta)\overline f^{\,2}-\eta.
\end{equation}
The swaps themselves need not commute even on disjoint subsets, since they share Alice's factor; neither of these steps assumes that they do.

Combining \eqref{eq:pq-edge-upper} and \eqref{eq:pq-edge-lower} yields
\begin{equation}
(k-1)(1+\eta)\overline f^{\,2}-(k-r)\overline f-(k-1)\eta-r+1\le0.
\end{equation}
Put $h=N-kq$ and $\theta=h/(N-q)=1-(k-1)\eta$. The left side factors as $(\overline f-1)[(k-\theta)\overline f+r-\theta]$. Since $-1\le\overline f\le1$, this proves
\begin{equation}
\overline f\ge-\frac{r-\theta}{k-\theta}
=-\frac{r-1+(k-r)q/N}{k-1},
\end{equation}
which is \eqref{eq:pq-star-converse}. The constants are independent of the share dimensions and the inequality is continuous in the recovered expectations, proving the assertion about limits.
\end{proof}

The improvement in the magnitude of the allowed negative parameter over the disjoint-subset bound is exactly
\begin{equation}\label{eq:pq-star-improvement}
\frac rk-\left[\lambda+\frac{(r-1)(1-\lambda)}{k-1}\right]
=\frac{(k-r)(N-kq)}{k(k-1)N}.
\end{equation}
It is strictly positive when $k>d-1$ and $q\nmid N$. For $d=2$ the result is $f\ge-q/N$, agreeing with the exact region already proved in Corollary~\ref{cor:depol}.

\subsubsection{A complementary converse for overlapping recovery choices}

When $k\le d-1$, the preceding converse can be trivial. The following bound retains different information from the same disjointness graph.

\begin{theorem}\label{thm:pq-overlap-converse}
Let $d\ge3$ and $N>(d-1)q$, and set $\eta=q/(N-q)$. If $W_d(f)$ is $(p,q)$-extendible, then
\begin{equation}\label{eq:pq-overlap-converse}
f\ge-\frac{5d-4+\eta(d-2)(d+1)}{7d-2-\eta(d-2)(d+1)}.
\end{equation}
This necessary condition also holds in the closure over finite share dimensions. In particular, $W_d(-1)$ can have such an extension only if $N\le(d-1)q$.
\end{theorem}
\begin{proof}
Use the common dilation from \eqref{eq:pq-dilated-swaps} and define
\begin{equation}
O_S=\frac{E^A_{01}e^S_{02}-E^A_{02}e^S_{01}}{\sqrt2},\qquad
x_S=O_S\ket\psi.
\end{equation}
The operator $O_S^\dagger O_S$ is the projector onto the normalised antisymmetric vector on levels $1,2$ of the decoded pair. Thus $\norm{x_S}^2=a=(1-f)/[d(d-1)]$. Average these positive Gram matrices over a common $U(d)$ rotation of Alice's and all decoded matrix units. This is an average of mathematical Gram matrices, so it requires no simultaneous implementation of overlapping decoders.

For disjoint decoded outputs $B,C$ put $C_3=F_{AB}F_{AC}$. The three-system twirl obeys
\begin{equation}\label{eq:pq-triple-twirl}
\mathcal T\bigl(\operatorname{Re}(O_B^\dagger O_C)\bigr)
=\frac{F_{AB}+F_{AC}+(d-1)F_{BC}-\tfrac d2(C_3+C_3^\dagger)-I}
{d(d-2)(d^2-1)}.
\end{equation}
To verify this identity, use the permutation-operator description of the $U\otimes U\otimes U$ commutant~\cite{EggelingWerner01}. The six permutation operators are linearly independent for $d\ge3$, and their Hilbert--Schmidt inner products with either side of \eqref{eq:pq-triple-twirl}, in the order $I,F_{AB},F_{AC},F_{BC},C_3,C_3^\dagger$, are $0,0,0,1,-1/2,-1/2$. The right side lies in their span, and these equalities follow by $\tr(P_\pi)=d^{\#\text{cycles}(\pi)}$, proving the twirl identity.

Let $g$ and $z$ be the averages of $\langle F_{BC}\rangle$ and $\operatorname{Re}\langle C_3\rangle$ over disjoint pairs. The average edge inner product of the twirled Gram matrix is
\begin{equation}
b=\frac{2f+(d-1)g-dz-1}{d(d-2)(d^2-1)}.
\end{equation}
Equation~\eqref{eq:pq-kneser} gives $b\ge-\eta a$, or
\begin{equation}\label{eq:pq-triple-constraint}
L(f,g,z):=2f+(d-1)g-dz-1+\eta(d-2)(d+1)(1-f)\ge0.
\end{equation}
Twirl the averaged decoded triple and symmetrise $B,C$. Its possible triples $(f,g,z)$ form the convex hull of
\begin{equation}
(1,1,1),\quad(-1,-1,1),\quad(-\tfrac12,1,-\tfrac12),\quad(\tfrac12,-1,-\tfrac12).
\end{equation}
Indeed the first two triples are the symmetric and antisymmetric sectors. On the standard representation of $S_3$, $F_{AB}+F_{AC}=-F_{BC}$ and $(C_3+C_3^\dagger)/2=-I/2$; diagonalising $F_{BC}$ gives the remaining two endpoints. This is the elementary three-system permutation decomposition used in~\cite{EggelingWerner01}.

At these four vertices $L$ has values $0,-A,B,D$, where
\begin{align}
A&=2(d+1)[1-\eta(d-2)]>0,\nonumber\\
B&=\tfrac32(d-2)[1+\eta(d+1)],\nonumber\\
D&=\tfrac12(d-2)[-1+\eta(d+1)].
\end{align}
Set $c=(A+2B)/[2(A+B)]$. The affine function $f+c-L/[2(A+B)]$ takes values $1+c,0,0,(2A+3B-D)/[2(A+B)]$ on these vertices, all nonnegative because $3B-D=(d-2)[5+4\eta(d+1)]>0$. Thus $L\ge0$ implies $f\ge-c$, and simplification gives \eqref{eq:pq-overlap-converse}. The assumed $N>(d-1)q$ ensures $A>0$ and makes this lower bound strictly greater than $-1$. Continuity proves the closure statement.
\end{proof}

\subsubsection{Structure at the antisymmetric endpoint}

The necessary condition \(N\le(d-1)q\) does not establish attainability when equality holds. Saturation nevertheless forces an exact structure.

\begin{proposition}\label{prop:s7-endpoint-factorization}
Let \(d\ge3\), \(N=(d-1)q\), and suppose a finite-dimensional distributed extension recovers \(W_d(-1)\) from every \(q\)-subset. Fix a unitary dilation of each decoder, with its own initially pure ancilla, and purify the common source. For every partition \(\mathcal C\) of \([N]\) into \(d-1\) subsets of size \(q\), the corresponding simultaneous decoded pure state has the form
\begin{equation}\label{eq:s7-endpoint-factorization}
\ket{\epsilon_d}_{A\,\{B_S:S\in\mathcal C\}}
\otimes\ket{\chi_{\mathcal C}}_{\{J_S:S\in\mathcal C\}E},
\end{equation}
where \(J_S\) is the discarded output of the decoder and \(\ket{\epsilon_d}\) is the normalized determinant state. In particular, if \(\mathcal E_S\) is the marginal encoding channel from a logical \(d\)-dimensional system to the shares \(C_S\), its decoder isometry \(V_S\) satisfies
\begin{equation}\label{eq:s7-endpoint-pair-channel}
V_S\mathcal E_S(X)V_S^\dagger
=\frac{\tr(X)I_d-X^T}{d-1}\otimes\tau_S
\end{equation}
for a fixed state \(\tau_S\).
\end{proposition}
\begin{proof}
Every decoded pair has swap expectation \(-1\). Since \(I+F_{AB_S}\ge0\), the simultaneous output is supported in the common \(-1\) eigenspace of the \(d-1\) swaps \(F_{AB_S}\). These star transpositions generate the permutation group on the \(d\) decoded systems. Their common eigenspace is therefore \(\wedge^d\C^d\), which is one-dimensional. A pure marginal factors from its purifying systems, proving \eqref{eq:s7-endpoint-factorization}.

Alice's marginal is \(I_d/d\), so the source is the normalized Choi state of an encoding channel. Trace all decoded systems except \(AB_SJ_S\) in \eqref{eq:s7-endpoint-factorization}. This gives \(W_d(-1)_{AB_S}\otimes\tau_S\). Equality of normalized Choi operators gives \eqref{eq:s7-endpoint-pair-channel}. The isometry \(V_S\) is fixed independently of the partition; the displayed product identity therefore holds for the same marginal encoding channel whenever \(S\) occurs.
\end{proof}

For the unresolved case \(d=4,N=6,q=2\), use the pulled-back matrix units \(e^S_{ij}\) of \eqref{eq:pq-dilated-swaps}. The determinant identity implies, for every perfect matching \(\mathcal C\),
\begin{equation}\label{eq:s7-endpoint-charges}
\left(E^A_{ij}+\sum_{S\in\mathcal C}e^S_{ij}\right)\ket\psi
=\delta_{ij}\ket\psi.
\end{equation}
Comparing the matchings \(ab|cd|ef\) and \(ac|bd|ef\) gives
\((e^{ab}_{ij}+e^{cd}_{ij}-e^{ac}_{ij}-e^{bd}_{ij})\ket\psi=0\).
Conditioning Alice on outcome zero also gives three projectors for each pair whose sum is identity on the conditional vector; equal-colour projectors for disjoint pairs annihilate that vector. These are state-dependent relations. The known equality \(\chi_q(KG(6,2))=4\)~\cite{WocjanElphickDarbari20} requires completeness and edge orthogonality as operator identities on a common Hilbert space. The pair matrix units need not preserve the encoded logical support, so the state-dependent relations do not supply such a representation. Neither endpoint existence nor the remaining reference-state cases are decided by this argument.

\subsubsection{The reference state and an exact qutrit example}

For $\seed=W_8(-1/181)$ and $q=8$, the construction \eqref{eq:coherentwerner} reaches all $8\le p\le10106$. To locate its endpoint exactly, the expression $1-\binom{N-7}8/\binom N8$ decreases with $N$, and
\begin{align}
1-\frac{\binom{10107}8}{\binom{10114}8}-\frac1{181}
&=\frac{1982916304976349515}{3730554700608033210150128}>0,\nonumber\\
1-\frac{\binom{10108}8}{\binom{10115}8}-\frac1{181}
&=-\frac{202919100669073251}{14932552748971213265005360}<0.
\end{align}
The converse \eqref{eq:pq-star-converse} excludes every $p\ge10129$. In fact, for $N=10136+h=8\cdot1267+h$, $1\le h\le7$, one has $k=1267$, $r=7$ and
\begin{equation}\label{eq:pq-reference-gap}
\frac1{181}-\left[\frac8N+\frac{6(1-8/N)}{1266}\right]
=\frac{30h}{38191(10136+h)}>0.
\end{equation}
For $p\ge10136$ the ordinary disjoint-subset bound already excludes the state. Moreover \eqref{eq:pq-reference-gap} is robust: for arbitrary decoded outputs and $p=10128+h$, trace-norm duality gives
\begin{equation}\label{eq:pq-reference-distance}
\frac1{\binom N8}\sum_{|S|=8}\frac12\norm{\omega^S-\seed}_1
\ge\frac{15h}{38191(10136+h)},\qquad1\le h\le7.
\end{equation}
Indeed $|\tr(F_8\omega^S)+1/181|\le\norm{\omega^S-\seed}_1$, and averaging followed by \eqref{eq:pq-star-converse} proves the claim. Thus precisely twenty-two integer values, $10107\le p\le10128$, remain unclassified by these bounds.

The determinant construction \eqref{eq:coherentwerner} need not be
optimal. For $d=3,N=5,q=2$ it gives $f=-7/10$, whereas the following
explicit certificate gives a strictly smaller parameter.

\begin{proposition}\label{prop:pq-rational}
The Werner state $W_3(-1769/2500)$ is symmetrically
$(3,2)$-extendible. A source on $(\C^3)^{\otimes6}$ and ten channels
from two qutrits to one qutrit suffice before finite role-label
symmetrization, a Werner twirl, and a flag mixture.
\end{proposition}
\begin{proof}
The file \texttt{d3\_N5\_q2\_exact\_certificate.json} specifies
an integer vector $w\in\mathbb Z^{729}$ and ten integer matrices
$B_S\in\mathbb Z^{27\times27}$, indexed by pairs
$S\subseteq\{1,\ldots,5\}$. The source order is
$A,C_1,\ldots,C_5$. For each decoder, the Choi order is output
followed by the two input shares, in increasing order. Define
\begin{align}
\Omega&=\frac{ww^T}{w^Tw},\qquad Q_S=B_SB_S^T,\nonumber\\
T_S&=\tr_{\mathrm{out}}Q_S,\qquad
L_S=\max_i\sum_j|(T_S)_{ij}|,\nonumber\\
J_S&=\frac{Q_S+\ketbra00\otimes(L_SI_9-T_S)}{L_S}.
\label{eq:pq-rational-data}
\end{align}
Here $w^Tw>0$ and every $L_S>0$. The matrix $Q_S$ is positive
by its Gram factorization. Moreover $L_SI_9-T_S$ is real symmetric,
has nonnegative diagonal, and is diagonally dominant. It is therefore
positive, and $J_S\ge0$. Directly,
$\tr_{\mathrm{out}}J_S=I_9$, so each $J_S$ is the unnormalized
Choi operator of a trace-preserving completely positive map~\cite{Choi75}.

Write $R^S_{ai,bj}$ for the matrix entries of $\Omega_{AC_S}$,
where $a,b\in\{0,1,2\}$ and $i,j\in\{0,\ldots,8\}$. The
mean decoded swap expectation is
\begin{equation}\label{eq:pq-rational-swap}
\bar f=\frac1{10}\sum_{|S|=2}\sum_{a,b,i,j}
R^S_{ai,bj}(J_S)_{bi,aj}
=-0.70763339331742596966\ldots< -\frac{1769}{2500}.
\end{equation}
The accompanying \texttt{verify\_rational\_certificate.py} reconstructs
all matrices from their integer factors, checks diagonal dominance
and trace preservation exactly, and evaluates $\bar f$ as a rational
number. Its strict comparison with $-1769/2500$ uses integer
cross-multiplication. The decimal in \eqref{eq:pq-rational-swap}
is only a readable approximation.

Attach the original role of each share as a local classical label
and average over all permutations of the five labelled shares.
Every recovery pair can then apply the appropriate decoder, and
every pair has the same averaged output with swap expectation
$\bar f$. Apply a finite Werner twirl, with the unitary label copied
to each share as in Lemma~\ref{lem:twirl}. This gives a symmetric
finite extension of $W_3(\bar f)$. Finally mix with the freely
preparable extension of $W_3(1)$, using a flag available in every
share, to obtain $W_3(-1769/2500)$ exactly.
\end{proof}

There is a precise restricted recovery model for which $-7/10$ is a lower bound. Prepare an arbitrary source on Alice and logical qutrits $B_1,\ldots,B_k$, and assign each physical recovery pair a logical register by a proper colouring of the disjointness graph $KG(5,2)$. The decoder recovers only that assigned logical register. Its final processing may use that register and fixed or shared classical data, but no additional correlated quantum register retained from the physical shares. For each colour a single optimal final channel can be used throughout the class and absorbed into its logical register: replacing the channels by a best one can only decrease the average swap objective. This model includes the usual threshold-code construction, but the restriction on the decoder is material.

Let $w_1\ge\cdots\ge w_k$ be the fractions of pairs in the colour classes, with $w_{k+1}=0$ and missing weights set to zero. The ordinary star bound gives
\begin{align}
\sum_iw_iF_{AB_i}
&=\sum_j(w_j-w_{j+1})\sum_{i=1}^jF_{AB_i}\nonumber\\
&\ge-\sum_j(w_j-w_{j+1})\min\{j,2\}I
=-(w_1+w_2)I.
\end{align}
The union of two colour classes is an induced bipartite subgraph of the Petersen graph $KG(5,2)$, and it has at most seven vertices. To check this directly, deleting two vertices has two cases up to relabelling: deleting $12,13$ leaves the odd cycle $14,23,15,24,35$, while deleting $12,34$ leaves $13,24,15,23,45$. Hence no induced eight-vertex subgraph is bipartite. Seven vertices are possible by taking all pairs containing $1$ or $2$. Therefore $w_1+w_2\le7/10$, and the mean swap is at least $-7/10$. The same conclusion holds after shared-random mixing. Proposition~\ref{prop:pq-rational} strictly improves this restricted model. It does not prove a separation from every quantum secret-sharing protocol or determine the optimum over unrestricted distributed recovery channels.

For $d=3,N=5,q=2$, Theorem~\ref{thm:pq-overlap-converse} and Proposition~\ref{prop:pq-rational} place the infimum of the admissible $f$ in
\begin{equation}\label{eq:pq-qutrit-interval}
\left[-\frac{41}{49},-\frac{1769}{2500}\right].
\end{equation}
The finite-parameter classification in dimension $d\ge3$, including this qutrit case and the twenty-two reference-state cases above, remains open.

\subsubsection{A restriction on a two-register construction}

One modification of \eqref{eq:werner-determinant-source} would reserve only five of the eight-dimensional determinant registers and distribute the remaining two. The following estimate excludes an improvement from the indicated source and encodings, even when their recovered registers are processed jointly.

Use a determinant on \(A,H_1,\ldots,H_5,D_1,D_2\), and filter \(D_1D_2\) by multiplying \(\ket{0\wedge j}\) by \(a\ge0\) and \(\ket{i\wedge j}\), \(i,j>0\), by one. Here \(\ket{i\wedge j}=(\ket{ij}-\ket{ji})/\sqrt2\). After tracing the five reserved registers, the unnormalized source is the correspondingly filtered projector onto \(\wedge^3\C^8\), of trace \(Z=7(2a^2+6)\). Let the loss channel on \(D_1D_2\) have parameters
\[
0<u\le10^{-3},\qquad 0\le v\le u^2,\qquad w=u-v,\qquad z=1-2u+v.
\]
Its no-loss Kraus operator is diagonal with entries \(1,\sqrt u,\sqrt v\) on the vacuum, one-excitation and two-excitation sectors. Its single-loss Kraus operators are
\[
L^{(2)}_j=\sqrt{1-u}\ketbra{00}{0j}
+\sqrt w\sum_{i>0}\ketbra{i0}{ij},
\qquad
L^{(1)}_i=\sqrt{1-u}\ketbra{00}{i0}
+\sqrt w\sum_{j>0}\ketbra{0j}{ij},
\]
and its double-loss Kraus operators are \(\sqrt z\ketbra{00}{ij}\), \(i,j>0\).
These operators satisfy the trace-preservation identity.

\begin{proposition}\label{prop:s7-two-register}
For the displayed filtered source and loss channel, every joint CPTP decoder \(D_1D_2\to\C^8\) has decoded swap expectation strictly greater than \(-2u+v\). Consequently neither two independent single-excitation encodings nor the encoding with the two excitations on distinct physical shares improves the reference construction \eqref{eq:coherentwerner} in any of the twenty-two unresolved reference-state cases.
\end{proposition}
\begin{proof}
First suppose \(a^2(1-u)\ge z\). The noisy state commutes with the swap of \(D_1,D_2\), so measuring their symmetric and antisymmetric sectors before the decoder leaves it unchanged. The occupied symmetric sector is the vacuum together with
\(V_\pm=\operatorname{span}\{(\ket{0j}\pm\ket{j0})/\sqrt2:j>0\}\);
the antisymmetric sector is
\(V_-\oplus\wedge^2\C^7\).

In the antisymmetric sector put
\[
L=7[2a^2u+5w],\quad R=35v,\quad L_0=7w,
\qquad C=14\sqrt2\,a\sqrt{uv}.
\]
These are respectively the weights of the internal-A/\(V_-\) block, internal-A/two-excitation block, A-zero/\(V_-\) block, and the cross-term coefficient. The remaining A-zero/two-excitation diagonal block has nonnegative swap contribution and can be omitted from a lower bound. For an arbitrary decoder, let \(x^2\) be its average probability of output zero on \(V_-\), and \(y\) its average probability of internal output on \(\wedge^2\C^7\). The bound \(F\succeq-I\) on the internal-output sector and Kraus-operator Cauchy--Schwarz give
\[
f_-^{\rm unnorm}\ge-L(1-x^2)-Ry+L_0x^2-Cx\sqrt y
\ge-L-R+(L+L_0)x^2-Cx
\ge-L-R-\frac{C^2}{4(L+L_0)}.
\]
For the cross-term estimate, pair the amplitudes
\(\langle0|K_\ell|0\wedge i\rangle\) with
\(\langle j|K_\ell|i\wedge j\rangle\) and
\(-\langle i|K_\ell|i\wedge j\rangle\).
Their summed squared norms are bounded by \(42x^2\) and \(21y\); the displayed coefficient follows from the source expansion.

Identifying \(V_+\) with the internal input basis, the symmetric-sector density operator has coefficients
\[
a_{00}=7z,\quad b_0=2a^2(1-u)+5z,\quad b_1=w,\quad
\kappa=a\sqrt{2w(1-u)},\quad \delta=5w/3
\]
in the decomposition
\[
a_{00}\ketbra{00}{00}
+b_0\sum_i\ketbra{i0}{i0}
+b_1\sum_j\ketbra{0j}{0j}
-\kappa\sum_j(\ketbra{0j}{j0}+\ketbra{j0}{0j})
+\delta P_{\wedge^2\C^7}.
\]
If \(\alpha\) is the probability of output zero on vacuum input and \(\zeta\) its average probability on the internal input, the same two inequalities give
\[
f_+^{\rm unnorm}\ge
a_{00}\alpha+b_0(1-\alpha)+7b_1\zeta
-21\delta(1-\zeta)-14\kappa\sqrt{\alpha(1-\zeta)}.
\]
Since \(b_0-a_{00}=2[a^2(1-u)-z]\ge0\), this is minimized at \(\alpha=1,\zeta=0\). Combining the two bounds and putting \(t=\sqrt{2u}\,a\), \(D=t^2/u+6\), gives
\[
Df\ge z-t^2-5(u+w)-2t\sqrt{w(1-u)/u}
-\frac{t^2v}{t^2+6w}.
\]
The decisive identity is
\begin{equation}\label{eq:s7-two-register-square}
D(f+2u-v)\ge
\left(\sqrt{w/u}\,t-\sqrt{1-u}\right)^2
+u-\frac{t^2v}{t^2+6w}
\ge u-v=w>0.
\end{equation}

If \(a^2(1-u)<z\), then \(a^2<1\). The source marginal on Alice has eigenvalues
\[
\frac1{2a^2+6},\qquad
\frac{2a^2+5}{7(2a^2+6)}\quad\text{with multiplicity seven},
\]
all at least \(5/42\). Replacing both virtual registers by vacuum therefore gives decoded swap at least \(5/42\), for every decoder. Common-environment isometries for the loss and replacement channels have overlap \(1,\sqrt{1-u},\sqrt z\) on the three excitation sectors. Their operator-norm distance is \(\sqrt{2-2\sqrt z}\), so the output trace-norm distance is at most
\[
2\sqrt{2-2\sqrt z}\le2\sqrt{\frac{2u}{1-u}}
\le\sqrt{\frac8{999}}<\frac5{42}.
\]
Every decoded swap in this regime is strictly positive.

Finally let \(N\) be the total number of physical shares, \(m=N-5\), and \(u=q/m\). Two independent encodings give \(v=u^2\); putting the excitations uniformly on distinct shares gives \(v=q(q-1)/[m(m-1)]\). The single-loss formulas above follow by tracing the positions outside the recovery subset. A subset misses all five reserved registers with probability \(P_0=\binom mq/\binom Nq\); every other branch has swap at least \(-1\). For the distinct-position encoding,
\[
-1+P_0(1-2u+v)
=-1+\frac{\binom{N-7}q}{\binom Nq}.
\]
The independent encoding has a larger \(v\), so its lower bound is no better. Strictness follows from the no-reserved-register branch. For \(q=8\) and \(10107\le p\le10128\), one has \(u=8/(p+3)<10^{-3}\), as required.
\end{proof}

The restriction to this source filter and these encodings is essential. The proposition does not exclude arbitrary distributed extensions.

\section{Sharp Schmidt-rank-two tensor margins}\label{sec:smkernel}

We prove \eqref{eq:sharp-trace-norm}. Let $P_1(Z)=Z-\tr(Z)I_d/d$ and $P_n=P_1^{\otimes n}$. These are Hilbert--Schmidt orthogonal projections, and vectorisation identifies $P_n$ with $(I-\Phi_d)^{\otimes n}$. Thus
\begin{equation}
\norm{P_nZ}_2^2=\sum_{S\subseteq[n]}(-d)^{-\abs S}\norm{\tr_SZ}_2^2.
\end{equation}
The central point is to contract the first factor against product vectors instead of taking its partial trace. Such contractions preserve the rank bound.

Strictly positive finite-copy margins already underlie the constructions of D\"ur et al.~\cite{DCLB00} and Watrous~\cite{Watrous04}; the latter uses the lower bound $(1-2/d)^{2n}$ for $2n$ copies. For product vectors, the exact value $(1-1/d)^n$ follows from the multiplicativity result of M\"uller-Hermes, Reeb, and Wolf~\cite{MRW16}. Here we determine the exact optimum under a global Schmidt-rank-two constraint and, more generally, at prescribed nonzero singular values.

\subsection{An adapted product decomposition}

For positive operators $\rho,\sigma$ on $R\otimes A$, with $R\simeq\C^2$ and $A\simeq\C^d$, write $\rho_u=(I_R\otimes\bra u)\rho(I_R\otimes\ket u)$ and similarly for $\sigma_u$. These are unnormalised positive $2\times2$ matrices.

\begin{lemma}\label{lem:margin-decomposition}
There is a finite collection of orthogonal unit-vector pairs $u_j,v_j\in\C^d$ and nonnegative weights $w_j$ such that
\begin{align}
I-\Phi_d&=\sum_jw_j\ketbra{u_j}{u_j}\otimes\ketbra{\overline{v_j}}{\overline{v_j}},\label{eq:margin-decomposition}\\
\sum_jw_j\sqrt{\det\rho_{u_j}\det\sigma_{v_j}}
&\le\frac{1-1/d}{2}\bigl[\tr\rho\,\tr\sigma-\tr(\rho\sigma)\bigr].\label{eq:margin-budget}
\end{align}
The decomposition may depend on both $\rho$ and $\sigma$.
\end{lemma}
\begin{proof}
We first prove the claim for $d=2$. Let $\boldsymbol\sigma=(\sigma_1,\sigma_2,\sigma_3)$ be the Pauli matrices. For any orthonormal frame $n_1,n_2,n_3$ in $\mathbb R^3$, let $u_{j,\pm}$ be the eigenvectors of $n_j\cdot\boldsymbol\sigma$. Then
\begin{equation}\label{eq:margin-six}
I-\Phi_2=\frac12\sum_{j=1}^3\sum_{\epsilon=\pm}
\ketbra{u_{j,\epsilon}}{u_{j,\epsilon}}
\otimes\ketbra{\overline{u_{j,-\epsilon}}}{\overline{u_{j,-\epsilon}}}.
\end{equation}
Indeed its right side is $3I\otimes I/4-\sum_a\sigma_a\otimes\sigma_a^T/4$.

For nonzero inputs, normalise $\rho$ and $\sigma$ separately, and write
\begin{align}
\rho&=\tfrac14\bigl[I\otimes I+r\cdot\boldsymbol\sigma\otimes I+I\otimes s\cdot\boldsymbol\sigma+\sum_{a,b}T_{ab}\sigma_a\otimes\sigma_b\bigr],\nonumber\\
\sigma&=\tfrac14\bigl[I\otimes I+r'\cdot\boldsymbol\sigma\otimes I+I\otimes s'\cdot\boldsymbol\sigma+\sum_{a,b}U_{ab}\sigma_a\otimes\sigma_b\bigr].\label{eq:margin-bloch}
\end{align}
All coefficients are real. Choose $n_1$ parallel to $s+s'$ when this vector is nonzero, and complete it to an orthonormal frame; otherwise any frame suffices. For one axis $n$, put $A=\rho_{u_+}$, $B=\rho_{u_-}$, $C=\sigma_{u_+}$ and $D=\sigma_{u_-}$. In particular,
\begin{equation}
A=\tfrac14[(1+s\cdot n)I+(r+Tn)\cdot\boldsymbol\sigma],\quad
B=\tfrac14[(1-s\cdot n)I+(r-Tn)\cdot\boldsymbol\sigma].
\end{equation}
Define, locally in this proof,
\begin{align}
c_\rho(n)&=1-|r|^2+(s\cdot n)^2-|Tn|^2,\nonumber\\
c_\sigma(n)&=1-|r'|^2+(s'\cdot n)^2-|Un|^2,\nonumber\\
S_n&=16(\sqrt{\det A\det D}+\sqrt{\det B\det C}),\nonumber\\
D_n&=c_\rho(n)+c_\sigma(n)-S_n.
\end{align}
The identity $\det(xI+y\cdot\boldsymbol\sigma)=x^2-|y|^2$ gives $\det A+\det B=c_\rho(n)/8$, and hence
\begin{equation}\label{eq:margin-deficit}
D_n=8\bigl[(\sqrt{\det A}-\sqrt{\det D})^2+(\sqrt{\det B}-\sqrt{\det C})^2\bigr]\ge0.
\end{equation}
For positive $2\times2$ matrices $Y,Z$, arithmetic--geometric mean applied to $Y^{1/2}ZY^{1/2}$ gives $\tr(YZ)\ge2\sqrt{\det Y\det Z}$, also for singular matrices by continuity. Consequently
\begin{align}
D_n&\ge c_\rho(n)+c_\sigma(n)-8\tr(AD+BC)\nonumber\\
&=|(s+s')\cdot n|^2-|r+r'|^2-|(T-U)n|^2.\label{eq:margin-axis}
\end{align}
Here $\tr(AD+BC)=[1-(s\cdot n)(s'\cdot n)+r\cdot r'-(Tn)\cdot(Un)]/4$. Apply \eqref{eq:margin-axis} to $n_1$ and \eqref{eq:margin-deficit} to the other axes. It follows that
\begin{equation}
\sum_jD_{n_j}\ge |s+s'|^2-|r+r'|^2-\norm{T-U}_F^2.
\end{equation}
For $s+s'=0$ the right side is nonpositive, so the same inequality follows directly from \eqref{eq:margin-deficit}. Summing the $c$ terms and subtracting gives
\begin{align}
\sum_jS_{n_j}
&\le6-2r\cdot r'-2s\cdot s'-2\tr(T^TU)-2|r-r'|^2\nonumber\\
&\le8[1-\tr(\rho\sigma)],
\end{align}
because $\tr(\rho\sigma)=[1+r\cdot r'+s\cdot s'+\tr(T^TU)]/4$. The left side of \eqref{eq:margin-budget} for the decomposition \eqref{eq:margin-six} is $\sum_jS_{n_j}/32$. This proves its required bound for normalised inputs. Homogeneity proves the unnormalised case, including a zero input.

For general $d$, let $V\colon\C^2\to\C^d$ be a Haar-distributed isometry and $P=VV^\dagger$. The embedded operator
\begin{equation}
(V\otimes\overline V)(I-\Phi_2)(V^\dagger\otimes V^T)
=P\otimes\overline P-\tfrac12\ketbra{\vect P}{\vect P}
\end{equation}
has trace three and annihilates $\ket{\phi_d}$. Unitary invariance therefore gives
\begin{equation}\label{eq:margin-planes}
\mathbb E_V[(V\otimes\overline V)(I-\Phi_2)(V^\dagger\otimes V^T)]
=\frac3{d^2-1}(I-\Phi_d).
\end{equation}
The second moment of $P$ has the form $\mathbb E(P\otimes P)=aI+bF_A$; taking its trace and its trace against the swap yields
\begin{equation}\label{eq:margin-plane-moment}
a=\frac{2(2d-1)}{d(d^2-1)},\qquad b=\frac{2(d-2)}{d(d^2-1)}.
\end{equation}
All averages used here depend linearly on $P\otimes P$. By compactness and Carath\'eodory's theorem, a finite weighted collection of rank-two projections has exactly this second moment. Fix one isometry for each such projection. Equation~\eqref{eq:margin-planes} and all subsequent averages are therefore exact finite sums.

Compress $\rho$ and $\sigma$ by $I_R\otimes V$, denoting the resulting operators by $\rho_V$ and $\sigma_V$. On each selected plane choose the qubit frame just constructed for these two compressed inputs. Multiplying its six weights by $(d^2-1)/3$ and by the plane weight gives an exact product decomposition of $I-\Phi_d$. Its determinant sum is at most
\begin{equation}\label{eq:margin-plane-cost}
\frac{d^2-1}{12}\mathbb E_V
[\tr\rho_V\,\tr\sigma_V-\tr(\rho_V\sigma_V)].
\end{equation}
Write $p=\tr\rho\,\tr\sigma$, $q=\tr(\rho\sigma)$, $s_A=\tr(\rho_A\sigma_A)$ and $r_R=\tr(\rho_R\sigma_R)$ within this calculation. The two terms in this expectation are $ap+bs_A$ and $aq+br_R$, respectively. Thus \eqref{eq:margin-plane-cost} equals
\begin{equation}
\frac{(2d-1)(p-q)+(d-2)(s_A-r_R)}{6d}.
\end{equation}
On the two copies of $R\otimes A$, the swaps $F_R,F_A$ commute. Positivity of $(I+F_R)(I-F_A)$ and of $\rho\otimes\sigma$ implies
\begin{equation}
0\le\tr[(\rho\otimes\sigma)(I+F_R)(I-F_A)]
=p-q-s_A+r_R.
\end{equation}
The preceding cost is consequently at most $(d-1)(p-q)/(2d)$, proving \eqref{eq:margin-budget}.
\end{proof}

\subsection{Rank-preserving contractions and induction}

\begin{lemma}\label{lem:margin-contractions}
Let $Z$ act on $A\otimes B$, where $A\simeq\C^d$, and suppose $\rank Z\le2$. There is a decomposition \eqref{eq:margin-decomposition} for which the contractions
$Z_{uv}=(\bra u\otimes I_B)Z(\ket v\otimes I_B)$ satisfy
\begin{align}
\sum_jw_j\norm{Z_{u_jv_j}}_2^2
&=\norm Z_2^2-\frac1d\norm{\tr_AZ}_2^2,\label{eq:margin-hs-budget}\\
\sum_jw_j\norm{Z_{u_jv_j}}_1^2
&\le\norm Z_2^2+\Bigl(1-\frac1d\Bigr)\norm Z_1^2-\norm{\tr_AZ}_2^2.\label{eq:margin-nuclear-budget}
\end{align}
Every contraction has rank at most two.
\end{lemma}
\begin{proof}
Write a singular-value decomposition $Z=\sum_{\alpha=1}^2s_\alpha\ketbra{a_\alpha}{b_\alpha}$, permitting a zero singular value, and form
\begin{equation}
\ket L=\sum_\alpha\sqrt{s_\alpha}\ket\alpha_R\ket{a_\alpha}_{AB},\qquad
\ket M=\sum_\alpha\sqrt{s_\alpha}\ket\alpha_R\ket{b_\alpha}_{AB}.
\end{equation}
Let $\rho=\tr_B\ketbra LL$ and $\sigma=\tr_B\ketbra MM$. Then
\begin{equation}\label{eq:margin-purification}
\tr\rho=\tr\sigma=\norm Z_1,\qquad
\tr(\rho\sigma)=\norm{\tr_A Z}_2^2.
\end{equation}
To verify the second identity without any reality assumption, write the amplitudes as $a_{\alpha,ik}$ and $b_{\alpha,il}$. Expansion of the overlap gives
$\tr(\rho\sigma)=\sum_{k,l}|\sum_{\alpha,i}s_\alpha a_{\alpha,ik}\overline{b_{\alpha,il}}|^2$, which is exactly the stated Hilbert--Schmidt norm.

Apply Lemma~\ref{lem:margin-decomposition} to these inputs. Vectorising $Z$ and contracting its $A$ row and column factors proves \eqref{eq:margin-hs-budget}. For the trace norm, let $L_u,M_v$ be the two-column matrices with columns $\sqrt{s_\alpha}(\bra u\otimes I)\ket{a_\alpha}$ and $\sqrt{s_\alpha}(\bra v\otimes I)\ket{b_\alpha}$. Then $Z_{uv}=L_uM_v^\dagger$. The transposes of the Gram matrices $L_u^\dagger L_u$ and $M_v^\dagger M_v$ are $\rho_u$ and $\sigma_v$. Taking the second exterior power of this rank-at-most-two product shows that the product of its two nonzero singular values, with zero padding, is $\sqrt{\det\rho_u\det\sigma_v}$. Hence
\begin{equation}
\norm{Z_{uv}}_1^2=\norm{Z_{uv}}_2^2+2\sqrt{\det\rho_u\det\sigma_v}.
\end{equation}
Summing and using \eqref{eq:margin-budget}, \eqref{eq:margin-hs-budget} and \eqref{eq:margin-purification} gives \eqref{eq:margin-nuclear-budget}. The rank statement follows directly from the contraction formula.
\end{proof}

\begin{proof}[Proof of \eqref{eq:sharp-trace-norm}]
Set $h=1-1/d$. At $n=1$,
$\norm{P_1Z}_2^2=\norm Z_2^2-|\tr Z|^2/d\ge\norm Z_2^2-\norm Z_1^2/d$.
Assume the result for $n-1$ and apply Lemma~\ref{lem:margin-contractions} to the first tensor factor. Since \eqref{eq:margin-decomposition} is an exact operator identity,
\begin{align}
\norm{P_nZ}_2^2
&=\sum_jw_j\norm{P_{n-1}Z_{u_jv_j}}_2^2\nonumber\\
&\ge h^{n-2}\sum_jw_j
\Bigl(\norm{Z_{u_jv_j}}_2^2-\frac1d\norm{Z_{u_jv_j}}_1^2\Bigr)\nonumber\\
&\ge h^{n-2}\Bigl[\norm Z_2^2-\frac{\norm{\tr_AZ}_2^2}d
-\frac1d\bigl(\norm Z_2^2+h\norm Z_1^2-\norm{\tr_AZ}_2^2\bigr)\Bigr]\nonumber\\
&=h^{n-1}\Bigl(\norm Z_2^2-\frac1d\norm Z_1^2\Bigr).
\end{align}
Every application of the induction hypothesis is to an operator of rank at most two. For \eqref{eq:margin-extremizer}, the first factor contributes $s_1^2+s_2^2-(s_1+s_2)^2/d$, and each remaining factor contributes $h$, proving equality at the prescribed singular values. The result is valid for arbitrary complex operators.
\end{proof}

For $d=4$, the exact margin is $m_n(4)=\tfrac23(3/4)^n$. In particular $m_3(4)=9/32$, and the finite-horizon construction now uses an exponential estimate in $N$. The input dependence in Lemma~\ref{lem:margin-decomposition} is essential to this proof: the determinant estimate was established for the selected frame, and it has not been replaced by an unjustified estimate for a fixed Haar product ensemble.

\section{The certificate for \texorpdfstring{$\seed$}{rho*} and a ball centred at \texorpdfstring{$\seed$}{rho*}}\label{sec:smcert}

The certificate for $\seed$ is the one found by Faisal~\cite{Faisal26} and extended to private states by Blakaj et al.~\cite{Blakaj26}; we record it in the form of Definition~\ref{def:cert}, together with a finite proof of its three conditions that can be replayed in exact arithmetic.

\paragraph{Data.} $A_0=B_0=A=B=\C^8$, $\chi=u_8$, and
\begin{equation}
L(X)=5\tr(X)I-3X^T,\quad M(X)=18\tr(X)I+37X,\quad \cC(\ketbra{u_8}{u_8})=851I-111F_8=53576\,\seed,
\end{equation}
with Choi matrices $J_L=5I-3F_8\ge0$ and $J_M=18I+37\ketbra{u_8}{u_8}\ge0$. On four tensor factors in the order (input, input, output, output), with basis tuples $r=(i,j,k,l)$ and $c=(a,b,e,f)$,
\begin{equation}
J_{r,c}=(5\delta_{ia}\delta_{ke}-3\delta_{ie}\delta_{ka})(18\delta_{jb}\delta_{lf}+37\delta_{jl}\delta_{bf}),\qquad
40\,Q_{r,c}=\sum_{\pi\in S_4}m_\pi\prod_{s=1}^4\delta_{r'_s,c'_{\pi(s)}},
\end{equation}
with $r'=(i,b,k,l)$ and $c'=(a,j,e,f)$, where the permutations are ordered lexicographically and the integer coefficients are
\begin{equation}
\begin{aligned}
(m_\pi)=(&88,77,16,24,24,16,380,40,-288,128,-525,760,\\&-288,-525,884,-876,612,-756,128,760,-876,2060,-756,-172).
\end{aligned}
\end{equation}
$J$ is the Choi matrix of $\cC=L\otimes M$ and $Q$ that of $\cS$; $(40Q^{\PT_{12}})_{r,c}=(40Q)_{(a,b,k,l),(i,j,e,f)}$. The conditions \eqref{eq:CJ} are $J\pm Q\ge0$, $Q^{\PT_{12}}\ge0$ and $(J-Q)(u_8\otimes I)=0$.

\paragraph{Block reduction.} Assign to a tuple $(i,j,k,l)$ the weight $e_j-e_i-e_k-e_l\in\Z^8$ for $J\pm Q$, and $e_i-e_j-e_k-e_l$ for $Q^{\PT_{12}}$. The delta formulas vanish between different weights, and relabelling the eight symbols leaves them unchanged, so weights of the same pattern give permutation-equivalent blocks. Five block sizes occur: $1,3,6$ (multiplicities $56,336,280$, when the positive index differs from the three negative ones with multiplicities $3$, $2{+}1$, $1{+}1{+}1$), $22$ (multiplicity $8$, weight $-2e_a$) and $42$ (multiplicity $28$, weight $-e_a-e_b$); $56+3\cdot336+6\cdot280+22\cdot8+42\cdot28=4096$.

\paragraph{Characteristic polynomials.} For a representative block $B$ of each size, $\det(tI+B)$ factors as in Table~\ref{tab:cert}, with the polynomials
{\small\begin{align*}
a&=t+2797,\quad b=t+1075,\quad c=t^2+9128t+12384199,\quad f_0=t+83,\quad g=t+10445,\\
d_0&=t^3+41427t^2+305491160t+370211761600,\qquad e_0=t^3+107677t^2+577701512t+261844094240,\\
h&=t^2+5272t+96679,\quad i_0=t^2+23213t+9468440,\quad j_0=t^2+107683t+436037032,\\
k_0&=t+3,\quad l_0=t+27,\quad m_0=t+125,\quad n_0=t+245,\\
o&=t^3+27691t^2+17068840t+210068000,\qquad p_0=t^3+24405t^2+77356616t+4084910160 .
\end{align*}}
\begin{table}[H]\centering
\begin{tabular}{cccc}\toprule
block size & $40(J+Q)$ & $40(J-Q)$ & $40Q^{\PT_{12}}$\\\midrule
1 & $a$ & $f_0$ & $n_0$\\
3 & $ac$ & $f_0h$ & $k_0m_0n_0$\\
6 & $bac^2$ & $f_0gh^2$ & $k_0^2l_0m_0^2n_0$\\
22 & $a^7c^6d_0$ & $tf_0^7h^6i_0$ & $k_0^6m_0^6n_0^7o$\\
42 & $b^5a^7c^{12}d_0e_0$ & $t^2f_0^7g^5h^{12}i_0j_0$ & $k_0^{12}l_0^5m_0^{12}n_0^7op_0$\\\bottomrule
\end{tabular}
\caption{Characteristic polynomials $\det(tI+B)$ of the representative blocks.}\label{tab:cert}
\end{table}
Every factor other than the explicit powers of $t$ has positive coefficients, so no block has a negative eigenvalue, and the only zero eigenvalues are the $8+2\cdot28=64$ zeros of $J-Q$; the ranks are $4096$, $4032$ and $4096$. The kernel is the matching condition: for all output labels $k,l$, both $J$ and $Q$ map $u_8\otimes\ket{kl}$ to
\begin{equation}
90\sum_i\ket{i,i,k,l}-54\sum_i\ket{k,i,i,l}+185\sum_i\ket{l,i,k,i}-111\sum_i\ket{k,i,l,i}.
\end{equation}
Shifting $t\mapsto t-40$ and $t\mapsto t-3$ in the factors shows the margins
\begin{equation}\label{eq:margins}
J+Q\ge I,\qquad Q^{\PT_{12}}\ge\tfrac3{40}I .
\end{equation}
\paragraph{Exact verification.}
The accompanying \texttt{npt\_certificate\_audit.py} reconstructs the
$4096\times4096$ matrices from the delta formulas, using integer arithmetic
after multiplication by $40$, and checks positivity by rational $LDL^T$
elimination and the matching condition.
The script \texttt{verify\_certificate\_margins.py} reuses those reconstructed
matrices and checks every canonical weight block, all fifteen factorizations
in Table~\ref{tab:cert}, the displayed matching image, and the coefficient
signs after the shifts used in \eqref{eq:margins}.
Its output is recorded in \texttt{certificate\_margins.json}.
All these checks are exact; they use no numerical eigenvalue estimate.

\begin{proposition}[A certified ball centred at $\seed$]\label{prop:seedball}
If $\Delta=\Delta^\dagger$, $\tr\Delta=0$ and $\norm\Delta_2<10^{-8}$, then $\seed+\Delta\in\cZ$ and $\seed+\Delta$ is NPT.
\end{proposition}
\begin{proof}
$L$ is invertible with $L^{-1}(X)=\tfrac5{111}\tr(X)I-\tfrac13X^T$ and $\norm{L^{-1}}_{2\to2}=1/3$ (eigenvalue $37$ on scalars, singular value $3$ on traceless matrices). Define a Hermiticity-preserving map $N$ by its Choi matrix $J_N=53576(L^{-1}\otimes\id)(\Delta)$, so that $(L\otimes(M+N))(\ketbra{u_8}{u_8})=53576(\seed+\Delta)$ and $\norm{J_N}_2<53576/(3\cdot10^8)$. Since $J_M\ge18I$, $M'=M+N$ is CP. Put $J'=J_{L\otimes M'}=J+\delta J$ and $Q'=Q+\delta J$; as $\norm{J_L}_2=44$, $\norm{\delta J}_2\le44\norm{J_N}_2<1/125$. Then $J'-Q'=J-Q\ge0$ with the same kernel, $J'+Q'\ge(1-\tfrac2{125})I$ and $(Q')^{\PT_{12}}\ge(\tfrac3{40}-\tfrac1{125})I$ by \eqref{eq:margins}, so $(L,M',u_8,\cS')$ is a certificate for $53576(\seed+\Delta)$. Finally $\norm{\Delta^{\PT}}_\infty\le\norm\Delta_2<1/1448$, so the negative expectation of $\seed^{\PT}$ on $\phi_8$ persists.
\end{proof}

The radius here is tiny because the certificate itself is perturbed; the balls of Proposition~\ref{prop:balls} are much larger because they use convexity with separable states instead.
\section{The dimension-ten PPT-composition counterexample, with an exact certificate}\label{sec:smppt2}

The PPT pair and the dimension-$21$ channel below are due to OpenAI~\cite[Sections~6--8]{OpenAI26}. We reproduce the construction in the notation of Sec.~\ref{sec:smcertificates} and replace its intersection-theoretic existence step by an explicit rational certificate, using multiplication matrices of a twenty-dimensional quotient algebra. The accompanying \texttt{audit\_ppt2.py} reconstructs the minors, quotient matrices and modular factorisations from the four defining integer matrices. We use the input-first Choi convention $J(\Lambda)=\sum_{i,j}E_{ij}\otimes\Lambda(E_{ij})$ and write $P_x=xx^*$. A map is PPT if it and its composition with the output transposition are completely positive; no trace condition is imposed until the channel constructions.

\subsection{A PPT map on \texorpdfstring{$M_4$}{M4} with twenty singular directions}

Let
\begin{equation}\label{eq:Mmats}
\begin{aligned}
M_0&=\begin{pmatrix}6&0&0&0\\0&6&0&0\\0&0&6&0\\0&0&0&6\\0&0&0&0\\0&0&0&0\end{pmatrix},&
M_1&=\begin{pmatrix}-12&0&0&0\\0&-6&0&0\\0&0&6&0\\0&0&0&12\\-6&0&6&6\\-6&-6&6&0\end{pmatrix},\\[4pt]
M_2&=\begin{pmatrix}0&6&-2&0\\6&6&0&2\\-2&0&10&0\\0&2&0&24\\0&0&0&6\\0&-6&6&-6\end{pmatrix},&
M_3&=\begin{pmatrix}0&0&-4&-3\\0&-2&-3&-4\\-4&-3&11&6\\-3&-4&6&25\\6&6&0&0\\0&-6&6&6\end{pmatrix},
\end{aligned}
\end{equation}
and define $L\colon M_4\to M_4$ by $L(E_{ij})=M_i^TM_j$. Exact multiplication gives
\begin{equation}\label{eq:Msym}
M_i^TM_j=M_j^TM_i\quad(0\le i,j\le3),\qquad M_0^TM_0=36I_4 .
\end{equation}
With $Q_r$ the $4\times4$ matrix whose $i$th column is the transpose of row $r$ of $M_i$, one has $L(A)=\sum_{r=1}^6Q_rAQ_r^*$, so $L$ is CP; by \eqref{eq:Msym} every $L(E_{ij})$ is symmetric, so $T\circ L=L$ and $L$ is PPT. For $M(x)=\sum_ix_iM_i$ and complex $x$, \eqref{eq:Msym} gives $L(P_x)=M(x)^*M(x)$; hence $\rank L(P_x)=\rank M(x)$ and $L(P_{e_0})=36I_4$.

\paragraph{The singular directions.} Let $p_\rho(t)$, with $\rho$ ranging over the fifteen four-element subsets of the six rows in lexicographic order, be the $4\times4$ minors of $M_0+t_1M_1+t_2M_2+t_3M_3$. Order the exponent triples by total degree and then by $(a,b,d-a-b)$ with $a$ then $b$ increasing, let $v$ be the column of the twenty monomials of degree at most three and $w$ the column of the fifteen monomials of degree four. Exact expansion writes $p=Dv+Hw$ with $D\in M_{15,20}(\Z)$, $H\in M_{15}(\Z)$, and
\begin{equation}
\det H=4647838136575323254753500448472406723500212063461504450560\ne0 .
\end{equation}
Put $C=-H^{-1}D\in M_{15,20}(\Q)$ and define $N_i\in M_{20}(\Q)$ by $N_ie_\alpha=e_{\alpha+e_i}$ for $\abs\alpha\le2$ and $N_ie_\alpha=\sum_{\abs\beta\le3}C_{\alpha+e_i,\beta}e_\beta$ for $\abs\alpha=3$. Exact arithmetic establishes: $[N_i,N_j]=0$; $N^\alpha e_0=e_\alpha$ for every $\abs\alpha\le3$; and, for $f(z)=\det(zI_{20}-N_1)$, which is monic of degree twenty with coefficients integral away from $\det H$,
\begin{equation}\label{eq:modtable}
\begin{array}{c|c|c}
p & \det H \bmod p & \text{degrees of the irreducible factors of } f\bmod p\\\hline
41&40&20\\131&23&1,\,2,\,17\\139&9&1,\,19
\end{array}
\end{equation}
all three reductions being squarefree (the degree pattern is read off from $\deg\gcd(f,z^{p^k}-z)$, $1\le k\le20$).

\begin{lemma}\label{lem:quotient}
Let $I=(p_\rho)\subset\Q[t_1,t_2,t_3]$ and $A=\Q[t]/I$. Then $A$ has the twenty low monomials as a basis, the $N_i$ are the multiplication matrices of $t_i$, $A=\Q[t_1]\cong\Q[z]/(f)$ is a field, and the affine common zeros of the minors are exactly the twenty points $t^{(j)}=(\lambda_j,h_2(\lambda_j),h_3(\lambda_j))$, $\lambda_j$ the roots of $f$, for rational polynomials $h_2,h_3$; there are no zeros at infinity. Hence $\rank M(x)<4$ exactly at the twenty projective points $x_j=(1,t^{(j)})$, where the rank is three.
\end{lemma}
\begin{proof}
Since $H$ is invertible, $p=Dv+Hw=0$ expresses every degree-four monomial in $A$ through lower ones, so $\dim A\le20$. By the definition of the $N_i$, each $p_\rho(N_1,N_2,N_3)$ annihilates $e_0$; the $N_i$ commute and $e_0$ is cyclic, so $p_\rho(N)=0$ and evaluation on $e_0$ is a surjection $A\to\Q^{20}$, giving $\dim A=20$ with the $N_i$ as multiplication matrices. The coefficients of $f$ have denominators dividing powers of $\det H$, which is a unit modulo $41$, where $f$ is irreducible; a monic factorisation over $\Q$ would reduce to one modulo $41$ (Gauss), so $f$ is irreducible over $\Q$, and it is the minimal polynomial of $t_1$ in $A$; thus $\Q[t_1]$ is a twenty-dimensional subfield of the twenty-dimensional algebra $A$, so $A=\Q[t_1]$ and $t_i=h_i(t_1)$. Irreducibility in characteristic zero gives twenty distinct roots and $A\otimes\C\cong\C^{20}$, whose characters are the evaluations at the $t^{(j)}$. At infinity the degree-four parts are $Hw(x_1,x_2,x_3)$, and invertibility of $H$ forces $x_1^4=x_2^4=x_3^4=0$. It remains to exclude rank at most two at a point $x_j$. Since $A\otimes\C\cong\C^{20}$, each affine common zero of the minors is reduced and has zero Zariski tangent space. Thus the differentials of the minors at that point span the three-dimensional cotangent space. If $M(x_j)$ had rank at most two, every $3\times3$ cofactor would vanish, so the differential of each $4\times4$ minor would vanish, a contradiction. All $4\times4$ minors vanish at $x_j$, so its rank is exactly three.
\end{proof}

\begin{lemma}[Quadratic general position]\label{lem:genpos}
Every ten of the twenty vectors $\hat x_j=U^*(x_j\otimes x_j)\in\C^{10}$ (coordinates $x_i^2$ and $\sqrt2x_ix_k$) are linearly independent; equivalently, no nonzero quadratic form in four variables vanishes at ten of the twenty points $x_j$.
\end{lemma}
\begin{proof}
By Dedekind's theorem on the cycle type of Frobenius~\cite[Section~13.4]{Cox12}, a monic rational polynomial integral at $p$ with squarefree reduction of factor degrees $s_1,\dots,s_r$ has a Galois group containing a permutation of its roots with these cycle lengths. By \eqref{eq:modtable} the Galois group $G\le S_{20}$ of $f$ contains a $20$-cycle, a permutation of type $(1,19)$ and one of type $(1,2,17)$. Transitivity plus the $19$-cycle fixing a point make $G$ two-transitive, and the seventeenth power of the $(1,2,17)$ element is a transposition; a two-transitive group containing a transposition is the full symmetric group, so $G=S_{20}$. The $20\times10$ evaluation matrix $E_{j,\alpha}=(t^{(j)})^\alpha$, $\abs\alpha\le2$, has rank ten, because the ten monomials are part of the basis of $A$ and $A\otimes K\cong K^{20}$ for the splitting field $K$; so some ten-row minor is nonzero, and $S_{20}$ transports it to every other ten-row minor, which are therefore all nonzero. The passage from $(t^{(j)})^\alpha$ to $\hat x_j$ is an invertible rescaling of coordinates.
\end{proof}

\subsection{The PPT pair and its entangled composition}

Let $U\colon\C^{10}\to\C^4\otimes\C^4$ and $V\colon\C^6\to\C^4\otimes\C^4$ be the isometries onto the symmetric and antisymmetric subspaces, $Ue_{ii}=e_i\otimes e_i$, $Ue_{ik}=(e_i\otimes e_k+e_k\otimes e_i)/\sqrt2$, $Ve_{ik}=(e_i\otimes e_k-e_k\otimes e_i)/\sqrt2$ ($i<k$), and let $K$ be the signed permutation of the exterior basis $(01,02,03,12,13,23)$ given by $(e_{23},-e_{13},e_{12},e_{03},-e_{02},e_{01})$, so that $\langle K\bar w,u\rangle=[w\wedge u]_{0123}$ for $w,u\in\Lambda^2\C^4$. Define
\begin{equation}\label{eq:SRFG}
S(A)=V^*(L\otimes L)(UAU^*)V,\qquad R(A)=KS(A)^TK^*,\qquad F=S\circ T_{10},\qquad G=R^{*},
\end{equation}
with $F\colon M_{10}\to M_6$ and $G\colon M_6\to M_{10}$, where $R^*$ is the adjoint for the bilinear pairing $\tr(XY)$. Tensor products of PPT maps are PPT, compressions by isometries preserve CP and co-CP, output transposition and conjugation by a real orthogonal matrix preserve PPT, and adjoints and input transpositions preserve PPT; so $S,R,F,G$ are PPT.

\begin{theorem}[{\cite[Theorem~1.2]{OpenAI26}}]\label{thm:ppt2}
The Choi matrix $Z=J(G\circ F)$ on $\C^{10}\otimes\C^{10}$ is positive, nonzero and PPT, its kernel contains the twenty vectors $\hat x_j\otimes\hat x_j$, and its range contains no nonzero product vector. Hence $Z$ is entangled and $G\circ F$ is not entanglement breaking. With $E\colon\C^6\hookrightarrow\C^{10}$ the coordinate inclusion, $\Phi_1=\mathrm{Ad}_E\circ F$ and $\Phi_2=G\circ\mathrm{Ad}_{E^*}$ are PPT maps on $M_{10}$ with $\Phi_2\circ\Phi_1=G\circ F$.
\end{theorem}
\begin{proof}
The Choi convention gives $\tr[(a\otimes b)Z]=\tr[b\,R^*S(a)]=\tr[R(b)S(a)]$ for Hermitian $a,b$ (the input transposition in $F$ cancels the transpose of the Choi identity). For a singular direction $x=x_j$ let $B=L(P_x)\ge0$ with range $W$, $\dim W=3$. Then $S(P_{\hat x})=V^*(B\otimes B)V=\Lambda^2B$ has range $\Lambda^2W$, and $R(P_{\hat x})=K(\Lambda^2\bar B)K^*$ has range $K\Lambda^2\bar W$; these ranges are orthogonal because $\langle K\bar w,u\rangle=[w\wedge u]_{0123}=0$ for $w,u\in\Lambda^2W$, as $\Lambda^4W=0$. Hence $\langle\hat x\otimes\hat x,Z(\hat x\otimes\hat x)\rangle=\tr[R(P_{\hat x})S(P_{\hat x})]=0$, and for the positive operator $Z$ this makes $\hat x\otimes\hat x$ a kernel vector. For $y=e_0$, $B=36I_4$ and $\langle\hat y\otimes\hat y,Z(\hat y\otimes\hat y)\rangle=6\cdot36^4>0$. If a product vector $a\otimes b\ne0$ lay in $\ran Z=(\ker Z)^\perp$, then $(a^*\hat x_j)(b^*\hat x_j)=0$ for all $j$; $a^*\hat x$ and $b^*\hat x$ are nonzero quadratic forms in $x$, each vanishing at no more than nine of the twenty points by Lemma~\ref{lem:genpos}, and $9+9<20$. A nonzero separable positive operator has a product vector in its range (take any term of a decomposition into product projectors), so $Z$ is entangled. $Z$ is PPT because the composition of PPT maps is PPT: $T\circ G\circ F=(T\circ G\circ T)\circ(T\circ F)$.
\end{proof}

\subsection{The reverse composition is entanglement breaking}

The order of the two maps matters. Although $G\circ F$ is not entanglement breaking, the reverse composition $F\circ G\colon M_6\to M_6$ is entanglement breaking. An explicit separability certificate proves this and determines the entanglement-breaking indices of the two channel constructions below.

\begin{proposition}\label{prop:reverseEB}
For the maps in \eqref{eq:SRFG}, $J(F\circ G)$ is positive definite and separable.
\end{proposition}
\begin{proof}
Equation~\eqref{eq:Msym} implies $L\circ T_4=T_4\circ L=L$. Since $U,V,K$ are real, it follows that $S\circ T_{10}=T_6\circ S=S$, and therefore
\begin{equation}\label{eq:FGreal}
F=S,\qquad G=S^*\circ\mathrm{Ad}_K.
\end{equation}
Put $V_0=\sqrt2V$ and $T_\mu=Q_a\otimes Q_b$, where $\mu=(a,b)$ ranges over $\{1,\ldots,6\}^2$. The matrices
\begin{equation}\label{eq:reverseintegerkraus}
B_{\mu\nu}=V_0^T T_\mu(I_{16}+F_4)T_\nu^T V_0K
\end{equation}
are integral. Since $UU^T=(I_{16}+F_4)/2$, the matrices $B_{\mu\nu}/4$ are Kraus operators of $F\circ G$. Thus, with row vectorisation in the input-first Choi convention,
\begin{equation}\label{eq:reverseJ0}
J_0:=16J(F\circ G)
=\sum_{\mu,\nu}\vect(B_{\mu\nu}^T)\vect(B_{\mu\nu}^T)^*,
\qquad \tr J_0=16\cdot909099583449.
\end{equation}

The file \texttt{reverse\_separable\_rational\_data.json} supplies two invertible integer matrices $A,B\in M_6(\Z)$ and $512$ pairs of integer vectors $a_j,b_j\in\Z^6$. Define
\begin{equation}
 X=(A\otimes B)J_0(A\otimes B)^T,\qquad T_X=\tr X,
 \qquad Y=\sum_{j=1}^{512}P_{a_j\otimes b_j},\qquad D_0=512\cdot10^{24}.
\end{equation}
The data give, by exact integer arithmetic,
\begin{align*}
 \det A&=16146838594446936059055538919209822014,\\
 \det B&=5227447963949008080081324049090171200,\\
 T_X&=14545589186491657577540107808298131328.
\end{align*}
In particular both filters are invertible and $T_X>0$. Introduce the integer residual
\begin{equation}\label{eq:reverseintegerresidual}
 N=2000D_0X-2000T_XY-D_0T_XI_{36}.
\end{equation}
Direct reconstruction from \eqref{eq:Mmats} and the supplied vectors gives the strict integer inequality
\begin{equation}\label{eq:reverseintegerbound}
 4096\sum_{i,j=1}^{36}N_{ij}^2<(D_0T_X)^2.
\end{equation}
The program \texttt{certify\_reverse\_separable.py} verifies this inequality using arbitrary-size integers. The independent program \texttt{verify\_reverse\_independent.py} obtains $J_0$ instead by composing the matrix representations of $S$ and $S^*$, applying the input conjugation by $K$ from \eqref{eq:FGreal}, and reshuffling to the Choi convention; it then repeats the integer residual comparison using only the Python standard library. Both calculations also verify the determinant in \eqref{eq:faithfuldet} below. The numerical search used to find the vectors is not part of either verification.

Dividing \eqref{eq:reverseintegerresidual} by $2000D_0T_X$ gives the exact identity
\begin{equation}\label{eq:reverseball}
 \frac{X}{T_X}=\frac{Y}{D_0}+\frac1{2000}I_{36}+\Delta,
 \qquad \norm\Delta_2<\frac1{128000}.
\end{equation}
Here $Y/D_0$ is a sum of positive product operators. The Gurvits--Barnum ball theorem~\cite[Theorem~1]{GB02} states that $cI+H$ is separable whenever $H=H^*$ and $\norm H_2\le c$. It therefore makes the remaining term $I_{36}/2000+\Delta$ separable. Moreover,
\begin{equation}
 \frac{X}{T_X}\ge\left(\frac1{2000}-\norm\Delta_\infty\right)I_{36}
 >\frac{63}{128000}I_{36}>0.
\end{equation}
Invertible local congruence preserves separability and positive definiteness. Applying the inverses of $A$ and $B$ proves both assertions for $J(F\circ G)$.
\end{proof}

\subsection{A trace-preserving PPT channel on \texorpdfstring{$M_{21}$}{M21} with entanglement-breaking index three}

For a channel $\Lambda$, its entanglement-breaking index is the least positive integer $n$ for which $\Lambda^n$ is entanglement breaking, when such an integer exists. For $i=1,2$ let $A_i=\Phi_i^*(I_{10})$, $c_i=(1+\tr A_i)^{-1}$ and $F_i=I_{10}-c_iA_i\ge0$. The channel of~\cite{OpenAI26} on $\C^{21}=H_0\oplus H_1\oplus\C\ket\ast$, with $\dim H_j=10$, is
\begin{equation}\label{eq:Theta}
\Theta(X)=\begin{pmatrix}c_2\Phi_2(X_{11})&0&0\\0&c_1\Phi_1(X_{00})&0\\0&0&\tr(F_1X_{00})+\tr(F_2X_{11})+x_{\ast\ast}\end{pmatrix}.
\end{equation}
Each moving block is CP and co-CP, and each flag term is a positive functional times a rank-one output projector. Hence $\Theta$ is PPT. It is trace preserving because $c_iA_i+F_i=I$, and its flag is absorbing.

\begin{theorem}\label{thm:Thetaindex}
The channel $\Theta$ has entanglement-breaking index exactly three: $\Theta^2$ is not entanglement breaking, whereas $\Theta^3$ is.
\end{theorem}
\begin{proof}
For an input supported on $H_0$, the $H_0$ output of $\Theta^2$ is $c_1c_2\Phi_2\Phi_1(X_{00})$. Thus a local compression of $J(\Theta^2)$ equals $c_1c_2Z$, which is entangled by Theorem~\ref{thm:ppt2}. This is the square obstruction of~\cite{OpenAI26}.

By Proposition~\ref{prop:reverseEB},
\begin{equation}
\Phi_1\Phi_2=\mathrm{Ad}_E\circ(F\circ G)\circ\mathrm{Ad}_{E^*}
\end{equation}
is entanglement breaking. After three applications of $\Theta$, the two paths that have not reached the flag are positive multiples of $\Phi_1\Phi_2\Phi_1$ and $\Phi_2\Phi_1\Phi_2$. Both are entanglement breaking, because composition of an entanglement-breaking map with a CP map, on either side, preserves that property. Every path reaching the absorbing flag has a fixed one-dimensional output and is also entanglement breaking. The initial pinching removes all coherences between the input blocks; the sum of these separable Choi contributions is separable. Therefore $\Theta^3$ is entanglement breaking.
\end{proof}

\subsection{A trace-preserving PPT channel on \texorpdfstring{$M_{16}$}{M16} with the same index}

Pullagurla~\cite{Pullagurla26} observed that the rectangular factors $M_{10}\to M_6\to M_{10}$ permit channels in dimensions $17$ and $16$, whose squares contain the entangled composition up to local filters. We use a simultaneous normalisation of the same two factors to preserve the reverse entanglement-breaking composition as well.

First, $F^*(I_6)>0$ can be checked without numerical eigenvalues. Let $U_0$ have the unnormalised symmetric basis columns in the order $(00,01,02,03,11,12,13,22,23,33)$ and put
\begin{equation}
D_s=\diag(1,2,2,2,1,2,2,1,2,1),\qquad C_\mu=V_0^TT_\mu U_0.
\end{equation}
Then $U=U_0D_s^{-1/2}$ and
\begin{equation}\label{eq:faithfulF}
F^*(I_6)=\frac12D_s^{-1/2}\left(\sum_\mu C_\mu^TC_\mu\right)D_s^{-1/2}.
\end{equation}
The middle matrix is an integer Gram matrix, with
\begin{equation}\label{eq:faithfuldet}
\det\left(\sum_\mu C_\mu^TC_\mu\right)
=17540890713862640876656613033437629504257865547776>0.
\end{equation}
The two exact reverse-composition verifiers reconstruct this Gram matrix directly from \eqref{eq:Mmats} and independently verify its determinant. The standard-library verifier uses fraction-free integer elimination.

\begin{theorem}\label{thm:Theta16index}
There exist positive definite $a\in M_{10}$, $b\in M_6$ and $\lambda>0$ such that
\begin{equation}\label{eq:couplednormalisation}
\widehat F=\mathrm{Ad}_{b^{1/2}}\circ F\circ\mathrm{Ad}_{a^{-1/2}},\qquad
\widehat G=\lambda^{-1}\mathrm{Ad}_{a^{1/2}}\circ G\circ\mathrm{Ad}_{b^{-1/2}}
\end{equation}
are trace-preserving PPT maps. The channel on $M_{16}$ given by
\begin{equation}\label{eq:Theta16}
\Theta_{16}\begin{pmatrix}X&Z'\\W'&Y\end{pmatrix}
=\begin{pmatrix}\widehat G(Y)&0\\0&\widehat F(X)\end{pmatrix},
\qquad X\in M_{10},\ Y\in M_6,
\end{equation}
has entanglement-breaking index exactly three.
\end{theorem}
\begin{proof}
Positive definiteness of $J(F\circ G)$ implies that $(F\circ G)^*=G^*F^*$ sends every nonzero positive matrix to a positive definite matrix: its pairing with a rank-one projector is a strictly positive product-vector expectation of the Choi matrix. Hence the map
\begin{equation}
b\longmapsto\frac{G^*F^*(b)}{\tr[G^*F^*(b)]}
\end{equation}
is a continuous self-map of the compact convex set of density matrices on $\C^6$. A fixed point exists by Brouwer's fixed-point theorem~\cite{Brouwer11} and is positive definite. Thus $G^*F^*(b)=\lambda b$ with $\lambda>0$. Put $a=F^*(b)$. Since $b\ge\epsilon I_6$ for some $\epsilon>0$, \eqref{eq:faithfulF} gives $a\ge\epsilon F^*(I_6)>0$.

The adjoints of the two maps in \eqref{eq:couplednormalisation} send the corresponding identities to themselves:
\begin{equation}
\widehat F^*(I_6)=a^{-1/2}F^*(b)a^{-1/2}=I_{10},\qquad
\widehat G^*(I_{10})=\lambda^{-1}b^{-1/2}G^*(a)b^{-1/2}=I_6.
\end{equation}
Invertible local congruences preserve complete positivity and the PPT property. The intermediate filters cancel in both compositions, giving
\begin{align}
\widehat G\widehat F
&=\lambda^{-1}\mathrm{Ad}_{a^{1/2}}\circ(GF)\circ\mathrm{Ad}_{a^{-1/2}},\label{eq:forwardfiltered}\\
\widehat F\widehat G
&=\lambda^{-1}\mathrm{Ad}_{b^{1/2}}\circ(FG)\circ\mathrm{Ad}_{b^{-1/2}}.\label{eq:reversefiltered}
\end{align}
Their Choi matrices are related to those of $GF$ and $FG$ by invertible local congruences. The first composition is therefore not entanglement breaking, whereas the second is entanglement breaking. The block channel \eqref{eq:Theta16} is trace preserving and PPT. Its square has $\widehat G\widehat F$ as a local corner, and its cube has only the paths $\widehat F\widehat G\widehat F$ and $\widehat G\widehat F\widehat G$, both entanglement breaking. This proves the asserted index.
\end{proof}

Eventual entanglement breaking is established more generally in Refs.~\cite{Park26EB,TurtureanBao26,LiuQiao26}. In particular, the bound $2(d-1)$ for compositions on $M_d$ allows distinct PPT maps. The exact index-three results above concern the two specified channels and do not assert that every composition of three PPT channels is entanglement breaking. The smaller channel dimension was proposed in Ref.~\cite{Pullagurla26}; the simultaneous normalization here preserves the separable reverse composition as well.

\subsection{Consequences for key, and the relation to the certificate}

\begin{corollary}\label{cor:ppt2key}
The normalised state $Z/\tr Z$ on $\C^{10}\otimes\C^{10}$ and the Choi states of $\Theta^2$ and $\Theta_{16}^2$ are PPT entangled states in $\cZ$, hence with $\KD=0$ against all LOCC protocols with an eavesdropper holding a purification and the public record. Every normalized nonzero output of a finite LOCC protocol on their tensor powers passes a $K$-symbol privacy test with probability at most $\beta_K=(1+\sqrt K)/(2K)$. Its candidate classical key, including the adversary, has fidelity at most $\beta_K$ to every ideal key, by Lemma~\ref{lem:classical-privacy-lift}. Both $\Theta^2$ and $\Theta_{16}^2$ have $\Ptw=\Qtw=P=Q=0$.
\end{corollary}
\begin{proof}
As in the proof of Theorem~\ref{thm:main}, $Z=(F^\top\otimes G)(\ketbra{u_6}{u_6})$ with $F^\top=T\circ F^\dagger\circ T$ and $G$ both CP and completely copositive, so $(F^\top,G,u_6,\cS=\cC)$ is a certificate (Definition~\ref{def:cert} does not require trace preservation); Theorem~\ref{thm:zerokey} gives the key statements, and both $\Theta^2$ and $\Theta_{16}^2$ are compositions of two PPT channels, so Theorem~\ref{thm:main} applies.
\end{proof}

This is the zero-key statement in the title of~\cite{OpenAI26}, proved there for a specified class of almost-surely terminating protocols and placed in the certified family by~\cite{Blakaj26}; the mechanism, a product $\cC=F^\sharp\otimes G$ of local CP and co-CP maps applied to the maximally entangled vector (with $F^\sharp=T_{10}\circ F^*\circ T_6$ the transpose-Kraus map, $J(GF)=(F^\sharp\otimes G)(\ketbra{u_6}{u_6})$), is the case $\cS=\cC$ of Definition~\ref{def:cert}. The NPT reference state $\seed$ of Sec.~\ref{sec:smcert} requires the auxiliary map $\cS\ne\cC$, which is why it can be NPT, whereas every composition of PPT maps is PPT. The formalisation released with~\cite{OpenAI26} covers the original dimension-ten PPT pair and the non-entanglement-breaking square of the dimension-$21$ channel; it does not cover the key statement or the reverse-composition and index-three results added here. The rational quotient, reverse-separability and faithful-normalisation calculations in this section have their own accompanying exact verifiers.

\section{Resolved questions and open problems}\label{sec:smopen}

The rank-two boundary-margin question is answered by Theorem~\ref{thm:twocopy} and Sec.~\ref{sec:smkernel}. We first record related contemporaneous results, then retain the previous numbers for the remaining open questions.

\subsection{Relation to contemporaneous work}\label{sec:concurrent-comparison}

Gao's crossed-coherence bound, as presented in Appendix B of Zhang~\cite{Zhang26}, sharpens the certified privacy-test ceiling to $1/K$. It improves the fidelity exponent from $R/2$ to $R$ and removes the factor two from the certified relative-entropy key bound. It also upgrades the private-state inequalities in Sec.~\ref{sec:pure-helper-immunity} to the corresponding exact pure-input and flagged-channel formulas. The proofs here use the bound $\beta_K=(1+\sqrt K)/(2K)$ from Ref.~\cite{Blakaj26}, which already proves Theorem~\ref{thm:main} in our first arXiv version. The universal zero-key extension of that bound also appears in Appendix G of Ref.~\cite{Zhang26}, where it is attributed to Gao; Sec.~\ref{sec:smcont} gives the local-balancing proof from the criterion of Pankowski and Horodecki~\cite{PankowskiHorodecki11}.

Faisal's second version~\cite{Faisal26v2} gives further certified NPT states in local dimensions three through seven and larger Werner intervals. These broaden the available examples to which the channel and activation arguments can be applied. The explicit certified NPT inputs used in the present proofs follow from the original dimension-eight certificate~\cite{Faisal26}; the multiple-vector example in \eqref{eq:multivector-explicit} uses that certificate as well.

\subsection{Remaining questions}

\setcounter{problem}{1}
\begin{problem}[Positive key from NPT bound entanglement]\label{prob:key}
Is there an NPT state with $\ED=0$ and $\KD>0$? The product $\seed\otimes\tau_0$ is one-copy entanglement undistillable but four-copy entanglement distillable (Theorems~\ref{thm:omega1} and~\ref{thm:omega4}), so it does not answer this existence question. More generally, Theorem~\ref{thm:tau-universal} excludes every product $\rho_{\mathrm{NPT}}\otimes\tau_0$. A different state and an all-copy entanglement undistillability argument are required. The two-copy and three-copy distillability of this particular product remain undetermined here. The exact identity $\SN(\tau_0^{\otimes n})=2^n$ (Theorem~\ref{thm:s7-helper-tensor-sn}) excludes a Schmidt-number-three decomposition of its square as a way to prove two-copy entanglement undistillability; it does not decide that distillability question.
\end{problem}

\begin{problem}[The activator's key]\label{prob:activator}
Is $\KD(\eta_8)=0$? The exact value of its relative entropy gives $0\le\KD(\eta_8)\le E_R(\eta_8)=0.0763045224\ldots$ (Theorem~\ref{thm:eta-ER}); no positive lower bound or zero-key converse is proved. Since $\Ptw(\cA_8)=\KD(\eta_8)$, a zero-key answer would make Theorem~\ref{thm:activation} a superactivation of two-way private capacity from two zero-key channels. Proposition~\ref{prop:witness} places $\eta_8$ at trace distance at least $1/572$ from the certified family, while Proposition~\ref{prop:immediate} rules out the immediate key-measurement protocol. Its Schmidt number two and the entanglement-breaking square of $\cA_8$ do not decide its key rate; the former is shared by the positive-key state $\tau_0$.
\end{problem}

\begin{problem}[Delayed quantum capacity in fixed dimension]\label{prob:delayed}
Is there $p\in(0,a]$ with $Q(\cM_p)=0$? Theorem~\ref{thm:horizonSM} gives $Q^{(1)}(\cM_{p_N}^{\otimes n})=0$ for $n\le N$, and Theorem~\ref{thm:uniform} shows $Q(\cM_{p_N})\to0$; a positive answer would give a strictly NPT member of this four-dimensional family with zero quantum and positive private capacity, beyond the PPT limit $\cM_0$, and together with Theorem~\ref{thm:erasure} a fixed-dimension superactivation of $Q$ inside the family.
\end{problem}

\paragraph{Further tensor-margin questions.}
The rank-two boundary-margin problem posed in the previous version is resolved by Theorem~\ref{thm:twocopy}: $m_n(d)=(1-2/d)(1-1/d)^{n-1}$ for every $n$, and the finite-horizon parameters now use this exact value. The broader question remains: determine $\min_{\norm v=1,\SR(v)\le r}\bra v(\rho^{\PT})^{\otimes n}\ket v$ for Werner states, in particular for NPT parameters and $n\ge3$, or establish sharp lower bounds that hold uniformly in $n$. The proof in Sec.~\ref{sec:smkernel} uses the separability of $I-\Phi_d$ and does not extend automatically to an NPT Werner operator.

\setcounter{problem}{5}
\begin{problem}[Distributed extendibility of Werner states]\label{prob:pq}
For $d\ge3$, determine the symmetric $(p,q)$-extendibility region of $W_d(f)$. Proposition~\ref{prop:wernerpq} gives the combined sufficient condition \eqref{eq:wernersuff}, while Theorems~\ref{thm:pq-star-converse} and~\ref{thm:pq-overlap-converse} give complementary necessary conditions. For the reference state $\seed$ at $q=8$, a finite symmetric extension is constructed for $8\le p\le10106$, and every $p\ge10129$ is excluded, including limits with unbounded finite share dimensions; the twenty-two cases $10107\le p\le10128$ remain open. For $d=3,N=5,q=2$, the infimum of the admissible $f$ lies between $-41/49$ and $-1769/2500$, by \eqref{eq:pq-qutrit-interval}. The exact rational construction improves the determinant construction and the restricted logical-register recovery model described in Sec.~\ref{sec:pq}; unrestricted optimality remains open. Proposition~\ref{prop:s7-endpoint-factorization} gives necessary structure at $N=(d-1)q$, without establishing endpoint existence, and Proposition~\ref{prop:s7-two-register} rules out only the specified two-register modification of the reference construction. Neither result resolves the twenty-two cases above.
\end{problem}

\begin{problem}[Continuity]\label{prob:continuity}
Is $\Qtw$ continuous at every remaining rank-deficient positive-capacity channel, and is $\Ptw$ continuous in all finite dimensions? Is $\KD$ continuous at every positive-key bound entangled state?

Section~\ref{sec:smcont} proves continuity of $\Qtw$ and $\Ptw$ at every respective zero point, without a rank or certificate assumption. Both capacities are continuous on the entire qubit-input, qubit-output channel set (Theorem~\ref{thm:s7-adaptive-qubit-continuity}). At positive $\Qtw$, the same conclusion holds whenever the minimal complement is injective or surjective as a linear map, and along perturbations preserving its linear rank (Corollary~\ref{cor:s7-adaptive-continuity} and Proposition~\ref{prop:s7-adaptive-fixed-rank}). The existing full-rank Choi result for $\Qtw$ is retained. Higher-dimensional rank-increasing perturbations outside these classes remain uncovered; Proposition~\ref{prop:s7-adaptive-obstruction} shows that the particular factorisation used here cannot settle all of them. The ebit-funding argument also does not apply at $\Qtw=0<\Ptw$.

For states, Theorem~\ref{thm:s7-zero-state} and Corollary~\ref{cor:s7-zero-positiveED} prove continuity of $\KD$ whenever $\KD=0$ or $\ED>0$. Thus a possible remaining discontinuity must occur at $\ED=0<\KD$. The zero-key assistance estimate does not establish a general bound of the form $\KD(\rho\otimes\Phi_D)\le\KD(\rho)+O(\log D)$ at those positive-key states. The zero-capacity Choi equivalences likewise do not identify positive state and channel rates. The full problem therefore remains open.
\end{problem}

\begin{problem}[PPT compositions and tensor-stable maps]\label{prob:ppt2}
The PPT-squared conjecture holds in dimension three~\cite{CMW19,CYT19} and fails for the maps $M_{10}\to M_6\to M_{10}$ of Theorem~\ref{thm:ppt2} and the channel squares on $M_{21}$ and $M_{16}$ in Theorems~\ref{thm:Thetaindex} and~\ref{thm:Theta16index}; the smaller block construction was proposed in~\cite{Pullagurla26}. For which $4\le d\le9$ does the two-map conjecture fail, and what is the smallest dimension of a trace-preserving PPT channel whose square is not entanglement breaking? Both specified channels have entanglement-breaking index exactly three. Whether every composition of three PPT channels is entanglement breaking remains a different question. By Theorem~\ref{thm:main}, for a PPT channel $\Phi$ the private-capacity index $\min\{m:\Ptw(\Phi^m)=0\}$ belongs to $\{1,2\}$; both values occur, since PPT channels with positive two-way key exist, including the limit $\cM_0$ of Sec.~\ref{sec:smprivate}.

Is there a tensor-stable positive map that is neither CP nor co-CP? M\"uller-Hermes, Reeb and Wolf~\cite{MRW16} showed that such a map would yield NPT bound entanglement and would contradict the PPT-squared conjecture. Both consequences are now known to hold, so neither excludes such a map, but the existence question remains open. Proposition~\ref{prop:schwarz} constructs only completely copositive tensor-stable $2$-positive maps.
\end{problem}

\end{document}